\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.25in]{geometry}
\usepackage{verbatim}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{float}
\usepackage{aliascnt}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{cleveref}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\ddiv}{div}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ver}{Ver}

\DeclareMathOperator{\Pic}{Pic}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\torz}[1]{\Z/#1\Z}
\newcommand{\tg}[2]{\Z/#1\Z\times\Z/#2\Z}
\newcommand{\dm}[1]{\langle #1\rangle}
\newcommand{\ClCusp}{\Cl^{c}}
\newcommand{\Cart}{\mathcal{C}}

\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{remark}{Remark}
\sharedtheorem{example}{Example}
\numberwithin{equation}{section}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}

\newcommand{\lmfdbec}[3]{\href{https://www.lmfdb.org/EllipticCurve/Q/#1/#2/#3}{#1.#2#3}}

\newcommand{\lmfdbnewform}[4]{\href{https://www.lmfdb.org/ModularForm/GL2/Q/holomorphic/#1/#2/#3/#4}{#1.#2.#3.#4}}
\newcommand{\lmfdbnf}[1]{\href{https://www.lmfdb.org/NumberField/#1}{#1}}
\newcommand{\xpoint}[1]{\href{https://x1mn-sporadic.github.io/point.html?id=#1}{#1}}

\newcommand{\gitrev}{f6fd8ebfda3d3c25d3a4f41b52c1475d36a5fff0}
\newcommand{\gitrevshort}{f6fd8eb}
\newcommand{\gitlink}[2]{\href{https://github.com/F-Najman/deg10_torsion/blob/\gitrev/#1}{#2}}
\newcommand{\githubbare}[1]{\href{https://github.com/F-Najman/deg10_torsion/blob/\gitrev/#1}{\path{#1}}}
\newcommand{\githubdir}[1]{\href{https://github.com/F-Najman/deg10_torsion/tree/\gitrev/#1}{\path{#1}}}

\title[Torsion over number fields of degree $10$]
      {Torsion of elliptic curves over number fields of degree $10$}
\author{Filip Najman}
\address{University of Zagreb Faculty of Science, Department of Mathematics,
Bijeni\v cka cesta 30, 10000 Zagreb, Croatia}
\email{fnajman@math.hr}
\thanks{The author was supported by the Croatian Science Foundation under the project no.\ IP-2022-10-5008, by the project ``Implementation of cutting-edge research and its application as part of the Scientific Center of Excellence for Quantum and Complex Systems, and Representations of Lie Algebras'', PK.1.1.10.0004, co-financed by the European Union through the European Regional Development Fund -- Competitiveness and Cohesion Programme 2021--2027, and by the European Union -- NextGenerationEU through the National Recovery and Resilience Plan 2021--2026, via an institutional grant of the University of Zagreb Faculty of Science, IK IA 1.1.3, Impact4Math.}

\begin{document}

\begin{abstract}
We determine all the groups that appear as the torsion group of an elliptic curve over a number field of degree $10$.
There are $69$ such groups, and $53$ of them appear as the torsion group of infinitely many $\overline{\Q}$-isomorphism
classes of elliptic curves over number fields of degree $10$. For $4$ of the groups, namely $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$, we also
determine all the elliptic curves over number fields of degree $10$ that realize them, and there are only finitely many.
These four groups were not known to occur over number fields of degree $10$.
The proofs combine the global method of Derickx, Hecke sieves, formal immersion criteria at the prime $2$, and
Riemann-Roch computations on modular curves and their quotients over finite fields.
\end{abstract}

\date{\today}
\maketitle

\section{Introduction}\label{sec:intro}

Let $E$ be an elliptic curve over a number field $K$. By the Mordell-Weil theorem
$E(K)\simeq E(K)_\tors\times \Z^r$, and by Merel's theorem \cite{merel} the torsion subgroup
$E(K)_\tors$ is bounded in terms of $d=[K:\Q]$ alone. Hence, for every $d\geq 1$ the set
\[
\Phi(d):=\{\,E(K)_\tors \;:\; [K:\Q]=d,\ E/K \text{ an elliptic curve}\,\}
\]
is finite. The set $\Phi(1)$ was determined by Mazur \cite{mazur}, building on work of
Kubert \cite{kubert}, and $\Phi(2)$ by Kamienny \cite{kamienny}, building on work of Kenku and
Momose \cite{KM}. Derickx, Etropolski, van Hoeij, Morrow and Zureick-Brown \cite{DEHMZ}
determined $\Phi(3)$, using earlier work of Jeon, Kim and Schweizer \cite{JKS}, Parent
\cite{parent} and Najman \cite{najman}. Derickx and Najman \cite{DN} determined $\Phi(4)$, using
earlier work of Jeon, Kim and Park \cite{JKP} and Bruin and Najman \cite{bruin_najman2016}.
The author determined $\Phi(5)$ in \cite{N5}, and $\Phi(6)$, $\Phi(7)$, $\Phi(8)$ and $\Phi(9)$ in \cite{N69}. In this
paper we determine $\Phi(10)$.

Write $\Phi^\infty(d)\subseteq\Phi(d)$ for the subset of groups that occur as $E(K)_\tors$ for
infinitely many $\overline\Q$-isomorphism classes of elliptic curves $E$ over number fields $K$
of degree $d$. The sets $\Phi^\infty(d)$ are known for $d\leq 9$: we have $\Phi^\infty(d)=\Phi(d)$ for $d=1,2$, the sets
$\Phi^\infty(3)$ and $\Phi^\infty(4)$ were determined by Jeon, Kim and Schweizer \cite{JKS} and Jeon, Kim and Park
\cite{JKP}, $\Phi^\infty(5)$ and $\Phi^\infty(6)$ by Derickx and Sutherland \cite{DS}, and $\Phi^\infty(7)$,
$\Phi^\infty(8)$ and $\Phi^\infty(9)$ by Najman and Varivoda \cite{NV}. We also determine $\Phi^\infty(10)$.

Closely related is the set $S(d)$ of primes $p$ for which there exists an elliptic curve over a
number field of degree $d$ with a point of order $p$. The sets $S(d)$ for $d\leq 8$ follow from the work of Mazur,
Kamienny, Kenku and Momose, Parent, Derickx, Kamienny, Stein and Stoll, and Khawaja
\cite{mazur,kamienny,KM,parent,DKSS,khawaja}, and Derickx and Stoll \cite{DSt} developed tools that rule out most primes
for any given $d$. The author \cite[Theorem 1.1]{Sd} recently determined $S(d)$ for $9\leq d\leq 22$, and in particular
showed that $S(10)$ is the set of primes up to $37$. This is the starting point of our proof.

Our main result is the following theorem.

\begin{theorem}\label{thm:main}
Let $K$ be a number field of degree $10$ and let $E$ be an elliptic curve over $K$. Then $E(K)_\tors$ is isomorphic to
one of the following groups:
\begin{alignat*}{2}
&\torz{n}, \qquad && n=1,\dots,40,\ 42,\ 45,\ 50,\\
&\tg{2}{2n}, \qquad && n=1,\dots, 15,\\
&\tg{3}{3n}, \qquad && n=1,\dots, 6,\\
&\tg{4}{4n}, \qquad && n=1,2,3,\\
&\tg{6}{6n}, \qquad && n=1,2.
\end{alignat*}
Each of these $69$ groups occurs as the torsion group of an elliptic curve over a number field of degree $10$.
\end{theorem}

Of these $69$ groups, the $35$ groups of $\Phi^\infty(1)\cup\Phi^\infty(2)\cup\Phi^\infty(5)$ and the $18$ groups
\begin{gather*}
\torz n,\ n\in\{23,26,27,28,30,32,33,34,36\},\qquad \tg{2}{2n},\ n\in\{9,10,11,12\},\\
\tg39,\quad \tg3{12},\quad \tg48,\quad \tg4{12},\quad \tg66
\end{gather*}
occur for infinitely many $\overline\Q$-isomorphism classes of elliptic curves over number fields of degree $10$
(\Cref{lem:base,prop:families}). The groups $\tg{2}{28}$ and $\tg{2}{30}$ occur because the quintic curves with
torsion $\torz{28}$ and $\torz{30}$ of \cite{N5} gain full $2$-torsion over a quadratic extension
(\Cref{prop:2x28-2x30}). For
$N\in\{29,31,35,37,38,39,40,42,45,50\}$ the group $\torz N$ is the torsion group of an elliptic curve coming from a
point of degree $10$ on $X_1(N)$ found by van Hoeij \cite{vanHoeij} (\Cref{prop:explicit_cyclic}). For the remaining
$4$ groups we also determine all the elliptic curves in question.

\begin{theorem}\label{thm:sporadic}
Let $G$ be one of the groups in the following table, let $K$ be a number field of degree $10$, and let $E/K$ be an
elliptic curve such that $E(K)$ has a subgroup isomorphic to $G$. Then $E(K)_\tors\simeq G$, and up to isomorphism the
pair $(K,E)$ is one of the pairs given in \Cref{sec:sporadic}. The number of these pairs and their fields $K$ are as
follows.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$G$ & pairs $(K,E)$ & fields $K$\\
\midrule
$\tg{2}{26}$ & $2$ & \lmfdbnf{10.6.396320664709.1}, \lmfdbnf{10.2.799905449.1}\\
$\tg{3}{15}$ & $1$ & \lmfdbnf{10.0.306454347.1}\\
$\tg{3}{18}$ & $2$ & \lmfdbnf{10.0.2571428187.1}\\
$\tg{6}{12}$ & $1$ & \lmfdbnf{10.0.4678854192.1}\\
\bottomrule
\end{tabular}
\end{center}
In particular, these $4$ groups occur for only finitely many $\overline\Q$-isomorphism classes of elliptic curves over
number fields of degree $10$.
\end{theorem}

The two pairs with torsion group $\tg{3}{18}$ are defined over the same field, and their elliptic curves are
$2$-isogenous. All the curves of \Cref{thm:sporadic} have $j$-invariants of degree $5$ over $\Q$, which are not
algebraic integers, so none of them has complex multiplication.

The elliptic curves of \Cref{thm:sporadic} are new, and they are listed in \cite{x1mn} as the points
\xpoint{2.26.10.a}, \xpoint{2.26.10.b}, \xpoint{3.15.10.a}, \xpoint{3.18.10.a}, \xpoint{3.18.10.b} and \xpoint{6.12.10.a}.
We found them in the course of this work, so the groups $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$ were not
known to occur in degree $10$. The elliptic curves with torsion groups $\tg{2}{28}$ and $\tg{2}{30}$ over decic fields of
\Cref{prop:2x28-2x30} (the points \xpoint{2.28.10.a}, \xpoint{2.30.10.a} and \xpoint{2.30.10.b}), which we obtained from the
quintic curves of van Hoeij with torsion $\torz{28}$ and $\torz{30}$, are also new.

The isomorphism of pairs is defined in \Cref{subsec:trace}. Note that $\torz{37}$ occurs in degrees $6$ and $10$, but
in none of the degrees $7$, $8$ and $9$ \cite[Theorem 1.1]{N69}.

Our second main result is the determination of $\Phi^\infty(10)$.

\begin{theorem}\label{thm:infinite}
The set $\Phi^\infty(10)$ consists of the following $53$ groups:
\begin{alignat*}{2}
&\torz{n}, \qquad && n=1,\dots,28,\ 30,\ 32,\ 33,\ 34,\ 36,\\
&\tg{2}{2n}, \qquad && n=1,\dots, 12,\\
&\tg{3}{3n}, \qquad && n=1,\dots, 4,\\
&\tg{4}{4n}, \qquad && n=1,2,3,\\
&\tg{6}{6}. &&
\end{alignat*}
\end{theorem}

Hence the $16$ groups of \Cref{thm:main} that occur for only finitely many $\overline\Q$-isomorphism classes of elliptic
curves over number fields of degree $10$ are
\begin{gather*}
\torz n,\ n\in\{29,31,35,37,38,39,40,42,45,50\},\qquad \tg{2}{2n},\ n\in\{13,14,15\},\\
\tg{3}{15},\quad \tg{3}{18},\quad \tg{6}{12}.
\end{gather*}
For $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$ this is \Cref{thm:sporadic}, and for the cyclic groups
other than $\torz{37}$ and for $\tg{2}{28}$ it follows from the known ranks and gonalities of the modular curves. The
Jacobian of $X_1(2,30)$ also has rank $0$, but the lower bound $10$ for its gonality from \cite[Table 1]{NV} is not
sufficient, and we show that $X_1(2,30)$ has no function of degree at most $10$ over $\Q$ by computing the classes of
all its effective rational cuspidal divisors of degree $10$ (\Cref{prop:inf-2x30}). The hardest case is $\torz{37}$,
as $J_1(37)$ has positive rank and $\gon_\Q X_1(37)=18<2\cdot10$, so neither of the usual criteria applies. As in the
proof of \cite[Proposition 5.7]{NV}, where Najman and Varivoda showed that $X_1(37)$ has only finitely many points of
degree $9$, we reduce this case to a computation of Riemann-Roch spaces on $X_1(37)$ over $\F_2$ (\Cref{prop:inf-37}).

\subsection*{Outline of the proof and of the paper}
As in \cite{DN}, \cite{N5} and \cite{N69}, the classification reduces to showing that certain modular curves
$X_1(m,n)$ have no non-cuspidal points over number fields of degree $10$. We introduce the notation and collect the
general tools from \cite{N69} in \Cref{sec:prelim}. In \Cref{sec:occur} we show that the groups of \Cref{thm:main}
occur, apart from the $4$ groups of \Cref{thm:sporadic}, and in \Cref{sec:groups} we show that $110$ groups have to be
ruled out. Over a number field $K$ of degree $10$ with $\tg mn\subseteq E(K)$ we have $m\in\{1,2,3,4,6,11,22\}$, and for
$m\in\{3,4,6\}$ the problem becomes one about points of degree $5$ over $\Q(\zeta_m)$.

The global method of Derickx \cite[Proposition 4.3]{DN}, combined with arguments with diamond operators, eliminates
the groups $\torz n$ of $\mathcal M_{10}$ with $n\geq 95$ apart from $n\in\{99,100,105,117\}$ (\Cref{sec:global}). The groups
$\tg mn$ with $m\geq3$ are treated in \Cref{sec:mxn}, and the groups $\tg{2}{2n}$, together with the cyclic groups
that \Cref{lem:isogeny} reduces to them, in \Cref{sec:2x2n}. The remaining cyclic groups are treated in
\Cref{sec:sieve,sec:formal,sec:further}: with the Hecke sieve of \cite[Proposition 5.5]{DN} and computations with
the Picard groups of modular curves over finite fields, often after pushing the divisors forward to a curve of
smaller level (\Cref{sec:sieve}), with formal immersion criteria at the prime $2$ (\Cref{sec:formal}), and, together with $\tg{3}{39}$, with
combinations of these methods on quotients of $X_1(n)$ (\Cref{sec:further}). In \Cref{sec:sporadic} we construct the
elliptic curves with torsion groups $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$ and determine all the
points of the relevant degree on the corresponding modular curves, which also rules out the groups properly containing
them. We prove \Cref{thm:main,thm:sporadic} in \Cref{sec:proof} and \Cref{thm:infinite} in \Cref{sec:infinite}, and
the computations are described in \Cref{sec:computations}.

\subsection*{Data availability and reproducibility}
The code, the stored logs and the data of the computations described in this paper are available at
\begin{center}
\url{https://github.com/F-Najman/deg10_torsion}
\end{center}
This paper refers to the revision \texttt{\gitrevshort} of this repository, and the links in the paper point to this
revision. The \texttt{README} file there lists, statement by statement, which scripts establish each claim and which
logs they produced, and also the checks that the proofs do not need (see \Cref{sec:computations}). In the digital form
of this article, the words reporting a computation, such as ``we \gitlink{computations/witness_C29.m}{compute}'', are
hyperlinks to the script that carries it out.

\subsection*{AI disclosure and comments}
AI models were extensively used in the work leading to this paper. After completing \cite{DN} (with Derickx) and
\cite{N5} and giving talks about this work, I was asked several times whether we could do such a classification
for number fields of degree $d>5$. My answer was that I thought it was not possible as it would require explicit
computations that did not seem feasible to me. To check whether this was correct, in mid-October 2026 I asked AI
whether this was possible, and whether it could do it. To my surprise, it was able to complete the
classifications of possible torsion groups of elliptic curves over number fields, not only in degree 6, but later
also in degrees 7, 8, 9 and finally 10. After some initial hesitation about releasing primarily AI-generated mathematics, I
decided that the results were simply too interesting and the mathematics too beautiful to just stay on my
computer.

OpenAI's GPT-6.1 Sol produced almost all of the mathematical content of the first version of the proof and
carried out most of the computations. Anthropic's Claude Opus 5.5 reviewed that version, independently recomputed some of the
computations (see \Cref{sec:computations}) and the explicit examples, wrote the draft of the present manuscript and
organized the code repository.


\section{Notation and auxiliary results}\label{sec:prelim}

We will be using the conventions and notation from \cite[Section 2]{N69}, which we will essentially
repeat here for the convenience of the reader. We also collect the auxiliary results of \cite{N69} that
we use. They are stated there for number fields of degree $6$, $7$, $8$ and $9$, but most of them are
stated for an arbitrary degree $d$, and their proofs do not use the degree otherwise.

\subsection{Modular curves}\label{subsec:modular}
Throughout, $m\mid n$ are positive integers with $mn>4$. We
denote by $X:=X_1(m,n)$ the modular curve parametrizing triples $(E,P,Q)$ consisting of a
generalized elliptic curve $E$ and points $P,Q$ of orders $m$ and $n$ generating a subgroup of
$E[n]$ isomorphic to $\tg{m}{n}$, such that the Weil pairing of $P$ and $(n/m)Q$ is $\zeta_m$. It is a smooth
projective geometrically irreducible curve over $\Z[\zeta_m,\tfrac1n]$, and it is a fine moduli
space when $n>4$ (see \cite[\S 2]{DN} and \cite[\S 2]{DS}). Every curve $X_1(m,n)$ that we use has
$n\geq 5$, so we use the fine moduli interpretation throughout. We write $Y_1(m,n)$ for the open
subscheme obtained by removing the cusps, and $J:=J_1(m,n)$ for the Jacobian of $X$. We
abbreviate $X_1(n):=X_1(1,n)$ and $J_1(n):=J_1(1,n)$. For $m\leq 2$ the curve $X$ is defined
over $\Q$. For $d\geq1$ we write $X^{(d)}$ for the $d$-th symmetric power of $X$, so that
$X^{(d)}(\Q(\zeta_m))$ is the set of effective $\Q(\zeta_m)$-rational divisors of degree $d$ on $X$. For a curve
$X$ over a field $F$ with a set of cusps, such as $X_1(m,n)$ over $\Q(\zeta_m)$ or a quotient of it, we
write $\ClCusp_F X$ for the subgroup of $J_X(F)$ generated by the classes of the $F$-rational
divisors of degree $0$ supported on the cusps. For a curve $X$ we write
$\gon_k X$ for its gonality over a field $k$, and $J_X$ or $J(X)$ for its Jacobian. For a divisor $D$ on a curve $X$ over a field $k$
we write $L(D):=\{f\in k(X)^\times:\ddiv(f)+D\geq0\}\cup\{0\}$ for its Riemann-Roch space and $\ell(D)=\dim L(D)$.
Similarly, we write $\Omega(D)$ for the space consisting of $0$ and the non-zero differentials
$\omega$ on $X$ with $\ddiv(\omega)\geq D$. Then $\Omega(0)=H^0(X,\Omega^1)$ is the space of
holomorphic differentials on $X$, and if $D=\sum_P m_PP$ is effective, then $\Omega(D)$ is its
subspace of the differentials that vanish to order at least $m_P$ at every $P$. The
Riemann-Roch theorem states that $\ell(D)=\deg D+1-g+\dim\Omega(D)$, where $g$ is the genus
of $X$.

The cusps of $X_1(m,n)$ correspond to N\'eron $k$-gons with $m\mid k\mid n$ together with a level
structure (see \cite[\S 2]{DN}). All cusps are defined over $\Q(\zeta_n)$, and
$\Gal(\Q(\zeta_n)/\Q(\zeta_m))$ acts on them through its action on $\mathbb G_m$. The cuspidal
subscheme is finite \'etale over $\Z[\zeta_m,\tfrac1n]$. We denote by $c_0$ the cusp given by
the N\'eron $n$-gon together with the level structure $(a,b)\mapsto (\zeta_m^a,b)$ (see
\cite[Lemma 2.8]{DN}), which is $\Q(\zeta_m)$-rational, and by $c_\ast$ an arbitrary $\Q(\zeta_m)$-rational
cusp used as a base point. For a cusp $c$
we write $\sigma_q(c)$ for its image under the automorphism $\zeta_n\mapsto\zeta_n^q$ of $\Q(\zeta_n)$.
When we list the degrees of closed cusps or of Galois orbits of cusps, $a^r$ stands for $r$ of them of
degree $a$.

For a congruence subgroup $\Gamma\subseteq\SL_2(\Z)$ we write $\overline\Gamma$ for its image
in $\PSL_2(\Z)$. The curve $X_1(m,n)_\C$ is the modular curve of the group
$\Gamma_1(n)\cap\Gamma(m)$, and for $n>2$ we have
$[\PSL_2(\Z):\overline{\Gamma_1(n)\cap\Gamma(m)}]=\tfrac m2\,n^2\prod_{\ell\mid n}(1-\ell^{-2})$,
the product being over the primes dividing $n$. We write $i(m,n)$ for this index, and $i(n):=i(1,n)$.

For $a\in(\torz n)^\times$ we write $\dm a$ for the diamond automorphism
$(E,P,Q)\mapsto (E,a^{-1}P,aQ)$ of $X_1(m,n)$, which preserves the Weil pairing. For $m\leq 2$
it is the usual diamond operator, which is $(E,P)\mapsto(E,aP)$ on $X_1(n)$ and
$(E,P,Q)\mapsto(E,P,aQ)$ on $X_1(2,n)$. It depends only on $a$ modulo
$\pm1$, and we call $\Delta(n):=(\torz n)^\times/\{\pm1\}$ the group of diamond operators. We write $\Z[\Delta(n)]$ for its group ring, which acts on divisors, on divisor classes and on $J$.
For $a_1,\dots,a_r\in(\torz n)^\times$ we write $X/\dm{a_1,\dots,a_r}$ for the quotient of $X$ by
the subgroup of $\Delta(n)$ generated by $\dm{a_1},\dots,\dm{a_r}$.
For a prime $q\nmid n$ with $q\equiv 1\pmod m$ we write $T_q$ for the Hecke correspondence
$T_q(E,P,Q)=\sum_{G}(E/G,P\bmod G,Q\bmod G)$, the sum being over the $q+1$ subgroups
$G\subseteq E[q]$ of order $q$, and we set
\[
A_q:=T_q-q\dm q-1 .
\]
The congruence $q\equiv1\pmod m$ ensures that $T_q$ preserves the Weil pairing, and that $q$
splits completely in $\Q(\zeta_m)$. The operator $A_q$ commutes with the diamond operators. For a prime $q\mid n$ we
write $U_q$ for the Hecke operator at $q$.

An automorphism of $X_1(m,n)$ of the form $(E,P,Q)\mapsto(E,P',Q')$, where $P',Q'$ are integral linear
combinations of $P$ and $Q$, will be called a \textit{level automorphism}. The diamond operators are level
automorphisms. Some of the level automorphisms are defined over $\Q(\zeta_m)$, namely those that preserve
the Weil pairing.

We will use reduction modulo primes of good reduction also for quotients of $X_1(m,n)$, by the following
result of Liu and Lorenzini.

\begin{lemma}[{\cite[Corollary 4.10]{LL}}]\label{lem:goodred}
Let $f:X\to Y$ be a finite morphism of curves over a number field $F$, and let $\mathfrak p$ be a prime of
$F$. Assume that $X$ has good reduction at $\mathfrak p$ and that $Y$ has positive genus. Then $Y$ has good
reduction at $\mathfrak p$, and $f$ extends to a finite morphism of the smooth models over the localization
of the ring of integers of $F$ at $\mathfrak p$.
\end{lemma}

In particular, every quotient of $X_1(m,n)$ of positive genus by a group of automorphisms defined over
$\Q(\zeta_m)$ has good reduction at the primes above every prime $p\nmid n$, and we use these smooth models
for reduction modulo the primes above $p$.

\subsection{Trace divisors}\label{subsec:trace}
Let $K$ be a number field of degree $10$ and $E/K$ an elliptic curve with
$\tg{m}{n}\subseteq E(K)$. By the Weil pairing $\Q(\zeta_m)\subseteq K$, so $\varphi(m)\mid 10$, and we
put $d_m:=10/\varphi(m)=[K:\Q(\zeta_m)]$. Hence $m\in\{1,2,3,4,6,11,22\}$, and $d_m=10$ for $m\leq2$, $d_m=5$
for $m\in\{3,4,6\}$ and $d_m=1$ for $m\in\{11,22\}$. Choosing generators $P,Q$ with the right Weil pairing we
obtain a point $x\in Y_1(m,n)(K)$. We write $x^{(d_m)}$ for the sum of the
$\Q(\zeta_m)$-conjugates of $x$, each counted $[K:\Q(\zeta_m)(x)]$ times. It is an effective
$\Q(\zeta_m)$-rational divisor of degree $d_m$ on $X$ whose support contains no cusp, and we call it the
\textit{trace divisor} of $x$, usually denoted by $D$. All the arguments below are applied to trace divisors,
so they also cover the case in which the residue field $\Q(\zeta_m)(x)$ is smaller than $K$.

If $\mathfrak p$ is a prime of $\Q(\zeta_m)$ above a prime $p\nmid n$, the reduction of $D$ modulo $\mathfrak p$ is
$\sum_{\wp\mid\mathfrak p}e(\wp/\mathfrak p)[k_\wp:\kappa(x_\wp)]\,x_\wp$, where $\wp$ runs over the primes of $K$ above
$\mathfrak p$, $k_\wp$ is the residue field of $\wp$, and $x_\wp$ is the closed point of $X_{k_{\mathfrak p}}$ given by the
reduction of $x$ modulo $\wp$, with residue field $\kappa(x_\wp)$. In particular, a non-cuspidal closed point which occurs
in the reduction with multiplicity $1$ is $x_\wp$ for a prime $\wp$ which is unramified over $\mathfrak p$ and satisfies
$k_\wp=\kappa(x_\wp)$.

Two pairs $(K,E)$ and $(K',E')$, consisting of a number field and an elliptic curve over it, are
\textit{isomorphic} if there is a field isomorphism $\sigma:K\to K'$ such that $E^\sigma\simeq E'$ over $K'$.

\subsection{Hecke operators and reduction}\label{subsec:hecke}

\begin{proposition}[{\cite[Proposition 2.2]{N69}}]\label{prop:tools}
Let $X$ be $X_1(m,n)$ or its quotient by a subgroup of $\Delta(n)$, and let $q\nmid 2n$ be a prime with
$q\equiv1\pmod m$.
\begin{enumerate}
\item[a)] \textup{(Eichler-Shimura)} $T_{q,\F_q}=\Frob_q+\dm q_{\F_q,*}\Ver_q$ on $J_{X,\F_q}$, where
      $\F_q$ is the residue field of a prime of $\Q(\zeta_m)$ above $q$.
\item[b)] If $L\supseteq \Q(\zeta_m)$ is a number field in which $q$ splits completely, then
      $A_q\bigl(J_X(L)_\tors\bigr)=0$.
\item[c)] $A_q(C)=0$ as a divisor for every $\Q(\zeta_m)$-rational cuspidal divisor $C$.
\item[d)] If $J_X(\Q(\zeta_m))$ is finite, then $[A_q(D)]=0$ for every $\Q(\zeta_m)$-rational divisor $D$ on $X$. In
      particular $A_q(D)$ is principal for every $D\in X^{(d)}(\Q(\zeta_m))$ and every $d$.
\end{enumerate}
\end{proposition}

For $m\leq2$ these are \cite[(2.2), Proposition 2.6, Lemma 2.8 and Lemma 5.4]{DN}. We also need the action
of $T_q$ on all the cusps, not only on the rational ones.

\begin{lemma}[{\cite[Lemma 2.3]{N69}}]\label{lem:cuspHecke}
Let $X$ be $X_1(m,n)$ or its quotient by a subgroup of $\Delta(n)$, let $q\nmid n$ be a prime with
$q\equiv1\pmod m$, and let $\sigma_q\in\Gal(\Q(\zeta_n)/\Q(\zeta_m))$ be the automorphism with
$\sigma_q(\zeta_n)=\zeta_n^q$. For every cusp $c$ of $X$ we have
\[
T_qc=\sigma_q(c)+q\dm q\sigma_q^{-1}(c)
\]
as divisors. Hence $A_qC=(\sigma_qC-C)+q\dm q(\sigma_q^{-1}C-C)$ for every cuspidal divisor $C$, and $A_qC=0$ if
$\sigma_q(C)=C$. The same holds for the reductions modulo a prime $p\nmid qn$, where $\sigma_q$ acts on the
closed cusps through the reduction of the cusps, and in particular $A_qC=0$ for every cuspidal divisor $C$ on
$X_{\F_{p^f}}$ if $q\equiv p^{fk}\pmod n$ for some $k$.
\end{lemma}

Some of our computations use models of $X_1(n)$ and its quotients given by $q$-expansions, which
parametrize the dual objects $(E/\dm P,\ \text{the induced }\mu_n\text{-structure})$. The isomorphism
between the two models conjugates $\dm a$ to $\dm{a}^{-1}$, and on the dual model the
Eichler-Shimura relation reads $T_q=\dm q\Frob_q+q\Frob_q^{-1}$, with annihilator $T_q-\dm q-q$, and the formula of
\Cref{lem:cuspHecke} reads $T_qc=\dm q\sigma_q(c)+q\sigma_q^{-1}(c)$ (see \cite[Section 2.3]{N69}).

We will also use the following results.
\begin{itemize}
\item (\textit{Manin-Drinfeld \cite{manin,drinfeld}}) the class of a degree $0$ cuspidal divisor
      on $X$ is torsion in $J(\Qbar)$;
\item (\textit{Katz \cite[Appendix]{katz}}) if $p>2$ is a prime and $A$ is an abelian variety over a
      number field $L$ with good reduction at a prime $\wp$ of $L$ above $p$ which is unramified
      in $L$, then reduction modulo $\wp$ is injective on $A(L)_\tors$;
\item (\textit{Parent \cite[Proposition 2.3]{parent}}) if $A$ is an abelian variety over a
      number field $L$ with good reduction at a prime $\lambda$ above $2$ which is unramified
      in $L$, then the kernel of reduction modulo $\lambda$ on $A(L)_\tors$ is trivial or of
      exponent $2$ (see \cite[Section 2.3]{N69});
\item (\textit{Abramovich \cite[proof of Theorem 0.1]{abramovich}, with the bound
      $\lambda_1\geq 975/4096$ of Kim-Sarnak \cite[Appendix 2]{kim}}) for a congruence subgroup
      $\Gamma\subseteq\PSL_2(\Z)$,
      \[
        \gon_\C X_\Gamma\geq\tfrac{325}{2^{15}}\,[\PSL_2(\Z):\Gamma];
      \]
\item (\textit{Kato \cite[Corollary 14.3]{kato}}) if $A$ is a quotient of $J_1(n)$ over $\Q$ with
      $L(A,1)\neq0$, then $A(\Q)$ is finite.
\end{itemize}

We use Kato's theorem in the form of the \textit{winding quotient}, as in \cite[Section 2.3]{N69}: we compute, for
each Galois orbit of even Dirichlet characters $\chi$ modulo $n$, the winding submodule of the space of
modular symbols with character $\chi$, and if it is the whole space, then all the factors with
character $\chi$ have finitely many rational points.

\begin{lemma}[{\cite[Lemma 2.4]{N69}}]\label{lem:additive}
Let $K$ be a number field, let $E/K$ be an elliptic curve with $\tg{m}{n}\subseteq E(K)$, and
let $\wp$ be a prime of $K$ above a rational prime $p\nmid n$. Then $E$ does not have additive
reduction at $\wp$.
\end{lemma}

The following proposition is \cite[Proposition 5.2]{DN}, stated also for quotients of $X_1(m,n)$ and for
one prime of $\Q(\zeta_m)$ above $p$ at a time, as in \cite[Proposition 2.5]{N69}.

\begin{proposition}[{\cite[Proposition 2.5]{N69}}]\label{prop:main}
Let $F=\Q(\zeta_m)$, let $p\nmid n$ be a prime, let $X$ be $X_1(m,n)$ or its quotient of positive genus by a
subgroup of $\Delta(n)$, and let $d\geq1$. Assume that $J_X(F)$ is finite and
that one of the following holds:
\begin{enumerate}
\item[a)] $p>2$ and $\gon_FX>d$;
\item[b)] $p=2$ and $\gon_FX>2d$.
\end{enumerate}
Then no effective $F$-rational divisor of degree $d$ on $X$ whose support contains no cusp reduces to a
cuspidal divisor modulo a prime of $F$ above $p$. In particular, if $X=X_1(m,n)$, then every elliptic curve $E$
over a degree $d$ extension $K$ of $F$ with $\tg{m}{n}\subseteq E(K)$ has, for every prime $\mathfrak p$ of $F$
above $p$, good reduction at at least one prime of $K$ above $\mathfrak p$.
\end{proposition}

The proof of \Cref{prop:main} shows a little more, which we will use when the gonality bound is not
available. If $J_X(F)$ is finite, $p$ is odd and $D$ reduces to an effective cuspidal divisor $\overline C$ modulo
a prime above $p$, then $D\sim C$ over a number field unramified above $p$, where $C$ is the lift of $\overline C$,
so $\ell(\overline C)\geq\ell(C)\geq2$ by semicontinuity. For $p=2$ we use the following lemma, which is
\cite[Lemma 5.3]{N69}, whose proof works for any prime
$\mathfrak p$ of $F$ above $2$.

\begin{lemma}[{\cite[Lemma 5.3]{N69}}]\label{lem:doubled}
Let $m\mid n$ with $n$ odd and $mn>4$, let $F=\Q(\zeta_m)$, let $\mathfrak p$ be a prime of $F$ above $2$ with
residue field $k$, and let $d\geq1$. Let $X=X_1(m,n)$, and assume that $J_X(F)$ is finite and that
\[
\ell(2\overline C)=1
\]
for every effective cuspidal divisor $\overline C$ of degree $d$ on $X_k$. Then no effective $F$-rational
divisor of degree $d$ on $X$ whose support contains no cusp reduces to a cuspidal divisor modulo $\mathfrak p$.
\end{lemma}

\begin{lemma}[{\cite[Lemma 2.6]{N69}, \cite[Lemma 5.3]{DN}}]\label{lem:badred}
Let $p\nmid n$ be a prime and let $K\supseteq \Q(\zeta_m)$ be a number field. Suppose that for every
prime $\wp$ of $K$ above $p$ there is no elliptic curve $E'$ over the residue field $\F_\wp$
with $\tg{m}{n}\subseteq E'(\F_\wp)$. Then no elliptic curve $E/K$ with
$\tg{m}{n}\subseteq E(K)$ has good reduction at a prime of $K$ above $p$.
\end{lemma}

Whenever we invoke \Cref{lem:badred}, the hypothesis follows from the Hasse bound, from
Waterhouse's description \cite[Theorem 4.1]{waterhouse} of the possible traces of Frobenius,
or from an explicit enumeration of all elliptic curves over the relevant finite fields.

\subsection{Divisors and level automorphisms}\label{subsec:divisors}

\begin{lemma}[{\cite[Lemma 2.7]{N69}}]\label{lem:closed}
Let $X$ be a curve over a field $F$, and let $D$ and $A$ be effective $F$-rational divisors of
degree $d$ on $X$ with $A\sim D$.
\begin{enumerate}
\item[a)] If $\gon_F X>d$, then $A=D$.
\item[b)] If $D$ is a closed point of degree $d$ and $A\neq D$, then there is a function on $X$ over $F$ of degree
      exactly $d$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma 2.8]{N69}}]\label{lem:orbits}
Let $G$ be a finite group of level automorphisms of $X_1(m,n)$, and let $D$ be a divisor on $X_1(m,n)$ whose
support consists of non-cuspidal points without complex multiplication. Then no element $g\neq1$ of $G$ fixes
a geometric point in the support of $D$. If moreover $gD=D$ for all $g\in G$, then the geometric points in the
support of $D$ form a union of $G$-orbits of length $\#G$, and $D=\sum_O m_O\sum_{x\in O}x$, where $O$ runs
over these orbits. In particular $\#G\mid\deg D$.
\end{lemma}

\begin{lemma}[{\cite[Lemma 2.9]{N69}}]\label{lem:stab}
Let $F=\Q(\zeta_m)$, let $p\nmid n$ be a prime, and let $X$ be $X_1(m,n)$ or its quotient of positive genus by a
subgroup of $\Delta(n)$. Let $g$ be a level automorphism of $X$ defined
over $F$, which maps cusps to cusps and extends to the smooth model of $X$ over the primes above $p$, such
that $(g-1)J_X(F)$ is finite. Let $D$ be an effective $F$-rational divisor of degree $d$ on $X$, and let $C$
be an effective cuspidal divisor of degree $e$ defined over a number field $L\supseteq F$ which is unramified
above $p$, such that $g$ fixes the reduction of $D-C$ modulo a prime above $p$. Assume that one of the following
holds:
\begin{enumerate}
\item[a)] $p$ is odd, $C$ is $F$-rational and $\gon_F X>d+e$,
\item[b)] $p$ is odd and $\gon_\C X>d+e$,
\item[c)] $p=2$ and $\gon_\C X>2(d+e)$,
\item[d)] $p=2$, $C$ is $F$-rational, $g$ has odd order and acts trivially on $J_X(F)[2]$, and
      $\gon_F X>d+e$.
\end{enumerate}
Then $gD+C=D+gC$. In particular, if the support of $D$ contains no cusp, then $gD=D$ and $gC=C$.
\end{lemma}

Every level automorphism of $X$ defined over $F$ satisfies the assumption on $g$ if $J_X(F)$ is finite. For
$m=1$ and $g=\dm a$ the assumption holds if all the factors of $J_X$ on which $\dm a$ acts non-trivially have
finitely many rational points, in particular if every character $\chi$ for which the winding submodule is not
the whole space satisfies $\chi(a)=1$.

\begin{lemma}[{\cite[Lemma 2.10]{N69}}]\label{lem:quadchar}
Let $C$ be a smooth projective curve over $\F_q$ with $q$ odd, and let $f$ be a function on $C$ with $\ddiv(f)=2A$ for a divisor
$A$. For a divisor $Z=\sum n_PP$ whose support is disjoint from that of $\ddiv(f)$ put
$\chi_f(Z)=\prod_P N_{\F_q(P)/\F_q}(f(P))^{n_P}$ modulo $\F_q^{\times2}$. Then $\chi_f$ induces a homomorphism
$\chi_f:\Pic^0(C)\to\F_q^\times/\F_q^{\times2}$, which is trivial on every subgroup of odd order.
\end{lemma}

\begin{lemma}[{\cite[Proposition 2.2]{DSt}, \cite[Lemma 2.13]{N69}}]\label{lem:tree}
Let $X$ be $X_1(n)$ or its quotient by a subgroup of $\Delta(n)$, and let $q\nmid n$ be a prime. Let
$L$ be a divisor on $X_\C$ whose support consists of non-cuspidal points at which the elliptic curve has no
complex multiplication. If $A_qL=0$, then $L=0$.
\end{lemma}

\begin{lemma}[{\cite[Lemma 8.1]{N69}}]\label{lem:mult}
Let $X$ be a smooth projective geometrically integral curve over a field $k$, and let $B=T-U$
with $T,U$ effective divisors of the same degree. Let $\mathcal L,\mathcal M$ be line bundles on $X$,
and choose $0\neq F\in H^0(X,\mathcal L(-T))$ and $H\in H^0(X,\mathcal M(-T))$. If the linear map
\[
H^0(X,\mathcal L)\longrightarrow H^0(U,\mathcal L|_U)\oplus \frac{H^0(X,\mathcal L\otimes\mathcal M)}{F\cdot H^0(X,\mathcal M)},\qquad G\longmapsto\bigl(G|_U,\ GH \bmod F\cdot H^0(X,\mathcal M)\bigr)
\]
is injective, then $\ell(B)=0$. The same holds if several sections $H$ are used.
\end{lemma}

We will use the following consequence of the results of Clark, Corn, Rice and Stankewicz on torsion of elliptic curves
with complex multiplication.

\begin{lemma}\label{lem:CM}
Let $K$ be a number field whose degree divides $10$, and let $E/K$ be an elliptic curve with complex multiplication.
Then $E(K)_\tors$ is isomorphic to $\torz m$ for $m\in\{1,2,3,4,6,7,10,11,22,31,50\}$, to $\tg2m$ for
$m\in\{2,4,6,22\}$, or to $\tg33$.
\end{lemma}

\begin{proof}
For $[K:\Q]=10$ this is \cite[Section 4.10]{CCRS14}. If $[K:\Q]$ is a proper divisor of $10$, then by \Cref{lem:base}
there is a number field $K'\supseteq K$ of degree $10$ with $E(K')_\tors=E(K)_\tors$.
\end{proof}

All these groups lie in $\mathcal G_{10}$ (\Cref{sec:groups}), and none of them contains a group of $\mathcal M_{10}$ or one
of the groups $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$. Hence, in the trace divisor of a point giving such a
subgroup over a number field of degree $10$, every point corresponds to an elliptic curve without complex multiplication,
as its residue field has degree dividing $10$, and \Cref{lem:orbits} applies.

The following lemma generalizes \cite[Lemma 11.7]{N69}.

\begin{lemma}\label{lem:section}
Let $F=\Q(\zeta_m)$, let $X=X_1(m,n)$ with $J_X(F)$ finite, let $\mathfrak p$ be a prime of $F$ above an odd prime
$p\nmid n$, and let $g$ be a level automorphism of $X$ defined over $F$, of order $r$. Let $D$ be an effective
$F$-rational divisor on $X$ whose support contains no cusp, and suppose that its reduction modulo $\mathfrak p$ is
$D'+C'$, where $D'$ has non-cuspidal support and satisfies $gD'=D'$, and $C'$ is an effective cuspidal divisor. If
$$\ell\Bigl(D'+\sum_{j=0}^{r-1}g^jC'\Bigr)=1$$
on $X_{k_{\mathfrak p}}$, then $gD=D$ and $gC'=C'$. In particular, if $g$ acts on the geometric cusps of $X$ with all
orbits of length $r$, then $r\mid\deg C'$.
\end{lemma}

\begin{proof}
The cusps of $X$ are defined over $\Q(\zeta_n)$, which is unramified above $p$, so $C'$ lifts to an effective
cuspidal divisor $C$ over a number field $L\supseteq F$ which is unramified above $p$. As in \cite[proof of Lemma 2.9]{N69},
the class $[gD-D-gC+C]\in J_X(L)$ is torsion, by the finiteness of $J_X(F)$ and the Manin-Drinfeld theorem. It
reduces to $[gD'-D']=0$ modulo a prime above $\mathfrak p$, so it is $0$ by Katz's result. Put
$\Omega=\sum_{j=0}^{r-1}g^jC$. The divisors $D+\Omega-C$ and $gD+\Omega-gC$ are effective and linearly equivalent, and
both reduce to $D'+\sum_jg^jC'$. By semicontinuity $\ell(D+\Omega-C)\leq1$, so $D+\Omega-C=gD+\Omega-gC$, and hence
$D-gD=C-gC$. The left side has non-cuspidal support and the right side is cuspidal, so $gD=D$ and $gC=C$, and hence $gC'=C'$. If
all the orbits of $g$ on the geometric cusps have length $r$, then the coefficients of the $g$-invariant divisor $C'$ are
constant on these orbits, so $r\mid\deg C'$.
\end{proof}

\subsection{The Hecke sieve and push-forwards}\label{subsec:sieve}

Let $X=X_1(m,n)$ with $J(\Q(\zeta_m))$ finite, let $\mathfrak p$ be a prime of $\Q(\zeta_m)$ above a
prime $p\nmid n$, with residue field $k=\F_{p^f}$, and let $D$ be the trace divisor of a point
$x\in Y_1(m,n)(K)$, where $[K:\Q]=10$. Reducing modulo $\mathfrak p$ we write
\[
D_k=D'+C',
\]
where $D'$ is effective of degree $e$ with non-cuspidal support and $C'$ is effective and cuspidal
of degree $d_m-e$. Note that $e\geq 1$ if and only if the elliptic curve corresponding to $x$ has
good reduction at some prime of $K$ above $\mathfrak p$. As in \cite[\S 6]{N5} and \cite[Section 6.1]{N69}
we call the multiset of degrees of the closed points occurring in $D'$, a partition of $e$, the
\textit{type} of the decomposition, and write it in brackets, as in $[3,3]$.

The Hecke sieve \cite[Proposition 5.5]{DN} says that if $[A_q(D')]\neq 0$ and $A_q(C')=0$ for some
prime $q\nmid 2pn$ with $q\equiv1\pmod m$, then this decomposition cannot occur, since $[A_q(D)]=0$ by
\Cref{prop:tools}~d) and its reduction is $[A_q(D')]+[A_q(C')]$. By \Cref{lem:cuspHecke},
$A_q(C')=0$ if $\sigma_q$ fixes every closed cusp occurring in $C'$, and we then call $q$
\textit{admissible} for $C'$. Every prime $q\equiv p^{fj}\pmod n$, for some $j\geq0$, is admissible for
every $C'$, and every $q$ is admissible for $C'$ if each closed cusp occurring in $C'$ is the
reduction of a $\Q(\zeta_m)$-rational cuspidal divisor of the same degree. As $A_q$
commutes with the diamond operators, and more generally with the level automorphisms defined over
$\Q(\zeta_m)$, it suffices to test one $D'$ in each orbit of these automorphisms.

\begin{lemma}[{\cite[Lemma 5.6]{N69}}]\label{lem:classtest}
Let $X$ be a curve over a number field $F$ with an $F$-rational cusp $c_\ast$, let $\mathfrak p$ be a
prime of good reduction of $X$ with residue field $k$, and let $G\subseteq J(k)$ be a subgroup
containing the reduction of $J(F)$. Let $D\in X^{(d)}(F)$, and write its reduction modulo
$\mathfrak p$ as $D'+C'$, where $D'$ is effective of degree $e$ with non-cuspidal support and $C'$ is
effective and cuspidal. Then
\[
[D'+C'-d\,\overline{c_\ast}]\in G.
\]
\end{lemma}

We apply \Cref{lem:classtest} on $X$ itself or after pushing the trace divisor forward to
another curve, as in \cite[Section 6.1]{N69}. Let $m\leq2$, let $\pi:X\to Y$ be a morphism of modular curves
over $\Q$ which maps cusps to cusps and non-cusps to non-cusps, let $p$ be a prime of good reduction of both
curves such that $\pi$ extends over $\Z_{(p)}$, and let $y_0$ be a rational cusp of $Y$. Assume that $J_Y(\Q)$
is finite, and let $G\subseteq J_Y(\F_p)$ be a subgroup containing the reduction of $J_Y(\Q)$. If the
reduction of $D$ is $D'+C'$ as above, with $\deg D'=e$, then \Cref{lem:classtest}, applied to $\pi_*D$, gives
\begin{equation}\label{eq:pushclass}
[\pi_*D'-e\,\overline{y_0}]\in G+\mathcal S_{10-e},
\end{equation}
where $\mathcal S_j$ is the set of the classes $[j\overline{y_0}-B]$ for the effective cuspidal
divisors $B$ of degree $j$ on $Y_{\F_p}$. Note that we allow all the cuspidal divisors
$B$ over $\F_p$, also those that are not reductions of rational cuspidal divisors. If every closed
cusp of $Y_{\F_p}$ is the reduction of a rational cuspidal divisor of the same degree, then
$\mathcal S_j\subseteq G$, and \eqref{eq:pushclass} reduces to $[\pi_*D'-e\,\overline{y_0}]\in G$.

\subsection{Formal immersion at the prime \texorpdfstring{$2$}{2}}\label{subsec:formal}

Reduction modulo $2$ need not be injective on the torsion of the Jacobian. The following lemma shows
that a suitable Hecke operator kills the torsion points in the kernel of reduction.

\begin{lemma}[{\cite[Lemma 7.1]{N69}}]\label{lem:dyadic}
Let $A$ be an abelian scheme over $\Z_2$, and let $T$ and $\delta$ be endomorphisms of $A$ such
that $T=F+\delta V$ on the special fibre $A_{\F_2}$, where $F$ and $V$ are the Frobenius and the
Verschiebung of $A_{\F_2}$. If $z\in A(\Q_2)$ satisfies $2z=0$ and reduces to $0$ modulo $2$, then
$(T-\delta)z=0$.
\end{lemma}

Let $n$ be odd, let $H\subseteq\Delta(n)$ be a subgroup, and put $Y=X_1(n)/H$. We assume that $H$ has
odd order, or that $H$ acts freely on the geometric points of $X_1(n)$ in characteristic $2$, cusps
included. In both cases $Y$ is the generic fibre of a smooth proper curve over $\Z_{(2)}$, the
quotient of the smooth model of $X_1(n)$, and its cuspidal subscheme is finite \'etale over
$\Z_{(2)}$. We write $\Cart$ for the Cartier operator on the differentials of $Y_{\F_2}$, and
$\mathbb T_Y$ for the ring of endomorphisms of $J_Y$ generated by the Hecke operators $T_\ell$ for primes
$\ell\nmid n$, the operators $U_\ell$ for primes $\ell\mid n$, and the diamond operators. For $\psi\in\mathbb T_Y$
we write $\psi^*$ for its action on the cotangent space $H^0(Y_{\F_2},\Omega^1)$ of the special fibre of the
N\'eron model of $J_Y$ over $\Z_2$. By the Eichler-Shimura relation we have
$(T_2-\dm2)^*=(\Cart-1)\dm2^*$ on $H^0(Y_{\F_2},\Omega^1)$ (see \cite[Section 7]{N69}).

\begin{proposition}[{\cite[Proposition 7.3]{N69}}]\label{prop:cartier}
Let $Y=X_1(n)/H$ be as above, let $\psi_1,\dots,\psi_r\in\mathbb T_Y$ be such that each
$\psi_i\bigl(J_Y(\Q)\bigr)$ is finite, and put
\[
U:=(\Cart-1)\Bigl(\sum_{i=1}^r\psi_i^*H^0(Y_{\F_2},\Omega^1)\Bigr).
\]
Let $\overline C$ be an effective cuspidal divisor of degree $d$ on $Y_{\F_2}$ such that the
restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective, i.e.\ such that
$\dim U-\dim\bigl(U\cap\Omega(\overline C)\bigr)=d$. Then no effective rational divisor of degree
$d$ on $Y$ with non-cuspidal support reduces to $\overline C$ modulo $2$.
\end{proposition}

When $J_Y(\Q)$ is finite we take $r=1$ and $\psi_1=1$, and then $U=(\Cart-1)H^0(Y_{\F_2},\Omega^1)$.

\section{The groups that occur}\label{sec:occur}

Let $\mathcal G_{10}$ be the set of the $69$ groups listed in \Cref{thm:main}. In this section we show that
$65$ of them are torsion groups of elliptic curves over number fields of degree $10$: $38$ of them already occur in
degree $1$, $2$ or $5$ (\Cref{subsec:base}), $15$ occur because the corresponding modular curve has a function of
the right degree (\Cref{subsec:families}), and for the remaining $12$ we give explicit elliptic curves
(\Cref{subsec:explicit}). The remaining $4$ groups $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$ are
realized in \Cref{sec:sporadic}, where we also determine all the elliptic curves with these torsion groups. In
\Cref{subsec:families} we also show that $3$ of the groups that occur in degree $5$, namely $\torz{28}$, $\torz{30}$ and
$\tg{2}{18}$, occur for infinitely many $\overline\Q$-isomorphism classes of elliptic curves over number fields of degree
$10$, which we need in \Cref{sec:infinite}.

\subsection{Groups from smaller degrees}\label{subsec:base}

The following lemma is well known. We give the proof, which uses the same trick as \cite[Lemma 3.1]{Sd}.

\begin{lemma}\label{lem:base}
Let $F$ be a number field of degree $e$, let $E/F$ be an elliptic curve and let $d$ be a multiple of $e$. Then there
is a number field $K\supseteq F$ of degree $d$ such that $E(K)_\tors=E(F)_\tors$. In particular, $\Phi(e)\subseteq\Phi(d)$.
\end{lemma}

\begin{proof}
By Merel's theorem \cite{merel} there are only finitely many points $P\in E(\overline F)_\tors$ with $[F(P):F]\leq d/e$.
Let $M$ be the Galois closure over $F$ of the compositum of the fields $F(P)$ for these points $P$, let $\ell$ be a
rational prime which is unramified in $M$, and let $\alpha$ be a root of $x^{d/e}-\ell$. This polynomial is
Eisenstein at every prime of $F$ above $\ell$, so $K=F(\alpha)$ has degree $d/e$ over $F$, and every prime of $F$
above $\ell$ is totally ramified in $K$. If $P\in E(K)_\tors$, then $F(P)\subseteq K\cap M$, and $K\cap M$ is an
extension of $F$ which is both unramified and totally ramified at the primes above $\ell$. Hence $K\cap M=F$ and
$P\in E(F)$.
\end{proof}

By Mazur's theorem \cite{mazur}, the theorem of Kamienny \cite{kamienny} and Kenku and Momose \cite{KM}, and
\cite[Theorem 1.1]{N5}, the sets $\Phi(1)$, $\Phi(2)$ and $\Phi(5)$ consist of the groups
\begin{alignat*}{2}
\Phi(1):\ &\torz{n},\ n=1,\dots,10,12, &&\qquad\tg{2}{2n},\ n=1,\dots,4,\\
\Phi(2):\ &\torz{n},\ n=1,\dots,16,18, &&\qquad\tg{2}{2n},\ n=1,\dots,6,\\
          &\tg33,\ \tg36,\ \tg44, && \\
\Phi(5):\ &\torz{n},\ n=1,\dots,22,24,25,28,30, &&\qquad\tg{2}{2n},\ n=1,\dots,9.
\end{alignat*}
By \Cref{lem:base} all these groups lie in $\Phi(10)$. There are $38$ of them: the groups $\torz n$ for
$1\leq n\leq 25$, $n\neq 23$, and $n\in\{28,30\}$, the groups $\tg{2}{2n}$ for $1\leq n\leq 9$, and $\tg33$, $\tg36$
and $\tg44$.

\subsection{Groups from functions on modular curves}\label{subsec:families}

\begin{lemma}\label{lem:hilbert}
Let $m\in\{1,2,3,4,6\}$, let $m\mid n$ with $n\geq5$, put $F=\Q(\zeta_m)$, and suppose that $X_1(m,n)$ has a
function of degree $d_m=10/\varphi(m)$ over $F$. Then there are infinitely many pairs $(K,E)$, consisting of a number
field $K$ of degree $10$ and an elliptic curve $E/K$ with $E(K)_\tors\simeq\tg mn$, such that the $j$-invariants
$j(E)$ are pairwise distinct.
\end{lemma}

\begin{proof}
This is \cite[Lemma 5.1]{DS}. The idea is to apply Hilbert's irreducibility theorem to $f$ and to its compositions with
the forgetful maps from the modular curves with larger level structures, which have degree at least $2$, so that for
infinitely many fibres of $f$ the elliptic curve gains no further torsion over the residue field.
\end{proof}

We use the following model of $X_1(m,n)$, as in Derickx's package \texttt{mdsage} \cite{mdsage}. Let
$H\subseteq(\torz{mn})^\times$ be the subgroup generated by $-1$ and by $1+kn$ for $1\leq k<m$. The map
$X_1(mn)\to X_1(m,n)$, $(E,P)\mapsto\bigl(E/\dm{nP},\,R\bmod\dm{nP},\,P\bmod\dm{nP}\bigr)$, where $R\in E[m]$ is a
point whose Weil pairing with $nP$ is $\zeta_m$, induces an isomorphism over $F=\Q(\zeta_m)$ between the modular curve
$X_H(mn)$ of the group $\Gamma_H(mn)$ and $X_1(m,n)$. The curve $X_H(mn)$ is defined over $\Q$, so a rational function
of degree $d$ on $X_H(mn)$ gives a function of degree $d$ on $X_1(m,n)$ over $F$. For $m=1$ we have $X_H(n)=X_1(n)$.

\begin{proposition}\label{prop:families}
Let $(m,n)$ be one of the following pairs:
\begin{gather*}
(1,n)\ \text{for}\ n\in\{23,26,27,28,30,32,33,34,36\},\qquad (2,n)\ \text{for}\ n\in\{18,20,22,24\},\\
(3,9),\quad (3,12),\quad (4,8),\quad (4,12),\quad (6,6).
\end{gather*}
Then $X_1(m,n)$ has a function of degree $d_m$ over $\Q(\zeta_m)$. Hence each of the $18$ groups $\tg mn$ is the torsion
group of infinitely many elliptic curves over number fields of degree $10$, with pairwise distinct $j$-invariants.
\end{proposition}

\begin{proof}
We look for a modular unit of degree $d_m$, that is, a function on $X_H(mn)$ over $\Q$ whose divisor is supported on the
cusps. A divisor of degree $0$ supported on the cusps is the divisor of a function over $\overline\Q$ if and only if
its image under the Abel-Jacobi map, computed with modular symbols, is $0$, and if it is moreover invariant under
$\Gal(\overline\Q/\Q)$, then by Hilbert's theorem $90$ it is the divisor of a function defined over $\Q$. Using
the function \texttt{has\_modular\_unit\_of\_degree} of Derickx's package \texttt{mdsage} \cite{mdsage} we
\gitlink{computations/unit_1_23.py}{find}, for each of the $18$ pairs, a Galois-invariant divisor of degree $0$ supported
on the cusps of $X_H(mn)$ which lies in the lattice of divisors of rational modular units and whose positive part has
degree $d_m$ (see \githubdir{occurrences} for the divisors and the lattices, and the scripts
\path{computations/unit_m_n.py}; for the pairs $(1,28)$, $(1,30)$ and $(2,18)$ see the script
\githubbare{phi_infinity/work/unit_degree10.py} and the files \path{phi_infinity/outputs/unit_m_n_degree10.json}). The last
statement follows from \Cref{lem:hilbert}.
\end{proof}

\subsection{Explicit curves}\label{subsec:explicit}

Recall that for $b,c$ in a field, the curve
\begin{equation}\label{eq:tate}
E(b,c):\quad y^2+(1-c)xy-by=x^3-bx^2
\end{equation}
in Tate normal form has the point $(0,0)$, which is a point of order $N$ exactly when $(b,c)$ comes from a point of
$Y_1(N)$. As in \cite[Section 13.1]{N69}, for a point $(x,y)$ on the model of $X_1(N)$ of van Hoeij \cite{vanHoeij} we
put
\[
r=\frac{x^2y-xy+y-1}{x^2y-x},\qquad s=\frac{xy-y+1}{xy},\qquad b=rs(r-1),\qquad c=s(r-1),
\]
and denote by $E(b,c)$ the curve \eqref{eq:tate}, on which $(0,0)$ has order $N$.

\begin{proposition}\label{prop:explicit_cyclic}
Let $N$, $f$ and $g$ be one of the following, let $x$ be a root of $f$, let $y$ be determined by $g(x,y)=0$, and put
$K=\Q(x)$ and $E=E(b,c)$.
{\small
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{r@{\quad}l}
N & f\text{ and }g\\\hline
29 & x^{10}-3x^9+8x^7-5x^6-6x^5+5x^4-2x^2+1\\
   & 29y-2x^9-x^8+11x^7+8x^6-49x^5+77x^3-35x^2-46x+13\\
31 & x^{10}-4x^9+3x^8+6x^7-2x^6-8x^5-8x^4+11x^3+6x^2-5x+1\\
   & 215y-109x^9+266x^8+207x^7-801x^6-606x^5+304x^4+1470x^3\\
   & \qquad{}+410x^2-1000x-71\\
35 & x^{10}+2x^8+x^7-9x^6-6x^5+7x^4+8x^3-x^2-3x-1\\
   & 191y-39x^9+192x^8-127x^7+454x^6+452x^5-1286x^4-862x^3+479x^2+443x-7\\
37 & x^{10}-5x^8+3x^7+10x^6-8x^5-7x^4+9x^3-3x+1\\
   & y-2x^9-x^8+10x^7-x^6-23x^5+6x^4+22x^3-11x^2-9x+5\\
38 & x^{10}+3x^9+x^8-6x^7-9x^6-x^5+8x^4+7x^3-2x-1\\
   & y-2x^9-5x^8+10x^6+11x^5-2x^4-10x^3-5x^2+x\\
39 & x^{10}+2x^8+14x^7-6x^6-20x^5+4x^4+7x^3-2x^2+1\\
   & 449y-748x^9-643x^8-2185x^7-12166x^6-6406x^5+8021x^4+6917x^3\\
   & \qquad{}+192x^2-243x+889\\
40 & x^{10}-7x^8-5x^7+17x^6+x^5-11x^4+x^3+x^2+2x-1\\
   & 137y-712x^9-515x^8+4624x^7+6920x^6-7151x^5-6022x^4+3395x^3\\
   & \qquad{}+1608x^2+565x-912\\
42 & x^{10}-5x^9+4x^8+14x^7-24x^6+6x^5+5x^4-6x^3+8x^2-5x+1\\
   & 3y-16x^9+68x^8-12x^7-237x^6+206x^5+74x^4-35x^3+61x^2-80x+16\\
45 & x^{10}-5x^9+11x^8-14x^7+6x^6+10x^5-12x^4+x^3-x^2+3x-1\\
   & 135y-19x^9+123x^8-335x^7+496x^6-331x^5-243x^4+609x^3-217x^2-157x-158\\
50 & x^{10}-2x^9+x^8+7x^6-10x^5+4x^4-2x^3+5x^2-4x+1\\
   & 49y+255x^9-435x^8+104x^7+45x^6+1804x^5-2005x^4+266x^3\\
   & \qquad{}-426x^2+1118x-622
\end{array}
\]
}
Then $[K:\Q]=10$ and $E(K)_\tors\simeq\torz N$. The fields $K$ are listed in \Cref{table:explicit}.
\end{proposition}

\begin{proof}
These points are taken from the lists of van Hoeij \cite{vanHoeij}, and they are also listed in \cite{x1mn}. For each
of them we \gitlink{computations/witness_C29.m}{compute} that $f$ is irreducible and that $(0,0)$ has order $N$ on
$E$, and we find a prime $p$ and a prime $\wp$ of $K$ above $p$ of residue degree $1$, unramified in $K$, at which $E$
has good reduction and $\#\widetilde E(\F_p)=N$ (\Cref{table:explicit}). As $p$ is odd and $\wp$ is unramified,
$E(K)_\tors$ injects into $\widetilde E(\F_p)$, so $E(K)_\tors\simeq\torz N$. The computation is done with the model
$E(b,c)$ written in terms of another generator of $K$, given in the scripts \path{computations/witness_CN.m}, and we
\gitlink{independent_checks/same_pair_check.m}{check} that, after an isomorphism of the fields, it is isomorphic to the
curve defined by van Hoeij's coordinates.
\end{proof}

\begin{table}[htbp]
\centering
\begin{tabular}{rlrrl}
\toprule
$N$ & $K$ & $p$ & $\#\widetilde E(\F_p)$ & point in \cite{x1mn}\\
\midrule
$29$ & \lmfdbnf{10.2.917035997.1} & $31$ & $29$ & \xpoint{1.29.10.b}\\
$31$ & \lmfdbnf{10.0.224415603.1} & $43$ & $31$ & \xpoint{1.31.10.a}\\
$35$ & \lmfdbnf{10.2.809040437.1} & $29$ & $35$ & \xpoint{1.35.10.b}\\
$37$ & \lmfdbnf{10.2.803282693.1} & $29$ & $37$ & \xpoint{1.37.10.a}\\
$38$ & \lmfdbnf{10.2.801214577.1} & $29$ & $38$ & \xpoint{1.38.10.a}\\
$39$ & \lmfdbnf{10.4.3393524187.1} & $31$ & $39$ & \xpoint{1.39.10.a}\\
$40$ & \lmfdbnf{10.2.2022480784.1} & $31$ & $40$ & \xpoint{1.40.10.a}\\
$42$ & \lmfdbnf{10.4.11125027323.1} & $37$ & $42$ & \xpoint{1.42.10.b}\\
$45$ & \lmfdbnf{10.2.2630071125.1} & $37$ & $45$ & \xpoint{1.45.10.a}\\
$50$ & \lmfdbnf{10.0.400000000.1} & $37$ & $50$ & \xpoint{1.50.10.a}\\
\bottomrule
\end{tabular}
\caption{The fields of the elliptic curves of \Cref{prop:explicit_cyclic}, a prime of good reduction of residue
degree $1$ which bounds the torsion, and the label of the point in \cite{x1mn}.}
\label{table:explicit}
\end{table}

The groups $\tg{2}{28}$ and $\tg{2}{30}$ are obtained from the quintic sporadic points of \cite{N5}.

\begin{proposition}\label{prop:2x28-2x30}
Let $(F,E)$ be the pair with $E(F)_\tors\simeq\torz{28}$, respectively the first pair with $E(F)_\tors\simeq\torz{30}$,
of \cite[Theorem 1.2]{N5}, so that $F=\Q(\alpha)$ with $\alpha^5-\alpha^4-2\alpha^3-\alpha^2+2\alpha+2=0$, respectively
$\alpha^5+\alpha^4-3\alpha^3+3\alpha+1=0$, and $E=E(b,c)$ with
\begin{align*}
b&=419\alpha^4-759\alpha^3-222\alpha^2-239\alpha+1032,\\
c&=17\alpha^4-31\alpha^3-8\alpha^2-11\alpha+42,
\intertext{respectively}
b&=-6378\alpha^4-1917\alpha^3+20475\alpha^2-14321\alpha-9118,\\
c&=-114\alpha^4-34\alpha^3+366\alpha^2-257\alpha-162.
\end{align*}
The $2$-division polynomial of $E$ has exactly one irreducible factor $h$ of degree $2$ over $F$. Let $K=F(\beta)$,
where $h(\beta)=0$. Then $[K:\Q]=10$ and $E(K)_\tors\simeq\tg{2}{28}$, respectively $E(K)_\tors\simeq\tg{2}{30}$. The
field $K$ is \lmfdbnf{10.2.9630499328.1}, respectively \lmfdbnf{10.2.3574086417.1}, and the points of $X_1(2,28)$ and
$X_1(2,30)$ given by $E$ are \xpoint{2.28.10.a}, respectively \xpoint{2.30.10.a}, in \cite{x1mn}.
\end{proposition}

\begin{proof}
Over $K$ all the points of order $2$ of $E$ are rational, and $(0,0)$ has order $28$, respectively $30$, so
$\tg{2}{28}$, respectively $\tg{2}{30}$, is a subgroup of $E(K)$. We \gitlink{computations/quintic_full2_28_v2.m}{find}
a prime of $K$ of residue degree $1$ above $43$, unramified in $K$, at which $E$ has good reduction with
$56$ points, and \gitlink{computations/quintic_full2_30a_v2.m}{similarly} a prime above $53$ with $60$ points in the
second case. This proves the claim.
\end{proof}

The same holds for the second curve with torsion $\torz{30}$ in \cite[Theorem 1.2]{N5}, which is $2$-isogenous to the
first one over $F$ (see \githubbare{computations/quintic_full2_30b_v2.m}), over the field of the point
\xpoint{2.30.10.b} of \cite{x1mn}.

\section{The groups that have to be considered}\label{sec:groups}

Every finite subgroup of $E(K)$ is isomorphic to $\tg{m}{n}$ with $m\mid n$. The set $\mathcal G_{10}$ of the $69$ groups
of \Cref{thm:main} is closed under passing to subgroups, and by \Cref{sec:occur,sec:sporadic} it is contained in
$\Phi(10)$. Recall that $S(10)$ is the set of primes up to $37$ \cite[Theorem 1.1]{Sd}.

\begin{lemma}\label{lem:minimal}
Let $\mathcal M_{10}$ be the set of groups $\tg mn$ with $m\mid n$ such that $\varphi(m)\mid 10$, every prime dividing
$n$ lies in $S(10)$, $\tg mn\notin\mathcal G_{10}$, and every proper subgroup of $\tg mn$ lies in $\mathcal G_{10}$.
Then $\mathcal M_{10}$ consists of the following $110$ groups:
\[
\begin{array}{l}
\torz{n}\ \text{ for }\ n\in\{44,46,48,49,51,52,54,55,56,57,58,60,62,63,64,65,66,68,69,70,\\
\qquad\quad 72,74,75,76,77,78,80,81,84,85,87,90,91,93,95,99,100,105,111,115,117,\\
\qquad\quad 119,121,125,133,135,143,145,155,161,169,175,185,187,203,209,217,221,\\
\qquad\quad 247,253,259,289,299,319,323,341,361,377,391,403,407,437,481,493,527,\\
\qquad\quad 529,551,589,629,667,703,713,841,851,899,961,1073,1147,1369\},\\[2pt]
\tg{2}{2n}\ \text{ for }\ n\in\{16,17,18,19,20,21,25\},\\[2pt]
\tg{3}{3n}\ \text{ for }\ n\in\{7,8,9,10,11,12,13,15\},\\[2pt]
\tg{4}{4n}\ \text{ for }\ n\in\{4,5,6,7\},\\[2pt]
\tg{6}{18},\quad \tg{11}{11}.
\end{array}
\]
Every group in $\Phi(10)\setminus\mathcal G_{10}$ contains a member of $\mathcal M_{10}$.
\end{lemma}

\begin{proof}
By the Weil pairing and by \cite[Theorem 1.1]{Sd}, every group in $\Phi(10)$ is of the form $\tg mn$ with
$\varphi(m)\mid 10$, that is, $m\in\{1,2,3,4,6,11,22\}$, and with all the primes dividing $n$ in $S(10)$. As
$\mathcal G_{10}$ is closed under passing to subgroups, a group in $\Phi(10)\setminus\mathcal G_{10}$ contains a subgroup
of minimal order which is not in $\mathcal G_{10}$, and this subgroup lies in $\mathcal M_{10}$. If
$\torz n\in\mathcal M_{10}$, then $\Z/(n/p)\Z\in\mathcal G_{10}$ for every prime $p\mid n$, so $n\leq37\cdot50$, and if
$\tg mn\in\mathcal M_{10}$ with $m>1$, then $\torz n\in\mathcal G_{10}$, so $n\leq 50$. It remains to run through these
finitely many groups, which we \gitlink{candidates.py}{do} by computer.
\end{proof}

Note that $\tg{22}{22}$ does not occur in $\mathcal M_{10}$, as it contains $\tg{11}{11}$.

\begin{remark}\label{rem:exactdegree}
Let $\tg mn\in\mathcal M_{10}$ with $m\leq 2$, and suppose that $n$ is divisible by a prime $p\geq23$. As
$S(1)\cup S(2)\cup S(5)$ consists of the primes up to $19$ \cite{mazur,kamienny,DKSS}, a point
$x\in Y_1(m,n)$ defined over a number field of degree $10$ has $[\Q(x):\Q]=10$, so its trace divisor is a closed point of
degree $10$.
\end{remark}

To rule out a group $\tg mn\in\mathcal M_{10}$ we show that no effective $\Q(\zeta_m)$-rational divisor of degree
$d_m$ on $X_1(m,n)$ with non-cuspidal support is the trace divisor (\Cref{subsec:trace}) of a point
$x\in Y_1(m,n)(K)$ with $[K:\Q]=10$.

Several members of $\mathcal M_{10}$ are reduced to others by an isogeny.

\begin{lemma}\label{lem:isogeny}
Let $m\mid n$, let $K$ be a number field containing $\mu_m$, and let $E/K$ be an elliptic curve with a point of order
$mn$ over $K$. Then there is an elliptic curve $E'$ over $K$, isogenous to $E$ over $K$, with $\tg mn\subseteq E'(K)$.
In particular, if $\tg{2}{2k}$ is not a subgroup of the torsion of any elliptic curve over a number field $K$, then
neither is $\torz{4k}$.
\end{lemma}

\begin{proof}
Let $P\in E(K)$ have order $mn$, and let $\phi:E\to E'=E/\dm{nP}$, which is defined over $K$. The kernel of the dual
isogeny $\widehat\phi$ is $\phi(E[m])$, which is cyclic of order $m$ and, by the Weil pairing, isomorphic to $\mu_m$
as a Galois module, as $\dm{nP}\simeq\torz m$. As $\mu_m\subseteq K$, all the points of $\ker\widehat\phi$ are defined
over $K$. The point $Q=\phi(P)\in E'(K)$ has order $n$, and $\widehat\phi(Q)=mP$ also has order $n$, so
$\dm Q\cap\ker\widehat\phi=0$. Hence $\ker\widehat\phi+\dm Q\simeq\tg mn$ is a subgroup of $E'(K)$. For the last
statement take $m=2$ and $n=2k$.
\end{proof}

By \Cref{lem:isogeny}, the exclusion of $\tg{2}{2k}$ for $2k\in\{32,34,36,38,40,42,50\}$ in \Cref{sec:2x2n} also
excludes $\torz{4k}$ for $4k\in\{64,68,72,76,80,84,100\}$. It does not apply to $\torz{52}$, as $\tg{2}{26}$ lies in
$\Phi(10)$, and we treat this group in \Cref{prop:52}. \Cref{sec:proof} lists where each of the groups in
$\mathcal M_{10}$ is excluded.

\section{The global method and diamond operators}\label{sec:global}

Most of the groups $\torz n$ with large $n$ are excluded by the global method of Derickx
\cite[Proposition 4.3]{DN}, which we recall in \Cref{subsec:glob-method}. With $q=3$ it excludes the $45$ groups
$\torz n$ of \Cref{table:global} (\Cref{prop:globaltable}), and with $q=2$ the groups $\torz{115}$, $\torz{121}$
and $\torz{135}$ (\Cref{subsec:glob-dyadic}). For $n=155$ the global method only shows that the trace divisor is
invariant under a diamond operator whose order divides $10$, and we conclude by descending the point to a quadratic
field (\Cref{subsec:glob-descent}). Finally, the groups $\torz{95}$ and $\torz{111}$ are
excluded in \Cref{subsec:glob-95-111} with a diamond operator of order $3$, using that all the reductions modulo
the primes above $2$ are bad.

We use the following consequence of Kato's theorem, as in \cite[Section 4]{N69}. The isogeny decomposition
\[
J_1(n)\sim\bigoplus_{n'\mid n}\bigoplus_{[f]}A_{[f]}^{\sigma_0(n/n')},
\]
where the inner sum is over the Galois orbits of newforms of weight $2$ and level $n'$, is equivariant for the
diamond operators, $\dm a$ acting on $A_{[f]}$ through $\chi_f(a)$, where $\chi_f$ is the nebentypus of $f$, and
$A_{[f]}(\Q)$ is finite if $L(f,1)\neq0$ by Kato's theorem \cite[Corollary 14.3]{kato}. Hence the group
$(\dm a-1)J_1(n)(\Q)$ is finite if $\chi_f(a)=1$ for every newform $f$ of weight $2$ and level dividing $n$ with
$L(f,1)=0$. We obtain this condition either from the LMFDB \cite{lmfdb}, where all the analytic ranks that we use
are recorded as proved, or from the winding quotient (\Cref{subsec:hecke}). For a Galois orbit of even Dirichlet
characters $\chi$ modulo $n$ we write $S_\chi$ for the plus quotient of the space of cuspidal modular symbols of
weight $2$ and character $\chi$, and $W_\chi$ for its winding submodule, the Hecke module generated by the
projection of the winding element. If $W_\chi=S_\chi$, then $L(f,1)\neq0$ for every newform $f$ of level dividing
$n$ whose character lies in the orbit of $\chi$. Whenever we compute $W_\chi$ for all the orbits, we check that no
orbit is missed by verifying that the sum of $\varphi(\ord\chi)\dim S_\chi$ over all of them is the genus of
$X_1(n)$. For characters of large order we first check, as in the proof of \cite[Lemma 4.1]{N69}, whether the
vectors $v,vT_2,\dots,vT_2^{k-1}$, where $v$ is the projection of the winding element and $k=\dim S_\chi$, are
linearly independent modulo a prime of degree $1$ of the field of values of $\chi$ at which all the denominators
are units. If they are, then $W_\chi=S_\chi$, and if not, we compute $W_\chi$ over the field of values of $\chi$.

\subsection{The global method}\label{subsec:glob-method}

The main tool is the global method of Derickx \cite[Proposition 4.3]{DN}, which we recall for number fields of
degree $10$, as in \cite[Section 4]{N5} and \cite[Section 4.1]{N69}.

\begin{proposition}[Derickx {\cite[Proposition 4.3]{DN}}]\label{prop:global}
Let $n\geq5$ be an integer, let $q\nmid n$ be a prime and let $a\in(\torz n)^\times$ be such that
$(\dm a-1)J_1(n)(\Q)$ is finite. If $q=2$, assume also that $n$ is odd and that $(\dm a-1)J_1(n)(\Q)$ has odd
order. Put $k_q=2q+1$ if $a\equiv\pm q^{\pm1}\pmod n$, and $k_q=2(q+1)$ if not. If $10k_q<\gon_\Q X_1(n)$, then every effective
$\Q$-rational divisor $D$ of degree $10$ on $X_1(n)$ whose support contains no cusp satisfies $\dm aD=D$. The
inequality $10k_q<\gon_\Q X_1(n)$ holds as soon as
\[
b(n):=\frac{325}{2^{15}}\cdot\frac{i(n)}{k_q}>10.
\]
\end{proposition}

\begin{proof}
For odd $q$ this is \cite[Proposition 4.3]{DN} with $H=\{\pm1\}$ and $d=10$. Its proof applies $A_q$, which kills
the torsion of $J_1(n)(\Q)$ and the rational cuspidal divisors by \Cref{prop:tools}~b) and~c), to the class of
$(\dm a-1)(D-10c_0)$, and $10k_q$ bounds the degree of the positive part of the resulting principal divisor. For $q=2$ the proof applies without change, by \Cref{lem:cuspHecke}, which
allows $q=2$ as $n$ is odd, and as reduction modulo $2$ is injective on the torsion of odd order by Parent's result
(\Cref{subsec:hecke}). The last statement follows from Abramovich's bound (\Cref{subsec:hecke}), as
$\gon_\Q X_1(n)\geq\gon_\C X_1(n)\geq\tfrac{325}{2^{15}}i(n)$.
\end{proof}

We apply \Cref{prop:global} to the trace divisor $D$ of a point of order $n$ over a number field of degree $10$
(\Cref{subsec:trace}). By \Cref{lem:CM} the support of $D$ consists of non-CM points, so if $\dm aD=D$, then by \Cref{lem:orbits} the order of $\dm a$ in $\Delta(n)$ divides $10$. For the $32$ levels of
\Cref{table:global} that also occur in \cite[Table 1]{N69} we use the same elements $a$ as there. For $n=119$ the
inequality $b(119)>10$ fails with $k_3=7$, and we use instead that $J_1(119)(\Q)$ is finite (see the proof of
\Cref{prop:globaltable}). The other $11$ levels, all of them except $175$ divisible
by $37$, are listed in \Cref{table:glob-new}.

We \gitlink{computations/replay_new_certificates_v2.py}{check} the entries of \Cref{table:global} for the levels of
\Cref{table:glob-new}. For the other levels the entries are those of \cite[Table 1]{N69}, apart from $k_3$ and $b(n)$ for $n=119$.
They are recorded in \githubbare{exclusions/global3.json} and \githubbare{exclusions/global3_additional.json}, where for $n=133$ and $n=247$ the elements $a=27$ and $a=12$ are used instead, which generate the same subgroups of order $3$ of $\Delta(n)$ as $64$ and $144$.

\begin{table}[tbp]
\centering
\footnotesize
\begin{tabular}{rrrrrr}
\toprule
$n$ & $a$ & $\ord\dm a$ & $k_3$ & $i(n)$ & $b(n)$\\
\midrule
$119$  & --   & --  & $4$ & $6912$   & $17.13$\\
$125$  & $3$   & $50$  & $7$ & $7500$   & $10.62$\\
$133$  & $64$  & $3$   & $8$ & $8640$   & $10.71$\\
$143$  & $67$  & $12$  & $8$ & $10080$  & $12.49$\\
$145$  & $3$   & $14$  & $7$ & $10080$  & $14.28$\\
$161$  & $3$   & $66$  & $7$ & $12672$  & $17.95$\\
$169$  & $3$   & $39$  & $7$ & $14196$  & $20.11$\\
$175$  & $18$  & $12$  & $8$ & $14400$  & $17.85$\\
$185$  & $2$   & $18$  & $8$ & $16416$  & $20.35$\\
$187$  & $122$ & $16$  & $8$ & $17280$  & $21.42$\\
$203$  & $6$   & $7$   & $8$ & $20160$  & $24.99$\\
$209$  & $34$  & $18$  & $8$ & $21600$  & $26.77$\\
$217$  & $3$   & $15$  & $7$ & $23040$  & $32.64$\\
$221$  & $3$   & $48$  & $7$ & $24192$  & $34.27$\\
$247$  & $144$ & $3$   & $8$ & $30240$  & $37.49$\\
$253$  & $3$   & $55$  & $7$ & $31680$  & $44.88$\\
$259$  & $3$   & $9$   & $7$ & $32832$  & $46.51$\\
$289$  & $3$   & $136$ & $7$ & $41616$  & $58.96$\\
$299$  & $3$   & $33$  & $7$ & $44352$  & $62.84$\\
$319$  & $3$   & $140$ & $7$ & $50400$  & $71.41$\\
$323$  & $101$ & $18$  & $8$ & $51840$  & $64.27$\\
$341$  & $56$  & $3$   & $8$ & $57600$  & $71.41$\\
$361$  & $3$   & $171$ & $7$ & $64980$  & $92.06$\\
$377$  & $5$   & $28$  & $8$ & $70560$  & $87.47$\\
$391$  & $3$   & $176$ & $7$ & $76032$  & $107.72$\\
$403$  & $118$ & $3$   & $8$ & $80640$  & $99.97$\\
$407$  & $10$  & $6$   & $8$ & $82080$  & $101.76$\\
$437$  & $3$   & $198$ & $7$ & $95040$  & $134.66$\\
$481$  & $3$   & $18$  & $7$ & $114912$ & $162.81$\\
$493$  & $3$   & $112$ & $7$ & $120960$ & $171.38$\\
$527$  & $3$   & $240$ & $7$ & $138240$ & $195.87$\\
$529$  & $3$   & $253$ & $7$ & $139656$ & $197.87$\\
$551$  & $12$  & $12$  & $8$ & $151200$ & $187.45$\\
$589$  & $3$   & $45$  & $7$ & $172800$ & $244.83$\\
$629$  & $6$   & $16$  & $8$ & $196992$ & $244.22$\\
$667$  & $3$   & $308$ & $7$ & $221760$ & $314.20$\\
$703$  & $3$   & $9$   & $7$ & $246240$ & $348.89$\\
$713$  & $2$   & $55$  & $8$ & $253440$ & $314.20$\\
$841$  & $12$  & $58$  & $8$ & $353220$ & $437.91$\\
$851$  & $3$   & $198$ & $7$ & $361152$ & $511.71$\\
$899$  & $3$   & $420$ & $7$ & $403200$ & $571.28$\\
$961$  & $3$   & $465$ & $7$ & $461280$ & $653.58$\\
$1073$ & $3$   & $252$ & $7$ & $574560$ & $814.08$\\
$1147$ & $3$   & $45$  & $7$ & $656640$ & $930.38$\\
$1369$ & $6$   & $74$  & $8$ & $936396$ & $1160.92$\\
\bottomrule
\end{tabular}
\medskip
\caption{The levels $n$ of \Cref{prop:globaltable}, with $q=3$. The order of $\dm a$ is its order in $\Delta(n)$,
and $b(n)$ is rounded down to two decimal places. For $n=119$ the group $J_1(119)(\Q)$ is finite, and the
column $k_3$ gives the degree $4$ of $T_3$ instead (see the proof of \Cref{prop:globaltable}).}
\label{table:global}
\end{table}

\begin{lemma}\label{lem:glob-finite}
Let $n$ and $a$ be as in one of the rows of \Cref{table:global}. Then $(\dm a-1)J_1(n)(\Q)$ is finite. The group
$J_1(119)(\Q)$ is also finite.
\end{lemma}

\begin{proof}
An LMFDB search shows that every newform of weight $2$ and level dividing $119$ has analytic rank $0$ (see
\githubbare{inputs/global_newforms_cache.json}), so $J_1(119)(\Q)$ is finite by Kato's theorem.

For the other $31$ levels of \Cref{table:global} that occur in \cite[Table 1]{N69} with the same element $a$, the
finiteness of $(\dm a-1)J_1(n)(\Q)$ is shown in the proof of \cite[Proposition 4.2]{N69}, in a part of that proof which
does not depend on the degree. For $n=341$ and $n=403$, where \cite[Table 1]{N69} uses elements of order $2$, the
computation of the winding submodules for the proof of \cite[Proposition 4.2]{N69}
(\githubbare{inputs/global_archive/winding_probe_minimal.m}, with the logs
\githubbare{inputs/global_archive/winding341.log} and \githubbare{inputs/global_archive/winding403.log}) shows that
$W_\chi=S_\chi$ unless $\chi$ has order $1$ or $5$, respectively order $1$, $3$, $5$ or $15$, and it lists the elements
of $(\torz n)^\times$ on which all these characters are trivial, among them $56$ and $118$.

For the $11$ levels of \Cref{table:glob-new} we compute $W_\chi$ for every Galois orbit of even characters $\chi$
modulo $n$, with the scripts linked in \Cref{table:glob-new} (for $n=1147$ the computation is split between
\githubbare{computations/winding1147.m} and \githubbare{computations/winding1147_resume.m}). In every case the sum
of $\varphi(\ord\chi)\dim S_\chi$ is the genus of $X_1(n)$, and $W_\chi=S_\chi$ unless the order of $\chi$ is one
of those listed in \Cref{table:glob-new}, and the same scripts check that the element $a$ of \Cref{table:global} lies in
the kernel of these characters. (For $n=185$ only one of the two Galois orbits of even characters of order $4$, both of
conductor $185$, has $W_\chi\neq S_\chi$, and it is trivial on $2$.) Hence $(\dm a-1)J_1(n)(\Q)$ is finite.
\end{proof}

\begin{table}[tbp]
\centering
\begin{tabular}{rrl}
\toprule
$n$ & $g(X_1(n))$ & orders of the $\chi$ with $W_\chi\neq S_\chi$\\
\midrule
\gitlink{computations/winding175.m}{$175$}  & $1033$  & $1$, $5$\\
\gitlink{computations/winding185.m}{$185$}  & $1225$  & $1$, $4$\\
\gitlink{computations/winding259.m}{$259$}  & $2521$  & $1$\\
\gitlink{computations/winding407.m}{$407$}  & $6481$  & $1$, $6$\\
\gitlink{computations/winding481.m}{$481$}  & $9145$  & $1$\\
\gitlink{computations/winding629.m}{$629$}  & $15841$ & $1$, $9$\\
\gitlink{computations/winding703.m}{$703$}  & $19873$ & $1$\\
\gitlink{computations/winding851.m}{$851$}  & $29305$ & $1$\\
\gitlink{computations/winding1073.m}{$1073$} & $46873$ & $1$\\
\gitlink{computations/winding1147_resume.m}{$1147$} & $53641$ & $1$\\
\gitlink{computations/winding1369.m}{$1369$} & $77044$ & $1$, $3$, $9$\\
\bottomrule
\end{tabular}
\medskip
\caption{The $11$ levels of \Cref{table:global} that do not occur in \cite[Table 1]{N69}, the genus of $X_1(n)$,
and the orders of the even characters $\chi$ modulo $n$ whose winding submodule is not the whole space. Each level
is a link to the script that computes the winding submodules.}
\label{table:glob-new}
\end{table}

\begin{proposition}\label{prop:globaltable}
Let $n$ be one of the $45$ levels of \Cref{table:global}. Then the group $\torz n$ is not a subgroup of the torsion
of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $n$ over a number field of degree $10$. By
\Cref{lem:CM} the support of $D$ consists of non-CM points.

Suppose first that $n=119$. As $J_1(119)(\Q)$ is finite by \Cref{lem:glob-finite}, the divisor $A_3D$ is principal
by \Cref{prop:tools}~d). Its positive part is contained in $T_3D$, which has degree $40$, and
$\gon_\Q X_1(119)\geq\tfrac{325}{2^{15}}\cdot6912>68$ by Abramovich's bound, so $A_3D=0$. This contradicts
\Cref{lem:tree}.

Suppose now that $n\neq119$, and take $q=3$ and $a$ as in \Cref{table:global}. By \Cref{lem:glob-finite} the
hypotheses of \Cref{prop:global} are satisfied, and by \Cref{table:global} we have $b(n)>10$, so $\dm aD=D$. By
\Cref{lem:orbits} the order of $\dm a$ in $\Delta(n)$ divides $10$, which contradicts \Cref{table:global}.
\end{proof}

\subsection{The global method at the prime \texorpdfstring{$2$}{2}}\label{subsec:glob-dyadic}

For $n=115$, $121$ and $135$ we use \Cref{prop:global} with $q=2$. Note that for $n=115$ this is the argument of
\cite[Proposition 4.2]{N69} in degree $9$, which also works in degree $10$. For $n=121$ the choice $q=3$ and $a=2$
gives only $b(121)=9.0007\ldots$ (see \cite[Table 1]{N69}), and $3$ divides $135$.

\begin{lemma}\label{lem:glob-odd}
Let $(n,a,p)$ be one of the triples $(115,16,3)$, $(121,2,3)$ and $(135,16,31)$, and let $B_n:=(\dm a-1)J_1(n)$.
Then $B_n(\Q)$ is finite and $\#B_n(\F_p)$ is odd. In particular $(\dm a-1)J_1(n)(\Q)$ is finite of odd order.
\end{lemma}

\begin{proof}
The abelian variety $B_n$ is isogenous to the product of the parts of $J_1(n)$ with characters $\chi$ such that
$\chi(a)\neq1$. These are the characters of order $11$, $22$ and $44$ for $n=115$, of order $5$, $11$ and $55$ for
$n=121$, and of order $3$, $6$, $9$, $12$, $18$ and $36$ for $n=135$, and $B_n$ has dimension $400$, $520$ and
$480$, respectively.

For $n=115$ the group $B_n(\Q)$ is finite by \cite[Lemma 4.1]{N69}. For $n=121$ the only newform of weight $2$ and
level dividing $121$ with positive analytic rank is \lmfdbnewform{121}{2}{a}{b}, which has trivial character (see
\githubbare{inputs/global_newforms_cache.json}). For
$n=135$ we \gitlink{computations/cont_winding135.m}{compute} that $W_\chi=S_\chi$ for every non-trivial even
character $\chi$ modulo $135$, the sum of $\varphi(\ord\chi)\dim S_\chi$ over all the orbits being
$529=g(X_1(135))$. Hence $B_n(\Q)$ is finite in all three cases.

For every Galois orbit of characters $\chi$ with $\chi(a)\neq1$ we compute the norm of
$\det\bigl((1+p\chi(p))-T_p\bigr)$ on $S_\chi$. By the Eichler-Shimura relation it is a power of the number of
$\F_p$-points of the part of $J_1(n)$ with characters in the orbit of $\chi$, and we find that all these norms are
odd. For $n=115$ this is the computation in the proof of \cite[Proposition 4.2]{N69}, and for $n=121$ and $n=135$
we compute it with \githubbare{computations/image121_no2_v2.m} and \githubbare{computations/cont_image135_a16_no2.m}.
As the number of points over a finite field is invariant under isogeny, $\#B_n(\F_p)$ is odd. As $p$ is odd and
$B_n$ has good reduction at $p$, reduction modulo $p$ is injective on $B_n(\Q)_\tors$ by Katz's result, so
$B_n(\Q)$ has odd order, and so has its subgroup $(\dm a-1)J_1(n)(\Q)$.
\end{proof}

\begin{proposition}\label{prop:115-121}
The groups $\torz{115}$ and $\torz{121}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $n\in\{115,121\}$, put $a=16$ if $n=115$ and $a=2$ if $n=121$, and let $D$ be the trace divisor of a point of
order $n$ over a number field of degree $10$. By \Cref{lem:glob-odd} we can apply \Cref{prop:global} with $q=2$. As
$16\not\equiv\pm2^{\pm1}\pmod{115}$ we have $k_2=6$ for $n=115$, and $k_2=5$ for $n=121$. As $i(115)=6336$ and
$i(121)=7260$, we get $b(115)=\tfrac{10725}{1024}>10.47$ and $b(121)=\tfrac{117975}{8192}>14.40$, so $\dm aD=D$.
By \Cref{lem:CM} the support of $D$ consists of non-CM points, so
by \Cref{lem:orbits} the order of $\dm a$ in $\Delta(n)$ divides $10$. But $\dm{16}$ has order $11$ in
$\Delta(115)$ and $\dm2$ has order $55$ in $\Delta(121)$, which is a contradiction.
\end{proof}

\begin{proposition}\label{prop:135}
The group $\torz{135}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $135$ over a number field of degree $10$. By \Cref{lem:glob-odd}
we can apply \Cref{prop:global} with $q=2$ and $a=16$. As $16\not\equiv\pm2^{\pm1}\pmod{135}$ we have $k_2=6$, and
as $i(135)=7776$, we get $b(135)=\tfrac{26325}{2048}>12.85$, so $\dm{16}D=D$. By \Cref{lem:CM} the
support of $D$ consists of non-CM points, and by \Cref{lem:orbits} the order of $\dm{16}$ in $\Delta(135)$ divides
$10$. We \gitlink{computations/cont_image135_a16_no2.m}{compute} that this order is $9$, which is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{155}$}{Z/155Z}}\label{subsec:glob-descent}

For $n=155$ we \gitlink{computations/cont_winding155.m}{compute} that every element $a$ for which $(\dm a-1)J_1(155)(\Q)$
is known to be finite lies in the subgroup of order $5$ of $\Delta(155)$ generated by $\dm{16}$, so the global method
only shows that the trace divisor is invariant under $\dm{16}$. We use that a closed point which is mapped to itself
by a diamond operator has an image on a modular curve of smaller level which is defined over a smaller field.

\begin{lemma}\label{lem:glob-descent}
Let $n\geq5$, let $a\in(\torz n)^\times$, and let $r$ be the order of $\dm a$ in $\Delta(n)$. Let $x$ be a closed
point of $Y_1(n)$ whose geometric points have no complex multiplication, and suppose that $\dm a$ maps $x$ to
itself. Then $\dm a$ induces an automorphism $\phi$ of the residue field $\Q(x)$ of $x$ of order $r$. If
$\pi:X_1(n)\to Z$ is a morphism of curves over $\Q$ with $\pi\circ\dm a=\pi$, then the residue field of $\pi(x)$
is contained in the fixed field $\Q(x)^\phi$, which has degree $[\Q(x):\Q]/r$.
\end{lemma}

\begin{proof}
As $\dm a$ is an automorphism of $X_1(n)$ over $\Q$ which maps the closed point $x$ to itself, it induces an
automorphism $\phi$ of $\Q(x)$, and it acts on the geometric points of $x$, which correspond to the embeddings
$\iota:\Q(x)\to\Qbar$, by $\iota\mapsto\iota\circ\phi$ (or $\iota\mapsto\iota\circ\phi^{-1}$, depending on the
convention). If $\phi^k=1$ for some $0<k<r$, then $\dm a^k\neq1$ fixes the geometric points of $x$, which
contradicts \Cref{lem:orbits}. As $\dm a^r=1$, the order of $\phi$ is $r$. If $\pi\circ\dm a=\pi$, then the
geometric points of $\pi(x)$ given by $\iota$ and by $\iota\circ\phi$ coincide for every $\iota$, so $\phi$ is the
identity on the residue field of $\pi(x)$, viewed as a subfield of $\Q(x)$ via $\pi$.
\end{proof}

The descent leads to a quadratic point on the curve $Y_{31}:=X_1(31)/\dm2$, which we exclude with \Cref{prop:main}
at the prime $2$. We first collect the facts that we need about $Y_{31}$ and about the reduction modulo $2$.

\begin{lemma}\label{lem:glob-Y31}
The curve $Y_{31}=X_1(31)/\dm2$ has genus $6$, the group $J_{Y_{31}}(\Q)$ is finite, and
$\gon_\Q Y_{31}\geq5$.
\end{lemma}

\begin{proof}
The diamond operator $\dm2$ has order $5$ in $\Delta(31)$, and $Y_{31}$ is the curve $X_H(31)$ of \cite{Orlic}
with $H=\{\pm1,\pm2,\pm4,\pm8,\pm16\}$. We \gitlink{computations/cont_C155_local2.m}{compute} that its genus is
$6$. The group $J_1(31)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}. As $J_{Y_{31}}$ is isogenous to an abelian subvariety of $J_1(31)$, the group
$J_{Y_{31}}(\Q)$ is finite. The curve $Y_{31}$ has good reduction at $2$ (\Cref{lem:goodred}), and
$\gon_{\F_2}Y_{31}\geq5$ by \cite[Proposition 2.6 and Table 1]{Orlic}, so $\gon_\Q Y_{31}\geq\gon_{\F_2}Y_{31}\geq5$.
\end{proof}

\begin{lemma}\label{lem:glob-155-F2}
For $1\leq f\leq10$ no elliptic curve over $\F_{2^f}$ has a point of order $155$.
\end{lemma}

\begin{proof}
The only multiple of $155$ in one of the Hasse intervals $\bigl[2^f+1-2^{f/2+1},2^f+1+2^{f/2+1}\bigr]$ with $f\leq10$ is
$1085=7\cdot155$, for $f=10$, which corresponds to the trace of Frobenius $-60$. It is even, and an elliptic curve over
$\F_{2^{10}}$ with even trace of Frobenius is supersingular, so its trace is $0$, $\pm32$ or $\pm64$
\cite[Theorem 4.1]{waterhouse}.
\end{proof}

\begin{proposition}\label{prop:155}
The group $\torz{155}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $E$ be an elliptic curve over a number field of degree $10$ with a point of order $155$, let $x$ be the
corresponding closed point of $Y_1(155)$, with residue field $K:=\Q(x)$, and let $D$ be the trace divisor, which is a
positive multiple of $x$.

The group $(\dm{16}-1)J_1(155)(\Q)$ is finite, as we \gitlink{computations/cont_winding155.m}{compute} that
$W_\chi=S_\chi$ for every Galois orbit of even characters $\chi$ modulo $155$ except those of order $1$, $3$ and $12$, the
sum of $\varphi(\ord\chi)\dim S_\chi$ being $841=g(X_1(155))$, and these characters are trivial on $16$, which has
order $5$ in $\Delta(155)$. As $16\not\equiv\pm3^{\pm1}\pmod{155}$ we have $k_3=8$, and as $i(155)=11520$, we get
$b(155)=\tfrac{14625}{1024}>14$. So $\dm{16}D=D$ by \Cref{prop:global}, and $\dm{16}$ maps $x$ to itself. By
\Cref{lem:CM}, the geometric points of $x$ have no complex multiplication, so by
\Cref{lem:glob-descent} the degree of $K$ is divisible by $5$, and $\dm{16}$ induces an automorphism $\phi$ of $K$ of
order $5$. As $31$ is not in $S(5)$ \cite[Theorem 1.2]{DKSS}, we have $[K:\Q]\neq5$. Hence $[K:\Q]=10$, and
$F:=K^\phi$ is a quadratic field.

The residue fields of $K$ at the primes above $2$ have at most $2^{10}$ elements, so by \Cref{lem:glob-155-F2},
\Cref{lem:badred} and \Cref{lem:additive} the curve given by $x$ has multiplicative reduction at every prime of $K$
above $2$, and $j(x)$ has negative valuation at each of them. As $16\equiv2^4\pmod{31}$, the composition of
$X_1(155)\to X_1(31)$, $(E,P)\mapsto(E,5P)$, with the quotient map $X_1(31)\to Y_{31}$ is invariant under $\dm{16}$, so by
\Cref{lem:glob-descent} the image $y$ of $x$ on $Y_{31}$ is defined over $F$. In particular $j(y)=j(x)\in F$, and it has
negative valuation at every prime of $F$ above $2$. Let $D_Y$ be the sum of the images of $y$ under the two embeddings
of $F$ into $\Qbar$. It is an effective $\Q$-rational divisor of degree $2$ on $Y_{31}$ whose support contains no
cusp, and it reduces to a cuspidal divisor modulo $2$. But $J_{Y_{31}}(\Q)$ is finite and $\gon_\Q Y_{31}\geq5>4$ by
\Cref{lem:glob-Y31}, so this contradicts \Cref{prop:main}~b), applied with $X=Y_{31}$, $p=2$ and $d=2$.
\end{proof}

\subsection{The groups \texorpdfstring{$\torz{95}$ and $\torz{111}$}{Z/95Z and Z/111Z}}\label{subsec:glob-95-111}

For $n=95$ and $n=111$ we use, as in \cite[Section 4.2]{N69}, that the elliptic curve has bad reduction at all the
primes above $2$, together with a diamond operator of order $3$ and \Cref{lem:stab}~c).

\begin{lemma}\label{lem:glob-95-111}
Let $n\in\{95,111\}$, and let $h=\dm{11}$ if $n=95$ and $h=\dm{10}$ if $n=111$.
\begin{enumerate}
\item[a)] For $1\leq f\leq10$ no elliptic curve over $\F_{2^f}$ has a point of order $n$.
\item[b)] The diamond operator $h$ has order $3$ in $\Delta(n)$, and $(h-1)J_1(n)(\Q)$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
a) For $n=95$ and $f\leq7$, and for $n=111$ and $f\leq6$ or $f=8$, the Hasse interval
$\bigl[2^f+1-2^{f/2+1},2^f+1+2^{f/2+1}\bigr]$ contains no multiple of $n$. The remaining multiples of $n$ in the Hasse
intervals are $285$, $475$ and $1045$ for $n=95$ and $f=8,9,10$, and $111$, $555$ and $999$ for $n=111$ and
$f=7,9,10$, which correspond to the traces of Frobenius $-28$, $38$, $-20$, respectively $18$, $-42$, $26$. These are
even, and an elliptic curve over $\F_{2^f}$ with even trace of Frobenius is supersingular, so its trace is $0$ or
$\pm2^{(f+1)/2}$ for odd $f$, and $0$, $\pm2^{f/2}$ or $\pm2^{f/2+1}$ for even $f$ \cite[Theorem 4.1]{waterhouse}.
None of the six traces above is of this form.

b) The group $\Delta(n)$ is cyclic of order $36$, generated by $\dm2$, and $11\equiv2^{12}\pmod{95}$ and
$10\equiv2^{24}\pmod{111}$. So $h$ has order $3$, and a character of $\Delta(n)$ is non-trivial on $h$ if and only if
its order is $9$, $18$ or $36$. We compute, with \githubbare{computations/next95_winding.m} and
\githubbare{computations/winding111.m}, that $W_\chi=S_\chi$ for every Galois orbit of even characters $\chi$ modulo
$n$ except the characters of order $12$ for $n=95$, and of order $1$ and $6$ for $n=111$, the sums of
$\varphi(\ord\chi)\dim S_\chi$ being $289=g(X_1(95))$ and $385=g(X_1(111))$. These characters are trivial on $h$, so
$(h-1)J_1(n)(\Q)$ is finite.
\end{proof}

\begin{proposition}\label{prop:95-111}
The groups $\torz{95}$ and $\torz{111}$ are not subgroups of the torsion of an elliptic curve over a number field of
degree $10$.
\end{proposition}

\begin{proof}
Let $n\in\{95,111\}$, let $h$ be as in \Cref{lem:glob-95-111}, let $E$ be an elliptic curve over a number field $K$
of degree $10$ with a point of order $n$, and let $D$ be its trace divisor. The residue fields of $K$ at the primes
above $2$ are $\F_{2^f}$ with $f\leq10$, so by \Cref{lem:glob-95-111}~a) and \Cref{lem:badred} the curve $E$ has bad
reduction at every prime of $K$ above $2$. By Abramovich's bound,
$\gon_\C X_1(95)\geq\tfrac{325}{2^{15}}\cdot4320=\tfrac{43875}{1024}>42$ and
$\gon_\C X_1(111)\geq\tfrac{325}{2^{15}}\cdot5472=\tfrac{55575}{1024}>54$, so in both cases
$\gon_\C X_1(n)>40$. By \Cref{lem:additive} the reduction of $D$ modulo a prime above $2$ is cuspidal, and as the
cusps are defined over $\Q(\zeta_n)$, which is unramified above $2$, it lifts to an effective cuspidal divisor $C$ of
degree $10$ over a number field unramified above $2$. By \Cref{lem:glob-95-111}~b), \Cref{lem:stab}~c), with $g=h$,
$p=2$ and $d=e=10$, gives $hD=D$, as the reduction of $D-C$ is $0$. By \Cref{lem:CM} the support of $D$ consists of non-CM
points, so by \Cref{lem:orbits} the order $3$ of $h$ divides $10$, which is a contradiction.
\end{proof}

\section{The groups \texorpdfstring{$\tg mn$}{Z/mZ x Z/nZ} with \texorpdfstring{$m\geq3$}{m>=3}}\label{sec:mxn}

Let $E$ be an elliptic curve over a number field $K$ of degree $10$ with $\tg mn\subseteq E(K)$ for some $m\geq3$.
By the Weil pairing $m\in\{3,4,6,11,22\}$, and for $m\in\{3,4\}$ the trace divisor is an effective
$\Q(\zeta_m)$-rational divisor of degree $d_m=5$ on $X_1(m,n)$ (\Cref{subsec:trace}). We treat here the group
$\tg{11}{11}$, for which $K=\Q(\zeta_{11})$, and the groups $\tg{3}{21}$, $\tg{3}{24}$, $\tg{3}{27}$, $\tg{3}{33}$,
$\tg{4}{16}$, $\tg{4}{20}$, $\tg{4}{24}$ and $\tg{4}{28}$. The remaining groups $\tg mn\in\mathcal M_{10}$ (\Cref{lem:minimal}) with
$m\geq 3$, namely $\tg{3}{30}$, $\tg{3}{36}$, $\tg{3}{39}$, $\tg{3}{45}$ and $\tg{6}{18}$, are ruled out in
\Cref{cor:3x30-3x45,cor:3x36-6x18,prop:78-3x39}. For $\tg{3}{21}$, $\tg{3}{24}$ and $\tg{4}{24}$ the Hecke sieve at
a single prime suffices, as in \cite[Section 12]{N69}. For $\tg{4}{16}$ we compare the reductions at two primes,
for $\tg{4}{20}$ we use stabilizers of level automorphisms, for $\tg{3}{27}$ and $\tg{3}{33}$ we push the trace
divisor forward to $X_1(27)$ and $X_1(33)$ (for $\tg{3}{33}$ together with a formal immersion argument at $2$ on
the part of the Jacobian on which a diamond operator acts by $-1$), and for $\tg{4}{28}$ we work on $X_1(2,28)$
over $\Q$.

Recall that by \cite[Theorem 4.1]{DS} the group $J_1(m,n)(\Q(\zeta_m))$ is finite for
$(m,n)\in\{(3,21),(3,24),(3,27),(4,16),(4,20),(4,24)\}$, and that in the Hecke sieve it suffices to test one point in
each orbit of the level automorphisms defined over $\Q(\zeta_m)$ (\Cref{subsec:sieve}). If $D$ is the trace
divisor of a point $x=(E,P,Q)$ and $g$ is a level automorphism defined over $\Q(\zeta_m)$, then $gD$ is the trace
divisor of $g(x)$, which corresponds to the same elliptic curve $E$.

\subsection{The group \texorpdfstring{$\tg{11}{11}$}{Z/11Z x Z/11Z}}\label{subsec:mxn-11x11}

If $E[11]\subseteq E(K)$ with $[K:\Q]=10$, then $K=\Q(\zeta_{11})$ by the Weil pairing, and $E$ has a $K$-rational
point of order $11$. The modular curve $X_1(11)$ has genus $1$, and its Jacobian is the elliptic curve
\[
A\colon v^2+v=u^3-u^2
\]
(\lmfdbec{11}{a}{3}).

\begin{lemma}\label{lem:mxn-X111}
Let $K=\Q(\zeta_{11})$ and let $A$ be the elliptic curve $v^2+v=u^3-u^2$. Then $A(K)$ is finite.
\end{lemma}

\begin{proof}
Let $f$ be the newform of level $11$ attached to $A$. As in the proof of \cite[Lemma 5.1]{N69}, the restriction of
scalars of $A_K$ to $\Q$ is isogenous to a product of the abelian varieties attached to the Galois orbits of the
newforms associated with the twists $f\otimes\chi$, where $\chi$ runs over the characters of
$\Gal(K/\Q)\simeq(\torz{11})^\times$, so by Kato's theorem $A(K)$ is finite if $L(f\otimes\chi,1)\neq0$ for all
$\chi$. As $\chi$ has conductor $1$ or $11$, the newform associated with $f\otimes\chi$ has level $11$ or $121$, and
it has no complex multiplication, as $f$ has none ($j(A)=-2^{12}/11$ is not an integer). The data of the LMFDB
\cite{lmfdb} (see \githubbare{inputs/global_newforms_cache.json}) show that every newform of weight $2$ and level $11$
or $121$ without complex multiplication, with any character, has analytic rank $0$. Hence $A(K)$ is finite.
\end{proof}

\begin{proposition}\label{prop:11x11}
The group $\tg{11}{11}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, that $E[11]\subseteq E(K)$ for an elliptic curve $E$ over a number field $K$ of degree $10$.
Then $K=\Q(\zeta_{11})$. Let $P\in E(K)$ be a point of order $11$, let $x\in Y_1(11)(K)$ be the point given by
$(E,P)$, and let $\mathfrak p$ be a prime of $K$ above $23$. As $23\equiv1\pmod{11}$, the prime $23$ splits completely
in $K$, so the residue field of $\mathfrak p$ is $\F_{23}$. Every elliptic curve over $\F_{23}$ has at most
$(\sqrt{23}+1)^2<34<121$ points, so by \Cref{lem:badred} and \Cref{lem:additive} the curve $E$ has multiplicative
reduction at $\mathfrak p$, and $x$ reduces modulo $\mathfrak p$ to a cusp. The $10$ cusps of $X_1(11)$ are defined
over $K$, and their reductions modulo $\mathfrak p$ are the $10$ cusps of $X_1(11)_{\F_{23}}$, so the reduction of $x$
is the reduction of a cusp $c\in X_1(11)(K)$. The class $[x-c]$ lies in $J_1(11)(K)\simeq A(K)$, which is finite by
\Cref{lem:mxn-X111}, and its reduction modulo $\mathfrak p$ is $0$, so $[x-c]=0$ by Katz's result. As $X_1(11)$ has genus $1$, it follows that
$x=c$, which is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{3}{21}$}{Z/3Z x Z/21Z}}\label{subsec:mxn-3x21}

\begin{lemma}\label{lem:mxn-321}
Let $F=\Q(\zeta_3)$, let $X=X_1(3,21)$ over $F$, and let $\mathfrak p$ be the prime of $F$ above $2$, with residue
field $\F_4$.
\begin{itemize}
\item[a)] The curve $X$ has genus $25$, and $J_X(F)$ is finite.
\item[b)] The cusps of $X$ form Galois orbits over $F$ of degrees $1^{24},6^4$, and the closed cusps of $X_{\F_4}$
have degrees $1^{24},3^8$. In particular, every closed cusp of $X_{\F_4}$ of degree $1$ is the reduction of an
$F$-rational cusp.
\item[c)] The numbers of non-cuspidal closed points of $X_{\F_4}$ of degrees $1,\dots,5$ are $0$, $0$, $0$, $144$ and $216$.
\item[d)] For every effective cuspidal divisor $\overline C$ of degree $5$ on $X_{\F_4}$ we have $\ell(2\overline C)=1$.
\end{itemize}
\end{lemma}

\begin{proof}
Part a) is \cite[Theorem 4.1]{DS}. The Galois orbits of the cusps and their reductions are
\gitlink{continuation_20261029/replay_cusp_tate.py}{computed} from the description of the cusps in
\Cref{subsec:modular}: the Frobenius at $\mathfrak p$ acts as $\sigma_4$, which has order $3$ in
$\Gal(\Q(\zeta_{21})/F)$, so each of the $4$ orbits of length $6$ splits into $2$ closed cusps of degree $3$. Part c) is
a direct \gitlink{computations/cont_local_3_21_q4.m}{computation}. For d), there are
$\binom{28}{5}+8\binom{25}{2}=100680$ effective cuspidal divisors $\overline C=\sum_Pm_PP$ of degree $5$ on $X_{\F_4}$. As
explained after \cite[Lemma 5.3]{N69}, $\ell(2\overline C)=1$ if and only if the $10$ linear conditions on
$H^0(X_{\F_4},\Omega^1)$ given by the vanishing of the first $2m_P$ coefficients of the local expansions at each $P$ are
linearly independent, and we \gitlink{computations/cont_double_cusp_3_21_D5_dt.m}{compute} that this holds for all
$100680$ divisors.
\end{proof}

\begin{proposition}\label{prop:3x21}
The group $\tg{3}{21}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, let $F$, $X$ and $\mathfrak p$ be as in \Cref{lem:mxn-321}, and let $D$ be the trace divisor,
an effective $F$-rational divisor of degree $5$ on $X$ with non-cuspidal support. By \Cref{lem:mxn-321} a) and d) and
\Cref{lem:doubled}, the reduction of $D$ modulo $\mathfrak p$ is not entirely cuspidal. By \Cref{lem:mxn-321} c) it
is $D'+C'$, where either $D'$ is one of the $144$ non-cuspidal closed points of degree $4$ and $C'$ is a cusp of
degree $1$, or $D'$ is one of the $216$ non-cuspidal closed points of degree $5$ and $C'=0$. In both cases $C'$ is $0$ or
the reduction of an $F$-rational cusp by \Cref{lem:mxn-321} b), so $13$ is admissible for $C'$, and
$[A_{13}(D')]=0$ (\Cref{subsec:sieve}).

Write $Q_3=7Q$ and $Q_7=3Q$. The $72$ level automorphisms
$(P,Q)\mapsto(aP+bQ_3,\ cP+dQ_3+5uQ_7)$, with $\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL_2(\F_3)$ and
$u\in(\torz7)^\times$, taken modulo $\pm1$, are defined over $F$, and they have $2$ orbits on the non-cuspidal closed
points of $X_{\F_4}$ of degree $4$ and $3$ orbits on those of degree $5$. For the points of degree $4$ we computed in
the proof of \cite[Proposition 12.2]{N69} that $A_{13}x$ is not principal for a representative $x$ of each of the
$2$ orbits (see \githubbare{continuation_20261029/degree_independent_321/sieve_3_21_D4_p2.m}), and we
\gitlink{computations/cont_sieve_3_21_D5.m}{compute} that $A_{13}x$ is not principal for a representative $x$ of each
of the $3$ orbits of points of degree $5$. This is a contradiction.
\end{proof}

\subsection{The groups \texorpdfstring{$\tg{3}{24}$ and $\tg{4}{24}$}{Z/3Z x Z/24Z and Z/4Z x Z/24Z}}\label{subsec:mxn-3x24}

\begin{lemma}\label{lem:mxn-324-424}
\begin{itemize}
\item[a)] Let $F=\Q(\zeta_3)$, $X=X_1(3,24)$ over $F$, and let $\mathfrak p$ be a prime of $F$ above $7$, with
residue field $\F_7$. Then $X$ has genus $25$, $J_X(F)$ is finite and $\gon_\C X>5.71$. The cusps of $X$ form Galois
orbits over $F$ of degrees $1^{24},2^4,4^4$, the closed cusps of $X_{\F_7}$ have degrees $1^{24},2^{12}$, and those of
degree $1$ are the reductions of the $F$-rational cusps. The numbers of non-cuspidal closed points of $X_{\F_7}$ of
degrees $1,\dots,5$ are $0$, $0$, $48$, $456$ and $3456$.
\item[b)] Let $F=\Q(i)$, $X=X_1(4,24)$ over $F$, and let $\mathfrak p$ be a prime of $F$ above $5$, with residue field
$\F_5$. Then $X$ has genus $33$, $J_X(F)$ is finite and $\gon_\C X>7.61$. The cusps of $X$ form Galois orbits over
$F$ of degrees $1^{16},2^{16},4^4$, the closed cusps of $X_{\F_5}$ have degrees $1^{16},2^{24}$, and those of degree
$1$ are the reductions of the $F$-rational cusps. The numbers of non-cuspidal closed points of $X_{\F_5}$ of
degrees $1,\dots,5$ are $0$, $0$, $0$, $96$ and $704$.
\end{itemize}
\end{lemma}

\begin{proof}
The finiteness of $J_X(F)$ is \cite[Theorem 4.1]{DS}, and the gonality bounds follow from Abramovich's bound, as
$i(3,24)=576$ and $i(4,24)=768$. The Galois orbits of the cusps and their reductions are
\gitlink{continuation_20261029/replay_cusp_tate.py}{computed} from the description of the cusps in
\Cref{subsec:modular}, and the numbers of points are computed
\gitlink{computations/cont_local_3_24_q7.m}{for $X_1(3,24)$} and \gitlink{computations/cont_local_4_24_q5.m}{for
$X_1(4,24)$} directly.
\end{proof}

\begin{proposition}\label{prop:3x24-4x24}
The groups $\tg{3}{24}$ and $\tg{4}{24}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Suppose first that $\tg{3}{24}\subseteq E(K)$ for an elliptic curve $E$ over a number field $K$ of degree $10$, let $F$, $X$ and $\mathfrak p$ be as in \Cref{lem:mxn-324-424} a), and
let $D$ be the trace divisor, of degree $5$. As $\gon_FX\geq\gon_\C X>5$, \Cref{prop:main} a) shows that the
reduction of $D$ modulo $\mathfrak p$ is not entirely cuspidal, so it is $D'+C'$ of type $[3]$, with $C'$ effective
cuspidal of degree $2$, of type $[4]$, with $C'$ a cusp of degree $1$, or of type $[5]$, with $C'=0$. Write $R_3=8Q$
and $R_8=3Q$. The $48$ level automorphisms $(P,R_3,R_8)\mapsto(aP+bR_3,\ cP+dR_3,\ uR_8)$, with
$\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL_2(\F_3)$ and $u\in(\torz8)^\times$, taken modulo $\pm1$, have $1$, $13$
and $72$ orbits on the non-cuspidal closed points of $X_{\F_7}$ of degrees $3$, $4$ and $5$. In the types $[4]$ and
$[5]$ the prime $13$ is admissible for $C'$, and we compute that $A_{13}x$ is not principal for the representatives
$x$ of the $13$ orbits of \gitlink{computations/cont_sieve_3_24_D5_lower_supports.m}{degree $4$} and of the $72$
orbits of \gitlink{computations/cont_sieve_3_24_D5_shard0.m}{degree $5$} (the latter computation is split into the
six scripts \texttt{cont\_sieve\_3\_24\_D5\_shard}$i$, $i=0,\dots,5$). In the type
$[3]$ the cuspidal part $C'$ may contain cusps of degree $2$, which need not be reductions of $F$-rational cuspidal
divisors. But $31\equiv7\pmod{24}$, so $31$ is admissible for every $C'$ by \Cref{lem:cuspHecke}, and we
\gitlink{computations/cont_sieve_3_24_cubic31.m}{compute} that $A_{31}x$ is not principal for a representative $x$ of
the single orbit of points of degree $3$. This excludes all the possible reductions.

Suppose now that $\tg{4}{24}\subseteq E(K)$ for an elliptic curve $E$ over a number field $K$ of degree $10$, and let $F$, $X$ and $\mathfrak p$ be as in \Cref{lem:mxn-324-424} b).
As $\gon_FX>7.61>5$, the reduction of the trace divisor modulo $\mathfrak p$ is not entirely cuspidal by
\Cref{prop:main} a), so it is of type $[4]$, with $C'$ a cusp of degree $1$, or of type $[5]$, with $C'=0$, and in
both cases $13$ is admissible for $C'$. The $64$ level automorphisms $(P,Q)\mapsto(aP+6bQ,\ cP+dQ)$, with
$b,c\in\torz4$, $d\in\{1,5,7,11\}$ and $a\equiv d^{-1}(1+6bc)\pmod4$, taken modulo $\pm1$, have $4$ orbits on the
points of degree $4$ and $11$ orbits on the points of degree $5$, and we compute that $A_{13}x$ is not principal for
the representatives $x$ of all of them (see \gitlink{computations/cont_sieve_4_24_D5_d4_r1.m}{this script} for the
first orbit of points of degree $4$ and \gitlink{computations/cont_sieve_4_24_D5_d5_r1.m}{this script} for the first
orbit of points of degree $5$, and the analogous scripts \texttt{cont\_sieve\_4\_24\_D5\_d4\_r}$i$ and
\texttt{cont\_sieve\_4\_24\_D5\_d5\_r}$i$ for the others).
\end{proof}

\subsection{The group \texorpdfstring{$\tg{4}{16}$}{Z/4Z x Z/16Z}}\label{subsec:mxn-4x16}
For $\tg{4}{16}$ the Hecke sieve at one prime does not suffice, and we compare the reductions at two primes as in
\cite[Section 12.4]{N69}, using the following lemma.

\begin{lemma}[{\cite[Lemma 12.4]{N69}}]\label{lem:mxn-matched}
Let $X$ be a curve over a number field $F$ with $J_X(F)$ finite and with an $F$-rational cusp $c_\ast$. Let $\mathfrak
p_1,\mathfrak p_2$ be primes of good reduction, with residue fields $k_1,k_2$, such that reduction modulo
$\mathfrak p_1$ is injective on $J_X(F)$, let $H_i\subseteq J_X(k_i)$ be the image of $\ClCusp_F X$ under reduction
modulo $\mathfrak p_i$, and let $\psi:H_1\to H_2$ be the composite of the inverse of the reduction map $\ClCusp_F X\to
H_1$ with the reduction map $\ClCusp_F X\to H_2$. If $J_X(k_1)/H_1$ has exponent $e$, then for every $D\in
X^{(d)}(F)$, with reductions $\overline D_i$ and $\overline{c_{\ast,i}}$ of $D$ and $c_\ast$ modulo $\mathfrak p_i$,
we have
\[
\psi\bigl(e[\overline D_1-d\,\overline{c_{\ast,1}}]\bigr)=e[\overline D_2-d\,\overline{c_{\ast,2}}].
\]
\end{lemma}

\begin{lemma}\label{lem:mxn-416}
Let $F=\Q(i)$, let $X=X_1(4,16)$ over $F$, and let $\mathfrak p_5$, $\mathfrak p_3$ and $\mathfrak p_{13}$ be primes of
$F$ above $5$, $3$ and $13$, with residue fields $\F_5$, $\F_9$ and $\F_{13}$.
\begin{itemize}
\item[a)] The curve $X$ has genus $13$, $J_X(F)$ is finite and $\gon_FX\geq8$.
\item[b)] The cusps of $X$ form $24$ Galois orbits over $F$, of degrees $1^{16},2^4,4^4$. Modulo $\mathfrak p_5$ and
modulo $\mathfrak p_{13}$ each of them reduces to a single closed cusp of the same degree, and modulo $\mathfrak p_3$
the closed cusps have degrees $1^{24},2^8$.
\item[c)] The numbers of non-cuspidal closed points of degrees $1,\dots,5$ are $0$, $0$, $64$, $160$ and $512$ on $X_{\F_5}$ and
$0$, $0$, $320$, $1808$ and $11904$ on $X_{\F_9}$.
\item[d)] Let $H_5$ and $H_9$ be the reductions of $\ClCusp_F X$ modulo $\mathfrak p_5$ and $\mathfrak p_3$. Then
\begin{align*}
J_X(\F_5)&\simeq(\torz2)^6\times(\torz4)^2\times(\torz{40})^2\times(\torz{80})^2,\\
J_X(\F_9)&\simeq(\torz2)^8\times(\torz4)^2\times(\torz8)^2\times(\torz{80})^4,\\
H_5\simeq H_9\simeq\ClCusp_F X&\simeq(\torz2)^3\times(\torz4)^2\times\torz{20}\times(\torz{40})^2\times\torz{80},
\end{align*}
and $J_X(\F_5)/H_5\simeq(\torz2)^5$. In particular $2J_X(F)\subseteq\ClCusp_F X$.
\item[e)] The group $G$ of the $64$ level automorphisms $(P,Q)\mapsto(aP+4bQ,\ cP+dQ)$, with $b,c\in\torz4$,
$d\in(\torz{16})^\times$ and $a\equiv d^{-1}\pmod4$, taken modulo $\pm1$, consists of automorphisms defined over $F$,
and it has $5$, $33$ and $186$ orbits on the non-cuspidal closed points of $X_{\F_9}$ of degrees $3$, $4$ and $5$.
\end{itemize}
\end{lemma}

\begin{proof}
Part a) is \cite[Theorem 4.1]{DS} and \cite[Table 1]{NV}. In b), $\sigma_5$ and $\sigma_{13}$ generate
$\Gal(\Q(\zeta_{16})/F)$, while the Frobenius $\sigma_9$ at $\mathfrak p_3$ has order $2$, which splits each of the
$4$ orbits of degree $2$ into $2$ cusps of degree $1$ and each of the $4$ orbits of degree $4$ into $2$ cusps of
degree $2$. We identify the reductions of each Galois orbit at the three primes using the valuations of integral
modular units, in the normal form $y^2+xy+By=x^3+Bx^2$ with $P=(0,0)$ of order $4$. The numbers of points in c), the
groups in d) and the orbits in e) are \gitlink{computations/cont_diagonal_4_16_D5_v2.m}{computed} directly (see also
\githubbare{computations/cont_local_4_16_q5.m}). As $5$ is odd and unramified in $F$, reduction modulo $\mathfrak p_5$
is injective on $J_X(F)$, and the last claim of d) follows, as does $H_5\simeq\ClCusp_F X$. Similarly
$H_9\simeq\ClCusp_F X$.
\end{proof}

\begin{proposition}\label{prop:4x16}
The group $\tg{4}{16}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, let $F$, $X$, $\mathfrak p_5$, $\mathfrak p_3$, $\mathfrak p_{13}$, $H_5$, $H_9$ and $G$ be as
in \Cref{lem:mxn-416}, and let $D$ be the trace divisor, of degree $5$. As $\gon_FX\geq8>5$, by \Cref{prop:main} a)
the reductions of $D$ modulo $\mathfrak p_5$ and modulo $\mathfrak p_3$ are not entirely cuspidal. By
\Cref{lem:mxn-416} c), modulo $\mathfrak p_5$ the reduction of $D$ is a closed point of degree $3$ plus an effective
cuspidal divisor of degree $2$, a point of degree $4$ plus one of the $16$ cusps of degree $1$, or a point of degree
$5$, which gives
\[
64\Bigl(\tbinom{17}{2}+4\Bigr)+160\cdot16+512=12032
\]
possibilities. Modulo $\mathfrak p_3$ the reduction has the same types. Replacing $D$ by $gD$ for a suitable $g\in G$,
we may assume that its non-cuspidal part modulo $\mathfrak p_3$ is one of the representatives of the orbits of
\Cref{lem:mxn-416} e), and this does not affect the set of the $12032$ possibilities modulo $\mathfrak p_5$, which is
stable under $G$. Allowing all the cuspidal parts, this gives
\[
5\Bigl(\tbinom{25}{2}+8\Bigr)+33\cdot24+186=2518
\]
possibilities for the reduction $\overline D_3$ of $D$ modulo $\mathfrak p_3$.

Fix an $F$-rational cusp $c_0$, and let $\overline D_5$ be the reduction of $D$ modulo $\mathfrak p_5$. By
\Cref{lem:mxn-matched} with $\mathfrak p_1=\mathfrak p_5$, $\mathfrak p_2=\mathfrak p_3$ and $e=2$ we have
$\psi(2[\overline D_5-5\overline{c_0}])=2[\overline D_3-5\overline{c_0}]$. We
\gitlink{computations/cont_diagonal_4_16_D5_v2.m}{compute} that only $158$ of the $2518$ possibilities for
$\overline D_3$ satisfy this relation for one of the $12032$ possibilities for $\overline D_5$: $157$ consisting of a
point of degree $3$ and an effective cuspidal divisor of degree $2$, and one point of degree $5$. In each of these
$158$ cases the class $2[D-5c_0]$, which lies in $\ClCusp_F X$ by \Cref{lem:mxn-416} d), is determined by its
reduction modulo $\mathfrak p_3$, so $2D\sim L_v$, where
\[
L_v=10c_0+\sum_{j=1}^{24}v_j\bigl(C_j-\deg(C_j)c_0\bigr)
\]
for an explicit $v\in\Z^{24}$, the $C_j$ being the $24$ Galois orbits of cusps over $F$. Reducing modulo $\mathfrak
p_{13}$, the divisor $2\overline D_{13}$, where $\overline D_{13}$ is the reduction of $D$, is an effective
$\F_{13}$-rational divisor in the linear system $|\overline{L_v}|$ all of whose multiplicities are even. We
\gitlink{computations/cont_M4N16_D5_RR13.m}{compute} that $\ell(\overline{L_v})=1$ in $150$ of the $158$ cases and
$\ell(\overline{L_v})=2$ in the other $8$, and that each of the $150+8\cdot14=262$ effective $\F_{13}$-rational divisors
in these linear systems has a point of odd multiplicity. This is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{4}{20}$}{Z/4Z x Z/20Z}}\label{subsec:mxn-4x20}
For $\tg{4}{20}$ the Hecke sieve leaves $4$ possible reductions whose non-cuspidal parts are fixed by an involution,
and we exclude these with \Cref{lem:section} and \Cref{lem:stab}.

\begin{lemma}\label{lem:mxn-420}
Let $F=\Q(i)$, let $X=X_1(4,20)$ over $F$, and let $\mathfrak p$ be the prime of $F$ above $3$, with residue field
$\F_9$.
\begin{itemize}
\item[a)] The curve $X$ has genus $25$, $J_X(F)$ is finite and $\gon_\C X>5.71$.
\item[b)] The cusps of $X$ form Galois orbits over $F$ of degrees $1^{24},4^6$, the closed cusps of $X_{\F_9}$ have
degrees $1^{24},2^{12}$, and those of degree $1$ are the reductions of the $F$-rational cusps.
\item[c)] The numbers of non-cuspidal closed points of $X_{\F_9}$ of degrees $1,\dots,5$ are $0$, $96$, $320$, $888$ and $11904$.
\item[d)] Let $G$ be the group of the $96$ level automorphisms $(P,Q)\mapsto(aP+bQ_4,\ cP+dQ_4-uQ_5)$, where
$Q_4=5Q$, $Q_5=4Q$, $\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\SL_2(\torz4)$ and $u\in(\torz5)^\times$, taken modulo
$(-I,-1)$. Its elements are defined over $F$, and it has $2$, $4$, $12$ and $124$ orbits on the non-cuspidal closed
points of $X_{\F_9}$ of degrees $2$, $3$, $4$ and $5$.
\end{itemize}
\end{lemma}

\begin{proof}
The finiteness of $J_X(F)$ is \cite[Theorem 4.1]{DS}, and the gonality bound follows from Abramovich's bound, as
$i(4,20)=576$. The Galois orbits of the cusps and their reductions are
\gitlink{continuation_20261029/replay_cusp_tate420.py}{computed} from the description of the cusps in
\Cref{subsec:modular}, and the numbers of points are \gitlink{computations/cont_local_4_20_q9.m}{computed}
directly. The orbits of $G$ are computed in the scripts linked in the proof of \Cref{prop:4x20}.
\end{proof}

\begin{proposition}\label{prop:4x20}
The group $\tg{4}{20}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, let $F$, $X$, $\mathfrak p$ and $G$ be as in \Cref{lem:mxn-420}, and let $D$ be the trace
divisor, of degree $5$. As $\gon_FX\geq\gon_\C X>5$ by \Cref{lem:mxn-420} a), the reduction of $D$ modulo $\mathfrak p$ is not
entirely cuspidal by \Cref{prop:main} a), so by \Cref{lem:mxn-420} c) it is $D'+C'$ with $D'$ of type $[2]$, $[3]$,
$[4]$, $[5]$, $[2,2]$ or $[2,3]$ and $C'$ effective cuspidal of degree $3$, $2$, $1$, $0$, $1$ or $0$, respectively. In
the type $[2,2]$ the two points may coincide. As $29\equiv9\pmod{20}$, the prime $29$ is admissible for every $C'$ by
\Cref{lem:cuspHecke}, and by \Cref{lem:mxn-420} b) every prime, in particular $13$, is admissible for $C'$ when $C'$ is
$0$ or a cusp of degree $1$. Replacing $D$ by $gD$ for some $g\in G$, we may assume that $D'$ is a representative of
an orbit of $G$, and in the types $[2,3]$ and $[2,2]$ that the quadratic point, respectively one of the two quadratic
points, is such a representative. This gives the numbers of cases in the following table, and we compute that $A_qD'$
is not principal for one of the listed primes $q$ in all but $4$ of them.
\begin{center}
\begin{tabular}{cccc}
\toprule
type of $D'$ & cases & $q$ & remaining\\
\midrule
$[2]$ & $2$ & $29$ & $0$\\
$[3]$ & $4$ & $29$ & $0$\\
$[4]$ & $12$ & $29$, $13$ & $2$\\
$[5]$ & $124$ & $13$ & $0$\\
$[2,2]$ & $2\cdot96=192$ & $29$, $13$ & $2$\\
$[2,3]$ & $2\cdot320=640$ & $13$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
For the types $[2]$, $[3]$ and $[4]$ we \gitlink{computations/cont_sieve_4_20_lower.m}{compute} $A_{29}D'$, and for the
$4$ points of degree $4$ that remain we \gitlink{computations/cont_sieve_4_20_quartic_followup.m}{compute} $A_{13}D'$.
For the type $[5]$ we \gitlink{computations/cont_sieve_4_20_quintic_shard0.m}{compute} $A_{13}D'$ (the
computation is split into twelve scripts \texttt{cont\_sieve\_4\_20\_quintic\_shard}$i$, $i=0,\dots,11$). For the types
$[2,2]$ and $[2,3]$ we \gitlink{computations/cont_sieve_4_20_mixed_shard0.m}{compute} $A_{29}D'$ and $A_{13}D'$,
respectively (in eight scripts \texttt{cont\_sieve\_4\_20\_mixed\_shard}$i$, $i=0,\dots,7$), and for the $8$ divisors of type $[2,2]$ that remain we
\gitlink{computations/cont_sieve_4_20_pairs_followup.m}{compute} $A_{13}D'$.

In each of the $4$ remaining cases the reduction of $D$ is $B+\overline c$, where $B$ is a closed point of degree $4$ or
a sum of two closed points of degree $2$, and $\overline c$ is a closed cusp of degree $1$. We
\gitlink{computations/cont_sieve_4_20_pairs_followup.m}{compute} that the stabilizers in $G$ of the two
remaining points of degree $4$ have order $8$ and both contain the element with
$\begin{pmatrix}a&b\\c&d\end{pmatrix}=-I$ and $u=1$, and that the stabilizers of the two remaining divisors of type
$[2,2]$ have order $4$ and contain the elements with $u=1$ and
\[
\begin{pmatrix}a&b\\c&d\end{pmatrix}=\begin{pmatrix}3&2\\2&3\end{pmatrix},\quad\text{respectively}\quad
\begin{pmatrix}a&b\\c&d\end{pmatrix}=\begin{pmatrix}1&2\\0&1\end{pmatrix}.
\]
Let $g$ be this element in the case at hand, a level automorphism of order $2$ defined over $F$, which fixes $B$. We
\gitlink{additions/C4x20/rr420.m}{compute} that $\ell(B+\overline c_1+\overline c_2)=1$ on $X_{\F_9}$ for each of the $4$
divisors $B$ and all the closed cusps $\overline c_1,\overline c_2$ of degree $1$, possibly equal ($1200$ divisors in
total). As $g\overline c$ is again a closed cusp of degree $1$, we have $\ell(B+\overline c+g\overline c)=1$, and
\Cref{lem:section} with $r=2$ gives $g\overline c=\overline c$. So $g$ fixes the reduction $B+\overline c$ of $D$, and as
$J_X(F)$ is finite and $\gon_FX\geq\gon_\C X>5$, \Cref{lem:stab} a), with $C=0$, gives $gD=D$. By \Cref{lem:CM}, the
points in the support of $D$ correspond to elliptic curves without complex multiplication, so \Cref{lem:orbits},
applied to the group of order $2$ generated by $g$, shows that $\deg D$ is even. This contradicts $\deg D=5$.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{3}{27}$}{Z/3Z x Z/27Z}}\label{subsec:mxn-3x27}

\begin{lemma}\label{lem:mxn-327}
Let $F=\Q(\zeta_3)$, let $X=X_1(3,27)$ over $F$, let $\mathfrak p$ be the prime of $F$ above $2$, with residue field
$\F_4$, and let $\pi:X\to Y=X_1(27)_F$ be the map $(E,P,Q)\mapsto(E,Q)$.
\begin{itemize}
\item[a)] The curve $X$ has genus $46$, $\gon_\C X>9.64$, and $J_X(F)$ is finite of odd order.
\item[b)] Every Galois orbit of cusps of $X$ over $F$ reduces modulo $\mathfrak p$ to a single closed cusp of the same
degree. These degrees are $1^{27},3^6,9^3$.
\item[c)] The numbers of non-cuspidal closed points of $X_{\F_4}$ of degrees $1,\dots,5$ are $0$, $0$, $0$, $0$ and $162$.
\item[d)] The map $\pi$ sends the $162$ non-cuspidal closed points of degree $5$ of $X_{\F_4}$ onto $54$ closed points
of degree $5$ of $Y_{\F_4}$, which form $6$ orbits under the diamond operators.
\end{itemize}
\end{lemma}

\begin{proof}
For a), the gonality bound is Abramovich's bound with $i(3,27)=972$, and $J_X(F)$ is finite by
\cite[Theorem 4.1]{DS}. Over $F$ the curve $X$ is isomorphic to $X_H(81)$, the quotient of $X_1(81)$ by the subgroup
$H=\{1,28,55\}$ of the diamond operators \cite[Section 2]{DS}, and this isomorphism comes from the moduli
interpretation, so it is compatible with reduction at the primes of $F$ above $2$ and $37$. The Jacobian of $X_H(81)$
has dimension $46$, and we \gitlink{computations/d31b_m327_torsion_gcd.m}{compute} the characteristic polynomial of
Frobenius at $37$ on it and find that $\#J_X(\F_{37})$ is odd. As $37$ splits in $F$ and reduction modulo a
prime above $37$ is injective on $J_X(F)$ by Katz's result, $J_X(F)$ has odd order.

The group $\Gal(\Q(\zeta_{27})/F)$ is cyclic of order $9$, and it is generated by the Frobenius $\sigma_4$ at
$\mathfrak p$, as $4$ has order $9$ modulo $27$. So $\sigma_4$ acts transitively on each Galois orbit of cusps over
$F$, which proves the first claim of b). The degrees are
\gitlink{computations/d31b_m327_cusp_parity_v2.py}{computed} from the description of the cusps in
\Cref{subsec:modular}. We \gitlink{computations/d31b_m3n27_frob_preflight.m}{compute} c) from the Frobenius
polynomial of the Jacobian of $X_H(81)$ at $2$, and d) by \gitlink{computations/d31b_m3n27_physical_source.m}{running}
through all the elliptic curves over $\F_{4^5}$ with a subgroup isomorphic to $\tg{3}{27}$ and all their level
structures.
\end{proof}

\begin{proposition}\label{prop:3x27}
The group $\tg{3}{27}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, let $F$, $X$, $\mathfrak p$, $\pi$ and $Y$ be as in \Cref{lem:mxn-327}, and let $D$ be the trace
divisor, an effective $F$-rational divisor of degree $5$ on $X$ with non-cuspidal support.

Suppose first that the reduction of $D$ modulo $\mathfrak p$ is an effective cuspidal divisor $\overline C$. By
\Cref{lem:mxn-327} b), $\overline C$ is the reduction of an effective $F$-rational cuspidal divisor $C$. The class
$[D-C]\in J_X(F)$ reduces to $0$, so $2[D-C]=0$ by Parent's result, and $[D-C]=0$ as $J_X(F)$ has odd order. So
$D\sim C$ and $D\neq C$, which contradicts $\gon_FX\geq\gon_\C X>5$ (\Cref{lem:closed} a)).

So by \Cref{lem:mxn-327} c) the reduction of $D$ is one of the $162$ non-cuspidal closed points $x$ of degree $5$ of
$X_{\F_4}$, and the reduction of the effective $F$-rational divisor $\pi_*D$ of degree $5$ on $Y$ is the closed point
$N=\pi(x)$ of degree $5$. As $\pi^*:J_Y\to J_X$ has finite kernel and $J_X(F)$ is finite, $J_Y(F)$ is finite. Let $c_0$ be a rational cusp of $Y$. As $7$ splits in $F$ and $7\nmid 2\cdot27$, the
operator $A_7=T_7-7\dm7-1$ on $Y$ kills $J_Y(F)$ and $c_0$ (\Cref{prop:tools} b) and c)), so
$[A_7(\pi_*D)]=A_7[\pi_*D-5c_0]=0$, and $A_7N$ is principal on $Y_{\F_4}$. As $A_7$ commutes with the diamond
operators, by \Cref{lem:mxn-327} d) it suffices to check this for $6$ representatives $N$, and we
\gitlink{computations/d31b_m3n27_quotient_A7_v5.m}{compute} that $\ell(A_7N)=0$ for each of them. This is a
contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{3}{33}$}{Z/3Z x Z/33Z}}\label{subsec:mxn-3x33}
The group $J_1(3,33)(\Q(\zeta_3))$ is infinite, as over $\Q(\zeta_3)$ the curve $X_1(3,33)$ is isomorphic to a
quotient of $X_1(99)$ \cite[Section 2]{DS}, which maps to $X_0(99)$, and the elliptic curve \lmfdbec{99}{a}{2}, a
quotient of $J_0(99)$, has rank $1$. So \Cref{prop:main} and the Hecke sieve cannot be applied to $X_1(3,33)$
directly. Let $h=\dm{10}$, which is the involution $(E,P,Q)\mapsto(E,P,10Q)$ of $X_1(3,33)$, as $10\equiv1\pmod3$
and $10^2\equiv1\pmod{33}$. We use the part of the Jacobian on which $h$ acts by $-1$, which has finitely many points
over $\Q(\zeta_3)$ (\Cref{lem:mxn-333image}), and for the entirely cuspidal reduction modulo $2$ a formal immersion
argument over the unramified quadratic extension of $\Q_2$, which is a variant of \Cref{prop:cartier} with $\Cart^2$
in place of $\Cart$.

\begin{lemma}\label{lem:mxn-333image}
Let $F=\Q(\zeta_3)$, $X=X_1(3,33)$ and $h=\dm{10}$. Then $(h_*-1)J_X(F)$ is finite.
\end{lemma}

\begin{proof}
Over $F$ the curve $X$ is isomorphic to the quotient $X_H(99)$ of $X_1(99)$ by the subgroup
$H=\{1,34,67\}$ of the diamond operators \cite[Section 2]{DS}, and $h$ corresponds to the diamond operator $\dm{10}$ of $X_H(99)$. The image $B$ of
$\dm{10}_*-1$ on the Jacobian of $X_H(99)$ is an abelian variety over $\Q$, and the newforms occurring in it are those
whose character $\varepsilon$ satisfies $\varepsilon(34)=1$ and $\varepsilon(10)=-1$. Such characters factor through
$(\torz{33})^\times$, so their conductors divide $33$. We
\gitlink{computations/d31b_m333_antih10_winding.m}{compute} that they form two Galois orbits, of orders $2$ and $10$,
and that the corresponding spaces of cuspidal modular symbols with sign $+1$ have dimension $8$ over the field of
values of the character. This accounts for $8+4\cdot8=40=81-41$ dimensions, where $81$ and $41$ are the genera of
$X_H(99)$ and of its quotient by $\dm{10}$, which we also compute, so $B$ has dimension $40$. We also compute that in
both cases the winding element generates the whole space as a module over the Hecke algebra: the images of the winding
element under the products of $T_2,T_3,\dots,T_{23}$ span the space modulo a prime of degree $1$ of the field of
values, above $5$, respectively $11$. So $L(f,1)\neq0$ for every newform $f$ occurring in $B$.

Let $\chi_{-3}$ be the quadratic character of $F$. By the argument of the proof of \cite[Theorem 4.1]{DS}, $B(F)$ is
finite if $L(f,1)\neq0$ and $L(f\otimes\chi_{-3},1)\neq0$ for all such $f$, and as the conductor of $\varepsilon$
divides $33$ and $99=3\cdot33$, the twist $f\otimes\chi_{-3}$ again lies in $S_2(\Gamma_0(99),\varepsilon)$ (see
loc.\ cit.), so it again occurs in $B$. Hence $B(F)$ is finite, and so is $(h_*-1)J_X(F)$, as $(h_*-1)J_X$ corresponds
to $B$ under the isomorphism.
\end{proof}

Let $R$ be the ring of integers of the unramified quadratic extension of $\Q_2$, with residue field $k=\F_4$. For an
abelian scheme $A$ over $R$ of dimension $g$ we choose coordinates $z=(z_1,\dots,z_g)$ of its formal group. The points
of $A(R)$ which reduce to $0$ are those with coordinates in $2R$ (see the proof of \cite[Lemma 7.1]{N69}), and for such a
point $P$ we write $z(P)=2u$ with $u\in R^g$, and call the reduction $\tau(P):=\overline u$ the \textit{first order
tangent} of $P$. We view it as a tangent vector of $A_k$ at
$0$, which does not depend on the choice of coordinates. We write $V_4$ for the Verschiebung of $A_k$ relative to $k$. It
satisfies $V_4\circ\Frob_4=[4]$, where $\Frob_4$ is the Frobenius endomorphism of $A_k$, which raises the coordinates
to the $4$-th power. If $A$ is the Jacobian of a curve $\mathcal X$ over $R$, then $V_4^*=\Cart^2$ on
$H^0(A_k,\Omega^1)=H^0(\mathcal X_k,\Omega^1)$, where $\Cart$ is the Cartier operator \cite{oda}.

\begin{lemma}\label{lem:mxn-F4tangent}
Let $R$ be the ring of integers of the unramified quadratic extension of $\Q_2$, with residue field $k=\F_4$, let $A$
be an abelian scheme over $R$, and let $P\in A(R)$ be a torsion point which reduces to $0$.
\begin{itemize}
\item[a)] We have $2P=0$, and if $\tau(P)=0$, then $P=0$.
\item[b)] For every $\omega\in H^0(A_k,\Omega^1)$ we have $(V_4^*\omega-\omega)(\tau(P))=0$.
\end{itemize}
\end{lemma}

\begin{proof}
Multiplication by $2$ maps the points with coordinates in $2R$ to points with coordinates in $4R$, and a non-zero point
$v$ with coordinates in $4R$ is not killed by $2$: if $s\geq2$ is the least valuation of a coordinate of $v$, then in
such a coordinate the linear term of $[2](v)$ has valuation $s+1$, and all the other terms have valuation at least
$2s>s+1$. Multiplication by an odd integer is an automorphism of the formal group, so the points with coordinates in
$4R$ form a torsion-free group. As $2P$ has coordinates in $4R$ and is torsion, $2P=0$, and if $\tau(P)=0$, then $P$ has coordinates in $4R$, so $P=0$. This proves a).

For b), write $[2](z)=2z+\mathcal Q(z)+\mathcal S(z)$, where the coordinates of $\mathcal Q$ are homogeneous of degree
$2$ and $\mathcal S$ has only terms of degree at least $3$, all with coefficients in $R$. As $[2]=V\circ\Frob$ on
$A_k$, where $\Frob:A_k\to A_k^{(2)}$ is the relative Frobenius and $V$ the Verschiebung, the reduction of $\mathcal Q$
is $\overline{\mathcal Q}(z)=\overline M(z_1^2,\dots,z_g^2)^t$, where $\overline M$ is the matrix of the linear part of
$V$ (as in the proof of \cite[Lemma 7.1]{N69}). As $2P=0$, we have $0=[2](2u)\equiv4u+4\mathcal Q(u)\pmod8$, so
$\overline u=\overline M\,\overline u^{[2]}$, where $\overline u^{[2]}$ is obtained by squaring the coordinates of
$\overline u$. Applying the Frobenius of $k$ to this identity and using $\overline u^{[4]}=\overline u$, which holds
as $\overline u\in\F_4^g$, we get $\overline u^{[2]}=\overline M^{[2]}\,\overline u$, and hence
$\overline u=\overline M\,\overline M^{[2]}\,\overline u$. The matrix $\overline M^{[2]}$ is the matrix of the linear
part of $V^{(2)}:A_k^{(4)}\to A_k^{(2)}$, and $A_k^{(4)}=A_k$, so $\overline M\,\overline M^{[2]}$ is the matrix of the
tangent map of $V_4=V\circ V^{(2)}$ at $0$. Hence $\tau(P)$ is fixed by the tangent map of $V_4$, which is b).
\end{proof}

\begin{lemma}\label{lem:mxn-relformal}
Let $R$ be the ring of integers of the unramified quadratic extension of $\Q_2$, with residue field $k=\F_4$. Let
$\mathcal X$ be a smooth proper curve over $R$ with Jacobian $A$, let $h$ be an automorphism of $\mathcal X$ of
order $2$, and put $\alpha=h_*-1\in\End(A)$. Let $\Sigma\subseteq\mathcal X$ be a closed subscheme which is finite
\'etale over $R$ and stable under $h$, such that $h$ fixes no closed point of $\Sigma_k$. Let $\overline C$ be an
effective divisor of degree $d$ on $\mathcal X_k$ supported on $\Sigma_k$. For each pair $\{c,hc\}$ of closed points
of $\Sigma_k$ let $m_c$ be the smaller of the multiplicities of $c$ and $hc$ in $\overline C$, and put
$\overline B=\sum m_c(c+hc)$, the sum being over these pairs, $\overline C_0=\overline C-\overline B$ and
$k_0=\deg\overline B/2$. Let $C$ and $C_0$ be the effective divisors on $\mathcal X$ supported on $\Sigma$ which reduce
to $\overline C$ and $\overline C_0$ (they exist and are unique, as $\Sigma$ is finite \'etale over $R$), and put
\[
U=(\Cart^2-1)\,\alpha^*H^0(\mathcal X_k,\Omega^1)\subseteq H^0(\mathcal X_k,\Omega^1).
\]
Suppose that the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ has rank $d-k_0$. If
$D\in\mathcal X^{(d)}(R)$ reduces to $\overline C$ and $\alpha[D-C]$ is torsion, then $C_0\leq D$.
\end{lemma}

\begin{proof}
Note first that $h^*$ commutes with $\Cart$, so $U=\alpha^*(\Cart^2-1)H^0(\mathcal X_k,\Omega^1)\subseteq
\alpha^*H^0(\mathcal X_k,\Omega^1)$. Choose one point $c$ in each pair $\{c,hc\}$ and put $\overline G=\sum m_cc$. Then
$\overline B=\overline G+h\overline G$ and $\deg\overline G=k_0$. Let $G_0$ be the effective divisor supported on
$\Sigma$ which reduces to $\overline G$. Consider the morphisms
\[
f:\mathcal X^{(d)}\to A,\quad E\mapsto\alpha[E-C],\qquad\qquad \iota:\mathcal X^{(k_0)}\to\mathcal X^{(d)},\quad
G\mapsto C_0+G+hG.
\]
As $C=C_0+G_0+hG_0$ and $h_*(G+hG)=G+hG$, we have $f\circ\iota=0$. Let $\mathcal W$ and $\mathcal T$ be the formal
completions of $\mathcal X^{(d)}$ at $\overline C$ and of $\mathcal X^{(k_0)}$ at $\overline G$, which are formally smooth
over $R$ of relative dimensions $d$ and $k_0$.

We first show that $\iota$ induces a closed immersion $\mathcal T\to\mathcal W$. We may check this after an unramified
extension of $R$, so we may assume that the points of $\Sigma_k$ are rational. Then $\mathcal W$ is the product, over
the points $P$ in the support of $\overline C$, of the formal completions of the symmetric powers of $\mathcal X$ at
$n_P P$, where $n_P$ is the multiplicity of $P$ in $\overline C$, and the latter are described by the coefficients of a
monic polynomial of degree $n_P$ in a local parameter $t_P$ at $P$. We choose $t_{hc}=t_c\circ h^{-1}$. For a pair
$\{c,hc\}$, the polynomials of $\iota(G)$ at $c$ and at $hc$ are $\gamma_c\cdot\gamma$ and $\gamma_{hc}\cdot\gamma$,
where $\gamma$ is the polynomial of $G$ at $c$ and $\gamma_c,\gamma_{hc}$ are those of $C_0$ at $c$ and $hc$. By the
choice of $m_c$, one of $\gamma_c$ and $\gamma_{hc}$ is equal to $1$, so the coefficients of $\gamma$ are among the
coordinates of $\iota(G)$. This proves the claim. In particular, the tangent space $\mathcal T_0$ of $\iota(\mathcal T)_k$
at $\overline C$ has dimension $k_0$.

The cotangent space of $\mathcal W_k$ at $\overline C$ is $H^0(\overline C,\Omega^1|_{\overline C})$, and the
cotangent map of $f$ at $\overline C$ is $\omega\mapsto\alpha^*\omega|_{\overline C}$ (see the proof of
\cite[Proposition 7.3]{N69}). As $f\circ\iota=0$, the space $\mathcal T_0$ is contained in the annihilator of the
restriction of $\alpha^*H^0(\mathcal X_k,\Omega^1)$ to $\overline C$, hence in the annihilator of the restriction of $U$.
By assumption the latter has dimension $d-(d-k_0)=k_0$, so it is equal to $\mathcal T_0$.

Let $s=(s_1,\dots,s_d)$ be coordinates of $\mathcal W$ over $R$ with $s(C)=0$, choose coordinates $z$ of the formal
group of $A$ as above, and write $z(f(E))=\Phi(s(E))$ with $\Phi\in R[[s]]^{\dim A}$ and $\Phi(0)=0$. As $D$ reduces to $\overline C$, we have $s(D)=2v$ with $v\in R^d$, and $\overline v$
is a tangent vector of $\mathcal W_k$ at $\overline C$. The point $f(D)$ is torsion and reduces to $0$, and
$z(f(D))=\Phi(2v)\equiv2Jv\pmod4$, where $J$ is the Jacobian matrix of $\Phi$ at $0$, so $\tau(f(D))=df(\overline v)$.
By \Cref{lem:mxn-F4tangent} b), every $\omega\in H^0(\mathcal X_k,\Omega^1)$ satisfies
\[
0=\bigl((\Cart^2-1)\omega\bigr)\bigl(df(\overline v)\bigr)=\bigl(\alpha^*(\Cart^2-1)\omega\bigr)|_{\overline C}(\overline v),
\]
so $\overline v$ is annihilated by the restriction of $U$, and $\overline v\in\mathcal T_0$. Let $t$ be coordinates of
$\mathcal T$ over $R$ with $t(G_0)=0$. As $\overline v$ lies in the image of the tangent map of $\iota$, there is $w\in
R^{k_0}$ such that the point $G'\in\mathcal T(R)$ with $t(G')=2w$ satisfies $s(\iota(G'))\equiv2v=s(D)\pmod4$. Then
$z(f(D))=\Phi(s(D))\equiv\Phi(s(\iota(G')))=z(f(\iota(G')))=0\pmod4$, as $\Phi$ has coefficients in $R$, so
$\tau(f(D))=0$, and $f(D)=0$ by \Cref{lem:mxn-F4tangent} a).

Finally, the restriction of $\alpha^*H^0(\mathcal X_k,\Omega^1)$ to $\overline C$ has rank at least $d-k_0$, so we can
choose $d-k_0$ linear combinations $\phi_1,\dots,\phi_{d-k_0}$ of the coordinates of $\Phi$ whose differentials at $0$ are
linearly independent modulo $2$. By the implicit function theorem for formal power series, the closed formal
subscheme $\mathcal Z\subseteq\mathcal W$ defined by $\phi_1=\dots=\phi_{d-k_0}=0$ is formally smooth over $R$ of
relative dimension $k_0$. It contains $\iota(\mathcal T)$, which is also formally smooth of relative dimension $k_0$, and
the tangent spaces of $\mathcal Z_k$ and $\iota(\mathcal T)_k$ at $\overline C$ coincide. So $\iota(\mathcal T)=\mathcal
Z$, as a surjective homomorphism between power series rings over $R$ in $k_0$ variables is an isomorphism. As
$f(D)=0$, we have $D\in\mathcal Z(R)=\iota(\mathcal T(R))$, so $D=C_0+G+hG$ for some $G$, and $C_0\leq D$.
\end{proof}

\begin{lemma}\label{lem:mxn-333}
Let $F=\Q(\zeta_3)$, let $X=X_1(3,33)$ over $F$, let $h=\dm{10}$, let $\mathfrak p$ be the prime of $F$ above $2$, with
residue field $\F_4$, and let $\pi:X\to Y=X_1(33)_F$ be the map $(E,P,Q)\mapsto(E,Q)$.
\begin{itemize}
\item[a)] The numbers of non-cuspidal closed points of $X_{\F_4}$ of degrees $1,\dots,5$ are $0$, $0$, $0$, $0$ and $264$, and the
closed cusps of $X_{\F_4}$ have degrees $1^{40},5^8$. The involution $h$ fixes no closed cusp of $X_{\F_4}$, and it
interchanges the cusps of degree $1$ in $20$ pairs and those of degree $5$ in $4$ pairs.
\item[b)] Let $U=(\Cart^2-1)(h^*-1)H^0(X_{\F_4},\Omega^1)$. Then $\dim U=36$. For every effective cuspidal divisor
$\overline C$ of degree $5$ on $X_{\F_4}$, the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ has rank
$5-k_0$, where $k_0$ is defined as in \Cref{lem:mxn-relformal}.
\item[c)] The map $\pi$ sends the $264$ non-cuspidal closed points of degree $5$ of $X_{\F_4}$ onto $88$ closed points
of degree $5$ of $Y_{\F_4}$, which form $12$ orbits under the diamond operators.
\end{itemize}
\end{lemma}

\begin{proof}
By \cite[Lemma 7.2]{N69}, the diamond operator $\dm{10}$ of $X_1(33)$ fixes no geometric cusp in characteristic $2$,
as $10\equiv1\pmod3$ and $10\equiv-1\pmod{11}$, and as $\pi\circ h=\dm{10}\circ\pi$, the involution $h$ fixes no
geometric cusp of $X_{\F_4}$. As $h$ commutes with the Frobenius, it permutes the closed cusps of each degree, and it
fixes none of them, as an involution of the $5$ geometric points of a closed cusp of degree $5$ has a fixed point. This
gives the pairs in a), once we know the degrees of the closed cusps, which we
\gitlink{independent_checks/cusp_degrees.py}{compute} from the description of the Galois action on the cusps. We
\gitlink{computations/d31b_m3n33_frob_preflight.m}{compute} the numbers of points in a) from the Frobenius
polynomial of the Jacobian of $X_H(99)$ at $2$, with $H=\{1,34,67\}$ as in the proof of \Cref{lem:mxn-333image}. For b) we \gitlink{computations/d31b_m333_kummer_frame.m}{compute} a model of $X_{\F_4}$ as a
cyclic cubic cover of $X_1(33)_{\F_4}$: if $E$ is written as $y^2+A_1xy+A_3y=x^3$ with the point $11Q$ of order $3$ at
$(0,0)$, then adjoining a cube root $r$ of $A_1^3-27A_3$ to the function field of $X_1(33)_{\F_4}$ gives the
$x$-coordinate of a point of order $3$ independent of $11Q$, and we check that the resulting curve has genus $81$, the
genus of $X$. On this model we compute a basis of $H^0(X_{\F_4},\Omega^1)$, the matrices of $\Cart$ and $h^*$ in this
basis, and the space $U$. We then \gitlink{computations/d31b_m333_analytic_jets_v4.m}{compute} the first $5$
coefficients of the local expansions of the elements of $U$ at the $40$ cusps of degree $1$ and the first coefficient at
the $8$ cusps of degree $5$. There are $\binom{44}{5}=1086008$ effective divisors of degree $5$ supported on the
cusps of degree $1$, and $864008$, $213600$ and $8400$ of them have $k_0=0$, $1$ and $2$, respectively. We
\gitlink{computations/d31b_m333_prefix_ranks.py}{compute} that the restriction of $U$ to each of them has rank
$5-k_0$, and that the restriction to each of the $8$ cusps of degree $5$, for which $k_0=0$, has rank $5$. Part c) is
\gitlink{computations/d31b_m3n33_physical_source.m}{computed} by running through all the elliptic curves over
$\F_{4^5}$ with a subgroup isomorphic to $\tg{3}{33}$ and all their level structures.
\end{proof}

\begin{proposition}\label{prop:3x33}
The group $\tg{3}{33}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, let $F$, $X$, $h$, $\mathfrak p$, $\pi$ and $Y$ be as in \Cref{lem:mxn-333}, and let $D$ be the
trace divisor, an effective $F$-rational divisor of degree $5$ on $X$ with non-cuspidal support. By
\Cref{lem:mxn-333} a), the reduction of $D$ modulo $\mathfrak p$ is either an effective cuspidal divisor or a
non-cuspidal closed point of degree $5$.

Suppose first that $D$ reduces to an effective cuspidal divisor $\overline C$. Let $R$ be the completion of the ring of
integers of $F$ at $\mathfrak p$, the ring of integers of the unramified quadratic extension of $\Q_2$, and let $\mathcal X$
be the smooth model of $X$ over $R$, to which $h$ extends. The cuspidal subscheme $\Sigma$ of $\mathcal X$ is finite
\'etale over $R$ and stable under $h$, and $h$ fixes no closed point of $\Sigma_{\F_4}$ by \Cref{lem:mxn-333} a). Let $C$
be the effective divisor supported on $\Sigma$ which reduces to $\overline C$, and let $c_0$ be an $F$-rational cusp.
The class $\alpha[D-5c_0]$, where $\alpha=h_*-1$, is torsion by \Cref{lem:mxn-333image}, and $[C-5c_0]$ is torsion by
the Manin-Drinfeld theorem, so $\alpha[D-C]$ is torsion. As $D\in X^{(5)}(F)\subseteq\mathcal X^{(5)}(R)$ and
$(h_*-1)^*=h^*-1$ on differentials, \Cref{lem:mxn-relformal} and \Cref{lem:mxn-333} b) give $C_0\leq D$. As $\deg C_0
=5-2k_0$ is odd, $C_0\neq0$, which contradicts the fact that the support of $D$ contains no cusp.

So the reduction of $D$ is one of the $264$ non-cuspidal closed points $x$ of degree $5$ of $X_{\F_4}$, and the
reduction of the effective $F$-rational divisor $M=\pi_*D$ of degree $5$ on $Y$ is the closed point $N=\pi(x)$ of degree
$5$. Let $\sigma$ be the non-trivial automorphism of $F$. Then $M+M^\sigma$ is an effective rational divisor of degree
$10$ on $X_1(33)$, and as $2$ is inert in $F$, its reduction modulo $2$ is the divisor on $X_1(33)_{\F_2}$ whose base
change to $\F_4$ is $N+N^\sigma$, where $N^\sigma$ is the image of $N$ under the Frobenius of $\F_4$. The group
$J_1(33)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}, so by \Cref{prop:tools} d) the divisor $A_5(M+M^\sigma)$ is
principal, and hence so is $A_5(N+N^\sigma)$. As $A_5$ commutes with the diamond operators, by \Cref{lem:mxn-333} c)
it suffices to consider $12$ representatives $N$, and we
\gitlink{computations/d31b_m333_rational_trace_A5.m}{compute} that $\ell(A_5(N+N^\sigma))=0$ for $9$ of them.

For the remaining $3$ representatives we use the other elliptic curves in the isogeny class. Let $(E,P,Q)$ be the
point of $Y_1(3,33)(K)$ given by $E$. As the reduction of $D$ modulo $\mathfrak p$ is a closed point of degree
$5=[K:F]$, there is a unique prime $\mathfrak P$ of $K$ above $\mathfrak p$, its residue field is $\F_{4^5}$, and $E$
has good reduction at $\mathfrak P$ (\Cref{subsec:trace}). As $E[3]\subseteq E(K)$, for each of the $3$ subgroups $W\subseteq E[3]$ of order $3$
different from the subgroup generated by $11Q$, the isogeny $\phi_W:E\to E/W$ is defined over $K$ and $\phi_W(Q)$ has
order $33$. So $y_W=(E/W,\phi_W(Q))$ is a point of $Y_1(33)(K)$, and the argument above, applied to its trace divisor
$M_W$ over $F$, shows that the reduction of $A_5(M_W+M_W^\sigma)$ modulo $2$ is principal. This reduction is
determined by the reduction of $y_W$ modulo $\mathfrak P$, which depends only on the reduction of $(E,Q)$ and of $W$, and
the construction commutes with the diamond operators. We
\gitlink{computations/d31b_m333_rational_trace_3isog_A5.m}{compute} that for each of the $3$ remaining
representatives $N$, the dimensions of the Riemann-Roch spaces of these reductions, for the $3$ subgroups $W$, are
$(0,0,1)$, $(1,0,0)$ and $(1,0,0)$, respectively. So in each case one of these divisors is not principal, which is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{4}{28}$}{Z/4Z x Z/28Z}}\label{subsec:mxn-4x28}
The group $J_1(4,28)(\Q(i))$ is infinite, as over $\Q(i)$ the curve $X_1(4,28)$ is isomorphic to a quotient of
$X_1(112)$ \cite[Section 2]{DS}, which maps to $X_0(112)$, and the elliptic curve \lmfdbec{112}{a}{2}, a quotient of
$J_0(112)$, has rank $1$. So we work instead with the curve $X_1(2,28)$ over $\Q$, whose Jacobian has rank $0$, and
with four maps from it to $X_1(28)$. The additional $4$-torsion is used twice: through the residue fields of the
possible reductions, and through a $2$-isogeny.

\begin{lemma}\label{lem:mxn-428isog}
Let $L$ be a field of characteristic different from $2$ and $7$, let $E/L$ be an elliptic curve, and let $P_2,Q,U\in E(L)$
be points such that $P_2$ has order $2$, $Q$ has order $28$, $P_2\neq14Q$ and $2U=P_2$. Let $\phi:E\to E'$ be the
isogeny with kernel $\{0,P_2\}$. Then $\phi(U)$ has order $2$, $\phi(Q)$ has order $28$ and $\phi(U)\neq14\phi(Q)$, so
$(E',\phi(U),\phi(Q))$ is a point of $Y_1(2,28)(L)$.
\end{lemma}

\begin{proof}
As $P_2\neq14Q$, the kernel of $\phi$ meets the group generated by $Q$ trivially, so $\phi(Q)$ has order $28$. We have
$2\phi(U)=\phi(P_2)=0$, and $\phi(U)\neq0$ as $U\notin\{0,P_2\}$. The dual isogeny $\widehat\phi$ maps $\phi(U)$ to
$2U=P_2\neq0$ and $14\phi(Q)$ to $28Q=0$, so $\phi(U)\neq14\phi(Q)$.
\end{proof}

\begin{lemma}\label{lem:mxn-428}
Let $Y=X_1(2,28)$ and $Z=X_1(28)$.
\begin{itemize}
\item[a)] The curve $Y$ has genus $25$, $J_Y(\Q)$ is finite and $\gon_\Q Y\geq12$.
\item[b)] The group $J_Z(\Q)$ is equal to $\ClCusp_\Q Z$, and
$J_Z(\Q)\simeq\torz2\times\torz4\times\torz{12}\times\torz{936}$. Its reduction modulo $3$ has index $4$ in
$J_Z(\F_3)\simeq\torz4\times\torz4\times\torz{24}\times\torz{936}$.
\item[c)] The closed cusps of $Y_{\F_3}$ have degrees $1^{12},2^6,3^4,6^2$, and those of degrees $1$ and $2$ are the
reductions of Galois orbits of cusps of $Y$ over $\Q$ of the same degrees.
\item[d)] The curve $Y_{\F_3}$ has no non-cuspidal closed points of degree at most $4$. The numbers of its non-cuspidal
closed points of degrees $5$, $6$, $8$ and $10$ are $48$, $64$, $606$ and $6384$, and they form $2$, $5$, $29$ and $272$
orbits under the group of the $24$ automorphisms $(P_2,Q)\mapsto(P_2+14bQ,\ cP_2+aQ)$ of $Y$, with $b,c\in\{0,1\}$ and
$a\in\{1,3,5,9,11,13\}$, which are defined over $\Q$.
\end{itemize}
\end{lemma}

\begin{proof}
Part a) is \cite[Theorem 3.1(3)]{DEHMZ} and \cite[Table 1]{NV}, and b) is \cite[Theorem 3.1(2), Corollary 4.14 and
Table 2]{DEHMZ} together with a \gitlink{computations/d31b_m428_Y_fourmap.m}{computation} of $J_Z(\F_3)$ and of the
reduction of $J_Z(\Q)$. The degrees in c) are \gitlink{computations/d31b_Y228_AF_cusp_signature_probe.m}{computed}
directly. We \gitlink{independent_checks/cusp_degrees.py}{compute} that the cusps of $Y$ form Galois orbits over $\Q$
of degrees $1^{12},2^6,6^4$, and that modulo $3$ the orbits of degrees $1$ and $2$ stay irreducible, while those of degree
$6$ give closed cusps of degree $3$ or $6$. So the $18$ closed cusps of $Y_{\F_3}$ of degrees $1$ and $2$ are the reductions
of the $18$ Galois orbits of degrees $1$ and $2$.
An elliptic curve over $\F_{3^j}$ with a subgroup isomorphic to $\tg{2}{28}$ has a number of points divisible by $56$,
which is impossible for $j\leq4$ by the Hasse bound, as $(3^{j/2}+1)^2<56$ for $j\leq3$ and $(9-1)^2=64>56$ and
$(9+1)^2=100<112$. The numbers of points and orbits in d) are \gitlink{computations/d31b_m428_Y_fourmap.m}{computed}
directly.
\end{proof}

\begin{proposition}\label{prop:4x28}
The group $\tg{4}{28}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, that $\tg{4}{28}\subseteq E(K)$ for an elliptic curve $E$ over a number field $K$ of degree $10$.
Then $\Q(i)\subseteq K$ by the Weil pairing. Let $Y$ and $Z$ be as in \Cref{lem:mxn-428}, choose $P_2,Q\in E(K)$ of orders
$2$ and $28$ with $P_2\neq14Q$, and let $D$ be the trace divisor of the point $(E,P_2,Q)\in Y_1(2,28)(K)$, an effective
rational divisor of degree $10$ on $Y$ with non-cuspidal support. As $J_Y(\Q)$ is finite and $\gon_\Q Y\geq12>10$, the
reduction of $D$ modulo $3$ is not entirely cuspidal by \Cref{prop:main} a). Write it as $D'+C'$ as in
\Cref{subsec:sieve}.

Let $\mathfrak P$ be a prime of $K$ above $3$ at which $E$ has good reduction, with ramification index $e(\mathfrak
P)$ and residue degree $f(\mathfrak P)$. As $3$ is inert in $\Q(i)\subseteq K$, $f(\mathfrak P)$ is even. The reduction
$\overline x$ of $(E,P_2,Q)$ modulo $\mathfrak P$ is a non-cuspidal closed point of $Y_{\F_3}$ whose degree divides
$f(\mathfrak P)$, and it occurs in the reduction of $D$ with multiplicity at least $e(\mathfrak P)f(\mathfrak
P)/\deg\overline x$ (\Cref{subsec:trace}).
By \Cref{lem:mxn-428} d), $\deg\overline x\geq5$. As the numbers $e(\mathfrak P)f(\mathfrak P)$ add up to $10$, there is
exactly one such $\mathfrak P$, with $e(\mathfrak P)=1$ and $f(\mathfrak P)\in\{6,8,10\}$, and $D'$ is a closed point
of degree $6$, $8$ or $10$, with $C'$ of degree $4$, $2$ or $0$, respectively, or twice a closed point of degree $5$,
with $C'=0$. If $\deg D'\in\{6,8,10\}$, then the residue field of $D'$ is the residue field of $\mathfrak P$, and as
$Y$ is a fine moduli space, the elliptic curve of the point $D'$ is the reduction of $E$ modulo $\mathfrak P$, which has
full $4$-torsion over this field, as $E[4]\subseteq E(K)$. Writing this curve as $y^2=(x-e_1)(x-e_2)(x-e_3)$, this implies
that all the differences $e_i-e_j$ are squares in the residue field, by the usual description of the rational points
divisible by $2$ on an elliptic curve with full rational $2$-torsion over a field of characteristic different from $2$
(see \cite[Proposition X.1.4 and its proof]{silverman}). This
condition depends only on the orbit of the point under the $24$ automorphisms of \Cref{lem:mxn-428} d), and it holds
for $3$ of the $5$ orbits of points of degree $6$, for $11$ of the $29$ orbits of degree $8$ and for $158$ of the $272$
orbits of degree $10$. Replacing $(P_2,Q)$ by its image under one of these automorphisms, which gives another point of
$Y_1(2,28)(K)$ with the same $E$, we may assume that the closed point under $D'$ is one of the orbit representatives.
This leaves $2+3+11+158=174$ possibilities for this point.

We now use the four maps $f_j:Y\to Z$,
\begin{align*}
f_1(E,P_2,Q)&=(E,Q), & f_3(E,P_2,Q)&=(E/\langle P_2\rangle,\phi_3(Q)),\\
f_2(E,P_2,Q)&=(E,P_2+Q), & f_4(E,P_2,Q)&=(E/\langle P_2+14Q\rangle,\phi_4(Q)),
\end{align*}
where $\langle T\rangle$ is the subgroup generated by $T$ and $\phi_3$, $\phi_4$ are the quotient isogenies. They are
defined over $\Q$, map cusps to cusps and non-cusps to non-cusps, and extend over $\Z_{(3)}$. By \Cref{lem:mxn-428} b),
\eqref{eq:pushclass} applied to each $f_j$, with $G$ the reduction of $J_Z(\Q)$, gives four necessary conditions on
$D'$, and we \gitlink{computations/d31b_m428_Y_fourmap.m}{compute} that only $19$ of the $174$ possibilities satisfy
all four of them: $3$ in which $D'$ is a closed point of degree $8$, and $16$ in which it is a closed point of degree
$10$.

As $J_Y(\Q)$ is finite, $[A_5(D)]=0$ by \Cref{prop:tools} d), and by \Cref{lem:mxn-428} c) and \Cref{lem:cuspHecke},
$A_5(C')=0$ whenever $C'$ has degree at most $2$. So $A_5(D')$ is principal (\Cref{subsec:sieve}), and we
\gitlink{computations/d31b_Y228_A5_v5_s0.m}{compute} (in six scripts \texttt{d31b\_Y228\_A5\_v5\_s}$i$, $i=0,\dots,5$, with the
common part \githubbare{computations/d31b_Y228_A5_common_v5.m}) that this excludes $15$ of the $19$ possibilities. The
remaining $4$ are closed points of degree $10$, with $C'=0$.

In these $4$ cases we use the additional $4$-torsion once more. In each of them $\mathfrak P$ is the only prime of
$K$ above $3$, with residue field $\F_{3^{10}}$. As $E[4]\subseteq E(K)$, all the $4$ points $U$ with $2U=P_2$ are
defined over $K$, and as reduction modulo $\mathfrak P$ is injective on $E[4]$, we may choose $U$ such that its
reduction is the point $\overline U$ with $2\overline U=\overline{P_2}$ used in the computation below. By
\Cref{lem:mxn-428isog}, $x_1=(E/\langle P_2\rangle,\phi_3(U),\phi_3(Q))$ is again a point of $Y_1(2,28)(K)$, and its trace
divisor $D_1$ is an effective rational divisor of degree $10$ on $Y$ with non-cuspidal support. As $E/\langle P_2\rangle$
has good reduction at $\mathfrak P$, the reduction of $D_1$ modulo $3$ is $(10/\deg\overline{x_1})\,\overline{x_1}$
(\Cref{subsec:trace}), where
$\overline{x_1}$ is the closed point of $Y_{\F_3}$ given by the reduction of $x_1$ modulo $\mathfrak P$, and as above
$A_5$ of this divisor has to be principal. We \gitlink{computations/d31b_m428_neighbors_A5.m}{compute} that it is not,
in each of the $4$ cases. This is a contradiction.
\end{proof}

\section{The groups \texorpdfstring{$\tg{2}{2n}$}{Z/2Z x Z/2nZ}}\label{sec:2x2n}

The groups $\tg{2}{2n}$ treated here are those with $2n\in\{32,34,36,38,40,42,50\}$, and we show that none
of them is a subgroup of the torsion of an elliptic curve over a number field of degree $10$. By
\Cref{lem:isogeny} this also excludes the cyclic groups $\torz{64}$, $\torz{68}$, $\torz{72}$, $\torz{76}$,
$\torz{80}$, $\torz{84}$ and $\torz{100}$. The curves $X_1(2,2n)$ with $2n\in\{32,34,36,40,42\}$ were used
in \cite[Section 11]{N69} over number fields of degree at most $9$, and we follow the method used there. In all these cases the
Jacobian of $X_1(2,2n)$ has rank $0$ over $\Q$, and we study the reduction of the trace divisor modulo $p=3$ or
$p=5$. The entirely cuspidal reductions are excluded by \Cref{prop:main}, which needs $\gon_\Q X_1(2,2n)>10$.
For $2n\in\{32,34,36\}$ Abramovich's bound does not give this, and we prove it in
\Cref{lem:2x2n-32gon,lem:2x2n-34gon,lem:2x2n-36gon}: for $2n=32$ with the Castelnuovo-Severi inequality, and
for $2n=34,36$ by specializing a hypothetical pencil of degree $10$ modulo $p$ (\Cref{lem:2x2n-pencil}) and
computing the short vectors in the lattice of divisors of modular units. The other reductions are excluded by
pushing them forward to curves $X_1(m)$ and $X_1(2,m)$ with $m\mid 2n$, to $X_0(42)$ and to quotients of
$X_1(2,2n)$ by groups of level automorphisms (\Cref{lem:classtest} and \eqref{eq:pushclass}), by the Hecke
sieve, and by showing that a level automorphism which fixes the reduction of the trace divisor also fixes the
trace divisor, or the cuspidal part of its reduction (\Cref{lem:section}).

Let $X=X_1(2,N)$ with $N=2n$. It parametrizes triples $(E,P,Q)$ with $P$ of order $2$ and $Q$ of order $N$ such
that $P\neq nQ$. If $n$ is even, the maps
\begin{equation}\label{eq:2x2n-aut}
(E,P,Q)\longmapsto\bigl(E,P+n\varepsilon_1Q,\ \varepsilon_2P+aQ\bigr),\qquad \varepsilon_1,\varepsilon_2\in\{0,1\},\
a\in(\torz{N})^\times,
\end{equation}
are level automorphisms, and taken modulo $-1$ they form a group of $2\varphi(N)$ automorphisms of $X$
\cite[Section 11]{N69}. If $n$ is odd, put $P_1=P$, $P_2=nQ$ and $P_3=P+nQ$. Then the maps
$(E,P,Q)\mapsto(E,P_i,P_j+2aQ)$, with $i\neq j$ and $a\in(\torz{n})^\times$, are level automorphisms, and taken
modulo $-1$ they form a group of $3\varphi(n)$ automorphisms of $X$, isomorphic to $\SL_2(\F_2)\times\Delta(n)$.
For $N=32,34,36,38,40,42,50$ these groups have $32,48,24,54,32,36,60$ elements. These level automorphisms are
defined over $\Q$, so they map an effective rational divisor $D$ of degree $10$ whose support contains no cusp to
another such divisor. Hence in the sieves below we may replace $D$ by its image under a level automorphism, and, as
in \Cref{subsec:sieve}, it suffices to test one representative of each orbit of the first closed point occurring in
the reduction of $D$, together with all the possibilities for the other closed points.

We also use the four maps $\pi_1,\dots,\pi_4:X\to X_1(N)$ which keep $Q$ or $P+Q$, or divide $E$ by $\dm P$ or
$\dm{P+nQ}$ and keep the image of $Q$, which has order $N$ in all cases. Sending $(E,P,Q)$ to $(E/\dm P,R)$,
where $R$ is one of the two points with $\widehat\phi(R)=Q$ for the dual $\widehat\phi$ of the quotient map
$\phi:E\to E/\dm P$, identifies $X$ over $\Q$ with the modular curve $X_\Delta(2N)$ of the group
$\Delta=\{\pm1,\pm(N+1)\}\subseteq(\torz{2N})^\times$. Here $R$ has order $2N$ as $2R=\phi(Q)$ has order $N$,
the two choices of $R$ differ by $NR$, and $\widehat\phi$ recovers $(E,P,Q)$. We describe points of $X$ over
finite fields by the model
$$y^2=x^3+\gamma x^2+\beta(1-\beta-\gamma)x,\qquad P=(0,0),\quad Q=(\beta,\beta).$$
All the class groups of curves over finite fields that we use are computed with Magma's proven class group
algorithm.

By \cite[Theorem 3.1(3)]{DEHMZ}, $\rk J_1(2,N)(\Q)=0$ for all the $N$ above. For $N=38,40,42,50$ we have
$i(2,N)=1080,1152,1152,1800$, so $\gon_\C X\geq\frac{325}{2^{15}}\,i(2,N)>10.7$, and hence
$\gon_\Q X\geq\gon_\C X\geq11$. For $N=32,34,36$ we have $i(2,N)=768,864,864$, and we prove $\gon_\Q X\geq12$,
$11$, $11$, respectively, in \Cref{lem:2x2n-32gon,lem:2x2n-34gon,lem:2x2n-36gon}. So $\gon_\Q X>10$ in all
cases, and by \Cref{prop:main}~a) the reduction of the trace divisor modulo an odd prime $p\nmid N$ is not
entirely cuspidal. In \Cref{tab:2x2n-points} we list, for each curve, its genus $g$, the prime $p$ that we use, the
degrees of the closed cusps of $X_{\F_p}$, and the numbers of non-cuspidal closed points of $X_{\F_p}$ of degree at
most $10$. We find these points by running through all the elliptic curves over $\F_{p^k}$, $k\leq10$, and all
their level structures, and we check the numbers against the zeta functions of the Jacobians. The scripts which
carry out these computations are linked in the proofs below.

\begin{table}[H]
\centering
\caption{Closed cusps and non-cuspidal closed points of $X_1(2,2n)_{\F_p}$.}
\label{tab:2x2n-points}
\footnotesize
\begin{tabular}{lrrll}
\toprule
$X$ & $g$ & $p$ & closed cusps & non-cuspidal closed points of degree $1,\dots,10$\\
\midrule
$X_1(2,32)$ & $37$ & $3$ & $1^{16},2^8,4^2,8^2$ & $0,0,0,0,0,192,320,960,1824,6208$\\
$X_1(2,34)$ & $49$ & $3$ & $1^{24},8^3$ & $0,0,0,36,48,48,144,738,2160,6504$\\
$X_1(2,36)$ & $41$ & $5$ & $1^{24},2^8,6^4$ & $0,0,48,120,720,2904,10416,50334,218080,979512$\\
$X_1(2,38)$ & $64$ & $3$ & $1^{27},9^3$ & $0,0,0,0,54,63,162,756,2270,6129$\\
$X_1(2,40)$ & $57$ & $3$ & $1^{16},2^{12},4^{10}$ & $0,0,0,32,96,64,480,504,2048,6000$\\
$X_1(2,42)$ & $61$ & $5$ & $1^{18},2^9,3^6,6^3$ & $0,0,0,126,648,2080,11376,48816,211776,983196$\\
$X_1(2,50)$ & $109$ & $3$ & $1^{30},4^6,10^3$ & $0,0,0,0,0,0,60,1170,1860,5040$\\
\bottomrule
\end{tabular}
\end{table}

We will use the following lemma, which turns a lower bound for the gonality over $\F_p$ into a lower bound over
$\Q$.

\begin{lemma}\label{lem:2x2n-pencil}
Let $X$ be a curve over $\Q$ with good reduction at a prime $p$, let $\Sigma$ be a finite set of closed points
of $X$, and let $d\geq1$. Assume that
\begin{enumerate}
\item[a)] $\gon_{\F_p}X_{\F_p}\geq d$,
\item[b)] the reduction modulo $p$ of every effective rational divisor of degree $d$ on $X$ whose support is
      disjoint from $\Sigma$ is supported on the reduction of $\Sigma$, and
\item[c)] every morphism $X_{\F_p}\to\PP^1$ of degree $d$ has a fibre above a point of $\PP^1(\F_p)$ which is
      not supported on the reduction of $\Sigma$.
\end{enumerate}
Then $\gon_\Q X>d$.
\end{lemma}

\begin{proof}
Let $\mathcal X$ be the smooth proper model of $X$ over $\Z_{(p)}$, and suppose that $f\in\Q(X)$ has degree
$e\leq d$. Let $\mathcal L$ be the line bundle on $\mathcal X$ which extends $\mathcal O_X(f^*\infty)$, and let
$V$ be the intersection of the span of $1$ and $f$ with $H^0(\mathcal X,\mathcal L)$. Then $V$ is a saturated
submodule of rank $2$ of the free $\Z_{(p)}$-module $H^0(\mathcal X,\mathcal L)$, so its reduction is a
$2$-dimensional subspace of $H^0(X_{\F_p},\mathcal L_{\F_p})$. It defines a morphism $X_{\F_p}\to\PP^1$ of degree
$e-b$, where $b$ is the degree of its base locus, and by a) we get $e-b\geq d$. Hence $e=d$ and $b=0$, so $V$
generates $\mathcal L$, and it defines a morphism $F:\mathcal X\to\PP^1_{\Z_{(p)}}$ which extends $f$ and whose
special fibre $\overline f$ has degree $d$. By c) there is $\overline t\in\PP^1(\F_p)$ such that
$\overline f^*(\overline t)$ is not supported on the reduction of $\Sigma$. Choose $t\in\PP^1(\Q)$ which reduces
to $\overline t$ and does not lie in the finite set $f(\Sigma)$. Then $f^*(t)$ is an effective rational divisor of
degree $d$ whose support is disjoint from $\Sigma$, and its reduction is $\overline f^*(\overline t)$, as the
pull-back by $F$ of the closure of $t$ in $\PP^1_{\Z_{(p)}}$ is the closure of $f^*(t)$ in $\mathcal X$. This
contradicts b).
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(2,32)$}{X1(2,32)}}\label{subsec:2x2n-32}

The curve $X_1(2,32)$ has genus $37$, and we work at $p=3$. We use the level automorphism
$h_{32}:(E,P,Q)\mapsto(E,P,15Q)$, of order $2$, and the quotient $Y_{32}=X_1(2,32)/\dm{h_{32}}$, with quotient map
$\rho_{32}:X_1(2,32)\to Y_{32}$. The diamond operators commute with $h_{32}$, so they act on $Y_{32}$.

\begin{lemma}\label{lem:2x2n-32gon}
Let $X=X_1(2,32)$, let $h_{32}$ be the level automorphism $(E,P,Q)\mapsto(E,P,15Q)$ and let
$Y_{32}=X/\dm{h_{32}}$. Then $Y_{32}$ has genus $13$, $\gon_\Q Y_{32}\geq6$ and $\gon_\Q X\geq12$.
\end{lemma}

\begin{proof}
Under the identification of $X$ with $X_{\Delta_0}(64)$, $\Delta_0=\{\pm1,\pm31\}$, described at the beginning
of the section, $h_{32}$ corresponds to the diamond operator $\dm{15}$, as $\widehat\phi(15R)=15Q$. Hence
$Y_{32}\simeq X_{\Delta_1}(64)$ with $\Delta_1=\{\pm1,\pm15,\pm17,\pm31\}$, and $\gon_\Q Y_{32}\geq6$ by
\cite[Proposition 2.7 and Table 2]{Orlic}. We \gitlink{computations/next232_gonality_boundary.py}{compute} that the
groups belonging to $\Delta_0$ and $\Delta_1$ have index $768$ and $384$ in $\PSL_2(\Z)$, and that the curves
$X$ and $Y_{32}$ have genus $37$ and $13$. Suppose that $f\in\Q(X)$ has degree $d\leq11$. If $f$ is the pull-back
of a function on $Y_{32}$, this function has degree $d/2\leq5$, which is impossible. Otherwise $\Q(X)$ is
generated by $f$ and $\Q(Y_{32})$, as $[\Q(X):\Q(Y_{32})]=2$, and the Castelnuovo-Severi inequality
\cite[Theorem 3.11.3]{stichtenoth} gives
$$37=g(X)\leq2g(Y_{32})+(2-1)(d-1)=25+d\leq36,$$
which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-32Y}
Let $X=X_1(2,32)$, let $h_{32}$ and $Y_{32}$ be as in \Cref{lem:2x2n-32gon}, and let
$\rho_{32}:X\to Y_{32}$ be the quotient map.
\begin{enumerate}
\item[a)] The closed cusps of $X_{\F_3}$ of degree $1$ are the reductions of the $16$ rational cusps of $X$, and
      $h_{32}$ fixes every geometric point of the closed cusps of $X_{\F_3}$ of degree $2$ and $4$. The closed cusps
      of $Y_{32,\F_3}$ have degrees $1^8,2^8,4^4$, and those of degree $1$ are the images of the closed cusps of
      degree $1$ of $X_{\F_3}$.
\item[b)] Let $H_\Q\subseteq J_{Y_{32}}(\Q)$ be the subgroup generated by the classes of the rational cuspidal
      divisors of degree $0$. Then $J_{Y_{32}}(\Q)$ is finite and $[J_{Y_{32}}(\Q):H_\Q]\leq2$.
\item[c)] We have $J_{Y_{32}}(\F_3)\simeq(\torz2)^4\times\torz8\times(\torz{40})^2\times\torz{80}$, and the
      reduction $H_{32}$ of $H_\Q$ is isomorphic to $(\torz2)^2\times\torz4\times\torz{20}\times(\torz{40})^2$. It
      has order $512000$ and index $32$.
\end{enumerate}
\end{lemma}

\begin{proof}
a) We \gitlink{computations/next232_cusp_signatures.m}{compute} the Galois orbits of cusps of $X$ and their
reductions, using the valuations of integral modular units, and we
\gitlink{computations/next232_final_replay_v3.py}{check} the action of $h_{32}$ on the cusps, using their
description by Tate curves. We find $24$ geometric cusps of $X$ fixed by $h_{32}$, namely those in the closed cusps
of $X_{\F_3}$ of degree $2$ and $4$, and we \gitlink{computations/next232_quotient_cusps.py}{compute} the cusps of
$Y_{32}$ from this.

b) The Jacobian of $Y_{32}$ is a quotient of $J_X$, so $J_{Y_{32}}(\Q)$ is finite. For the index we use the
method of \cite[Section 4.3]{DEHMZ}. We work with the model of $Y_{32}$ given by $q$-expansions, on which the
operators $A_q$ of \Cref{prop:tools}~b) become $T_q-\dm q-q$ (see \Cref{subsec:hecke}). Let $M$ be the subgroup of
$J_{Y_{32}}(\Qbar)_\tors$ killed by $T_3-\dm3-3$, $T_5-\dm5-5$ and $\tau-1$, where $\tau$ is complex conjugation,
and let $\mathcal C\subseteq J_{Y_{32}}(\Qbar)$ be the subgroup generated by the classes of the cuspidal divisors
of degree $0$. By \Cref{prop:tools}~b), $J_{Y_{32}}(\Q)\subseteq M$. Using modular symbols, we
\gitlink{computations/next232_quotient13_integral_certificate.py}{compute} that $\#M=32768000$, that
$[M:M\cap\mathcal C]=2$, and that the subgroup of $\mathcal C$ fixed by $\Gal(\Qbar/\Q)$ is $H_\Q$, of order
$512000$. Hence $J_{Y_{32}}(\Q)\cap\mathcal C=H_\Q$, and $[J_{Y_{32}}(\Q):H_\Q]\leq[M:M\cap\mathcal C]=2$.

c) The curve $Y_{32}$ is the double cover of $X_1(2,16)$ obtained by adjoining $w$ with
$w^2=x(Q_{16})-x(8Q_{16})$, where $(E,P,Q_{16})$ is the universal triple over $X_1(2,16)$ in the model above, and
we \gitlink{computations/next232_quotient13_v2.m}{compute} $J_{Y_{32}}(\F_3)$ from this model. The $20$
closed cusps of $Y_{32,\F_3}$ come from $17$ Galois orbits of cusps of $Y_{32}$ over $\Q$, which we identify using
the valuations of integral modular units, and we \gitlink{computations/next232_quotient13_filter.m}{compute} the
subgroup $H_{32}$ generated by the reductions of these orbits.
\end{proof}

\begin{lemma}\label{lem:2x2n-32sieve}
Let $X=X_1(2,32)$ and let $D$ be an effective rational divisor of degree $10$ on $X$ whose support contains no
cusp. Suppose that the reduction of $D$ modulo $3$ is not entirely cuspidal. Then there is a level automorphism
$g$ of $X$ such that the reduction of $gD$ is $x_{32}+C'$, where $C'$ is an effective cuspidal divisor of degree
$4$ with no closed cusp of degree $1$ in its support, and $x_{32}$ is the closed point of degree $6$ of $X_{\F_3}$
represented by
$$\beta=\theta^5,\qquad\gamma=1+\theta^2+\theta^3+2\theta^4+\theta^5,\qquad\text{where }
\theta^6+2\theta^4+\theta^2+2\theta+2=0.$$
\end{lemma}

\begin{proof}
Write the reduction of $D$ as $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$ of degree $e$. By
\Cref{tab:2x2n-points}, $X_{\F_3}$ has no non-cuspidal closed points of degree at most $5$, so $D'$ is a single
closed point of degree $e\in\{6,\dots,10\}$. Up to the $32$ level automorphisms there are $8,10,32,57,198$ such
points of degree $6,7,8,9,10$, which we \gitlink{computations/next232_source_common.m}{compute}, and we replace $D$
by its image under a level automorphism to make $D'$ one of these $305$ representatives. The group
$J_1(32)(\Q)\simeq(\torz2)^3\times\torz4\times\torz{120}\times\torz{11640}$ is generated by rational cuspidal
divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and we
\gitlink{computations/next232_target_setup_v2.m}{compute} that its reduction $G$ has index $68$ in
$J_1(32)(\F_3)\simeq(\torz2)^3\times(\torz4)^2\times\torz{120}\times\torz{197880}$. We apply \eqref{eq:pushclass} to
the four maps $\pi_1,\dots,\pi_4$, allowing all the effective cuspidal divisors on $X_1(32)_{\F_3}$, and we
\gitlink{computations/next232_filter_common.m}{compute} that only one of the $305$ cases passes all four tests,
the point $x_{32}$. So $D'=x_{32}$ and $C'$ has degree $4$. We also
\gitlink{computations/next232_final_replay_v3.py}{compute} that, in the notation of \eqref{eq:pushclass} with a
rational cusp $y_0$ of $X_1(32)$, $[\pi_{i*}x_{32}-6\overline{y_0}]\notin G+\mathcal S_3$ for $i=1,\dots,4$.

Suppose that $C'$ contains a closed cusp of degree $1$. By \Cref{lem:2x2n-32Y}~a) it is the reduction
$\overline c$ of a rational cusp $c$ of $X$. The class $[\pi_{1*}(D-c)-9y_0]$ lies in $J_1(32)(\Q)$, and its
reduction is $[\pi_{1*}x_{32}+\pi_{1*}(C'-\overline c)-9\overline{y_0}]$, where $\pi_{1*}(C'-\overline c)$ is an
effective cuspidal divisor of degree $3$. Hence $[\pi_{1*}x_{32}-6\overline{y_0}]\in G+\mathcal S_3$, which is a
contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-32cosets}
Let $X$, $h_{32}$, $Y_{32}$, $\rho_{32}$ and $H_{32}$ be as in \Cref{lem:2x2n-32Y}, let $x_{32}$ be the closed
point of $X_{\F_3}$ of \Cref{lem:2x2n-32sieve}, and let $\overline{c_\ast}$ be a closed cusp of degree $1$ of
$Y_{32,\F_3}$. Then $h_{32}x_{32}=x_{32}$, and $y_{32}:=\rho_{32}(x_{32})$ is a closed point of degree $3$ with
$\rho_{32}^*y_{32}=x_{32}$. For $a\in\{1,3\}$ let $\mathcal T_a$ be the set of the elements $z$ of
$J_{Y_{32}}(\F_3)/H_{32}$ with $2z=0$ which are the classes of the divisors $\dm a y_{32}+c-5\overline{c_\ast}$,
with $c$ a closed cusp of degree $2$ of $Y_{32,\F_3}$. Then $\mathcal T_1\cap\mathcal T_3=\emptyset$.
\end{lemma}

\begin{proof}
We \gitlink{computations/next232_final_replay_v3.py}{check} that $h_{32}$ acts on the geometric points of
$x_{32}$ as the third power of the Frobenius, which proves the first two claims. In a basis of
$J_{Y_{32}}(\F_3)/H_{32}\simeq\torz2\times\torz2\times\torz8$ we
\gitlink{computations/next232_quotient13_orbit_filter.m}{compute}
$$\mathcal T_1=\{(1,1,0),(1,0,4)\}\qquad\text{and}\qquad\mathcal T_3=\{(1,1,4),(1,0,0)\}.$$
\end{proof}

\begin{proposition}\label{prop:2x32}
The groups $\tg{2}{32}$ and $\torz{64}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(2,32)$, and let $D$ be the trace divisor of a point of $Y_1(2,32)$ over a number field of degree $10$.
As $J_X(\Q)$ is finite and $\gon_\Q X\geq12$ by \Cref{lem:2x2n-32gon}, the reduction of $D$ modulo $3$ is not
entirely cuspidal by \Cref{prop:main}~a). By \Cref{lem:2x2n-32sieve}, after replacing $D$ by its image under a
level automorphism, the reduction of $D$ is $x_{32}+C'$, where $C'$ is an effective cuspidal divisor of degree
$4$ supported on closed cusps of degree $2$ and $4$. By \Cref{lem:2x2n-32Y}~a) and \Cref{lem:2x2n-32cosets},
$h_{32}$ fixes $C'$ and $x_{32}$, so it fixes the reduction of $D$, and \Cref{lem:stab}~a), with $C=0$ and
$\gon_\Q X>10$, gives $h_{32}D=D$. By \Cref{lem:CM}, the points in the support of $D$ correspond to elliptic curves
without complex multiplication, so by \Cref{lem:orbits} the geometric points in the support of $D$ form orbits of
length $2$ under $h_{32}$, on which the coefficients of $D$ are constant. So $D=\rho_{32}^*B$ for an effective rational
divisor $B$ of degree $5$ on $Y_{32}$. Its reduction
$\overline B$ satisfies $\rho_{32}^*\overline B=x_{32}+C'$, and as $\rho_{32}^*y_{32}=x_{32}$, we get
$\overline B=y_{32}+C_Y$ for an effective cuspidal divisor $C_Y$ of degree $2$ with $\rho_{32}^*C_Y=C'$. If $C_Y$
contained a closed cusp of degree $1$, then so would $C'$, by \Cref{lem:2x2n-32Y}~a). So $C_Y$ is a closed cusp
of degree $2$.

By \Cref{lem:2x2n-32Y}~a), $\overline{c_\ast}$ is the reduction of a rational cusp $c_\ast$ of $Y_{32}$. Let
$H_\Q$ be as in \Cref{lem:2x2n-32Y}~b). Reduction modulo $3$ is injective on $J_{Y_{32}}(\Q)$ and maps $H_\Q$
onto $H_{32}$, and $[J_{Y_{32}}(\Q):H_\Q]\leq2$, so the class $z$ of $[\overline B-5\overline{c_\ast}]$ modulo
$H_{32}$ satisfies $2z=0$, and $z\in\mathcal T_1$. The diamond operator $\dm3$ is an automorphism of $Y_{32}$
defined over $\Q$ which maps cusps to cusps, so it acts on $J_{Y_{32}}(\Q)/H_\Q$, trivially as this group has
order at most $2$. As $[\dm3c_\ast-c_\ast]\in H_\Q$, it follows that $[\dm3B-5c_\ast]-[B-5c_\ast]\in H_\Q$, so $z$
is also the class of $[\dm3y_{32}+\dm3C_Y-5\overline{c_\ast}]$. As $\dm3C_Y$ is a closed cusp of degree $2$, we
get $z\in\mathcal T_3$, which contradicts \Cref{lem:2x2n-32cosets}. Finally, $\torz{64}$ is excluded by
\Cref{lem:isogeny}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(2,34)$}{X1(2,34)}}\label{subsec:2x2n-34}

The curve $X_1(2,34)$ has genus $49$, and we work at $p=3$. We
\gitlink{computations/new234_cusp_lattice.py}{compute} that its cusps over $\Q$ form $24$ rational cusps and $3$
Galois orbits of length $8$. The closed cusps of $X_1(2,34)_{\F_3}$ have degrees $1^{24},8^3$, so those of degree
$1$ are the reductions of the rational cusps. Abramovich's bound gives only $\gon_\C X_1(2,34)\geq9$, and
we have $\gon_{\F_3}X_1(2,34)\geq10$ by \cite[Table 1]{NV}.

\begin{lemma}\label{lem:2x2n-34sieve}
Let $X=X_1(2,34)$. The reduction modulo $3$ of every effective rational divisor of degree $10$ on $X$ is
supported on the cusps.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction is $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$ of
degree $e$. By \Cref{tab:2x2n-points}, the type of $D'$ is one of $[4],\dots,[10]$, $[4,4]$, $[4,5]$, $[4,6]$ and
$[5,5]$. Up to the $48$ level automorphisms, the non-cuspidal closed points of degree $4,\dots,10$ form
$2,1,2,3,18,45,138$ orbits, which we \gitlink{computations/new234_source_common.m}{compute}. Normalizing the
first point of $D'$ and taking all the $36$, $48$, $48$ and $48$ possibilities for the second point in the types
$[4,4]$, $[4,5]$, $[4,6]$ and $[5,5]$, we get $209+72+96+96+48=521$ cases. The group
$J_1(34)(\Q)\simeq\torz{8760}\times\torz{595680}$ is generated by rational cuspidal divisor classes
\cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and we
\gitlink{computations/new234_target_setup_v2.m}{compute} that its reduction $G$ has index $128$ in
$J_1(34)(\F_3)\simeq(\torz4)^3\times\torz{8760}\times\torz{1191360}$ and contains the classes of all the cuspidal
divisors on $X_1(34)_{\F_3}$. So \Cref{lem:classtest}, applied to $\pi_{i*}D$ as in \eqref{eq:pushclass}, gives
$[\pi_{i*}D'-e\,\overline{y_0}]\in G$ for $i=1,\dots,4$, and we
\gitlink{computations/new234_filter_common.m}{compute} that each of the $521$ cases fails this for one of the
four maps.
\end{proof}

\begin{lemma}\label{lem:2x2n-34units}
Let $c_1,\dots,c_{24}$ be the rational cusps of $X=X_1(2,34)$. If $f\in\Q(X)$ is not constant and
$\ddiv(f)=\sum_ia_ic_i$, then $\sum_ia_i^2>60$.
\end{lemma}

\begin{proof}
We use the identification of $X$ with $X_\Delta(68)$, $\Delta=\{\pm1,\pm33\}$, described at the beginning of the
section. A cuspidal divisor of degree $0$ is principal if and only if its image under the Abel-Jacobi map, which
we compute with modular symbols, lies in the period lattice. This gives the lattice of the principal divisors
supported on the cusps, and we \gitlink{computations/new234_cusp_lattice.py}{compute} its intersection with the
group of divisors supported on $c_1,\dots,c_{24}$, a lattice of rank $23$ in $\Z^{24}$. We
\gitlink{computations/new234_short_cusp_units.m}{compute} that it contains no non-zero vector of squared norm at
most $60$. A function over $\Qbar$ whose divisor is supported on rational points is a constant multiple of a
function over $\Q$, so this proves the claim.
\end{proof}

\begin{lemma}\label{lem:2x2n-34fibres}
Let $X=X_1(2,34)$. Every morphism $X_{\F_3}\to\PP^1$ of degree $10$ has a fibre above a point of $\PP^1(\F_3)$
whose support contains a non-cuspidal point.
\end{lemma}

\begin{proof}
Suppose that $\overline f:X_{\F_3}\to\PP^1$ has degree $10$ and that its fibres $A_1,\dots,A_4$ above the four
points of $\PP^1(\F_3)$ are cuspidal. By \Cref{tab:2x2n-points}, $X(\F_3)$ consists of $24$ cusps, and each of them
lies in exactly one $A_i$. Let $n_i$ be the number of these cusps in $A_i$, and order the fibres with
$n_1\geq\dots\geq n_4$.
Then $\sum_in_i=24$ and $n_i\leq10$, so $n_1\geq6$ and $n_2\geq\lceil(24-n_1)/3\rceil\geq5$. The other closed cusps
have degree $8>10-5$, so $A_1$ and $A_2$ are supported on rational points. An effective divisor of degree $10$
supported on exactly $n$ rational points has squared norm $\sum_ia_i^2\leq(11-n)^2+n-1$, and checking the
possibilities $6\leq n_1\leq10$ and $\lceil(24-n_1)/3\rceil\leq n_2\leq n_1$, we find that the squared norm of
$A_1-A_2$ is at most $60$, as $A_1$ and $A_2$ have disjoint supports. The divisor $A_1-A_2$ is principal, and it
is the reduction of a rational cuspidal divisor $A$ of degree $0$, as the closed cusps of degree $1$ of
$X_{\F_3}$ are the reductions of the rational cusps. The class $[A]$ lies in the finite group $J_X(\Q)$ and reduces to $0$, so $[A]=0$ by
Katz's result, and $A$ is the divisor of a function as in \Cref{lem:2x2n-34units} with $\sum_ia_i^2\leq60$, which
is a contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-34gon}
We have $\gon_\Q X_1(2,34)\geq11$.
\end{lemma}

\begin{proof}
We apply \Cref{lem:2x2n-pencil} to $X=X_1(2,34)$ with $p=3$, $d=10$ and $\Sigma$ the set of cusps. Condition a)
holds as $\gon_{\F_3}X\geq10$ \cite[Table 1]{NV}, condition b) is \Cref{lem:2x2n-34sieve}, and condition c) is
\Cref{lem:2x2n-34fibres}.
\end{proof}

\begin{proposition}\label{prop:2x34}
The groups $\tg{2}{34}$ and $\torz{68}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of $Y_1(2,34)$ over a number field of degree $10$. As
$J_1(2,34)(\Q)$ is finite and $\gon_\Q X_1(2,34)>10$ by \Cref{lem:2x2n-34gon}, the reduction of $D$ modulo $3$ is
not entirely cuspidal by \Cref{prop:main}~a). This contradicts \Cref{lem:2x2n-34sieve}. Finally, $\torz{68}$ is
excluded by \Cref{lem:isogeny}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(2,36)$}{X1(2,36)}}\label{subsec:2x2n-36}

The curve $X_1(2,36)$ has genus $41$, and we work at $p=5$. We use the two maps $X_1(2,36)\to X_1(2,18)$ given by
$(E,P,Q)\mapsto(E,P,2Q)$ and $(E,P,Q)\mapsto(E/\dm{18Q},\phi(P),\phi(Q))$, where $\phi:E\to E/\dm{18Q}$ is the
quotient map, the four maps $\pi_1,\dots,\pi_4$ to $X_1(36)$, and two quotients of $X_1(2,36)$ which were also
used in \cite[Section 11.5]{N69}. The first one is the following.

\begin{lemma}[{\cite[Lemma 11.8 and its proof]{N69}}]\label{lem:2x2n-36Z}
Let $X=X_1(2,36)$, let $h_{36}$ be the level automorphism $(E,P,Q)\mapsto(E,P,13Q)$, of order $3$, and let
$Z_{36}=X/\dm{h_{36}}$, a curve of genus $9$. The classes of the cuspidal divisors of degree $0$ on
$Z_{36,\F_5}$ generate a subgroup $H_{36}\simeq(\torz3)^3\times(\torz{24})^3$ of index $8$ of
$J_{Z_{36}}(\F_5)\simeq(\torz3)^3\times(\torz{24})^2\times\torz{192}$, and $H_{36}$ contains the reduction modulo
$5$ of $J_{Z_{36}}(\Q)$.
\end{lemma}

For the second one, let $g_{36}$ be the level automorphism $(E,P,Q)\mapsto(E,P+18Q,P+Q)$ of $X_1(2,36)$, of order
$4$, with $g_{36}^2(E,P,Q)=(E,P,19Q)$. By \cite[Section 11.5]{N69}, the group generated by $g_{36}$ acts freely
on the non-cuspidal points of $X_1(2,36)$ and acts on the cusps with orbits of length $4$, so the quotient
$W_{36}=X_1(2,36)/\dm{g_{36}}$ is a curve of genus $11$ and the quotient map $\rho_{36}:X_1(2,36)\to W_{36}$ is
unramified. Let $t_9$ be the parameter of $X_1(9)$ in Tate normal form,
$$r_9=t_9^2-t_9+1,\quad c_9=t_9(r_9-1),\quad b_9=r_9c_9,\quad E_9:y^2+(1-c_9)xy-b_9y=x^3-b_9x^2,$$
and $j_9(t_9)=j(E_9)$. By \cite[Section 11.5]{N69}, the function $t_9$ of $(E,4Q)$ and the function
$w_{36}=4(x(9Q)-x(18Q))/(x(P)-x(P+18Q))$ are invariant under $g_{36}$, and $\Q(W_{36})=\Q(t_9,w_{36})$ with
$16(w_{36}^2+16)^3=j_9(t_9)w_{36}^4$.

\begin{lemma}\label{lem:2x2n-36sieve}
Let $X=X_1(2,36)$ and let $D$ be an effective rational divisor of degree $10$ on $X$ whose support contains no
cusp. Suppose that the reduction of $D$ modulo $5$ is not entirely cuspidal. Then there is a level automorphism
$g$ of $X$ such that the reduction of $gD$ is $x_{36}+C'$, where $C'$ is an effective cuspidal divisor of degree
$2$ and $x_{36}$ is the closed point of degree $8$ of $X_{\F_5}$ represented by
$$\beta=2\theta^4+3\theta^5+4\theta^7,\qquad\gamma=2+\theta+4\theta^3+2\theta^5+\theta^6+2\theta^7,\qquad
\text{where }\theta^8+\theta^4+3\theta^2+4\theta+2=0.$$
\end{lemma}

\begin{proof}
Write the reduction of $D$ as $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$ of degree $e$. By
\Cref{tab:2x2n-points}, the type of $D'$ is one of $[3],\dots,[10]$, $[3,3]$, $[3,4]$, $[3,5]$, $[3,6]$,
$[3,7]$, $[4,4]$, $[4,5]$, $[4,6]$, $[5,5]$, $[3,3,3]$ and $[3,3,4]$. Up to the $24$ level automorphisms, the
non-cuspidal closed points of degree $3,\dots,10$ form $2,5,30,126,434,2115,9088,40874$ orbits, which we
\gitlink{computations/new236_source_common.m}{compute}. Normalizing one point of $D'$ and taking all the
possibilities for the other points, we get $135282$ cases. We apply the following three tests, each of them an
instance of \eqref{eq:pushclass}.
\begin{enumerate}
\item[a)] The group $J_1(2,18)(\Q)\simeq\torz2\times\torz{42}\times\torz{126}$ is generated by rational cuspidal
      divisor classes \cite[Proposition 4.16 and Table 3]{DEHMZ}, and we
      \gitlink{computations/new236_filter_target18_setup.m}{compute} that its reduction has index $12$ in
      $J_1(2,18)(\F_5)\simeq\torz6\times\torz{84}\times\torz{252}$ and contains the classes of all the cuspidal
      divisors. We \gitlink{computations/new236_filter18_common_v2.m}{compute} that only $1251$ cases pass the test
      with both maps to $X_1(2,18)$.
\item[b)] By \Cref{lem:2x2n-36Z}, the class of the push-forward of $D'$ to $Z_{36,\F_5}$, relative to a rational
      cusp, lies in $H_{36}$. We
      \gitlink{C236_resolution_20261030/geometry/genus9_stage2_common_v2.m}{compute} that only $208$ of the $1251$
      cases pass this test.
\item[c)] The group $J_1(36)(\Q)\simeq\torz{12}\times\torz{252}\times\torz{7812}$ is generated by rational
      cuspidal divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and we
      \gitlink{computations/new236_geom_cyclic36_setup.m}{compute} that its reduction $G$ has index $214272$ in
      $J_1(36)(\F_5)\simeq(\torz4)^2\times(\torz{12})^2\times\torz{36}\times(\torz{7812})^2$, and that the images
      of the sets $\mathcal S_0,\dots,\mathcal S_7$ of \eqref{eq:pushclass} in $J_1(36)(\F_5)/G$ have
      $1,7,27,77,181,273,279,279$ elements. We
      \gitlink{C236_resolution_20261030/geometry/cyclic36_stage3_common.m}{compute} that only one of the $208$
      cases passes the test with the four maps $\pi_1,\dots,\pi_4$, the point $x_{36}$ with a cuspidal part of
      degree $2$.
\end{enumerate}
Hence $D'=x_{36}$ and $\deg C'=2$.
\end{proof}

\begin{lemma}\label{lem:2x2n-36x}
Let $X=X_1(2,36)$, let $g_{36}$, $W_{36}$ and $\rho_{36}$ be as above, and let $x_{36}$ be the closed point of
$X_{\F_5}$ of \Cref{lem:2x2n-36sieve}. Then $g_{36}x_{36}=x_{36}$, and
$$\ell\Bigl(x_{36}+\sum_{j=0}^3g_{36}^jC'\Bigr)=1$$
on $X_{\F_5}$ for every effective cuspidal divisor $C'$ of degree $2$ on $X_{\F_5}$.
\end{lemma}

\begin{proof}
The automorphism $g_{36}$ acts on the geometric points of $x_{36}$ as the sixth power of the Frobenius, as we
\gitlink{computations/new236_geom_cusp2_numeric.m}{compute}, so it fixes
$x_{36}$, and $x_{36}=\rho_{36}^*z_{36}$ for a closed point $z_{36}$ of degree $2$ of $W_{36,\F_5}$. After
completing the square in $E_9$, write its equation as $y^2=x^3+a_2x^2+a_4x+a_6$. The cubic $x^3+a_2x^2+a_4x+a_6$ and
the polynomial $w_{36}^2(a_2+3x)^2-4(w_{36}^2+4)(a_4+2a_2x+3x^2)$ have a unique common root $\xi$. Put
$\kappa=a_4+2a_2\xi+3\xi^2$ and $\Phi_{36}=16\kappa^3(1+4/w_{36})^2$. Over $\F_5$ the cover $\rho_{36}$ is given by
$z^4=\Phi_{36}$, and we \gitlink{computations/new236_geom_cusp2_numeric.m}{check} that
$\ddiv(\Phi_{36})=4\Lambda_{36}$ with $[\Lambda_{36}]$ of order $4$. Hence
$$\ell_X(\rho_{36}^*\Theta)=\sum_{j=0}^3\ell_{W_{36}}(\Theta+j\Lambda_{36})$$
for every divisor $\Theta$ on $W_{36,\F_5}$.

The closed cusps of $X_{\F_5}$ of degree $1$ form $6$ orbits of length $4$ under $g_{36}$, which map to $6$
closed cusps $c_1,\dots,c_6$ of degree $1$ of $W_{36,\F_5}$, and the closed cusps of degree $2$ form $2$ orbits of
length $4$, which map to $2$ closed cusps $u_1,u_2$ of degree $2$. As $g_{36}$ acts freely on the cusps, we have
$\sum_jg_{36}^jC'=\rho_{36}^*\rho_{36*}C'$, and $\rho_{36*}C'$ is one of the $21$ divisors $c_i+c_k$ with
$1\leq i\leq k\leq6$ or one of $u_1,u_2$. In all these $23$ cases we
\gitlink{computations/new236_geom_cusp2_numeric.m}{compute} that
$\ell_{W_{36}}(z_{36}+\rho_{36*}C'+j\Lambda_{36})=1,0,0,0$ for $j=0,1,2,3$. Hence
$\ell_X(x_{36}+\sum_jg_{36}^jC')=\ell_X(\rho_{36}^*(z_{36}+\rho_{36*}C'))=1$.
\end{proof}

\begin{lemma}\label{lem:2x2n-36nc}
Let $X=X_1(2,36)$. The reduction modulo $5$ of every effective rational divisor of degree $10$ on $X$ whose
support contains no cusp is supported on the cusps.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction is not supported on the cusps. By
\Cref{lem:2x2n-36sieve}, after replacing $D$ by its image under a level automorphism, the reduction of $D$ is
$x_{36}+C'$ with $C'$ effective cuspidal of degree $2$. By \Cref{lem:2x2n-36x}, $g_{36}$ fixes $x_{36}$ and
$\ell(x_{36}+\sum_{j=0}^3g_{36}^jC')=1$, and $g_{36}$ acts on the geometric cusps with orbits of length $4$. As
$J_X(\Q)$ is finite, \Cref{lem:section} gives $4\mid\deg C'=2$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-36fibres}
Let $X=X_1(2,36)$. Every morphism $X_{\F_5}\to\PP^1$ of degree $10$ has a fibre above a point of $\PP^1(\F_5)$
whose support contains a non-cuspidal point.
\end{lemma}

\begin{proof}
Suppose that $\overline f:X_{\F_5}\to\PP^1$ has degree $10$ and that its fibres $A_1,\dots,A_6$ above the six
points of $\PP^1(\F_5)$ are cuspidal. By \Cref{tab:2x2n-points}, $X(\F_5)$ consists of $24$ cusps, and each of them
lies in exactly one $A_i$. Let $n_i$ be the number of these cusps in $A_i$, and order the fibres with
$n_1\geq\dots\geq n_6$.
Then $\sum_in_i=24$, so $n_1\geq4$ and $n_2\geq\lceil(24-n_1)/5\rceil$. For a cuspidal divisor
$A=\sum_cm_cc$ on $X_{\F_5}$, the sum being over the closed cusps, put $\|A\|^2=\sum_c\deg(c)m_c^2$, which is the
squared norm of the corresponding divisor on the $64$ geometric cusps. If $A$ is effective of degree $10$ and
contains exactly $n$ closed cusps of degree $1$, then $\|A\|^2\leq(11-n)^2+n-1$. Checking the possibilities for
$4\leq n_1\leq10$ and $n_2$, we find $\|A_1-A_2\|^2\leq104$, as $A_1$ and $A_2$ have disjoint supports.

The closed cusps of $X_{\F_5}$ are the reductions of the orbits of the Frobenius automorphism $\sigma_5$ on the
geometric cusps of $X$, which are defined over $\Q(\zeta_{36})$. Let $A$ be the cuspidal divisor over
$\Q(\zeta_{36})$ which reduces to the principal divisor $A_1-A_2$ and has the same multiplicities on each
$\sigma_5$-orbit. Its class is torsion by the Manin-Drinfeld theorem and reduces to $0$ modulo a prime above $5$, so
$A$ is principal by Katz's result. So the vector of multiplicities of $A$ lies in the lattice of principal
divisors supported on the $64$ geometric cusps and fixed by $\sigma_5$. Using the identification of $X$ with
$X_\Delta(72)$, $\Delta=\{\pm1,\pm35\}$, and modular symbols as in the proof of \Cref{lem:2x2n-34units}, we
\gitlink{computations/new236_cusp_lattice.py}{compute} this lattice, which has rank $35$, and we
\gitlink{computations/new236_cusp_short.m}{compute} that it contains $24552$ pairs $\pm v$ of non-zero vectors of
squared norm at most $104$, none of which has positive part of degree $10$. As the positive part of $A$ is $A_1$,
of degree $10$, this is a contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-36gon}
We have $\gon_\Q X_1(2,36)\geq11$.
\end{lemma}

\begin{proof}
We apply \Cref{lem:2x2n-pencil} to $X=X_1(2,36)$ with $p=5$, $d=10$ and $\Sigma$ the set of cusps. Condition a)
holds as $\gon_{\F_5}X\geq10$ \cite[Table 1]{NV}, condition b) is \Cref{lem:2x2n-36nc}, and condition c) is
\Cref{lem:2x2n-36fibres}.
\end{proof}

\begin{proposition}\label{prop:2x36}
The groups $\tg{2}{36}$ and $\torz{72}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of $Y_1(2,36)$ over a number field of degree $10$. As $J_1(2,36)(\Q)$ is
finite and $\gon_\Q X_1(2,36)>10$ by \Cref{lem:2x2n-36gon}, the reduction of $D$ modulo $5$ is not entirely
cuspidal by \Cref{prop:main}~a). This contradicts \Cref{lem:2x2n-36nc}. Finally, $\torz{72}$ is excluded by
\Cref{lem:isogeny}.
\end{proof}

\subsection{The curves \texorpdfstring{$X_1(2,38)$}{X1(2,38)}, \texorpdfstring{$X_1(2,40)$}{X1(2,40)} and
\texorpdfstring{$X_1(2,50)$}{X1(2,50)}}\label{subsec:2x2n-38-40-50}

For these three curves we work at $p=3$, and the push-forwards to smaller levels, followed by the Hecke sieve on
$X_1(38)$ and $X_1(50)$, exclude all the reductions of the trace divisor which are not entirely cuspidal.

\begin{lemma}\label{lem:2x2n-38}
Let $X=X_1(2,38)$. The reduction modulo $3$ of every effective rational divisor of degree $10$ on $X$ whose
support contains no cusp is supported on the cusps.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction is $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$
of degree $e$. By \Cref{tab:2x2n-points}, the type of $D'$ is one of $[5],\dots,[10]$ and $[5,5]$. Up to the $54$
level automorphisms, the non-cuspidal closed points of degree $5,\dots,10$ form $1,2,3,14,43,116$ orbits, which we
\gitlink{computations/late238_source.m}{compute}, and normalizing the first point and taking all the $54$
possibilities for the second point in the type $[5,5]$, we get $179+54=233$ cases. Put $V=2Q$, of order $19$. We
use the four maps $X\to X_1(19)$ which keep $V$, or divide $E$ by $\dm P$, $\dm{19Q}$ or $\dm{P+19Q}$ and keep the
image of $V$. The group $J_1(19)(\Q)\simeq\torz{4383}$ is generated by rational cuspidal divisor classes
\cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and its reduction $G$ has index $2$ in
$J_1(19)(\F_3)\simeq\torz{8766}$ and contains the classes of all the cuspidal divisors. We
\gitlink{computations/late238_filter19_v2.m}{compute} that only $35$ cases satisfy \eqref{eq:pushclass} for all
four maps: one of type $[8]$, two of type $[9]$, fourteen of type $[10]$ and eighteen of type $[5,5]$. In all of
them $\deg C'\leq2$.

For these we use the map $\pi_1:X\to X_1(38)$, $(E,P,Q)\mapsto(E,Q)$. We
\gitlink{computations/late_cusp_tate.py}{compute} that the closed cusps of $X_1(38)_{\F_3}$ have degrees
$1^{18},9^2$, and that those of degree $1$ are the reductions of rational cusps. So $\pi_{1*}C'$ is the reduction
of a rational cuspidal divisor, and $A_5(\pi_{1*}C')=0$ by \Cref{prop:tools}~c). As $J_1(38)(\Q)$ is finite
\cite[Theorem 3.1(2)]{DEHMZ}, \Cref{prop:tools}~d) shows that $A_5(\pi_{1*}D)$ is principal, and hence so is
$A_5(\pi_{1*}D')$. We \gitlink{continuation_20261029b/C238/hecke_template.m}{compute} that $A_5(\pi_{1*}D')$ is not
principal in all $35$ cases, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:2x2n-40}
Let $X=X_1(2,40)$. The reduction modulo $3$ of every effective rational divisor of degree $10$ on $X$ whose
support contains no cusp is supported on the cusps.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction is $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$
of degree $e$. By \Cref{tab:2x2n-points}, the type of $D'$ is one of $[4],\dots,[10]$, $[4,4]$, $[4,5]$, $[4,6]$
and $[5,5]$. Up to the $32$ level automorphisms \eqref{eq:2x2n-aut}, the non-cuspidal closed points of degree
$4,\dots,10$ form $1,3,2,15,21,64,195$ orbits, which we
\gitlink{continuation_20261029b/C240/enumerate_direct.m}{compute}. Normalizing the first point and taking all the
possibilities for the second one, we get $301$ cases with one point and $32+96+64+288=480$ cases with two points,
$781$ in total. We use the maps $X\to X_1(2,20)$ given by $(E,P,Q)\mapsto(E,P,2Q)$ and by
$(E,P,Q)\mapsto(E/\dm{20Q},\phi(P),\phi(Q))$, where $\phi:E\to E/\dm{20Q}$ is the quotient map. The group
$J_1(2,20)(\Q)\simeq\torz4\times\torz{60}\times\torz{120}$ is generated by rational cuspidal divisor classes
\cite[Proposition 4.16 and Table 3]{DEHMZ}, and its reduction has index $4$ in
$J_1(2,20)(\F_3)\simeq\torz8\times(\torz{120})^2$ and contains the classes of all the cuspidal divisors. We
\gitlink{continuation_20261029b/C240/filter_quotient20_linear.m}{compute} that only $288$ of the $781$ cases
satisfy \eqref{eq:pushclass} for the first map, and we
\gitlink{continuation_20261029b/C240/filter_quotient20_isogeny.m}{compute} that only $118$ of these $288$ cases
satisfy it for the second map. For
these we use the four maps $\pi_1,\dots,\pi_4$ to $X_1(40)$. The group
$J_1(40)(\Q)\simeq(\torz2)^3\times\torz8\times\torz{120}\times\torz{895440}$ is generated by rational cuspidal
divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, its reduction $G$ has index $4592$ in
$J_1(40)(\F_3)\simeq(\torz2)^5\times\torz{16}\times\torz{68880}\times\torz{895440}$, and we
\gitlink{continuation_20261029b/C240/filter_cyclic40_portable.m}{compute} that each of the $118$ cases fails
\eqref{eq:pushclass}, with all the effective cuspidal divisors on $X_1(40)_{\F_3}$ allowed, for one of the four
maps.
\end{proof}

\begin{lemma}\label{lem:2x2n-50}
Let $X=X_1(2,50)$. The reduction modulo $3$ of every effective rational divisor of degree $10$ on $X$ whose
support contains no cusp is supported on the cusps.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction is $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$
of degree $e$. By \Cref{tab:2x2n-points}, $D'$ is a single closed point of degree $7,\dots,10$, and up to the $60$
level automorphisms there are $1,21,31,84$ of them, which we \gitlink{computations/late250_source.m}{compute},
$137$ cases in total. We use the four maps $X\to X_1(25)$ which keep $2Q$ on $E$ or on its quotients by its three
subgroups of order $2$. The group $J_1(25)(\Q)\simeq\torz{227555}$ is generated by rational cuspidal divisor
classes \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and its reduction has index $11$ in
$J_1(25)(\F_3)\simeq\torz{2503105}$ and contains the classes of all the cuspidal divisors. We
\gitlink{computations/late250_filter25.m}{compute} that only $3$ cases satisfy \eqref{eq:pushclass} for all four
maps, each of them a closed point of degree $8$, and hence $\deg C'=2$.

For these we use the map $\pi_1:X\to X_1(50)$, $(E,P,Q)\mapsto(E,Q)$. We
\gitlink{computations/late_cusp_tate.py}{compute} that the closed cusps of $X_1(50)_{\F_3}$ have degrees
$1^{20},4^4,10^2$, and that those of degree $1$ are the reductions of rational cusps. So $\pi_{1*}C'$ is the
reduction of a rational cuspidal divisor, and $A_7(\pi_{1*}C')=0$ by \Cref{prop:tools}~c). As $J_1(50)(\Q)$ is
finite \cite[Theorem 3.1(2)]{DEHMZ}, $A_7(\pi_{1*}D')$ is principal by \Cref{prop:tools}~d). We
\gitlink{continuation_20261029b/C250/hecke_template.m}{compute} that $A_7(\pi_{1*}D')$ is not principal in all
$3$ cases, which is a contradiction.
\end{proof}

\begin{proposition}\label{prop:2x38-2x40-2x50}
The groups $\tg{2}{38}$, $\tg{2}{40}$, $\tg{2}{50}$, $\torz{76}$, $\torz{80}$ and $\torz{100}$ are not subgroups of
the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $N\in\{38,40,50\}$ and let $D$ be the trace divisor of a point of $Y_1(2,N)$ over a number field of degree
$10$. As $J_1(2,N)(\Q)$ is finite and $\gon_\Q X_1(2,N)\geq11$, as explained at the beginning of the section, the
reduction of $D$ modulo $3$ is not entirely cuspidal by \Cref{prop:main}~a). This contradicts
\Cref{lem:2x2n-38,lem:2x2n-40,lem:2x2n-50}. Finally, the cyclic groups are excluded by \Cref{lem:isogeny}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(2,42)$}{X1(2,42)}}\label{subsec:2x2n-42}

The curve $X_1(2,42)$ has genus $61$, we work at $p=5$, and by Abramovich's bound $\gon_\C X_1(2,42)\geq12$. The
cusps of $X_1(2,42)$ have degrees $1^{18},2^9,6^6$ over $\Q$ \cite[Section 11.6]{N69}, and the closed cusps of
$X_1(2,42)_{\F_5}$ have degrees $1^{18},2^9,3^6,6^3$ (\Cref{tab:2x2n-points}), so those of degree $1$ and $2$ are the reductions of Galois orbits of cusps of the same degree. We use
the two maps $X_1(2,42)\to X_1(2,14)$ given by $(E,P,Q)\mapsto(E,P,3Q)$ and by
$(E,P,Q)\mapsto(E/\dm{14Q},\phi(P),\phi(Q))$, where $\phi:E\to E/\dm{14Q}$ is the quotient map, the four maps
$X_1(2,42)\to X_1(21)$ which keep $2Q$ on $E$ or on its quotients by its three subgroups of order $2$, and six
maps $X_1(2,42)\to X_0(42)$. These are the compositions of the natural map $X_1(42)\to X_0(42)$ with the maps
$X_1(2,42)\to X_1(42)$ which keep $Q$, $P+Q$ or $P+22Q$, or divide $E$ by $\dm P$ or $\dm{P+21Q}$ and keep the
image of $Q$, or divide $E$ by $\dm{21Q}$ and keep the image of $P+Q$. All these points have order $42$. We denote
by $\pi_0:X_1(2,42)\to X_0(42)$ the first of these six maps, $(E,P,Q)\mapsto(E,\dm Q)$. We also use the following quotient.

\begin{lemma}[{\cite[Lemma 11.12 and its proof]{N69}}]\label{lem:2x2n-42Y}
Let $X=X_1(2,42)$, let $G_9$ be the group of level automorphisms generated by $s_1:(E,P,Q)\mapsto(E,21Q,P+Q)$ and
$s_2:(E,P,Q)\mapsto(E,P,25Q)$, and let $Y_{42}=X/G_9$. Let $v$ be the parameter of $X_1(7)$ in Tate normal form,
evaluated at $(E,6Q)$, put $t=(v^3-3v+1)/(v(v-1))-8$ and
$$f_1=t^2+13t+49,\qquad f_2=t^2+5t+1,\qquad f_3=t^4+14t^3+63t^2+70t-7.$$
Then $Y_{42}$ has genus $5$, and its function field is obtained from $\Q(u)$, where $u^2=t$, by adjoining the
coordinates of a point of order $3$ on
$$E_u:y^2=x^3-\frac{f_2}{48f_1}x+\frac{f_3}{864f_1^2}.$$
The reduction of $J_{Y_{42}}(\Q)$ modulo $5$, taken relative to a rational cusp, is contained in a subgroup
$H_{42}\simeq(\torz2)^3\times\torz{24}$ of index $18$ of $J_{Y_{42}}(\F_5)\simeq\torz2\times(\torz6)^2\times\torz{48}$.
\end{lemma}

\begin{lemma}\label{lem:2x2n-42X0}
Let $\vartheta:X_1(42)\to X_0(42)$ be the natural map, let $y_0$ be the image of a rational cusp of $X_1(42)$,
and let $H_0\subseteq J_0(42)(\F_5)$ be the reduction modulo $5$ of $\vartheta_*J_1(42)(\Q)$. Then
$J_0(42)(\F_5)\simeq\torz2\times\torz4\times(\torz{48})^2$, $H_0\simeq\torz2\times\torz{48}$ has index $192$, and
for $j=0,\dots,6$ the images in $J_0(42)(\F_5)/H_0$ of the sets $\mathcal S_j$ of the classes $[j\overline{y_0}-B]$,
with $B$ effective cuspidal of degree $j$ on $X_0(42)_{\F_5}$, have $1,6,12,16,20,24,24$ elements.
\end{lemma}

\begin{proof}
The group $J_1(42)(\Q)$ is generated by rational cuspidal divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and
Table 2]{DEHMZ}, so $\vartheta_*J_1(42)(\Q)$ is generated by the push-forwards of the rational cuspidal divisors of
degree $0$. All the $8$ cusps of $X_0(42)$ are rational, and we
\gitlink{computations/next242_geom_x0_42_setup.m}{compute} the push-forwards of the Galois orbits of cusps of
$X_1(42)$, the group $J_0(42)(\F_5)$ and its subgroup $H_0$, and the sets $\mathcal S_j$.
\end{proof}

\begin{lemma}\label{lem:2x2n-42sieve}
Let $X=X_1(2,42)$ and let $D$ be an effective rational divisor of degree $10$ on $X$ whose support contains no
cusp. Suppose that the reduction of $D$ modulo $5$ is not entirely cuspidal. Then there is a level automorphism
$g$ of $X$ such that the reduction of $gD$ is $D'+C'$, with $C'$ effective cuspidal, where
\begin{enumerate}
\item[a)] either $D'$ is a closed point of degree $9$ which is fixed by a level automorphism of order $3$, and
      $\deg C'=1$,
\item[b)] or $D'=x_{42}$, the closed point of degree $6$ of $X_{\F_5}$ represented by
      $$\beta=2\theta^2+4\theta^3+2\theta^4+3\theta^5,\qquad\gamma=4+\theta+4\theta^2+\theta^5,\qquad\text{where }
      \theta^6+\theta^4+4\theta^3+\theta^2+2=0,$$
      and $\deg C'=4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write the reduction of $D$ as $D'+C'$ as in \Cref{subsec:sieve}, with $D'\neq0$ of degree $e$. By
\Cref{tab:2x2n-points}, the type of $D'$ is one of $[4],\dots,[10]$, $[4,4]$, $[4,5]$, $[4,6]$ and $[5,5]$. Up to
the $36$ level automorphisms, the non-cuspidal closed points of degree $4,\dots,10$ form $5$, $18$, $64$, $316$,
$1372$, $5888$ and $27374$ orbits, which we \gitlink{computations/next242_source_common.m}{compute}.
Normalizing the first point and taking all the $126$, $648$, $2080$ and $648$ possibilities for the second point
in the types $[4,4]$, $[4,5]$, $[4,6]$ and $[5,5]$, we get $35037+630+3240+10400+11664=60971$ cases. We apply the
following tests. In i), ii) and iii) we use \eqref{eq:pushclass}, with all the effective cuspidal divisors on the
target allowed.
\begin{enumerate}
\item[i)] The group $J_1(2,14)(\Q)\simeq(\torz2)^2\times\torz6\times\torz{18}$ is generated by rational cuspidal
      divisor classes \cite[Proposition 4.16 and Table 3]{DEHMZ}, and we
      \gitlink{computations/next242_target14_setup.m}{compute} that its reduction has index $4$ in
      $J_1(2,14)(\F_5)\simeq(\torz2)^2\times\torz{12}\times\torz{36}$ and contains the classes of all the
      cuspidal divisors. Only $4647$ cases pass the test with the two maps to $X_1(2,14)$, as we
      \gitlink{computations/next242_filter14_common.m}{compute}.
\item[ii)] With the subgroup $H_{42}$ of \Cref{lem:2x2n-42Y}, only $752$ of them pass the test with the
      quotient map $X\to Y_{42}$, as we
      \gitlink{next_cases_20261030/C242/geometry/quotient5_filter_common_v2.m}{compute}.
\item[iii)] The group $J_1(21)(\Q)\simeq\torz{364}$ is generated by rational cuspidal divisor classes
      \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and its reduction has index $6$ in
      $J_1(21)(\F_5)\simeq\torz{2184}$. Only $111$ of the $752$ cases pass the test with the four maps to
      $X_1(21)$, as we \gitlink{next_cases_20261030/C242/geometry/cyclic21_filter_common.m}{compute}. Exactly $3$
      of them are single closed points of degree $9$ (with a cuspidal part of degree $1$), and we
      \gitlink{computations/next242_cheap_stabilizers.py}{check} that each of them is fixed by one of the level
      automorphisms $(E,P,Q)\mapsto(E,21Q,P+25Q)$ and $(E,P,Q)\mapsto(E,P+21Q,P+4Q)$, which have order $3$. These
      $3$ cases are the cases in a).
\item[iv)] For each of the six maps $\pi:X\to X_0(42)$ described above, the class of $\pi_*D-10y_0$ lies in
      $\vartheta_*J_1(42)(\Q)$, so \Cref{lem:classtest} gives $[\pi_*D'-e\,\overline{y_0}]\in H_0+\mathcal
      S_{10-e}$, with the notation of \Cref{lem:2x2n-42X0}. Only $10$ of the remaining $108$ cases pass this test
      for all six maps, as we \gitlink{next_cases_20261030/C242/geometry/x0_42_filter_common.m}{compute}: one of
      type $[6]$, namely $x_{42}$ with $\deg C'=4$, one of type $[10]$, four of type $[4,4]$, two of type
      $[4,6]$ and two of type $[5,5]$.
\item[v)] Let $\pi'$ be one of the maps $(E,P,Q)\mapsto(E,Q)$ and $(E,P,Q)\mapsto(E,P+Q)$ from $X$ to $X_1(42)$.
      As $J_1(42)(\Q)$ is finite, $A_q(\pi'_*D)$ is principal for $q=11$ and $q=17$ by \Cref{prop:tools}~d), and
      hence so is its reduction $A_q(\pi'_*D')+A_q(\pi'_*C')$. If $\deg C'=0$, then $A_{11}(\pi'_*D')$ is
      principal. As $17\equiv5^5\pmod{42}$,
      we have $A_{17}C=0$ for every cuspidal divisor $C$ on $X_1(42)_{\F_5}$ by \Cref{lem:cuspHecke}, so
      $A_{17}(\pi'_*D')$ is principal in all cases. For the $5$ cases of degree $10$ we
      \gitlink{computations/next242_direct_hecke_common_v2.m}{compute} that $\ell(A_{11}(\pi'_*D'))=0$, and for the
      $4$ cases of type $[4,4]$ that $\ell(A_{17}(\pi'_*D'))=0$, with $\pi'(E,P,Q)=(E,Q)$ except for one case of
      type $[4,4]$, where we use $\pi'(E,P,Q)=(E,P+Q)$.
\end{enumerate}
So only the case b) remains.
\end{proof}

\begin{lemma}\label{lem:2x2n-42cubic}
Let $X=X_1(2,42)$ and let $D$ be an effective rational divisor of degree $10$ on $X$ whose support contains no
cusp. Suppose that the reduction of $D$ modulo $5$ is $x_{42}+C'$, where $x_{42}$ is the closed point of
\Cref{lem:2x2n-42sieve} and $C'$ is an effective cuspidal divisor of degree $4$. Then $C'$ consists of a closed
cusp of degree $3$ and a closed cusp of degree $1$.
\end{lemma}

\begin{proof}
Let $\pi_0$, $\vartheta$, $y_0$ and $H_0$ be as above and in \Cref{lem:2x2n-42X0}. We
\gitlink{next_cases_20261030/C242/geometry/x0_42_filter_common.m}{compute} that
$[\pi_{0*}x_{42}-6\overline{y_0}]\notin H_0$. Suppose that $C'$ contains no closed cusp of degree $3$. As $C'$ has
degree $4$, it is then supported on closed cusps of degree $1$ and $2$, so it is the reduction of a rational
cuspidal divisor $C$. The class of $\pi_{0*}(D-C)-6y_0$ lies in $\vartheta_*J_1(42)(\Q)$ and reduces to
$[\pi_{0*}x_{42}-6\overline{y_0}]$, which is a contradiction. So $C'$ contains a closed cusp of degree $3$, and the
remaining part of $C'$ is a closed cusp of degree $1$.
\end{proof}

\begin{lemma}\label{lem:2x2n-42W}
Let $X=X_1(2,42)$, let $h_{42}$ be the level automorphism $(E,P,Q)\mapsto(E,P+21Q,P+4Q)$, and let $x_{42}$ be the
closed point of \Cref{lem:2x2n-42sieve}. Then $h_{42}$ has order $3$, it fixes $x_{42}$, it acts freely on the $72$
geometric cusps of $X$, and
$$\ell\bigl(x_{42}+C'+h_{42}C'+h_{42}^2C'\bigr)=1$$
on $X_{\F_5}$ for every effective cuspidal divisor $C'$ on $X_{\F_5}$ consisting of a closed cusp of degree $3$
and a closed cusp of degree $1$.
\end{lemma}

\begin{proof}
One checks directly that $h_{42}$ has order $3$, and that $h_{42}=s_2s_1^2$ with $s_1,s_2$ as in
\Cref{lem:2x2n-42Y}. We \gitlink{computations/next242_case26_phases.m}{check} that $h_{42}$ acts on the geometric
points of $x_{42}$ as the square of the Frobenius, so it fixes $x_{42}$. The automorphism $h_{42}$ permutes the
three points of order $2$ cyclically, so it fixes no cusp, as at a cusp one of the points of order $2$ is
distinguished (see the proof of \cite[Proposition 11.13]{N69}). As $h_{42}$ has order $3$, it acts freely on the
$72$ geometric cusps.

Let $W_{42}=X/\dm{h_{42}}$, which is the curve $V$ of genus $17$ of \cite[proof of Proposition 11.13]{N69}, as
$\dm{h_{42}}=\dm{s_1s_2^2}$, and let $\rho_{42}:X\to W_{42}$ be the quotient map. In the notation of
\Cref{lem:2x2n-42Y}, the function field of $W_{42}$ is obtained from that of $Y_{42}$ by adjoining a root
$w_{42}$ of
$$w_{42}^3-\frac{f_2}{48}w_{42}+\frac{f_3(2t+13)}{1728f_1}-\frac{u}{8f_1}=0.$$
Here $w_{42}=r_0v_0+r_1v_1+r_2v_2$, where $r_0,r_1,r_2$ are the $x$-coordinates of the points of order $2$ in a
normalized model of $E$, ordered by the level structure, and $v_0=v$, $v_1=(v-1)/v$, $v_2=1/(1-v)$.
This is the model of the curve $V$ of genus $17$ in \cite[proof of Proposition 11.13]{N69}: the data
\githubbare{next_cases_20261030/C242/geometry/diagonal17_normalized_model_data.m} and
\githubbare{next_cases_20261030/C242/geometry/diagonal17_parameter_data.m} are those exported by the script
\href{https://github.com/F-Najman/nonic-torsion/blob/14d4464ea4e46cd90c251b2ca9485c7ea52e72c1/C2x42/diagonal_genus17_lattice/export.m}{\path{C2x42/diagonal_genus17_lattice/export.m}}
of the repository of \cite{N69} for degree $9$.
The function $u$ is regular at $x_{42}$ and satisfies $u^2+4u+2=0$ there, and $j=0$ at $x_{42}$. We
\gitlink{computations/next242_geom_case26_sections.m}{find} exactly $2$ closed points of degree $2$ of
$W_{42,\F_5}$ at which $u^2+4u+2=0$ and $j=0$, and both are unramified in $\rho_{42}$, with a closed point of degree
$6$ above them. So $x_{42}=\rho_{42}^*z_{42}$ for one of them, $z_{42}$ say, and we treat both possibilities.

The closed cusps of $W_{42,\F_5}$ have degrees $1^6,2^3,3^2,6$. As $h_{42}$ acts freely on the cusps,
$C'+h_{42}C'+h_{42}^2C'=\rho_{42}^*\rho_{42*}C'$, and $\rho_{42*}C'$ is the sum of one of the $2$ closed cusps of
degree $3$ and one of the $6$ closed cusps of degree $1$ of $W_{42,\F_5}$, which gives $12$ possibilities. To
compute $\ell(\rho_{42}^*\Theta)$ for divisors $\Theta$ on $W_{42}$, we extend the constants to $\F_{25}$. Put
$\tilde t=t+8$, $\delta_1=\tilde t^2-3\tilde t+9$ and $\delta_2=2\tilde t^3-9\tilde t^2+27\tilde t-27$, and note
that $\delta_2^2-4\delta_1^3=-27\delta_1^2$. The parameter $v$ satisfies $v^3-\tilde tv^2+(\tilde t-3)v+1=0$, and
generates the function field of $X$ over that of $W_{42}$. For a primitive cube root of unity $\zeta\in\F_{25}$,
the cover $X_{\F_{25}}\to W_{42,\F_{25}}$ is the Kummer cover $y^3=\Phi_{42}$ with
$\Phi_{42}=(\delta_2+3(\zeta-\zeta^2)\delta_1)/2$, as $3v-\tilde t=y+\delta_1/y$. With
$\Lambda_j=\lfloor j\ddiv(\Phi_{42})/3\rfloor$ for $j=0,1,2$, the integral bases of this tame Kummer cover give
$$\ell_X(\rho_{42}^*\Theta)=\sum_{j=0}^2\ell_{W_{42}}(\Theta+\Lambda_j)$$
for every divisor $\Theta$ on $W_{42,\F_{25}}$. For both choices of $z_{42}$ and all $12$ possibilities for
$\rho_{42*}C'$ we \gitlink{computations/next242_geom_case26_sections.m}{compute} that
$\ell_{W_{42}}(z_{42}+\rho_{42*}C'+\Lambda_j)=1,0,0$ for $j=0,1,2$. Hence
$\ell_X(x_{42}+\sum_jh_{42}^jC')=\ell_X(\rho_{42}^*(z_{42}+\rho_{42*}C'))=1$.
\end{proof}

\begin{proposition}\label{prop:2x42}
The groups $\tg{2}{42}$ and $\torz{84}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(2,42)$ and let $D$ be the trace divisor of a point of $Y_1(2,42)$ over a number field of degree $10$. As
$J_X(\Q)$ is finite and $\gon_\Q X\geq\gon_\C X\geq12$, the reduction of $D$ modulo $5$ is not entirely cuspidal by
\Cref{prop:main}~a). By \Cref{lem:2x2n-42sieve}, after replacing $D$ by its image under a level automorphism, one
of the cases a) and b) of that lemma holds.

Suppose first that a) holds, so the reduction of $D$ is $D'+\overline c$, where $D'$ is a closed point of degree
$9$ fixed by a level automorphism $h$ of order $3$, and $\overline c$ is a closed cusp of degree $1$. Let $c$ be a
cusp of $X$ which reduces to $\overline c$, which is defined over $\Q(\zeta_{42})$. Then $h$ fixes the reduction
$D'$ of $D-c$, and \Cref{lem:stab}~b), with $d=10$, $e=1$ and $\gon_\C X\geq12>11$, gives $hD=D$. By \Cref{lem:CM},
the points in the support of $D$ correspond to elliptic curves without complex multiplication, so \Cref{lem:orbits},
applied to the group of order $3$ generated by $h$, shows that $3\mid\deg D=10$, which is a contradiction.

Suppose now that b) holds, so the reduction of $D$ is $x_{42}+C'$ with $C'$ effective cuspidal of degree $4$. By
\Cref{lem:2x2n-42cubic}, $C'$ consists of a closed cusp of degree $3$ and one of degree $1$, so by
\Cref{lem:2x2n-42W} the automorphism $h_{42}$ fixes $x_{42}$, acts freely on the geometric cusps, and satisfies
$\ell(x_{42}+\sum_{j=0}^2h_{42}^jC')=1$. \Cref{lem:section} gives $3\mid\deg C'=4$, which is a
contradiction. Finally, $\torz{84}$ is excluded by \Cref{lem:isogeny}.
\end{proof}

\section{The Hecke sieve and push-forwards to smaller levels}\label{sec:sieve}

In this section we exclude the groups $\torz n$ for
$$n\in\{44,46,48,54,56,58,60,62,66,70,74\}.$$
In most of the cases we reduce the trace divisor $D$ of a point of order $n$ over a decic field
(\Cref{subsec:trace}) modulo a small prime $p$, and we exclude all the possible reductions $D'+C'$ with the Hecke
sieve and the push-forward class test of \Cref{subsec:sieve}, applied on $X_1(n)$ itself or after pushing $D$
forward to curves of smaller level, such as $X_1(n/2)$ and $X_1(2,n/2)$. For some of the groups, such as
$\torz{54}$, $\torz{56}$ and $\torz{58}$, we also use the reduction modulo $2$, Riemann-Roch computations on explicit
models, or known points of degree $10$ on curves of smaller level. Over nonic fields the groups $\torz{44}$, $\torz{46}$,
$\torz{48}$, $\torz{54}$, $\torz{58}$ and $\torz{62}$ were excluded in \cite[Propositions 6.7, 6.8, 6.11, 10.4 and
11.15]{N69} by the same methods, and for $n=44$ and $n=46$ we reuse the computations made there for the reductions
whose non-cuspidal part has degree at most $9$.

The numbers of non-cuspidal closed points of $X_1(n)_{\F_p}$ that we use for $n\in\{44,46,48,56\}$ are
listed in \Cref{table:sv-counts}, together with the numbers of their orbits under the diamond operators. For
$n\in\{44,46,48\}$ the numbers of points of degree at most $9$ are those of \cite[Table 3 and the proof of
Proposition 11.15]{N69}, and for $X_1(44)$ the numbers of orbits of degree $6,\dots,9$ are those of \cite[proof of
Proposition 6.8]{N69}. We \gitlink{continuation_20261031a/C44/new_finite_jets.m}{compute} the other
numbers by enumerating the closed points of degree $10$ on the models of $X_1(44)_{\F_3}$ and
$X_1(46)_{\F_3}$ (see also \githubbare{continuation_20261031a/C46/new_support_filter.m}), and, for
$X_1(48)_{\F_5}$ and $X_1(56)_{\F_3}$, by running through all the elliptic curves over $\F_{p^k}$,
$k\leq10$, with a point of order $n$ (see \githubbare{computations/d31a_even_p5_torsion_common.m} and
\githubbare{computations/d31a_even_p3_census_common.m}).

\begin{table}[H]
\centering
\small
\begin{tabular}{llll}
\toprule
$X$ & $p$ & & degree $1,2,\dots,10$\\
\midrule
$X_1(44)$ & $3$ & points & $0,0,0,0,60,160,240,920,2260,5854$\\
          &     & orbits & $0,0,0,0,6,16,24,92,226,590$\\
$X_1(46)$ & $3$ & points & $0,0,0,55,44,55,264,781,1958,6292$\\
          &     & orbits & $0,0,0,5,4,5,24,71,178,572$\\
$X_1(48)$ & $5$ & points & $0,0,16,64,656,2712,10784,48992,217520,977528$\\
          &     & orbits & $0,0,2,8,82,342,1348,6172,27190,122318$\\
$X_1(56)$ & $3$ & points & $0,0,0,0,72,48,324,588,2112,6300$\\
          &     & orbits & $0,0,0,0,6,4,27,54,176,530$\\
\bottomrule
\end{tabular}
\medskip
\caption{Non-cuspidal closed points of $X_{\F_p}$ of degree at most $10$, and the numbers of their orbits under
the diamond operators.}
\label{table:sv-counts}
\end{table}

\subsection{The curve \texorpdfstring{$X_1(44)$}{X1(44)}}\label{subsec:sv-44}

Over nonic fields, $\torz{44}$ is excluded in \cite[Proposition 6.8]{N69}, and we reuse the computations made
there. The new reductions in degree $10$ are treated with the canonical ring of $X_1(44)_{\F_3}$.

\begin{lemma}\label{lem:sv-44}
Let $D'$ be an effective divisor on $X_1(44)_{\F_3}$.
\begin{itemize}
\item[a)] If $D'$ is a closed point of degree $5$, or the sum of two (possibly equal) closed points of degree $5$,
      then $A_5D'$ is not principal.
\item[b)] If $D'$ is a closed point of degree $10$, then $A_5D'$ or $A_7D'$ is not principal.
\end{itemize}
\end{lemma}

\begin{proof}
As $A_q$ commutes with the diamond operators, we may take a closed point $D'$ of degree $5$ or $10$ among the
$6$ and $590$ representatives of the diamond orbits of \Cref{table:sv-counts}, and for a sum of two closed points
of degree $5$ we may take the first one among the $6$ representatives and the second one among all the $60$ closed
points of degree $5$. This gives $6+590+360=956$ divisors $D'$. Write $A_qD'=T-U$ with $T=T_qD'$ and
$U=D'+q\dm qD'$. We \gitlink{continuation_20261031a/C44/new_finite_jets.m}{compute} $T$ from the $q+1$ isogenies
of degree $q$ of the elliptic curves of the points in the support of $D'$, including the residue degrees, and $U$ by
multiplying the point of order $44$ by $q$, both on the moduli model. Both are effective, of degree $30$ or $60$ for
$q=5$ and of degree $80$ for $q=7$.

Let $K_X$ be a canonical divisor of $X=X_1(44)_{\F_3}$. We use the canonical model of $X$, of genus $36$ and degree
$70$ in $\PP^{35}$, and the multiplication map $R_2\times R_2\to R_4$, where $R_i=H^0(X,iK_X)$, $\dim R_2=105$ and
$\dim R_4=245$,
which were computed in the proof of \cite[Proposition 6.8]{N69} as the canonical embedding of a plane model of
degree $19$. From the plane model we also obtain the local parameters at the points in the support of $U$. We
\gitlink{continuation_20261031a/C44/new_matrix_sieve.m}{check} with \Cref{lem:mult}, with
$\mathcal L=\mathcal M=\mathcal O(2K_X)$ and non-zero sections $F,H\in H^0(X,2K_X-T)$, that the linear map of \Cref{lem:mult} has rank
$105=\dim R_2$, and hence $\ell(T-U)=0$, for $q=5$ for $954$ of the $956$ divisors. The remaining $2$ divisors are
closed points of degree $10$, and for them we \gitlink{continuation_20261031a/C44/q7_matrix_sieve.m}{check} in
the same way that $\ell(T-U)=0$ for $q=7$.
\end{proof}

\begin{proposition}\label{prop:44}
The group $\torz{44}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(44)$, and let $D$ be the trace divisor of a point of order $44$ over a decic field. We have
$\rk J_1(44)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ} and $\gon_\Q X=15$ \cite[Theorem D]{Varivoda26}, so by
\Cref{prop:main}~a) with $p=3$ the reduction of $D$ modulo $3$ is $D'+C'$ with $D'\neq0$. By
\Cref{table:sv-counts}, $D'$ is a closed point of degree $5\leq\deg D'\leq10$ or the sum of two closed points of
degree $5$. By \Cref{prop:tools}~d) we have $[A_q(D)]=0$, and hence $[A_q(D')]=-[A_q(C')]$, for every prime
$q\nmid 66$.

We \gitlink{continuation_20261031a/C44/cusp_audit.py}{compute} that the Galois orbits of cusps of $X$ over $\Q$
have degrees $1^{15},2^5,5,10^2$, and that the closed cusps of $X_{\F_3}$ have degrees $1^{15},2^5,5^3,10$. So
every closed cusp of $X_{\F_3}$ of degree at most $4$ is the reduction of a rational cuspidal divisor of the same
degree, and if $\deg C'\leq4$, then $A_qC'=0$ for every prime $q\nmid 66$. As $5\equiv3^8\pmod{44}$,
\Cref{lem:cuspHecke} also gives $A_5C'=0$ for every $C'$.

Suppose first that $\deg D'\in\{6,7,8\}$. Then $\deg C'\leq4$, and in the proof of \cite[Proposition 6.8]{N69} it
is computed that for every closed point $D'$ of $X_{\F_3}$ of degree $6$, $7$ or $8$ one of the classes
$[A_q(D')]$, $q\in\{5,7,13,17,19\}$, is non-zero, which is a contradiction. Suppose now that $\deg D'=9$. Then
$C'$ is a closed cusp of degree $1$, so $A_5D'$ is principal, and this is excluded in the proof of
\cite[Proposition 6.8]{N69}, where it is shown that $\ell(T_5P-P-5\dm5P)=0$ for all the closed points $P$ of degree
$9$ of $X_{\F_3}$. Finally, if $D'$ is a closed point of degree $5$, then $A_5D'$ is principal as $A_5C'=0$, and if
$\deg D'=10$, then $C'=0$ and $A_qD'$ is principal for every $q\nmid 66$. Both are impossible by
\Cref{lem:sv-44}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(46)$}{X1(46)}}\label{subsec:sv-46}

Over nonic fields, $\torz{46}$ is excluded in \cite[Proposition 6.7]{N69}, and we reuse the computations made
there. Let $\pi:X_1(46)\to X_1(23)$ be the map $(E,P)\mapsto(E,2P)$, which has degree $3$ and commutes with the
diamond operators. The group $J_1(23)(\Q)\simeq\torz{408991}$ is generated by rational cuspidal divisor classes
\cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and its reduction $G$ has index $23$ in
$J_1(23)(\F_3)\simeq\torz{9406793}$ \cite[proof of Proposition 6.7]{N69}. Let $y_0$ be a rational cusp of
$X_1(23)$.

\begin{lemma}\label{lem:sv-46}
Let $D'$ be an effective divisor of degree $10$ on $X_1(46)_{\F_3}$ with non-cuspidal support, of type $[10]$,
$[6,4]$ or $[5,5]$. Then $[\pi_*D'-10\overline{y_0}]\notin G$, or $A_5D'$ is not principal.
\end{lemma}

\begin{proof}
Both conditions are invariant under the diamond operators, as these commute with $\pi$ and $A_5$, and the
diamond operators of $X_1(23)$ preserve $G$ and map $\overline{y_0}$ to reductions of rational cusps, whose
differences have classes in $G$. Taking a representative of each diamond orbit, and for the types $[6,4]$ and
$[5,5]$ the first point up to the diamond operators and the second one arbitrary, we obtain by
\Cref{table:sv-counts} $572$ divisors of type $[10]$, $5\cdot55=275$ of type $[6,4]$ and $4\cdot44=176$ of type
$[5,5]$, $1023$ in total. We \gitlink{continuation_20261031a/C46/new_support_filter.m}{compute} that
$[\pi_*D'-10\overline{y_0}]\notin G$ for $552$, $264$ and $170$ of them, respectively. For the remaining $20$,
$11$ and $6$ divisors we \gitlink{computations/d31a_46_parent_exceptional_hecke_common.m}{compute} that
$\ell(A_5D')=0$ on the function field of $X_1(46)_{\F_3}$, which has genus $45$, where $T_5D'$ is computed from
the isogenies of degree $5$ of the elliptic curves of the points in the support of $D'$ on the moduli model,
including the residue degrees.
\end{proof}

\begin{proposition}\label{prop:46}
The group $\torz{46}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor on $X_1(46)$ of a point of order $46$ over a decic field. We have
$\rk J_1(46)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ} and $\gon_\Q X_1(46)=19$ \cite[Theorem D]{Varivoda26}, so by
\Cref{prop:main}~a) with $p=3$ the reduction of $D$ modulo $3$ is $D'+C'$ with $D'\neq0$ of degree $e\geq4$
(\Cref{table:sv-counts}). We \gitlink{continuation_20261031a/C46/cusp_audit.py}{compute} that the Galois orbits
of cusps of $X_1(46)$ over $\Q$ and the closed cusps of $X_1(46)_{\F_3}$ both have degrees $1^{22},11^2$. So $C'$,
which has degree at most $6$, is the reduction of a rational cuspidal divisor, and $A_qC'=0$ for every prime
$q\nmid138$ by \Cref{prop:tools}~c). By \Cref{prop:tools}~d) it follows that $[A_q(D')]=0$ for all these $q$. The
closed cusps of $X_1(23)_{\F_3}$ have degrees $1^{11},11$, so $\pi_*C'$ is the reduction of a rational cuspidal
divisor, and \eqref{eq:pushclass} gives $[\pi_*D'-e\overline{y_0}]\in G$. Note that neither of the two conditions
depends on the degree of $C'$.

By \Cref{table:sv-counts} the type of $D'$ is one of $[4]$, $[5]$, $[6]$, $[7]$, $[8]$, $[9]$, $[4,4]$, $[5,4]$, and
$[10]$, $[6,4]$, $[5,5]$. In the proof of \cite[Proposition 6.7]{N69} it is computed that every divisor $D'$ of one
of the first $8$ types, of which there are $782$ up to the diamond operators, satisfies
$[\pi_*D'-e\overline{y_0}]\notin G$ or $[A_q(D')]\neq0$ for some $q\in\{5,7,11,13,17,19\}$. The last $3$ types are
excluded by \Cref{lem:sv-46}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(48)$}{X1(48)}}\label{subsec:sv-48}

Over nonic fields, $\torz{48}$ is excluded in \cite[Proposition 11.15]{N69}. In degree $10$ we push the trace
divisor forward to $X_1(2,24)$, and use $A_{13}$ together with a description of its action on the cusps.

Let $\pi:X_1(48)\to X_1(2,24)$ be the map $(E,P)\mapsto(E/\dm{24P},T,\overline P)$ of \cite[proof of Proposition
11.15]{N69}, where $T$ is the non-zero point of the kernel of the dual isogeny and $\overline P$ is the image of $P$,
which has order $24$. It has degree $2$ and commutes with the diamond operators. The group
$J_1(2,24)(\Q)\simeq\torz2\times(\torz4)^2\times\torz{120}\times\torz{240}$ is generated by rational cuspidal divisor
classes \cite[Proposition 4.16 and Table 3]{DEHMZ}, and its reduction $H$ has order $921600$ and index $4608$ in
$J_1(2,24)(\F_5)\simeq(\torz2)^2\times(\torz4)^2\times\torz{12}\times\torz{24}\times(\torz{480})^2$
\cite[proofs of Propositions 11.2 and 11.15]{N69}. We fix a rational cusp $c_\ast$ of $X_1(2,24)$, and we write
$\mathcal S_j$ for the set of the classes $[j\overline{c_\ast}-B]$ for the effective cuspidal divisors $B$ of degree
$j$ on $X_1(2,24)_{\F_5}$, as in \eqref{eq:pushclass}. We
\gitlink{continuation_20261031b/C48/d31b_C48_low_class_common.m}{compute} that the images of
$\mathcal S_0,\dots,\mathcal S_7$ in $J_1(2,24)(\F_5)/H$ have $1$, $5$, $23$, $75$, $178$, $378$, $661$ and $1065$
elements.

\begin{lemma}\label{lem:sv-48-cusps}
For every effective cuspidal divisor $C$ on $X_1(48)_{\F_5}$, the divisor $A_{13}C$ is principal.
\end{lemma}

\begin{proof}
It is enough to prove this for a closed cusp $c$. By \Cref{lem:cuspHecke},
$A_{13}c=(\sigma_{13}c-c)+13\dm{13}(\sigma_{13}^{-1}c-c)$. The $56$ geometric cusps of $X_1(48)$ are given by the
pairs $(a,b)\in(\torz{48})^2$ of order $48$ modulo $(a,b)\sim\pm(a+kb,b)$, on which $\sigma_u(a,b)=(ua,b)$ and
$\dm u(a,b)=(ua,u^{-1}b)$. We \gitlink{continuation_20261031b/C48/d31b_C48_independent_cusp_labels.py}{compute}
that the closed cusps of $X_1(48)_{\F_5}$ have degrees $1^{16},2^{12},4^4$, and that $\sigma_{13}$ fixes $28$ of these
$32$ closed cusps, and hence $A_{13}c=0$ for them. The remaining $4$ are the $2$ closed cusps $C_2,C_2'$ of degree $2$
at which $j$ has a pole of order $2$, and the $2$ closed cusps $C_4,C_4'$ of degree $4$ at which $j$ has a pole of
order $1$. Both $\sigma_{13}$ and $\dm{13}$ interchange $C_i$ and $C_i'$ for $i=2,4$, and as
$\sigma_{13}^2=\sigma_{25}=\sigma_5^2$ fixes every closed cusp, we obtain
$$A_{13}C_i=(C_i'-C_i)+13(C_i-C_i')=12(C_i-C_i')=-A_{13}C_i'.$$
Note that this does not depend on the conventions for the diamond operators of \Cref{subsec:hecke}. We
\gitlink{continuation_20261031b/C48/d31b_C48_cusp_corrections_v2.m}{compute} functions $f_2$ and $f_4$ on
$X_1(48)_{\F_5}$ with $\ddiv(f_i)=12(C_i-C_i')$, which proves the claim.
\end{proof}

\begin{lemma}\label{lem:sv-48-sieve}
Let $N\neq0$ be an effective divisor of degree $r\leq10$ on $X_1(48)_{\F_5}$ with non-cuspidal support, such that
$[\pi_*N-r\overline{c_\ast}]\in H+\mathcal S_{10-r}$. If $r=10$, then $A_7N$ is not principal, and if $r<10$, then
$A_{13}N$ is not principal.
\end{lemma}

\begin{proof}
The diamond operators commute with $\pi$, $A_7$ and $A_{13}$, and they act on $X_1(2,24)$ by level automorphisms
defined over $\Q$, which preserve $H$ and the sets $\mathcal S_j$ and map $\overline{c_\ast}$ to reductions of rational
cusps. So both the condition and the conclusion are invariant under the diamond operators. By
\Cref{table:sv-counts} the possible types of $N$ are $[k]$ for $3\leq k\leq10$, $[3,3]$, $[3,4]$, $[3,5]$, $[3,6]$,
$[3,7]$, $[4,4]$, $[4,5]$, $[4,6]$, $[5,5]$, $[3,3,3]$ and $[3,3,4]$.

Suppose first that $N$ is a closed point of degree $9$ or $10$. There are $27190+122318=149508$ representatives of
the diamond orbits of these points. Before computing the classes we use $4$ characters $\chi_f$ as in
\Cref{lem:quadchar}, for functions $f$ on $X_1(2,24)_{\F_5}$ with $\ddiv(f)=2A_f$, which we check to be trivial on
$H$ (the functions are given in \githubbare{continuation_20261031b/C48/inputs/four_characters.m}). If $N$
satisfies the condition, then the values of the $4$ characters at $[\pi_*N-r\overline{c_\ast}]$ are those at an
element of $\mathcal S_{10-r}$. We \gitlink{continuation_20261031b/C48/d31b_C48_character_high_common_v3.m}{compute}
that this holds for $12603$ of the representatives, and we keep $1$ further representative, at which one of the
functions $f$ has a zero or a pole on the support of $\pi_*N$. For these $12604$ representatives we
\gitlink{continuation_20261031b/C48/d31b_C48_high_class_common.m}{compute} the classes, and find that the condition
holds for only $107$ of them, $57$ of degree $10$ and $50$ of degree $9$.

For the other types we take the first point of $N$ up to the diamond operators and the others arbitrary. This
gives $2$, $8$, $82$, $342$, $1348$ and $6172$ divisors of the types $[3],\dots,[8]$, and
\[
\begin{array}{c|ccccccccccc}
\text{type}&[3,3]&[3,4]&[3,5]&[3,6]&[3,7]&[4,4]&[4,5]&[4,6]&[5,5]&[3,3,3]&[3,3,4]\\\hline
\text{divisors}&32&128&1312&5424&21568&512&5248&21696&53792&272&2048
\end{array}
\]
of the other types, $119986$ in total. We \gitlink{continuation_20261031b/C48/d31b_C48_low_class_common.m}{compute}
that the condition holds for only $243$ of them, which form $201$ orbits under the diamond operators:
\[
\begin{array}{c|ccccccccccccc}
\text{type}&[4]&[5]&[6]&[7]&[8]&[3,3]&[3,5]&[3,6]&[3,7]&[4,4]&[4,5]&[4,6]&[5,5]\\\hline
\text{orbits}&4&6&20&24&55&4&10&4&8&16&8&12&30
\end{array}
\]

It remains to treat $107+201=308$ divisors $N$. For the $57+8+12+30=107$ of them of degree $10$ we
\gitlink{continuation_20261031b/C48/d31b_C48_high_hecke_common.m}{compute} that $\ell(A_7N)=0$, and for the other
$201$ we \gitlink{continuation_20261031b/C48/d31b_C48_low_hecke_common.m}{compute} that $\ell(A_{13}N)=0$, on the
function field of $X_1(48)_{\F_5}$, which has genus $37$. Here $T_qN$ is computed from the cyclic isogenies of degree
$q$ of the elliptic curves of the points in the support of $N$ on the moduli model, including the lengths of their
Frobenius orbits and the residue degrees.
\end{proof}

\begin{proposition}\label{prop:48}
The group $\torz{48}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor on $X_1(48)$ of a point of order $48$ over a decic field. We have
$\rk J_1(48)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ} and $\gon_\Q X_1(48)=16$ \cite[Theorem D]{Varivoda26}, so by
\Cref{prop:main}~a) with $p=5$ the reduction of $D$ modulo $5$ is $N+C'$ with $N\neq0$ effective of degree $r$ with
non-cuspidal support, and $C'$ effective and cuspidal of degree $10-r$. By \eqref{eq:pushclass}, with $y_0=c_\ast$ and $G=H$, we have
$[\pi_*N-r\overline{c_\ast}]\in H+\mathcal S_{10-r}$. By \Cref{prop:tools}~d) the classes
$[A_7(D)]$ and $[A_{13}(D)]$ are $0$. If $r=10$, then $C'=0$ and $A_7N$ is principal. If $r<10$, then
$A_{13}N+A_{13}C'$ is principal, and as $A_{13}C'$ is principal by \Cref{lem:sv-48-cusps}, so is $A_{13}N$. Both
contradict \Cref{lem:sv-48-sieve}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(54)$}{X1(54)}}\label{subsec:sv-54}

Over nonic fields, $\torz{54}$ is excluded in \cite[Section 10]{N69}. We write the points of $X_1(54)$ as triples
$(E,P_2,Q)$ with $P_2$ of order $2$ and $Q$ of order $27$, and use the two degeneracy maps
\[
\alpha,\beta:X_1(54)\to Z:=X_1(27),\qquad \alpha(E,P_2,Q)=(E,Q),\qquad \beta(E,P_2,Q)=(E/\dm{P_2},\phi(Q)),
\]
where $\phi:E\to E/\dm{P_2}$ is the quotient isogeny. Both are defined over $\Q$, have degree $3$, map cusps to
cusps and non-cusps to non-cusps, and commute with the diamond operators. We write $\delta=\dm2$ for the diamond
operator of $Z$. At the unique prime above $2$ at which the elliptic curve has good reduction, the reductions of the
push-forwards of the trace divisor under $\alpha$ and $\beta$ have the same non-cuspidal part, and their cuspidal
parts are related by $\delta$. We combine this with Riemann-Roch computations on $Z_{\F_2}$ and with class
computations on $Z_{\F_5}$.

\begin{lemma}\label{lem:sv-54-gon}
We have $\gon_\Q X_1(54)\geq12$.
\end{lemma}

\begin{proof}
The curve $X_1(54)$ has genus $52$ and $i(54)=972$, so Abramovich's bound gives
$\gon_\Q X_1(54)\geq\gon_\C X_1(54)\geq\tfrac{325}{2^{15}}\cdot972>9.6$. Let $W_{54}=X_1(54)/\dm{17}$, where
$\dm{17}$ has order $3$ in $\Delta(54)$, as $17^3\equiv-1\pmod{54}$. We
\gitlink{computations/d31a_54_parent_gonality_controls.py}{compute} from the action of $\PSL_2(\Z)$ on the cosets
that the group of $W_{54}$ has index $324$ in $\PSL_2(\Z)$, no elliptic points and $36$ cusps, so $W_{54}$ has genus
$1+324/12-36/2=10$. Suppose that there is a function $f$ on $X_1(54)$ over $\Q$ of degree
$n\in\{10,11\}$. As $[\Q(X_1(54)):\Q(W_{54})]=3$ is prime, either $f\in\Q(W_{54})$, in which case $3\mid n$, or
$\Q(X_1(54))=\Q(W_{54})(f)$, in which case the Castelnuovo-Severi inequality \cite[Theorem 3.11.3]{stichtenoth}
gives $52\leq3\cdot10+(3-1)(n-1)\leq50$. Both are impossible.
\end{proof}

\begin{lemma}\label{lem:sv-54-good2}
Let $E$ be an elliptic curve over a number field $K$ of degree $10$ with a point of order $54$. Then $E$ has good
reduction at some prime of $K$ above $2$. Every such prime is unramified and has residue degree between $6$ and $10$,
and the reduction of $E$ at it is ordinary.
\end{lemma}

\begin{proof}
This is \cite[Lemma 10.2]{N69} for number fields of degree $d\in\{7,8,9\}$, and its proof applies verbatim to
$d=10$. It uses only that $J_1(54)(\Q)$ is finite of odd order \cite[Theorem 3.1(2), Corollary 4.14 and
Table 2]{DEHMZ}, that $\gon_\Q X_1(54)>d$, which holds for $d=10$ by
\Cref{lem:sv-54-gon}, that $Z_{\F_2}$ has no non-cuspidal closed points of degree at most $5$, and that the
ramification index $e$ and the residue degree $f\geq6$ of a prime above $2$ of good reduction satisfy $ef\leq d$,
which forces $e=1$ also for $d=10$. The last step of that proof, which shows that the reduction is ordinary, is the case
of \Cref{lem:sw-twoisog}~a) in which the isogeny of degree $2$ is the quotient by the subgroup generated by the
$K$-rational point of order $2$, as the prime is unramified over $2$.
\end{proof}

\begin{lemma}\label{lem:sv-54-Z}
\begin{itemize}
\item[a)] The group $J_Z(\Q)\simeq(\torz3)^2\times\torz{52497}$ is generated by rational cuspidal divisor classes.
      Reduction modulo $2$ is an isomorphism $J_Z(\Q)\to J_Z(\F_2)$, and reduction modulo $5$ is injective on
      $J_Z(\Q)$.
\item[b)] The Galois orbits of cusps of $Z$ over $\Q$ have degrees $1^9,2^3,6,9$, and each of them reduces modulo
      $2$ and modulo $5$ to a single closed cusp of the same degree. The valuations of the functions $b$ and
      $b^4/\Delta$, where $\Delta$ is the discriminant of the Tate normal form $E(b,c)$ of \eqref{eq:tate}, are
      different at the $14$ orbits, and they are the same at the corresponding closed cusps of $Z_{\F_2}$ and
      $Z_{\F_5}$.
\item[c)] The curve $Z_{\F_2}$ has no non-cuspidal closed points of degree at most $5$. The non-cuspidal closed
      points of $Z_{\F_2}$ of degree $6$, $7$, $8$, $9$ and $10$ at which the elliptic curve is ordinary number $9$,
      $9$, $18$, $90$ and $99$, and they form $1$, $1$, $2$, $10$ and $11$ orbits under the diamond operators.
\end{itemize}
\end{lemma}

\begin{proof}
a) The first statement is \cite[Theorem 3.1(2), Theorem 4.13, Corollary 4.14 and Table 2]{DEHMZ}, the statement on
the reduction modulo $2$ is shown in \cite[Section 10]{N69} (the paragraph after Lemma 10.2), and reduction modulo $5$
is injective by Katz's result.

b) The cusps are defined over subfields of $\Q(\zeta_{27})$, and both $2$ and $5$ generate $(\torz{27})^\times$, so
each Galois orbit stays irreducible modulo $2$ and modulo $5$. The functions $b$ and $b^4/\Delta$ are units on
$Y_1(27)$ over $\Z[\tfrac1{27}]$, so their valuations at the cusps do not change under reduction. They are used in
\cite[Section 10]{N69} (the paragraph after Lemma 10.2) to match the closed cusps modulo $2$ and modulo $5$, and we
\gitlink{continuation_20261031b/C54/d31b_C54_dyadic_rigidity_v2.m}{compute} the degrees of the orbits and that these
valuations distinguish them.

c) The first statement is in the proof of \cite[Lemma 10.2]{N69}, and we
\gitlink{continuation_20261031b/C54/d31b_C54_dyadic_rigidity_v2.m}{compute} the second one. Note that an
elliptic curve over a finite field of characteristic $2$ is ordinary if and only if its $j$-invariant is non-zero.
\end{proof}

The following lemma describes the reductions modulo $2$. By the reduction of a divisor on $Z$ modulo $2$ we mean its
reduction on the smooth model of $Z$ over $\Z_{(2)}$.

\begin{lemma}\label{lem:sv-54-shape}
Let $K$ be a number field of degree $10$, and let $E/K$ be an elliptic curve with points $P_2,Q\in E(K)$ of orders
$2$ and $27$. Suppose that $E$ has good ordinary reduction at a prime $\mathfrak p$ of $K$ above $2$, that $P_2$
reduces to $0$ modulo $\mathfrak p$, and that $E$ has bad reduction at all the other primes of $K$ above $2$. Let $D$
be the trace divisor of $x=(E,P_2,Q)$ on $X_1(54)$, and put $D_0=\alpha_*D$ and $D_1=\beta_*D$. Then the residue
degree $f$ of $\mathfrak p$ satisfies $6\leq f\leq10$, and there are a non-cuspidal closed point $N$ of $Z_{\F_2}$ of
degree $f$ and effective rational cuspidal divisors $C_a$ and $C_e$ on $Z$ with $\deg C_a+\deg C_e=10-f$, such that
the reductions of $D_0$ and $D_1$ modulo $2$ are
\[
\overline{D_0}=N+\overline{C_a}+\overline{C_e},\qquad \overline{D_1}=N+\overline{C_a}+\delta\overline{C_e},
\]
and such that $D_1+C_e\sim D_0+\delta C_e$.
\end{lemma}

\begin{proof}
The divisors $D_0$ and $D_1$ are the trace divisors of the points $\alpha(x)$ and $\beta(x)$ of $Y_1(27)(K)$. For a
prime $\mathfrak q$ of $K$ above $2$ let $y_{\mathfrak q}$ and $y'_{\mathfrak q}$ be the closed points of $Z_{\F_2}$ given
by the reductions of $\alpha(x)$ and $\beta(x)$ modulo $\mathfrak q$, and let $e_{\mathfrak q}$ and $f_{\mathfrak q}$ be
the ramification index and the residue degree of $\mathfrak q$. By \Cref{subsec:trace}, $\overline{D_0}$ is the sum of
$e_{\mathfrak q}f_{\mathfrak q}/\deg(y_{\mathfrak q})\cdot y_{\mathfrak q}$ over these primes, and similarly for
$\overline{D_1}$, with $\deg(y'_{\mathfrak q})=\deg(y_{\mathfrak q})$ in all the cases below.

At $\mathfrak p$ the point $Q$, of odd order, reduces to a point of order $27$, so $y_{\mathfrak p}$ is non-cuspidal.
By \Cref{lem:sv-54-Z}~c) we have $\deg y_{\mathfrak p}\geq6$, and as $\deg y_{\mathfrak p}$ divides $f$ and
$e_{\mathfrak p}f\leq10$, it follows that $\deg y_{\mathfrak p}=f$ and $e_{\mathfrak p}=1$. As the reduction is
ordinary and $P_2$ reduces to $0$, the subgroup generated by $P_2$ is the generic fibre of the connected subgroup scheme
of order $2$ of the $2$-torsion of the N\'eron model of $E$ at $\mathfrak p$. Hence $\phi$ reduces to an isogeny of
degree $2$ with connected kernel, which is the Frobenius isogeny of the reduction of $E$, and the reduction of
$\beta(x)$ is the image of the reduction of $\alpha(x)$ under the $2$-power Frobenius. It follows that
$y'_{\mathfrak p}=y_{\mathfrak p}=:N$, with coefficient $1$ in both $\overline{D_0}$ and $\overline{D_1}$.

Let $\mathfrak q\neq\mathfrak p$ be a prime above $2$. By \Cref{lem:additive}, applied to the point $Q$ of odd order,
$E$ has multiplicative reduction at $\mathfrak q$, so $y_{\mathfrak q}$ and $y'_{\mathfrak q}$ are cusps. Over the
completion of the maximal unramified extension of $K_{\mathfrak q}$, the curve $E$ is a Tate curve
$\mathbb G_m/t^\Z$. Its subgroups of order $2$ are $\mu_2$ and the $2$ subgroups generated by $\pm t^{1/2}$, and the
computation in the proof of \Cref{lem:cuspHecke}, with $q=2$, which is prime to $27$, shows the following. If $P_2=-1$,
then the cusp to which $\beta(x)$ reduces is $\sigma_2(c)$, where $c$ is the cusp to which $\alpha(x)$ reduces, and
otherwise it is $\dm2\sigma_2^{-1}(c)$. As $\sigma_2$ acts on the reductions of the cusps as the Frobenius, we get
$y'_{\mathfrak q}=y_{\mathfrak q}$ in the first case and $y'_{\mathfrak q}=\delta y_{\mathfrak q}$ in the second one.
Let $\overline{C_a}$ and $\overline{C_e}$ be the sums of the contributions of the primes of the first and of the second
kind to $\overline{D_0}$. By \Cref{lem:sv-54-Z}~b) every closed cusp of $Z_{\F_2}$ is the reduction of a rational
cuspidal divisor of the same degree, so $\overline{C_a}$ and $\overline{C_e}$ are the reductions of effective rational
cuspidal divisors $C_a$ and $C_e$, and the reductions of $D_0$ and $D_1$ are as claimed.

Finally, the classes $[D_1-D_0]$ and $[\delta C_e-C_e]$ lie in $J_Z(\Q)$ and have the same reduction modulo $2$, so
they are equal by \Cref{lem:sv-54-Z}~a).
\end{proof}

\begin{lemma}\label{lem:sv-54-rigid}
Let $K$ be a number field of degree $10$, let $E/K$ be an elliptic curve with points $P_2,Q\in E(K)$ of orders $2$ and
$27$, let $D$ be the trace divisor of $(E,P_2,Q)$ on $X_1(54)$, and put $D_0=\alpha_*D$ and $D_1=\beta_*D$. Then
$D_0\neq D_1$.
\end{lemma}

\begin{proof}
As $E(K)$ has a point of order $54$, \Cref{lem:CM} shows that $E$ has no complex multiplication. Suppose
that $D_0=D_1$, and let $S$ be the support of $D_0$, a set of at most $10$ geometric points of $Z$. Consider the
directed graph with vertex set $S$ and an edge from $\alpha(x^\sigma)$ to $\beta(x^\sigma)$ for every embedding
$\sigma$ of $K$ into $\Qbar$, where $x=(E,P_2,Q)$. As $D_0=D_1$, every vertex has as many incoming as outgoing edges,
so the graph contains a directed cycle $s_1\to s_2\to\dots\to s_r\to s_1$ with $r\leq10$ distinct vertices. Every edge
$s_i\to s_{i+1}$ comes with an isogeny of degree $2$ between elliptic curves representing $s_i$ and $s_{i+1}$ which
maps the point of order $27$ of the first to that of the second, up to sign. Composing these isogenies and an
isomorphism, we obtain an endomorphism $\psi$ of degree $2^r$ of an elliptic curve $E_1$ isogenous to $E^\sigma$ for
some $\sigma$, and a point $Q_1\in E_1$ of order $27$ with $\psi(Q_1)=\pm Q_1$. As $E_1$ has no complex
multiplication, $\psi=\pm2^{r/2}$, so $r$ is even and $2^{r/2}\equiv\pm1\pmod{27}$. But $2$ has order $18$ modulo
$27$ and $2^9\equiv-1\pmod{27}$, so $r\geq18$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:sv-54-dyadic}
Let $c_\ast$ be a rational cusp of $Z$, and let $\mathcal N$ be a set of representatives of the $25$ diamond orbits of
the ordinary non-cuspidal closed points of $Z_{\F_2}$ of degree between $6$ and $10$ (\Cref{lem:sv-54-Z}~c)). Let
$\mathcal T$ be the set of the triples $(N,C_a',C_e')$ with $N\in\mathcal N$ and $C_a'$, $C_e'$ effective cuspidal
divisors on $Z_{\F_2}$ with $\deg N+\deg C_a'+\deg C_e'=10$, such that
\[
\ell(N+C_a'+C_e'+\delta C_e')\geq2,
\]
and let $\mathcal P\subseteq J_Z(\Q)^2$ be the set of the pairs whose reductions modulo $2$ are
$\bigl([N+C_a'+C_e'-10\overline{c_\ast}],[N+C_a'+\delta C_e'-10\overline{c_\ast}]\bigr)$ for
$(N,C_a',C_e')\in\mathcal T$. Then $\mathcal P$ has $4103$ elements, and their first coordinates take $800$ values.
\end{lemma}

\begin{proof}
As $\deg C_a'+\deg C_e'\leq4$, the divisors $C_a'$ and $C_e'$ are supported on the $12$ closed cusps of degree $1$ and
$2$ (\Cref{lem:sv-54-Z}~b)). This gives $8825$ triples $(N,C_a',C_e')$ without the condition on $\ell$, and we
\gitlink{continuation_20261031b/C54/d31b_C54_dyadic_rigidity_v2.m}{compute} that $\ell(N+C_a'+C_e'+\delta C_e')=1$
for $4721$ of them. The remaining $4104$ triples form $\mathcal T$, and we compute that they give $4103$ distinct pairs
of classes in $J_Z(\F_2)$, with $800$ distinct first coordinates. By \Cref{lem:sv-54-Z}~a) these pairs are the
reductions of a unique set of pairs in $J_Z(\Q)^2$.
\end{proof}

\begin{lemma}\label{lem:sv-54-five}
Let $c_\ast$ and $\mathcal P$ be as in \Cref{lem:sv-54-dyadic}, and write $\overline\xi$ for the reduction modulo $5$ of
$\xi\in J_Z(\Q)$. There are no $(\xi,\eta)\in\mathcal P$, no non-zero effective divisor $L$ on $X_1(54)_{\F_5}$ with
non-cuspidal support and no effective cuspidal divisors $B_0,B_1$ on $Z_{\F_5}$ of degree $10-\deg L$ such that
\[
[\alpha_*L+B_0-10\overline{c_\ast}]=\overline\xi\qquad\text{and}\qquad[\beta_*L+B_1-10\overline{c_\ast}]=\overline\eta.
\]
\end{lemma}

\begin{proof}
For each of the $800$ first coordinates $\xi$ we construct a divisor on $Z_{\F_5}$ in the class
$10\overline{c_\ast}+\overline\xi$ from the expression of $\xi$ in terms of the classes of rational cuspidal divisors
(\Cref{lem:sv-54-Z}~a)), using the identification of the cusps of \Cref{lem:sv-54-Z}~b), and we
\gitlink{continuation_20261031b/C54/d31b_C54_transport_800_resume.m}{compute} its Riemann-Roch space. Only $724$ of
these $800$ spaces are non-zero. We \gitlink{continuation_20261031b/C54/d31b_C54_enumerate_all_class_members.m}{list}
all the effective divisors in these $724$ classes: $217$ of them are cuspidal, and $1067$ have a non-cuspidal part.
If $(\xi,\eta)$, $L$, $B_0$ and $B_1$ are as in the statement, then $B=\alpha_*L+B_0$ is an effective divisor in the
class of $10\overline{c_\ast}+\overline\xi$. As $L\neq0$ and $\alpha$ maps cusps to cusps and non-cusps to
non-cusps, $B$ is one of the $1067$ divisors and $\alpha_*L$ is its non-cuspidal part. These $1067$ divisors involve
$192$ distinct non-cuspidal closed points of $Z_{\F_5}$.

Above a non-cuspidal closed point $y$ of $Z_{\F_5}$ of degree $k$, the closed points of $X_1(54)_{\F_5}$ correspond
to the Frobenius orbits of the subgroups of order $2$ of the elliptic curve of $y$, and hence to the irreducible
factors of its $2$-division polynomial over $\F_{5^k}$. A factor of degree $e$ gives a closed point of degree $ke$
whose push-forward under $\alpha$ is $ey$. So if $y$ occurs with multiplicity $m$ in $\alpha_*L$, then the points of
$L$ above $y$ correspond to factors of degrees $e_i$ with multiplicities $n_i$ such that $\sum_ie_in_i=m$. We
\gitlink{continuation_20261031b/C54/d31b_C54_member_two_isogenies_all.py}{compute} that there are $361$ closed points
of $X_1(54)_{\F_5}$ above the $192$ points, that their images under $\beta$ are $334$ distinct closed points, and that
there are only $147$ pairs $(B,L)$ of one of the $1067$ divisors $B$ and an effective divisor $L$ on
$X_1(54)_{\F_5}$ such that $\alpha_*L$ is the non-cuspidal part of $B$: for $59$ of them $L$ has degree $10$, and
for $88$ of them degree $9$. For each of these pairs we
\gitlink{continuation_20261031b/C54/d31b_C54_member_all_classes.m}{compute} the class
$[\beta_*L+B_1-10\overline{c_\ast}]$ for every effective cuspidal divisor $B_1$ of degree $10-\deg L$ on $Z_{\F_5}$,
and find that it is never equal to $\overline\eta$ for a pair $(\xi,\eta)\in\mathcal P$ with
$\overline\xi=[B-10\overline{c_\ast}]$.
\end{proof}

\begin{proposition}\label{prop:54}
The group $\torz{54}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, and let $E/K$ be an elliptic curve over a decic field with a point of order $54$. Then
$E(K)$ contains points $P_2$ and $Q$ of orders $2$ and $27$. By \Cref{lem:sv-54-good2}, $E$ has good ordinary
reduction at a prime $\mathfrak p$ of $K$ above $2$, of residue degree at least $6$, and as two such primes would
have residue degrees adding up to more than $10$, $\mathfrak p$ is the only prime above $2$ at which $E$ has good
reduction.

Suppose that $P_2$ does not reduce to $0$ modulo $\mathfrak p$. Then $\phi:E\to E'=E/\dm{P_2}$ reduces to a
separable isogeny, and as the multiplication by $2$ on the ordinary reduction of $E$ has inseparable degree $2$, the
dual isogeny $\widehat\phi$ reduces to an inseparable one. The kernel of $\widehat\phi$ is $\phi(E[2])$, whose
non-zero point $R$ is $K$-rational, so $R$ reduces to $0$ modulo $\mathfrak p$. As $E'$ is isogenous to $E$, it has
the same reduction types, and $(E',R,\phi(Q))$ is again a point of $X_1(54)$ over $K$. So, replacing $E$ by $E'$ if
necessary, we may assume that $P_2$ reduces to $0$ modulo $\mathfrak p$. Let $D$ be the trace divisor of
$x=(E,P_2,Q)$ on $X_1(54)$, and put $D_0=\alpha_*D$ and $D_1=\beta_*D$. By \Cref{lem:sv-54-shape} the reductions of
$D_0$ and $D_1$ modulo $2$ are $N+\overline{C_a}+\overline{C_e}$ and $N+\overline{C_a}+\delta\overline{C_e}$, and
$D_1+C_e\sim D_0+\delta C_e$. Replacing $Q$ by $aQ$ for a suitable $a\in(\torz{27})^\times$, which replaces $x$, $D$,
$D_0$, $D_1$, $N$, $C_a$ and $C_e$ by their images under $\dm a$, we may assume that $N\in\mathcal N$.

Suppose first that $\ell(N+\overline{C_a}+\overline{C_e}+\delta\overline{C_e})=1$ on $Z_{\F_2}$. The divisors
$D_1+C_e$ and $D_0+\delta C_e$ are effective, linearly equivalent, and both reduce modulo $2$ to
$N+\overline{C_a}+\overline{C_e}+\delta\overline{C_e}$. As $Z$ has good reduction at $2$, semicontinuity gives
$\ell(D_0+\delta C_e)\leq1$ over $\Q$, so $D_1+C_e=D_0+\delta C_e$. Comparing the non-cuspidal parts we get
$D_1=D_0$, which contradicts \Cref{lem:sv-54-rigid}.

Hence $(N,\overline{C_a},\overline{C_e})$ lies in the set $\mathcal T$ of \Cref{lem:sv-54-dyadic}, and the pair
$(\xi,\eta)=([D_0-10c_\ast],[D_1-10c_\ast])\in J_Z(\Q)^2$ lies in $\mathcal P$, as its reduction modulo $2$ is the
pair of classes of this triple. Now we reduce modulo $5$. As $J_1(54)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}, by
\Cref{lem:sv-54-gon} and \Cref{prop:main}~a) with $p=5$,
the reduction of $D$ modulo $5$ is $L+\overline C$, where $L\neq0$ is effective with non-cuspidal support and
$\overline C$ is effective and cuspidal. As $\alpha$ and $\beta$ map cusps to cusps and non-cusps to non-cusps, the
reductions of $D_0$ and $D_1$ modulo $5$ are $\alpha_*L+\alpha_*\overline C$ and $\beta_*L+\beta_*\overline C$, whose
classes relative to $10\overline{c_\ast}$ are $\overline\xi$ and $\overline\eta$. This contradicts
\Cref{lem:sv-54-five}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(56)$}{X1(56)}}\label{subsec:sv-56}

The group $\tg{2}{28}$ occurs over a decic field (\Cref{prop:2x28-2x30}), so we cannot exclude $\torz{56}$ by
\Cref{lem:isogeny}. We first sieve the reductions modulo $3$ with push-forwards to $X_1(2,28)$ and $X_1(28)$, and
treat the few remaining cases with Riemann-Roch computations on an explicit model of $X_1(56)$ as a double cover of
$X_1(2,28)$.

As in \cite[Section 11]{N69}, the curve $X_1(2,28)$ parametrizes triples $(E,P,Q)$ with $P$ of order $2$ and $Q$ of
order $28$ such that $P\notin\dm Q$, and its universal elliptic curve $\mathcal E$ has the model
\begin{equation}\label{eq:sv-56-model}
y^2=x^3+cx^2+b(1-b-c)x,\qquad P=(0,0),\qquad Q=(b,b).
\end{equation}
The functions $b$, $b(1-b-c)$ and $c^2-4b(1-b-c)$ are units on $Y_1(2,28)$ over $\Z[\tfrac1{56}]$
\cite[Section 11]{N69}. The maps
\begin{equation}\label{eq:sv-56-aut}
(E,P,Q)\longmapsto(E,P+14\beta Q,\gamma P+aQ),\qquad \beta,\gamma\in\{0,1\},\ a\in(\torz{28})^\times,
\end{equation}
taken modulo $-1$, form a group of $24$ level automorphisms of $X_1(2,28)$, which commute with $T_q$ for odd primes
$q\nmid 28$ and with the diamond operators \cite[Section 11]{N69}. Let
\[
\pi:X_1(56)\to X_1(2,28),\qquad (E,R)\longmapsto(E/\dm{28R},P_2,\phi(R)),
\]
where $\phi:E\to E/\dm{28R}$ is the quotient isogeny and $P_2$ is the non-zero point of the kernel of its dual
$\widehat\phi$. The point $\phi(R)$ has order $28$, and $P_2\neq14\phi(R)$, as
$\widehat\phi(14\phi(R))=28R\neq0$. The map $\pi$ has degree $2$, and it maps the diamond operator $\dm a$ of
$X_1(56)$ to the automorphism \eqref{eq:sv-56-aut} with $\beta=\gamma=0$ and the same $a$. Let
$\rho_1,\dots,\rho_4:X_1(2,28)\to X_1(28)$ be the $4$ maps of \cite[Section 11]{N69}, which keep $Q$ or $P+Q$, or
divide $E$ by $\dm P$ or by $\dm{P+14Q}$ and keep the image of $Q$.

By \cite[Theorem 3.1(2) and (3)]{DEHMZ} the groups $J_1(56)(\Q)$ and $J_1(2,28)(\Q)$ are finite.
The curve $X_1(56)$ has genus $61$ and $i(56)=1152$, so $\gon_\Q X_1(56)\geq\gon_\C X_1(56)\geq
\tfrac{325}{2^{15}}\cdot1152>11.4$ by Abramovich's bound, and $X_1(2,28)$ has genus $25$ and
$\gon_\Q X_1(2,28)\geq12$ \cite[Table 1]{NV}. The group $J_1(28)(\Q)\simeq\torz2\times\torz4\times\torz{12}\times
\torz{936}$ is generated by rational cuspidal divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and Table
2]{DEHMZ}, and its reduction $G_{28}$ has index $4$ in $J_1(28)(\F_3)\simeq(\torz4)^2\times\torz{24}\times\torz{936}$
\cite[Section 11.2]{N69} (see also \githubbare{computations/d31a_C56_target28_setup.m}). We fix a rational cusp
$z_\ast$ of $X_1(28)$, and we write $\mathcal S_j\subseteq J_1(28)(\F_3)$ for the sets of \eqref{eq:pushclass}
with $y_0=z_\ast$. The closed cusps of $X_1(2,28)_{\F_3}$ have degrees $1^{12},2^6,3^4,6^2$, those of degree $1$
and $2$ are reductions of rational cuspidal divisors of the same degree, and for every closed cusp $c$ of degree $3$
the divisor $A_5c$ is one of $17$ explicit divisors \cite[Section 11.2]{N69}. We write $\mathcal A$ for the set of
these $17$ divisors, which contains $0$.

\begin{lemma}\label{lem:sv-56-sieve}
Let $D'\neq0$ be an effective divisor of degree $e\leq10$ on $X_1(56)_{\F_3}$ with non-cuspidal support, and suppose
that
\begin{itemize}
\item[a)] $[(\rho_i\circ\pi)_*D'-e\overline{z_\ast}]\in G_{28}+\mathcal S_{10-e}$ for $i=1,2,3,4$, and
\item[b)] there is an effective cuspidal divisor $C_Y$ of degree $10-e$ on $X_1(2,28)_{\F_3}$ such that
      $A_5(\pi_*D'+C_Y)$ is principal.
\end{itemize}
Then, up to the diamond operators, $D'$ is one of the $11$ divisors of \Cref{table:sv-56}.
\end{lemma}

\begin{table}[H]
\centering
\begin{tabular}{c|c|c}
\toprule
divisors $D'$ & type & label of $\pi_*D'$\\
\midrule
$65$ & $[8]$ & $8$\\
$271$, $327$ & $[10]$ & $14$\\
$491$, $578$ & $[10]$ & $26$\\
$492$, $737$ & $[10]$ & $27$\\
$818$, $837$ & $[5,5]$ & $36$\\
$978$, $1009$ & $[5,5]$ & $41$\\
\bottomrule
\end{tabular}
\medskip
\caption{The divisors $D'$ of \Cref{lem:sv-56-sieve}, and the labels of their push-forwards to
$X_1(2,28)_{\F_3}$ up to the automorphisms \eqref{eq:sv-56-aut}.}
\label{table:sv-56}
\end{table}

\begin{proof}
By \Cref{table:sv-counts} the type of $D'$ is one of $[5],\dots,[10]$ and $[5,5]$. Taking a representative of each
diamond orbit, and for the type $[5,5]$ the first point among the $6$ representatives and the second one among all
the $72$ closed points of degree $5$, we obtain $797+432=1229$ divisors $D'$, which we number as in
\githubbare{continuation_20261031a/C56/fourmap_filter.m}. Condition a) is invariant under the diamond operators, as
in the proof of \Cref{lem:sv-46}. We \gitlink{computations/d31a_C56_fourmap_filter_v4.m}{compute} that a) holds for
only $135$ of the $1229$ divisors: $2$, $6$, $11$, $8$ and $48$ of the types $[6],\dots,[10]$, and $60$ of type
$[5,5]$.

Up to the $24$ automorphisms \eqref{eq:sv-56-aut}, the push-forwards $\pi_*D'$ of these $135$ divisors give $41$
divisors on $X_1(2,28)_{\F_3}$, which we number as in \githubbare{continuation_20261031b/Y228_shared/union_cases.m}.
Condition b) is invariant under these automorphisms, as they commute with $A_5$ and permute the effective cuspidal
divisors of each degree. If $\deg C_Y\leq2$, then $C_Y$ is supported on the closed cusps of degree $1$ and $2$, and
$A_5C_Y=0$. If $3\leq\deg C_Y\leq4$, then $C_Y$ contains at most one closed cusp of degree $3$, and $A_5C_Y\in\mathcal
A$. As $\deg C_Y=10-e$, only $A=0$ occurs if $e\geq8$. We \gitlink{computations/d31b_Y228_A5_common_v5.m}{compute} on
the function field of $X_1(2,28)_{\F_3}$ that $A_5(\pi_*D')+A$ is not principal for all $A\in\mathcal A$ if $e\leq7$,
and for $A=0$ if $e\geq8$, except for the $6$ divisors with labels $8$, $14$, $26$, $27$, $36$ and $41$. These are the push-forwards of $15$ of the $135$ divisors $D'$,
which form the $11$ diamond orbits of \Cref{table:sv-56} (see
\githubbare{continuation_20261031b/C56/d31b_C56_final_source_subset.py}).
\end{proof}

Next we give a model of $X_1(56)$ as a double cover of $X_1(2,28)$.

\begin{lemma}\label{lem:sv-56-cover}
Let $k$ be $\Q$ or $\F_3$, let $b,c$ be the functions of \eqref{eq:sv-56-model} on $X_1(2,28)_k$, and put
$s=c^2-4b(1-b-c)$. Then $k(X_1(56))=k(X_1(2,28))(z)$ with $z^2=b$, and $\pi$ corresponds to this extension. The
point
\[
R=\bigl(2b+c+2z,\ 2z(2b+c+2z)\bigr)
\]
on $E'':y^2=x^3-2cx^2+sx$ has order $56$, and the isogeny $E''\to\mathcal E$, $(x,y)\mapsto\bigl((x+s/x-2c)/4,\
y(1-s/x^2)/8\bigr)$, whose kernel is generated by $(0,0)$, maps $R$ to $Q$. Here $E''=\mathcal E/\dm P$. The map $\pi$
is unramified outside the cusps.
\end{lemma}

\begin{proof}
Write $u=2b+c+2z$. Using $z^2=b$, a direct computation gives $u^2-2cu+s=4bu$, so $u(u^2-2cu+s)=(2zu)^2$ and $R$
lies on $E''$, and $u^2-s=4zu$. Hence the isogeny maps $R$ to the point with coordinates
$(u^2-2cu+s)/(4u)=b$ and $2zu(u^2-s)/(8u^2)=b$, which is $Q$. So $R$ has order $28$ or $56$, and we
\gitlink{computations/d31b_C56_cover_hecke_common_v4.m}{check} that $28R\neq0$ in characteristic $3$, so also in
characteristic $0$. Hence $28R$ is a non-zero point which the isogeny maps to $28Q=0$, so $28R=(0,0)$, and
$E''/\dm{28R}\simeq\mathcal E$, with the kernel of the dual isogeny generated by $P$. So $(E'',R)$ is a point of $X_1(56)$ over $k(X_1(2,28))(z)$ whose image under $\pi$ is the
generic point $(\mathcal E,P,Q)$ of $X_1(2,28)$. As $\pi$ has degree $2$ and $b$ is not a square (its divisor has odd
valuations at $24$ cusps, as we \gitlink{computations/d31b_C56_cover_hecke_common_v4.m}{compute}), this identifies
$k(X_1(56))$ with $k(X_1(2,28))(z)$, and we also check that the genus of this function field over $\F_3$ is $61$.
As $b$ is a unit on $Y_1(2,28)$, the divisor of $b$ is supported on the cusps, so $\pi$ is unramified outside the
cusps.
\end{proof}

\begin{lemma}\label{lem:sv-56-rr}
Let $D'$ be one of the $11$ divisors of \Cref{table:sv-56}, and let $q=11$ if $D'$ has degree $8$ and $q=5$ otherwise.
Then $A_qD'$ is not principal on $X_1(56)_{\F_3}$.
\end{lemma}

\begin{proof}
Let $F_Y$ be the function field of $X_1(2,28)_{\F_3}$, and $L_Y=F_Y(z)$ that of $X_1(56)_{\F_3}$, with $z^2=b$ as
in \Cref{lem:sv-56-cover}. We
\gitlink{computations/d31b_C56_cover_hecke_common_v4.m}{compute} $T_qD'$ from the isogenies of degree $q$ of the
elliptic curves of the points in the support of $D'$ on the moduli model, including the residue degrees, and we locate
the places of $L_Y$ in the support of $G=A_qD'$ using the value of $z$ at the corresponding point of order $56$. Write
$G=\sum n_{\mathfrak Q}\mathfrak Q$. Its support contains no cusp, so $\pi$ is unramified at it by
\Cref{lem:sv-56-cover}. For a place $\mathfrak q$ of $F_Y$ put $a_{\mathfrak q}=\max(\{0\}\cup\{n_{\mathfrak Q}:
\mathfrak Q\mid\mathfrak q\})$ and $H=\sum a_{\mathfrak q}\mathfrak q$. Then $G\leq\pi^*H$. As the divisor
$\pi^*H$ is invariant under $z\mapsto-z$ and the characteristic is not $2$, we have
\[
L(\pi^*H)=L(H)\oplus z\,L(H+R_b),\qquad R_b=\bigl\lfloor\tfrac12\ddiv(b)\bigr\rfloor,
\]
where the spaces on the right are Riemann-Roch spaces on $X_1(2,28)_{\F_3}$. A function $g\in L(\pi^*H)$ lies in
$L(G)$ if and only if at every place $\mathfrak Q\mid\mathfrak q$ with $n_{\mathfrak Q}<a_{\mathfrak q}$ the first
$a_{\mathfrak q}-n_{\mathfrak Q}$ coefficients of the expansion of $t^{a_{\mathfrak q}}g$ vanish, where $t$ is a
local parameter at $\mathfrak Q$, and these are $(a_{\mathfrak q}-n_{\mathfrak Q})\deg\mathfrak Q$ linear conditions
over $\F_3$. We \gitlink{computations/d31b_C56_kummer_RR_direct_v4.m}{compute} bases of $L(H)$ and $L(H+R_b)$, local
parameters at the places in the support of $G$ by Hensel lifting on the plane model, and the matrix of these conditions.
For the $2$ divisors with label $27$ we \gitlink{additions/C56/rr56_common.m}{compute} $T_5D'$ and this matrix in the
same way (see \githubbare{additions/C56/rr56_case492.log} and \githubbare{additions/C56/rr56_case737.log}). The results
are the following:
\[
\begin{array}{c|c|c|c|c|c|c}
\text{label}&q&\deg H&\ell(H)&\ell(H+R_b)&\text{conditions}&\text{rank}\\\hline
14,26,27,36,41&5&60&36&24&120&60\\
8&11&96&72&60&192&132
\end{array}
\]
In all $11$ cases the rank is $\ell(H)+\ell(H+R_b)$, so $L(G)=0$.
\end{proof}

\begin{proposition}\label{prop:56}
The group $\torz{56}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor on $X_1(56)$ of a point $x$ of order $56$ over a decic field. As $\gon_\Q X_1(56)>10$,
\Cref{prop:main}~a) with $p=3$ shows that the reduction of $D$ modulo $3$ is $D'+C'$ with $D'\neq0$ of degree $e$.
Applying \eqref{eq:pushclass} to $(\rho_i\circ\pi)_*D$ shows that $D'$ satisfies condition a) of
\Cref{lem:sv-56-sieve}. By \Cref{prop:tools}~d) on $X_1(2,28)$ the divisor $A_5(\pi_*D)$ is principal, so
$A_5(\pi_*D'+\pi_*C')$ is principal, and $D'$ satisfies condition b) with $C_Y=\pi_*C'$. Replacing $x$ by its image
under a diamond operator, we may assume by \Cref{lem:sv-56-sieve} that $D'$ is one of the divisors of
\Cref{table:sv-56}.

If $D'$ has degree $8$, then $C'$ has degree $2$, and we
\gitlink{continuation_20261031b/C56/d31b_C56_cusp_A11_audit.py}{compute} that $\sigma_{11}$ fixes each of the $27$
closed cusps of degree at most $2$ of $X_1(56)_{\F_3}$, so $A_{11}C'=0$ by \Cref{lem:cuspHecke}. Otherwise $C'=0$.
So by \Cref{prop:tools}~d) on $X_1(56)$ the divisor $A_qD'$ is principal, with $q$ as in \Cref{lem:sv-56-rr}, which
contradicts this lemma.
\end{proof}


\subsection{The curves \texorpdfstring{$X_1(58)$ and $X_1(62)$}{X1(58) and X1(62)}}\label{subsec:sw-58-62}

Over nonic fields the groups $\torz{58}$ and $\torz{62}$ are excluded in \cite[Proposition 6.11]{N69} by pushing
the trace divisor forward to $X_1(29)$, respectively $X_1(31)$, and comparing the classes of the possible reductions
modulo $3$ with the reduction of the Mordell-Weil group. We do the same in degree $10$. The new cases are the closed
points of degree $10$ and, for $X_1(62)$, the sums of two closed points of degree $5$. Some classes survive, and they
are the reductions of known points of $X_1(29)$ and $X_1(31)$.

\begin{lemma}\label{lem:sw-5862-setup}
Let $N\in\{29,31\}$, put $n=2N$ and $Y=X_1(N)$, and let $\pi:X_1(n)\to Y$ be the morphism $(E,P)\mapsto(E,2P)$. Let
$H\subseteq J_Y(\F_3)$ be the reduction of $J_Y(\Q)$.
\begin{enumerate}
\item[a)] We have $\gon_\Q X_1(29)=11$ and $\gon_\Q X_1(31)=12$. The groups
$$J_1(29)(\Q)\simeq\torz4\times\torz4\times\torz{64427244},\qquad J_1(31)(\Q)\simeq\torz{10}\times\torz{1772833370}$$
are generated by the classes of rational cuspidal divisors, and reduction modulo $3$ is injective on them. We have
$$
\begin{gathered}
J_1(29)(\F_3)\simeq(\torz4)^3\times(\torz8)^2\times\torz{386563464},\\
J_1(31)(\F_3)\simeq(\torz2)^2\times\torz{10}\times\torz{3352427902670},
\end{gathered}
$$
in which $H$ has index $2^9\cdot3$, respectively $2^2\cdot31\cdot61$.
\item[b)] The closed cusps of $Y_{\F_3}$ have degrees $1^{N'},N'$, where $N'=(N-1)/2$, and those of degree $1$ are the
reductions of the $N'$ rational cusps of $Y$.
\item[c)] Let $Q$ be a non-cuspidal closed point of $X_1(n)_{\F_3}$ of degree $e\leq10$, and let $P=\pi(Q)$, a closed
point of degree $k$. If $N=29$, then either $k=e\in\{6,\dots,10\}$ and the elliptic curve corresponding to $P$ has a
point of order $2$ over the residue field of $P$, or $k=3$, $e=9$ and $\pi_*Q=3P$. If $N=31$, then the elliptic curve
corresponding to $P$ has a point of order $2$ over the residue field of $P$, and either $k=e\in\{5,\dots,10\}$, or
$k=5$, $e=10$ and $\pi_*Q=2P$.
\end{enumerate}
\end{lemma}

\begin{proof}
The gonalities are \cite[Theorem 4 and Table 1]{DvH}, the Mordell-Weil groups and their generation by rational
cuspidal divisors are \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, and injectivity follows from Katz's
result, as $J_Y(\Q)$ is finite. The groups $J_Y(\F_3)$ and the indices of $H$ are computed in the proof of
\cite[Proposition 6.11]{N69}, with Magma's proven class group algorithm (see
\githubbare{continuation_20261031a/C58/inputs/C58_X129/build_presentation.m} and its analogue for $N=31$). Part b)
holds as $3$ has order $N-1$ modulo $N$ (see \cite[Proposition 6.11]{N69}).

For c), note that the fibre of $\pi$ above a non-cuspidal point $(E,P_N)$ consists of the points $(E,P_N'+T)$, where
$P_N'$ is the unique point of order $N$ with $2P_N'=P_N$ and $T$ runs over $E[2]\setminus\{0\}$. Hence $e=rk$, where $r\in\{1,2,3\}$
is the degree of the irreducible factor of the $2$-division polynomial of the elliptic curve corresponding to $P$ that
belongs to $Q$, and $\pi_*Q=rP$. By \cite[Table 3]{N69}, the curve $X_1(58)_{\F_3}$ has no non-cuspidal closed points of
degree at most $5$, the curve $X_1(62)_{\F_3}$ none of degree at most $4$, and $X_1(29)_{\F_3}$ and $X_1(31)_{\F_3}$ none of
degree at most $2$, respectively $3$. If $r=2$, then the $2$-division polynomial at $P$ is the product of a linear and
a quadratic factor, and the linear factor gives a non-cuspidal closed point of $X_1(n)_{\F_3}$ of degree $k=e/2\leq5$,
so $N=31$ and $k=5$. If $r=3$, then $k\leq 3$, so $N=29$ and $k=3$. In the remaining case $r=1$ and $k=e$. In all the cases
with $N=31$ the $2$-division polynomial at $P$ has a root, which proves c).
\end{proof}

\begin{lemma}\label{lem:sw-58-classes}
Let $Y=X_1(29)$, let $c_0$ be a rational cusp of $Y$, and let $H$ be as in \Cref{lem:sw-5862-setup}. Let $P$ be a
non-cuspidal closed point of $Y_{\F_3}$ of degree $k$, and assume that either $k\in\{6,\dots,10\}$ and the elliptic curve
corresponding to $P$ has a point of order $2$ over the residue field of $P$, or $k=3$. Then
$[P-k\,\overline{c_0}]\notin H$ if $k\geq6$, and $[3P-9\,\overline{c_0}]\notin H$ if $k=3$, except for $21$ closed points $P$ of
degree $10$. These $21$ points are the reductions of the closed points of degree $10$ of $X_1(29)$ in the
$\Delta(29)$-orbits of the points \xpoint{1.29.10.a} and \xpoint{1.29.10.b} of van Hoeij \cite{vanHoeij,x1mn}, and the
elliptic curves corresponding to these two points have no point of order $2$ over their residue fields.
\end{lemma}

\begin{proof}
For $k\leq9$ these are the $14$, $84$, $168$, $476$ and $1582$ tests in degrees $3$, $6$, $7$, $8$ and $9$ of
\cite[Proposition 6.11]{N69}, none of which lies in $H$ (see \githubbare{continuation_20261031a/C58/inputs/C58_X129/classify58.m}).
Note that $H$ is stable under the diamond operators and contains $[\dm a\overline{c_0}-\overline{c_0}]$, so
$[\dm aP-k\,\overline{c_0}]=\dm a[P-k\,\overline{c_0}]+k[\dm a\overline{c_0}-\overline{c_0}]$ lies in $H$ if and only if
$[P-k\,\overline{c_0}]$ does, and it suffices to test one point in each $\Delta(29)$-orbit. We
\gitlink{continuation_20261031a/C58/degree10_filter.m}{compute} that $Y_{\F_3}$ has $5971$ non-cuspidal closed points of
degree $10$, in $430$ orbits under $\Delta(29)$, that the elliptic curve has a point of order $2$ over the residue field
at $4060$ of them, which form $293$ orbits, and that for the representatives of exactly $2$ of these $293$ orbits, of
lengths $7$ and $14$, the class $[P-10\,\overline{c_0}]$ lies in $H$ (see \githubbare{jobs/d31a_C58_class_filter.log}).

The points \xpoint{1.29.10.a} and \xpoint{1.29.10.b} have residue fields $\Q(a)$ with
$$
\begin{aligned}
f_a&=a^{10}-2a^9+2a^8-5a^7+7a^6-4a^5+4a^4-8a^3+5a^2-1,\\
f_b&=a^{10}-5a^9+15a^8-31a^7+47a^6-56a^5+51a^4-37a^3+20a^2-7a+1.
\end{aligned}
$$
We \gitlink{continuation_20261031a/C58/known_lift_binding_job_v3.m}{compute} that $f_a$ and $f_b$ are irreducible modulo
$3$, and that the reductions of the $14$ diamond translates of these two points are the $7$, respectively $14$, points of
the two surviving orbits. We also find that $f_a$ and $f_b$ have the simple roots $11$, respectively $5$, modulo $29$, and at the
corresponding primes of degree $1$ the elliptic curves have good reduction with $29$ points. As reduction is injective
on the torsion of order prime to $29$, these curves have no point of order $2$ over their residue fields.
\end{proof}

\begin{proposition}\label{prop:58}
The group $\torz{58}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $E/K$ have a point $P_{58}$ of order $58$, where $[K:\Q]=10$, let $D$ be the trace divisor of $x=(E,P_{58})$ on
$X_1(58)$, and let $Y$, $\pi$, $H$ be as in \Cref{lem:sw-5862-setup} with $N=29$. Then $D_Y:=\pi_*D$ is the trace divisor
of $\pi(x)=(E,2P_{58})$. By \Cref{lem:sw-5862-setup}~a) and \Cref{prop:main}~a), applied to $Y$ with $p=3$ and $d=10$,
the reduction of $D_Y$ modulo $3$ is not cuspidal. So the reduction of $D$ is $D'+C'$ with $D'\neq0$, and by
\Cref{lem:sw-5862-setup}~c) every non-cuspidal closed point of $X_1(58)_{\F_3}$ of degree at most $10$ has degree at least $6$, so
$D'$ is a single closed point $Q$ of degree $e\in\{6,\dots,10\}$ and $C'$ has degree $10-e\leq4$. The divisor $\pi_*C'$ is
cuspidal of degree at most $4$, so by \Cref{lem:sw-5862-setup}~b) it is supported on the reductions of the rational cusps,
and its class, normalized at a rational cusp $c_0$, lies in $H$. By \Cref{lem:classtest} applied to $D_Y$ we get
$[\pi_*Q-e\,\overline{c_0}]\in H$. By \Cref{lem:sw-5862-setup}~c) the divisor $\pi_*Q$ is a closed point $P$ of degree $e\geq6$ at
which the elliptic curve has a point of order $2$ over the residue field, or $3P$ with $P$ of degree $3$, so by
\Cref{lem:sw-58-classes}, $e=10$, $C'=0$, and $\pi_*Q=\overline B$ for a closed point $B$ of degree $10$ of $Y$ in the
$\Delta(29)$-orbit of one of the points \xpoint{1.29.10.a} and \xpoint{1.29.10.b}.

So $D_Y$ and $B$ have the same reduction, and as $[D_Y-B]\in J_Y(\Q)$ and reduction modulo $3$ is injective on $J_Y(\Q)$,
we get $D_Y\sim B$. As $\gon_\Q Y=11>10$, \Cref{lem:closed}~a) gives $D_Y=B$. Hence $\pi(x)$ is a $K$-rational point of
$Y$ above the closed point $B$, and as $Y$ is a fine moduli space, $E$ is isomorphic over $K$ to a conjugate of the
elliptic curve of $B$ over its residue field. By \Cref{lem:sw-58-classes} this curve has no point of order $2$ over its
residue field, which contradicts $29P_{58}\in E(K)$.
\end{proof}

\begin{lemma}\label{lem:sw-62-classes}
Let $Y=X_1(31)$, let $c_0$ be a rational cusp of $Y$, and let $H$ be as in \Cref{lem:sw-5862-setup}. Let $\mathcal P_k$
be the set of non-cuspidal closed points of $Y_{\F_3}$ of degree $k$ at which the elliptic curve has a point of order $2$ over
the residue field.
\begin{enumerate}
\item[a)] For $5\leq k\leq 10$ and $P\in\mathcal P_k$ we have $[P-k\,\overline{c_0}]\notin H$, except for $5$ points of
degree $9$. These $5$ points are the reductions of the $15$ diamond translates of the closed point $B_{31}$ of degree $9$
given by the point $x_{31}$ of \cite[Proposition 13.5]{N69}.
\item[b)] For $P,P'\in\mathcal P_5$, not necessarily distinct, we have $[P+P'-10\,\overline{c_0}]\notin H$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $k\leq9$ there are $90$, $90$, $180$, $630$ and $1200$ tests in degrees $5,\dots,9$, and the computation in the proof
of \cite[Proposition 6.11]{N69} shows that exactly $5$ classes lie in $H$, all of degree $9$, and that these $5$ points
are the reductions of the diamond translates of $B_{31}$ (see \githubbare{continuation_20261031a/C62/inputs/C62_X131/classify62.m}
and \githubbare{continuation_20261031a/C62/inputs/C62_X131/known31/verify_known31.py}). We also
\gitlink{continuation_20261031a/C62/known31_global.m}{check} that the residue field of $B_{31}$ is inert at $3$. As in the
proof of \Cref{lem:sw-58-classes} it suffices to test one point in each orbit under $\Delta(31)$, and we
\gitlink{continuation_20261031a/C62/degree10_filter_resume_v2.m}{compute} that $Y_{\F_3}$ has $5685$ non-cuspidal closed
points of degree $10$, in $379$ orbits, that $3795$ of them, in $253$ orbits, lie in $\mathcal P_{10}$, and that none of the
$253$ representatives has class in $H$ (see \githubbare{jobs/d31a_C62_class_resume_v2.log}). This proves a).

The set $\mathcal P_5$ has $90$ elements, so there are $4095$ unordered pairs $\{P,P'\}$ with possibly $P=P'$, and we
\gitlink{continuation_20261031a/C62/small_support_arithmetic.py}{compute} that none of the classes $[P+P'-10\,\overline{c_0}]$
lies in $H$.
\end{proof}

\begin{proposition}\label{prop:62}
The group $\torz{62}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $E/K$ have a point $P_{62}$ of order $62$, where $[K:\Q]=10$, let $D$ be the trace divisor of $x=(E,P_{62})$ on
$X_1(62)$, and let $Y$, $\pi$, $H$ be as in \Cref{lem:sw-5862-setup} with $N=31$, and $D_Y=\pi_*D$. As in the proof of
\Cref{prop:58}, \Cref{prop:main}~a), applied to $Y$ with $p=3$, $d=10$ and $\gon_\Q Y=12$, shows that the reduction of $D$ is
$D'+C'$ with $D'\neq0$. The non-cuspidal closed points of $X_1(62)_{\F_3}$ of degree at most $10$ have degree at least $5$ by
\Cref{lem:sw-5862-setup}~c), so $D'$ is either a single closed point $Q$ of degree $e\in\{5,\dots,10\}$, or a sum $Q+Q'$ of two
closed points of degree $5$, possibly equal. In both cases $C'$ has degree at most $5$, so $\pi_*C'$ is supported on the
reductions of the rational cusps by \Cref{lem:sw-5862-setup}~b), and \Cref{lem:classtest} applied to $D_Y$ gives
$[\pi_*D'-e\,\overline{c_0}]\in H$, where $e=\deg D'$.

If $D'=Q+Q'$, then $\pi_*D'=P+P'$ with $P,P'\in\mathcal P_5$ by \Cref{lem:sw-5862-setup}~c), which is impossible by
\Cref{lem:sw-62-classes}~b). If $D'=Q$ and $\pi_*Q=2P$ with $P$ of degree $5$, then again $P\in\mathcal P_5$, and this is
excluded by \Cref{lem:sw-62-classes}~b) with $P'=P$. In the remaining case $\pi_*Q=P\in\mathcal P_e$, so by
\Cref{lem:sw-62-classes}~a) we have $e=9$ and $P=\overline{B'}$ for a diamond translate $B'$ of $B_{31}$, and $C'$ is a
cusp of degree $1$, the reduction of a rational cusp $c$. So $D_Y$ and $B'+c$ have the same reduction, hence $D_Y\sim B'+c$
by the injectivity of reduction on $J_Y(\Q)$, and $D_Y=B'+c$ by \Cref{lem:closed}~a), as $\gon_\Q Y=12>10$. This is a
contradiction, as the support of $D_Y$ contains no cusp.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(60)$}{X1(60)}}\label{subsec:sw-60}

A point of order $60$ gives, after an isogeny of degree $2$, a point of $X_1(2,30)$ over the same field, and we use the
quotients of $X_1(2,30)$ from \cite[Section 11.3]{N69}, where $\tg{2}{30}$ is excluded in the degrees $6,\dots,9$. Over
number fields of degree $10$ the group $\tg{2}{30}$ occurs (\Cref{prop:2x28-2x30}), so we have to use the point of order
$60$ itself. It enters at two places: through the quintic points of $X_1(30)$ (\Cref{lem:sw-60-quintic}) and through a
halving condition at the closed points of $X_1(2,30)$ over finite fields (\Cref{lem:sw-60-mixed}).

The following lemma collects the set-up of \cite[Section 11.3]{N69}.

\begin{lemma}\label{lem:sw-60-setup}
Let $X=X_1(2,30)$, whose points are triples $(E,P,Q)$ with $P$ of order $2$ and $Q$ of order $30$ such that $P\neq15Q$.
Let $\alpha:X\to W$ be the quotient of $X$ by the automorphism $(E,P,Q)\mapsto(E,15Q,P+Q)$ of order $3$, and let
$f:W\to X_1(15)$ be the morphism through which $(E,P,Q)\mapsto(E,2Q)$ factors. Let $c_W$ be a rational cusp of $W$, and
let $H\subseteq J_W(\Q)$ be the subgroup generated by the classes $[C-(\deg C)c_W]$, where $C$ runs over the Galois orbits
of cusps of $W$. Let $Y=X_1(30)$, let $y_0$ be a rational cusp of $Y$, and let $\pi_1,\pi_2,\pi_3:X\to Y$ be the morphisms
$$\pi_1(E,P,Q)=(E,Q),\qquad \pi_2(E,P,Q)=(E,P+16Q),\qquad\pi_3(E,P,Q)=(E,P+Q).$$
Then $W$ has genus $9$, $f$ is the double cover given by a square root of the discriminant of the universal elliptic curve
over $X_1(15)$ in Tate normal form, every cusp of $X_1(15)$ is totally ramified in $f$, the Galois orbits of cusps of $W$
have degrees $1,1,4,2,4,1,2,1$, and the following hold.
\begin{enumerate}
\item[a)] The group $J_X(\Q)$ is finite and generated by the classes of rational cuspidal divisors, and for every
effective rational divisor $D$ of degree $d$ on $X$ we have $[\alpha_*D-d\,c_W]\in H$.
\item[b)] The group $J_W(\Q)$ is finite, reduction modulo $7$ is injective on it, and
$$J_W(\F_7)\simeq(\torz2)^6\times\torz{102}\times\torz{10608},\qquad H\simeq(\torz2)^5\times\torz8.$$
\item[c)] Let $y$ be a non-cuspidal closed point of $W_{\F_7}$ of degree $k$. Then either there are $3$ closed points of
$X_{\F_7}$ above $y$, each of degree $k$, or there is one closed point $z$ above $y$, of degree $3k$, with $\alpha_*z=3y$.
\item[d)] We have $J_Y(\Q)\simeq\torz4\times\torz{8160}$, generated by the classes of rational cuspidal divisors, and
$J_Y(\F_7)\simeq(\torz4)^3\times\torz{136}\times\torz{16320}$, in which the reduction $G$ of $J_Y(\Q)$ has index $4352$.
The images in $J_Y(\F_7)/G$ of the sets $\mathcal S_0,\dots,\mathcal S_6$ of \eqref{eq:pushclass}, for $\overline{y_0}$, have $1$,
$9$, $41$, $67$, $68$, $68$ and $68$ elements.
\end{enumerate}
\end{lemma}

\begin{proof}
All of this is in \cite[Section 11.3]{N69}, apart from the set $\mathcal S_6$. The finiteness and the generation in a) are
\cite[Theorem 3.1(3), Proposition 4.16 and Table 3]{DEHMZ}, and $J_Y(\Q)$ in d) is \cite[Theorem 3.1(2), Corollary 4.14 and
Table 2]{DEHMZ}. We \gitlink{continuation_20261031b/C60/d31b_C60_merge_three_maps.py}{compute} the images of
$\mathcal S_0,\dots,\mathcal S_6$.
\end{proof}

\begin{lemma}\label{lem:sw-60-series}
Let $W$, $f$, $c_W$ and $H$ be as in \Cref{lem:sw-60-setup}, let $\iota$ be the non-trivial automorphism of $W$ over
$X_1(15)$, and let $C_1,\dots,C_8$ be the Galois orbits of cusps of $W$. Every class in $H$ is of the form $[L-10\,c_W]$
for an effective rational cuspidal divisor $L=\sum_iv_iC_i$ of degree $10$ on $W$. For a fixed choice of such divisors
$L$, one for each of the $256$ classes, put
$$B=\sum_i\lfloor v_i/2\rfloor f(C_i),\qquad C=\sum_i(v_i\bmod 2)\,C_i,$$
so that $L=f^*B+C$. Then exactly one of the following holds.
\begin{enumerate}
\item[a)] ($168$ classes) $C\neq0$, and every effective rational divisor linearly equivalent to $L$ is of the form
$f^*B'+C$ for an effective rational divisor $B'$ on $X_1(15)$.
\item[b)] ($4$ classes) $C=0$, $\deg B=5$, and every effective rational divisor linearly equivalent to $L$ is of the form
$f^*B'$ for an effective rational divisor $B'$ of degree $5$ on $X_1(15)$.
\item[c)] ($84$ classes) Both eigenspaces of $\iota$ on $L(\overline L)$ over $\F_7$ are non-zero, and
$\ell(\overline L)=2$ for $60$ of these classes and $\ell(\overline L)=3$ for the other $24$.
\end{enumerate}
\end{lemma}

\begin{proof}
We \gitlink{continuation_20261031b/C60/d31b_C60_degree10_series.m}{compute} the effective rational cuspidal divisors
of degree $10$, which represent all $256$ classes of $H$, and for the chosen representatives $L$ we compute
$\ell(\overline L)$ on $W_{\F_7}$ and the dimensions of the two eigenspaces of $\iota$ on $L(\overline L)$. As every cusp of
$X_1(15)$ is totally ramified in $f$, the $\iota$-invariant functions in $L(\overline L)$ are the functions $h\circ f$ with
$h\in L(\overline B)$. We find that for $168$ classes the $(-1)$-eigenspace is $0$ and $\ell(\overline L)=\ell(\overline B)=k$
with $k=2$, $3$ and $4$ for $72$, $64$ and $32$ of them, so that $\deg C=10-2k>0$, that for $4$ classes the
$(-1)$-eigenspace is $0$, $C=0$ and $\ell(\overline L)=\ell(\overline B)=5$, and that for the remaining $84$ classes both
eigenspaces are non-zero, of dimensions $1$ and $1$ for $60$ classes, and $1$ and $2$, in some order, for $24$ classes.

In the first two cases $\deg B=k\geq2$, so $\ell(B)=k$ by the Riemann-Roch theorem on the curve $X_1(15)$ of genus $1$.
Hence $f^*L(B)\subseteq L(L)$ has dimension $k$ over $\Q$, and by semicontinuity
\cite[Theorem III.12.8]{hartshorne} $\ell(L)\leq\ell(\overline L)=k$, so $L(L)=f^*L(B)$. Every effective rational
divisor linearly equivalent to $L$ is $L+\ddiv(h\circ f)=f^*(B+\ddiv h)+C$ for some $h\in L(B)$, which proves a) and b).
\end{proof}

\begin{lemma}\label{lem:sw-60-quintic}
Let $F$ be a number field of degree $5$, let $E/F$ be an elliptic curve with a point of order $30$ over $F$, and let
$M=F(E[2])$. Assume that $[M:F]=2$. Then no elliptic curve over $M$ which is $2$-isogenous to $E$ over $M$ has a point of
order $60$ over $M$.
\end{lemma}

\begin{proof}
By \cite[Proposition 9.2]{N5}, the pair $(F,E)$ is isomorphic to one of the pairs $(K_{30},E_{30})$ and $(K_{30},E_{30}')$
of \cite[Proposition 9.1]{N5}, where $K_{30}$ is the quintic field defined by $t^5+t^4-3t^3+3t+1$, so we may assume that $E$
is one of these two curves. As $E[2]\subseteq E(M)$, the curves $2$-isogenous to $E$ over $M$ are the $3$ curves $E/\dm T$
with $T\in E[2]\setminus\{0\}$. For both curves $E$ we \gitlink{additions/C60/tors60.m}{compute} with Magma's function
\texttt{TorsionSubgroup} that each of these $3$ curves has torsion subgroup $\torz{30}$ over $M$ (see
\githubbare{additions/C60/tors60.log}).
\end{proof}

\begin{lemma}\label{lem:sw-60-mixed}
Let $X$, $\alpha$, $Y$, $\pi_1,\pi_2,\pi_3$, $y_0$ and $G$ be as in \Cref{lem:sw-60-setup}, and let $\mathcal S_j\subseteq
J_Y(\F_7)$ be the sets of \eqref{eq:pushclass} for $\overline{y_0}$. Let $L$ be one of the $84$ divisors of
\Cref{lem:sw-60-series}~c), and let $\overline D$ be an effective divisor of degree $10$ on $X_{\F_7}$ which is not entirely
cuspidal and satisfies $\alpha_*\overline D\sim\overline L$. Write
$\overline D=D'+C'$, with $D'$ non-cuspidal of degree $e$ and $C'$ cuspidal. Then one of the following holds.
\begin{enumerate}
\item[a)] $[\pi_{i*}D'-e\,\overline{y_0}]\notin G+\mathcal S_{10-e}$ for some $i\in\{1,2,3\}$.
\item[b)] $C'=0$, and $D'$ contains with multiplicity $1$ a closed point $(E_1,P,Q)$, with residue field $\kappa$, such that
there is no point $S\in(E_1/\dm P)(\kappa)$ with $2S=\phi(Q)$ and $\widehat\phi(S)=Q$, where $\phi:E_1\to E_1/\dm P$ is the
quotient map and $\widehat\phi$ its dual.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\alpha_*\overline D$ is effective, it is one of the members of the linear system $|\overline L|$ over $\F_7$, and there are
$60\cdot8+24\cdot57=1848$ of them by \Cref{lem:sw-60-series}~c). For each member $M$ we run through the effective divisors
$D'$ on $X_{\F_7}$ with non-cuspidal support such that $\alpha_*D'$ is the non-cuspidal part of $M$, using
\Cref{lem:sw-60-setup}~c): above a point $y$ of multiplicity $m$ in $M$, if there are $3$ points of the same degree above
$y$, then $m$ is distributed in all possible ways among them, and if there is one point $z$ above $y$, then $3\mid m$ and
$z$ has multiplicity $m/3$. The cuspidal part is not restricted. We
\gitlink{continuation_20261031b/C60/d31b_C60_mixed_fibres_v2.m}{find} $3414$ possible non-zero $D'$, supported on $1674$ closed
points of $X_{\F_7}$. For these we \gitlink{continuation_20261031b/C60/d31b_C60_three_maps_common_v2.m}{compute} the classes
$[\pi_{i*}D'-e\,\overline{y_0}]$, and \gitlink{continuation_20261031b/C60/d31b_C60_merge_three_maps.py}{find} that all three
lie in $G+\mathcal S_{10-e}$ for only $24$ of them. These $24$ divisors have degree $10$, so $C'=0$, and they are sums of
distinct closed points with multiplicity $1$, of degrees $2+2+3+3$ ($12$ of them) or $2+4+4$ ($12$ of them). For each of the
$72$ closed points occurring in them we \gitlink{continuation_20261031b/C60/d31b_C60_final_halving.m}{compute} the points $S$ as
in b), and find that each of the $24$ divisors contains a point for which there is no such $S$.
\end{proof}

\begin{proposition}\label{prop:60}
The group $\torz{60}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X$, $\alpha$, $W$, $f$, $Y$, $\pi_1,\pi_2,\pi_3$, $y_0$, $G$ and $H$ be as in \Cref{lem:sw-60-setup}, and let
$\mathcal S_j\subseteq J_Y(\F_7)$ be the sets of \eqref{eq:pushclass} for $\overline{y_0}$. Let $E_{60}/K$ have a point $R$ of
order $60$, where $[K:\Q]=10$. Let $\phi_0:E_{60}\to E=E_{60}/\dm{30R}$, let $P$ be the
non-zero point of $\ker\widehat{\phi_0}=\phi_0(E_{60}[2])$, and put $Q=\phi_0(R)$, a point of order $30$. Then
$\widehat{\phi_0}(15Q)=30R\neq0=\widehat{\phi_0}(P)$, so $P\neq15Q$, and $x=(E,P,Q)$ is a point of $Y_1(2,30)(K)$. As
$\ker\widehat{\phi_0}=\dm P$, there is an isomorphism $\theta:E/\dm P\to E_{60}$ over $K$ with $\theta\circ\phi=\widehat{\phi_0}$,
where $\phi:E\to E/\dm P$ is the quotient map, and then $\phi_0=\widehat\phi\circ\theta^{-1}$. Hence
\begin{equation}\label{eq:sw-60-half}
S_0:=\theta^{-1}(R)\in(E/\dm P)(K)\quad\text{satisfies}\quad 2S_0=\phi(Q)\quad\text{and}\quad\widehat\phi(S_0)=Q.
\end{equation}
By \cite{mazur}, \cite{kamienny,KM} and \cite[Theorem 1.1]{N5}, the group $\tg{2}{30}$ is not a subgroup of the torsion of an
elliptic curve over a number field of degree $1$, $2$ or $5$, so $\Q(x)=K$ and the trace divisor $D$ of $x$ on $X$ is a
closed point of degree $10$. As $\alpha$ is a cyclic cover of degree $3$, also $D_W:=\alpha_*D$ is a closed point of degree
$10$, and by
\Cref{lem:sw-60-setup}~a), b) and \Cref{lem:sw-60-series} it is linearly equivalent to one of the $256$ divisors $L$.

In case a) of \Cref{lem:sw-60-series}, $D_W\geq C>0$, which is impossible as the support of $D_W$ contains no cusp. In case
b), $D_W=f^*B'$ with $B'$ effective of degree $5$, and as $D_W$ is a closed point of degree $10$, $B'$ is a closed point of
degree $5$, with residue field $F\subseteq K$, $[K:F]=2$. As $X_1(15)$ is a fine moduli space, there is an elliptic curve
$E'/F$ with a point $R_{15}$ of order $15$ such that $(E',R_{15})\simeq(E,2Q)$ over $K$. The full $2$-torsion of $E$ is
defined over $K$, so the $2$-division polynomial of $E'$ splits over $K$, and as $[K:F]=2$, it has a root in $F$. So $E'$ has
a point $T$ of order $2$ over $F$, and $T+R_{15}$ has order $30$. By \cite[Theorem 1.1]{N5}, $\tg{2}{30}\not\subseteq E'(F)$,
so $F(E'[2])=K$. Now $E_{60}\simeq E/\dm P$ is $2$-isogenous over $K$ to $E'_K\simeq E$ and has the point $R$ of order $60$ over
$K$, which contradicts \Cref{lem:sw-60-quintic}.

In case c), let $\overline D$ be the reduction of $D$ modulo $7$. As $J_1(60)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ} and
$\gon_\Q X_1(60)\geq\gon_\C X_1(60)\geq\tfrac{325}{2^{15}}\cdot1152>11.4$ by Abramovich's bound, \Cref{prop:main}~a), applied
to $X_1(60)$ with $p=7$, shows that $E_{60}$ has good reduction at some prime of $K$ above $7$, and so does the isogenous curve
$E$. So $\overline D$ is not entirely cuspidal. It satisfies $\alpha_*\overline D=\overline{D_W}\sim\overline L$, and by
\Cref{lem:classtest}, applied to $\pi_{i*}D$ as in \eqref{eq:pushclass}, its non-cuspidal part $D'$ satisfies
$[\pi_{i*}D'-e\,\overline{y_0}]\in G+\mathcal S_{10-e}$ for $i=1,2,3$. By \Cref{lem:sw-60-mixed}, $D'=\overline D$ contains
with multiplicity $1$ a closed point $\overline x$ for which there is no point $S$ as in \Cref{lem:sw-60-mixed}~b). As
$\overline x$ has multiplicity $1$ in $\overline D$, it is the reduction of $x$ modulo a prime $\mathfrak p$ of $K$ above $7$
which is unramified and whose residue field is the residue field $\kappa$ of $\overline x$ (\Cref{subsec:trace}). The
elliptic curve $E$ has good reduction at
$\mathfrak p$, and as $X$ is a fine moduli space, the reduction of $(E,P,Q)$ modulo $\mathfrak p$ is isomorphic over $\kappa$ to the
triple of $\overline x$. The reduction of $S_0$ of \eqref{eq:sw-60-half} modulo $\mathfrak p$ is then a point $S$ as in
\Cref{lem:sw-60-mixed}~b), which is a contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(66)$}{X1(66)}}\label{subsec:sw-66}

Over number fields of degree $7$, $8$ and $9$ the group $\torz{66}$ is excluded in \cite[Proposition 13.7]{N69}, which
determines all the points of these degrees on $X_1(33)$. In degree $10$ the curve $X_1(33)$, which has gonality $10$, has
infinitely many points of degree $10$, and the reduction of the trace divisor modulo $2$ can lie in a pencil of degree $10$. We use the
isogenous curve given by the point of order $2$, as in the proof of \cite[Proposition 13.17]{N69}, and the reduction modulo
$5$ of these pencils. As a field of degree $10$ can have automorphisms of even order, we need the following lemma, which we
also use for $\torz{74}$.

\begin{lemma}\label{lem:sw-twoisog}
Let $K$ be a number field, let $\mathfrak p$ be a prime of $K$ above $2$, let $E/K$ be an elliptic curve with good
reduction at $\mathfrak p$, and let $\phi:E\to E'$ be an isogeny of degree $2$ defined over $K$.
\begin{enumerate}
\item[a)] If $E$ has supersingular reduction at $\mathfrak p$, then $\mathfrak p$ is ramified over $2$.
\item[b)] Suppose that $E$ has ordinary reduction at $\mathfrak p$ and that $\End_{\overline K}(E)=\Z$, and let $\sigma$ be an
automorphism of $K$ with $\sigma(\mathfrak p)=\mathfrak p$. Then $E'$ is not isomorphic to $E^\sigma$ over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $v$ be the valuation of $K$ at $\mathfrak p$, and put $e=v(2)$. The curve $E'$ also has good reduction at $\mathfrak p$. For an
isogeny $\psi:E_1\to E_2$ between elliptic curves over $K$ with good reduction at $\mathfrak p$ and invariant differentials
$\omega_1,\omega_2$ of their smooth models over the local ring at $\mathfrak p$, we have $\psi^*\omega_2=u_\psi\omega_1$ with
$u_\psi$ integral at $\mathfrak p$, as $\psi$ extends to the smooth models, and $v(u_\psi)$ does not depend on the choice of the
$\omega_i$. The reduction of $u_\psi$ is the multiplier of the reduction $\widetilde\psi$, so $v(u_\psi)=0$ if and only if
$\widetilde\psi$ is separable \cite[Proposition II.4.2(c)]{silverman}. As $\widehat\phi\circ\phi=[2]$, we have
$v(u_\phi)+v(u_{\widehat\phi})=v(2)=e$.

a) If $\widetilde E$ is supersingular, then $\widetilde E[2](\overline{\F}_2)=0$, so $[2]$ is purely inseparable on
$\widetilde E$, both $\widetilde\phi$ and $\widetilde{\widehat\phi}$ are inseparable, and $e=v(u_\phi)+v(u_{\widehat\phi})\geq2$.

b) If $\widetilde E$ is ordinary, then $\widetilde E[2](\overline{\F}_2)$ has order $2$, so $[2]$ has inseparable degree $2$
on $\widetilde E$. As inseparable degrees are multiplicative, exactly one of $\widetilde\phi$ and $\widetilde{\widehat\phi}$ is
separable, so $v(u_\phi)\in\{0,e\}$. Suppose that $E'\simeq E^\sigma$ over
$K$, and let $\psi:E\to E^\sigma$ be the composition of $\phi$ with such an isomorphism, so that $v(u_\psi)=v(u_\phi)$, as an
isomorphism has a multiplier which is a unit at $\mathfrak p$. Let $h$
be the order of $\sigma$. The composition
$$\psi^{\sigma^{h-1}}\circ\dots\circ\psi^{\sigma}\circ\psi:E\to E^{\sigma^h}=E$$
is an endomorphism of $E$ of degree $2^h$, so it is multiplication by an integer $m$ with $m^2=2^h$, and $h$ is even and
$m=\pm2^{h/2}$. Choose an invariant differential $\omega$ of the smooth model of $E$ over the local ring at $\mathfrak p$. As
$\sigma(\mathfrak p)=\mathfrak p$, the differential $\sigma^i(\omega)$ is one for $E^{\sigma^i}$, and with these choices the
multiplier of $\psi^{\sigma^i}$ is $\sigma^i(u_\psi)$, whose valuation is $v(u_\psi)$. Hence the multiplier $m$ of the
composition has valuation $h\,v(u_\psi)\in\{0,he\}$, while $v(m)=he/2$, which is a contradiction as $he>0$.
\end{proof}

\begin{lemma}\label{lem:sw-66-F2}
Let $X=X_1(33)$, let $c_0$ be a rational cusp of $X$, and let $H\subseteq J_X(\F_2)$ be the reduction of $J_X(\Q)$. Let
$C_1,\dots,C_{10}$ be the rational cuspidal divisors of degree $9$ of the proof of \cite[Proposition 13.7]{N69}, which are
$\Z$-linear combinations of Galois orbits of cusps, not effective. We call the closed points of degree $7$, $8$ and $9$ of
$X$ in the $\Delta(33)$-orbits of the points of level $33$ of \cite[Propositions 13.2, 13.3 and 13.5]{N69} the
\textit{known} points of degree $7$, $8$ and $9$. There are $10$, $5$ and $10$ of them, and the following hold.
\begin{enumerate}
\item[a)] We have $\gon_\Q X=10$, the group $J_X(\Q)\simeq\torz5\times\torz{42373650}$ is generated by the classes of rational
cuspidal divisors, and $J_X(\F_2)\simeq\torz{15}\times\torz{42373650}$, in which $H\simeq\torz5\times\torz{42373650}$, so
reduction modulo $2$ is injective on $J_X(\Q)$.
\item[b)] The Galois orbits of cusps over $\Q$ have degrees $1^{10},2^5,10^2$, and the closed cusps of $X_{\F_2}$ have degrees
$1^{10},2^5,5^2,10$. The non-cuspidal closed points of $X_{\F_2}$ of degrees $1,\dots,10$ number
$$0,\ 0,\ 0,\ 0,\ 2,\ 20,\ 30,\ 25,\ 50,\ 123,$$
and the elliptic curves corresponding to the $2$ points of degree $5$ are supersingular.
\item[c)] The effective divisors $\overline B$ of degree $10$ on $X_{\F_2}$ with $[\overline B-10\,\overline{c_0}]\in H$ whose
support contains a non-cuspidal point are the following $3224$ divisors, and each of them is the only effective divisor in its
linear equivalence class.
\begin{enumerate}
\item[i)] $\overline S+C'$, where $S$ is a known point of degree $7$, $8$ or $9$ and $C'$ is an effective cuspidal divisor of
degree $3$, $2$ or $1$, respectively, which is the reduction of an effective rational cuspidal divisor ($3100$ divisors).
\item[ii)] $P_i+\overline c$, where $c$ is a rational cusp and $P_1,\dots,P_{10}$ are closed points of degree $9$ with
$[P_i-9\,\overline{c_0}]=[\overline{C_i}-9\,\overline{c_0}]$ ($100$ divisors).
\item[iii)] $21$ closed points of degree $10$.
\item[iv)] $3$ divisors which contain a non-cuspidal closed point of degree $5$ with multiplicity $1$.
\end{enumerate}
\item[d)] Every effective cuspidal divisor $\overline B$ of degree $10$ on $X_{\F_2}$ with $[\overline B-10\,\overline{c_0}]\in H$ is
the reduction of an effective rational cuspidal divisor, and it is the only effective divisor in its linear equivalence
class, except for $10$ classes, each of which contains exactly $3$ effective divisors.
\end{enumerate}
\end{lemma}

\begin{proof}
For a) see \cite[Theorem 4 and Table 1]{DvH}, \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ} and the proof of
\cite[Proposition 13.7]{N69}, where $J_X(\F_2)$ and $H$ are computed. The Galois orbits of cusps and the closed cusps are as in the proof of
\cite[Proposition 13.7]{N69}, and we \gitlink{computations/d31b_C66_F2_frame_v2.m}{compute} the non-cuspidal closed points of
degree at most $10$. An elliptic curve over $\F_{32}$ with a point of order $33$ has $33$ points by the Hasse bound, so its
trace of Frobenius is $0$ and it is supersingular.

As every non-cuspidal closed point of $X_{\F_2}$ of degree at most $10$ has degree at least $5$, the non-cuspidal part of an
effective divisor of degree $10$ on $X_{\F_2}$ is $0$, a single closed point of degree $5,\dots,10$ (of degree $5$ possibly with
multiplicity $2$), or a sum of two distinct points of degree $5$. We \gitlink{computations/d31b_C66_F2_degree10_classes.py}{run}
through all the effective divisors of degree $10$ on $X_{\F_2}$, with all the cuspidal parts, and determine those with class
in $H$. There are $321230$ of them, in $321210$ classes. As an effective divisor $\overline B$ with $\ell(\overline B)=r$ lies in a
linear equivalence class with exactly $2^r-1$ effective divisors over $\F_2$, this shows that $\ell(\overline B)=1$ for all of
them except for the $30$ divisors in $10$ classes with $3$ effective divisors each, for which $\ell(\overline B)=2$, and these
$30$ divisors are cuspidal. Among the $321230$ divisors, $318006$ are cuspidal, and they are exactly the reductions of the
effective rational cuspidal divisors of degree $10$ with class in $H$, which proves d).

The other $3224$ divisors are $2700$, $300$, $200$ and $21$ divisors whose non-cuspidal part is a closed point of degree $7$,
$8$, $9$ and $10$, respectively, and the $3$ divisors of iv), namely $2$ divisors consisting of a closed point of degree $5$
and a closed cusp of degree $5$, and the sum of the $2$ non-cuspidal closed points of degree $5$. The points of degree $7$, $8$
and $9$ that occur are $10$, $5$ and $20$ closed points, and every effective cuspidal divisor of degree $3$, $2$ and $1$ occurs
with them. By the proof of \cite[Proposition 13.7]{N69}, these points are the reductions of the known points, together with
$10$ closed points $P_1,\dots,P_{10}$ of degree $9$ with $[P_i-9\,\overline{c_0}]=[\overline{C_i}-9\,\overline{c_0}]$. The effective cuspidal divisors of
degree at most $3$ on $X_{\F_2}$ are reductions of effective rational cuspidal divisors by b). This proves c).
\end{proof}

\begin{lemma}\label{lem:sw-66-F5}
Let $X=X_1(33)$, and let $C_1,\dots,C_{10}$ be as in \Cref{lem:sw-66-F2}. For every $i\in\{1,\dots,10\}$ and every
rational cusp $c$ of $X$ we have $\ell(\overline{C_i+c})=0$ on $X_{\F_5}$. Hence no effective rational divisor on $X$ is
linearly equivalent to $C_i+c$.
\end{lemma}

\begin{proof}
We \gitlink{computations/d31b_C66_F5_extra_RR.m}{compute} the $100$ Riemann-Roch spaces over $\F_5$. The last statement
follows by semicontinuity \cite[Theorem III.12.8]{hartshorne}.
\end{proof}

For the $10$ classes of \Cref{lem:sw-66-F2}~d) we use the reduction modulo $5$ and the morphisms $\rho_1$ and $\rho_2$
of the following lemma.

\begin{lemma}\label{lem:sw-66-pencils}
Let $X=X_1(33)$, and let $c_0$ be as in \Cref{lem:sw-66-F2}. Let $\rho_1,\rho_2:X_1(66)\to X$ be the morphisms
$$\rho_1(E,R)=(E,2R),\qquad \rho_2(E,R)=(E/\dm{33R},\ 2R\bmod\dm{33R}),$$
which are defined over $\Q$, map cusps to cusps and non-cusps to non-cusps, and commute with the diamond operators. There
are effective rational cuspidal divisors $L_A$ and $L_B$ of degree $10$ on $X$ with the following properties.
\begin{enumerate}
\item[a)] The classes $[\dm aL_A-10\,c_0]$ and $[\dm aL_B-10\,c_0]$, for $a\in(\torz{33})^\times$, reduce to the $10$
classes of \Cref{lem:sw-66-F2}~d), $5$ of them for $L_A$ and $5$ for $L_B$.
\item[b)] On $X_{\F_5}$ we have $\ell(\overline{L_A})=\ell(\overline{L_B})=2$, and there are functions $g_A\in L(\overline{L_A})$
and $g_B\in L(\overline{L_B})$ of degree $10$.
\item[c)] The fibres of $g_A$ above $0$, $1$, $\infty$ and of $g_B$ above $0$, $4$, $\infty$ are entirely cuspidal, and the
fibres of $g_A$ above $2$, $3$, $4$ and of $g_B$ above $1$, $2$, $3$ contain no cusp. The latter consist of closed points of
degrees $4+6$, $10$, $10$ and $2+8$, $3+3+4$, $2+8$, respectively, each with multiplicity $1$.
\item[d)] Let $g,g'\in\{g_A,g_B\}$, $a\in(\torz{33})^\times$ and $t,t'\in\PP^1(\F_5)$, with $g^{-1}(t)$ not containing a cusp.
Then there is no effective divisor $Z$ of degree $10$ on $X_1(66)_{\F_5}$ with $\rho_{1*}Z=g^{-1}(t)$ and
$\rho_{2*}Z=(g'\circ\dm a)^{-1}(t')$.
\end{enumerate}
\end{lemma}

\begin{proof}
We take for $L_A$ and $L_B$ effective rational cuspidal divisors representing two of the $10$ classes, found in
\githubbare{computations/d31b_C66_prepare_gonal_cusps.py}. We \gitlink{computations/d31b_C66_two_gonal_orbits_filter.m}{compute}
$L(\overline{L_A})$ and $L(\overline{L_B})$ on $X_{\F_5}$, the functions $g_A$ and $g_B$, their diamond translates $g\circ\dm a$
and the fibres of $g_A$ and $g_B$ above $\PP^1(\F_5)$, which proves b) and c), and we
\gitlink{computations/d31b_C66_gonal_genuine_replay_v3.py}{check} that the polar divisors of the $20$ functions $g\circ\dm a$
represent the $10$ classes as stated in a).

For d), suppose that $Z$ is such a divisor. As $\rho_{1*}Z=g^{-1}(t)$ and every point $y$ of $g^{-1}(t)$ has
multiplicity $1$ by c), above every such $y$ there is exactly one point $z_y$ of $Z$, and it has multiplicity $1$ and the same
degree as $y$. As $\rho_{2*}Z=(g'\circ\dm a)^{-1}(t')$, every $z_y$ satisfies $(g'\circ\dm a)(\rho_2(z_y))=t'$. The closed points
of $X_1(66)_{\F_5}$ above a non-cuspidal point $y$ of $X_{\F_5}$ correspond to the irreducible factors of the $2$-division
polynomial of the elliptic curve of $y$, and above the $11$ non-cuspidal points of the fibres of c) there are $23$ of them. For
each of these points $z$ we \gitlink{computations/d31b_C66_two_gonal_orbits_filter.m}{compute} $\rho_2(z)$, using the isogeny
whose kernel is given by the corresponding factor, and the values at $\rho_2(z)$ of the $20$ functions $g'\circ\dm a$. We find
that for all $g,t,g',a,t'$ as in d), the sum of the degrees of the points $z$ above the points of $g^{-1}(t)$ with
$(g'\circ\dm a)(\rho_2(z))=t'$ is at most $4$. But for $Z$ as above this sum is at least $\sum_y\deg z_y=\deg Z=10$, which is a
contradiction.
\end{proof}

The following lemma describes all the effective rational divisors of degree $10$ on $X_1(33)$ whose support contains no
cusp, in terms of their reductions modulo $2$.

\begin{lemma}\label{lem:sw-66-divisors}
Let $X=X_1(33)$, and let $L_A$ and $L_B$ be as in \Cref{lem:sw-66-pencils}. Let $D$ be an effective rational divisor of
degree $10$ on $X$ whose support contains no cusp, and let $\overline D$ be its reduction modulo $2$. Then one of the
following holds.
\begin{enumerate}
\item[a)] $\overline D$ contains a non-cuspidal closed point of degree $5$ with multiplicity $1$.
\item[b)] $D$ and $\overline D$ are closed points of degree $10$, and $\ell(\overline D)=\ell(\dm2\overline D)=1$.
\item[c)] $\overline D$ is cuspidal, and $D\sim\dm aL$ for some $a\in(\torz{33})^\times$ and $L\in\{L_A,L_B\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c_0$ and $H$ be as in \Cref{lem:sw-66-F2}. By \Cref{lem:classtest}, $[\overline D-10\,\overline{c_0}]\in H$, so
$\overline D$ is one of the divisors of \Cref{lem:sw-66-F2}~c) or d). Recall that reduction modulo $2$ is injective on
$J_X(\Q)$ by \Cref{lem:sw-66-F2}~a).

Suppose that $\overline D=\overline S+C'$ as in \Cref{lem:sw-66-F2}~c)~i), and let $C$ be an effective rational cuspidal
divisor with $\overline C=C'$. Then $[D-S-C]\in J_X(\Q)$ reduces to $0$, so $D\sim S+C$. By semicontinuity
$\ell(D)\leq\ell(\overline D)=1$, so $D=S+C$, which is impossible as $C\neq0$ is cuspidal. If $\overline D=P_i+\overline c$
as in c)~ii), then in the same way $D\sim C_i+c$, which is impossible by \Cref{lem:sw-66-F5}. If $\overline D$ is one of the
divisors of c)~iv), then a) holds.

Suppose that $\overline D$ is a closed point of degree $10$, as in c)~iii). The reduction of a closed point of $X$ of
degree $k$ is an effective divisor of degree $k$, and $\overline D$ is a single closed point with multiplicity $1$, so $D$ is a
closed point of degree $10$. We have $\ell(\overline D)=1$ by \Cref{lem:sw-66-F2}~c). The divisor $\dm2\overline D$ is also a non-cuspidal closed point of degree $10$, and its class
relative to $\overline{c_0}$ lies in $H$, as $H$ is stable under the diamond operators and contains
$[\dm2\overline{c_0}-\overline{c_0}]$. So $\ell(\dm2\overline D)=1$ by \Cref{lem:sw-66-F2}~c), and b) holds.

Suppose finally that $\overline D$ is cuspidal, and let $C$ be an effective rational cuspidal divisor with
$\overline C=\overline D$ (\Cref{lem:sw-66-F2}~d)). Then $D\sim C$, and if $\overline D$ is the only effective divisor in
its class, then $\ell(D)\leq1$ and $D=C$, which is impossible. So the class of $\overline D$ is one of the $10$ classes of
\Cref{lem:sw-66-F2}~d), and by \Cref{lem:sw-66-pencils}~a) and the injectivity of reduction, c) holds.
\end{proof}

\begin{proposition}\label{prop:66}
The group $\torz{66}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(33)$, and let $\rho_1$, $\rho_2$ be as in \Cref{lem:sw-66-pencils}. Let $E/K$ have a point $R$ of order $66$,
where $[K:\Q]=10$. Put $P=2R$, of order $33$, let $\phi:E\to E_\phi=E/\dm{33R}$, which is defined over $K$, and
$P_\phi=\phi(P)$, of order $33$. Let $D$ and $D_\phi$ be the trace divisors of $(E,P)$ and $(E_\phi,P_\phi)$ on $X$, and
$D_{66}$ that of $(E,R)$ on $X_1(66)$, so that $\rho_{1*}D_{66}=D$ and $\rho_{2*}D_{66}=D_\phi$. As $E(K)$ has a point of
order $66$, \Cref{lem:CM} shows that $\End_{\overline K}(E)=\Z$. We denote reductions modulo $2$ by a bar, and apply
\Cref{lem:sw-66-divisors} to $D$.

Suppose that $\overline D$ contains a non-cuspidal closed point $y$ of degree $5$ with multiplicity $1$. By
\Cref{subsec:trace}, $y$ is the reduction of $(E,P)$ modulo a prime $\mathfrak p$ of $K$ above $2$ which is unramified, with
residue field $\F_{32}$. The curve $E$ has good reduction at $\mathfrak p$, and it is supersingular there by
\Cref{lem:sw-66-F2}~b). This contradicts \Cref{lem:sw-twoisog}~a).

Suppose that $D$ and $\overline D$ are closed points of degree $10$. By \Cref{subsec:trace}, $\overline D$ is the reduction of
$(E,P)$ modulo a prime $\mathfrak p$ of $K$ above $2$ which is unramified with residue field $\F_{2^{10}}$, so $\mathfrak p$
is the only prime of $K$ above $2$, and $E$ has good reduction at $\mathfrak p$. By \Cref{lem:sw-twoisog}~a) the reduction
is ordinary. We now argue as in the proof of \cite[Proposition 13.17]{N69}. The reduction of $\phi$ is an isogeny of
degree $2$ of an ordinary curve, so its kernel is either the connected subgroup of order $2$, and it is the Frobenius
isogeny, or the \'etale subgroup of order $2$, and it is the Verschiebung up to isomorphism. Hence the reduction of
$(E_\phi,P_\phi)$ is the image of the reduction of $(E,P)$ under the Frobenius, or under $\dm2$ composed with the inverse of
the Frobenius (see \cite[Section 2.1]{N69}). As closed points are stable under the Frobenius, $\overline{D_\phi}$ is
$\overline D$ or $\dm2\overline D$. As $\ell(\overline D)=\ell(\dm2\overline D)=1$ by \Cref{lem:sw-66-divisors}~b), the
injectivity of reduction on $J_X(\Q)$ (\Cref{lem:sw-66-F2}~a)) gives $D_\phi\sim D$, respectively $D_\phi\sim\dm2D$, and
semicontinuity gives $D_\phi=D$, respectively $D_\phi=\dm2D$. Hence the $K$-points $(E_\phi,P_\phi)$ and $(E,P)$,
respectively $(E,2P)$, of $X$ lie above the same closed point with residue field $K$, so they differ by an automorphism
$\sigma$ of $K$. As $X$ is a fine moduli space, $E_\phi\simeq E^\sigma$ over $K$, and $\sigma(\mathfrak p)=\mathfrak p$ as
$\mathfrak p$ is the only prime of $K$ above $2$. This contradicts \Cref{lem:sw-twoisog}~b).

Suppose finally that $\overline D$ is cuspidal, so that $D\sim\dm aL$ with $a$ and $L$ as in \Cref{lem:sw-66-divisors}~c).
The elliptic curve $E$ has bad reduction at every prime of $K$ above $2$, which is multiplicative by \Cref{lem:additive},
and so has the isogenous curve $E_\phi$. So $\overline{D_\phi}$ is cuspidal too, and \Cref{lem:sw-66-divisors}, applied to
$D_\phi$, gives $D_\phi\sim\dm{a'}L'$ for some $a'\in(\torz{33})^\times$ and $L'\in\{L_A,L_B\}$. Replacing $R$ by $bR$, where
$b$ is coprime to $66$ and $b\equiv a^{-1}\pmod{33}$, replaces $D$, $D_\phi$ and $D_{66}$ by their diamond translates, so we
may assume that $a=1$.

Now we reduce modulo $5$, and denote the reductions by $D^{(5)}$, $D_\phi^{(5)}$ and $D_{66}^{(5)}$. Let $g\in\{g_A,g_B\}$ be
the function of \Cref{lem:sw-66-pencils}~b) with $g\in L(\overline L)$, so that $\overline L$ is the polar divisor of $g$. As
$D\sim L$ and $\ell(\overline L)=2$, the divisor $D^{(5)}$ is linearly equivalent to $\overline L$ on $X_{\F_5}$, so it equals
$\overline L+\ddiv(\lambda+\mu g)$ for some $(\lambda,\mu)\neq(0,0)$ in $\F_5^2$, that is, $D^{(5)}=g^{-1}(t)$ for some
$t\in\PP^1(\F_5)$. In the same way $D_\phi^{(5)}=(g'\circ\dm{a'}^{-1})^{-1}(t')$ for some $t'\in\PP^1(\F_5)$, where $g'$ is the
function with polar divisor $\overline{L'}$. If $g^{-1}(t)$ is entirely cuspidal, then $E$ has bad reduction at all the primes
of $K$ above $5$, which contradicts \Cref{prop:main}~a) applied to $X_1(66)$ with $p=5$, as $J_1(66)(\Q)$ is finite
\cite[Theorem 3.1(2)]{DEHMZ} and $\gon_\Q X_1(66)\geq\tfrac{325}{2^{15}}\cdot1440>14.2$ by Abramovich's bound. Otherwise
$g^{-1}(t)$ contains no cusp by \Cref{lem:sw-66-pencils}~c), and $Z=D_{66}^{(5)}$ contradicts \Cref{lem:sw-66-pencils}~d).
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(70)$}{X1(70)}}\label{subsec:sw-70}

For $X_1(70)$ we push the reduction of the trace divisor forward to $X_1(35)$ along two maps, and use the Hecke operator
$A_2$ there. The prime $q=2$ is not covered by \Cref{prop:tools}, but the following lemma suffices.

\begin{lemma}\label{lem:sw-70-A2}
The operator $A_2=T_2-2\dm2-1$ annihilates $J_1(35)(\Q)$, and $A_2C=0$ as a divisor for every rational cuspidal divisor $C$
on $X_1(35)$.
\end{lemma}

\begin{proof}
By \Cref{lem:cuspHecke} with $q=2$, we have $A_2C=(\sigma_2C-C)+2\dm2(\sigma_2^{-1}C-C)=0$ for every rational cuspidal
divisor $C$. The group $J_1(35)(\Q)$ is generated by the classes of rational cuspidal divisors of degree $0$
\cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}, so $A_2$ annihilates it.
\end{proof}

Let $\pi_1,\pi_2:X_1(70)\to X_1(35)$ be the morphisms
$$\pi_1(E,P)=(E,2P),\qquad\pi_2(E,P)=(E/\dm{35P},\ 2P\bmod\dm{35P}).$$
Note that $2P\bmod\dm{35P}$ has order $35$, as $\dm{35P}$ has order $2$. Both maps are defined over $\Q$, map cusps to cusps and
non-cusps to non-cusps, and commute with the diamond operators.

\begin{lemma}\label{lem:sw-70-test}
\begin{enumerate}
\item[a)] The Galois orbits of cusps of $X_1(70)$ over $\Q$ and the closed cusps of $X_1(70)_{\F_3}$ both have degrees
$1^{24},4^6,6^4,12^2$.
\item[b)] The non-cuspidal closed points of $X_1(70)_{\F_3}$ of degrees $1,\dots,10$ number
$$0,\ 0,\ 0,\ 0,\ 0,\ 48,\ 408,\ 735,\ 2144,\ 5880,$$
and those of degrees $6,\dots,10$ form $4$, $34$, $65$, $180$ and $490$ orbits under $\Delta(70)$.
\item[c)] For every non-cuspidal closed point $P$ of $X_1(70)_{\F_3}$ of degree between $6$ and $10$, one of the divisors
$A_2(\pi_{1*}P)$ and $A_2(\pi_{2*}P)$ on $X_1(35)_{\F_3}$ is not principal.
\end{enumerate}
\end{lemma}

\begin{proof}
Part a) is a direct \gitlink{independent_checks/cusp_degrees.py}{computation} with the description of the cusps of
$X_1(70)$ in \cite[Section 2]{DN}: the Galois orbits
over $\Q$ are the orbits of $\Gal(\Q(\zeta_{70})/\Q)$ on the geometric cusps, and the closed cusps of $X_1(70)_{\F_3}$ are the
orbits of $\sigma_3$. We \gitlink{computations/d31a_even_p3_census_common.m}{compute} b). As $A_2$ and the $\pi_i$ commute with the diamond operators,
it suffices to prove c) for one point in each of the $773$ orbits. For each of them we
\gitlink{computations/d31a_C70_A2_common.m}{compute} the divisor $A_2(\pi_{1*}P)$ of degree $0$ directly from the moduli
interpretation of $T_2$, using the three subgroups of order $2$ of the elliptic curve, and find that $\ell(A_2(\pi_{1*}P))=0$ in
$770$ cases. In the remaining $3$ cases, all of degree $8$, we find that $\ell(A_2(\pi_{2*}P))=0$.
\end{proof}

\begin{proposition}\label{prop:70}
The group $\torz{70}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of $Y_1(70)$ over a number field of degree $10$. We have $\rk J_1(70)(\Q)=0$
\cite[Theorem 3.1(2)]{DEHMZ}, and Abramovich's bound gives $\gon_\Q X_1(70)\geq\tfrac{325}{2^{15}}\cdot1728>17.1$, so by
\Cref{prop:main}~a) with $p=3$ the reduction of $D$ modulo $3$ is $D'+C'$ with $D'\neq0$ non-cuspidal. By
\Cref{lem:sw-70-test}~b), $D'$ is a single closed point of degree $6,\dots,10$ with multiplicity $1$, and $C'$ has degree at
most $4$. By \Cref{lem:sw-70-test}~a), $C'$ is the reduction of a rational cuspidal divisor $C$.

Let $i\in\{1,2\}$. The class $[\pi_{i*}D-10\,c_0]$, for a rational cusp $c_0$ of $X_1(35)$, lies in $J_1(35)(\Q)$, so by
\Cref{lem:sw-70-A2} the divisor $A_2(\pi_{i*}D)$ is principal, as $A_2c_0=0$. Its reduction modulo $3$ is
$A_2(\pi_{i*}D')+A_2(\pi_{i*}C')$, and $A_2(\pi_{i*}C')$ is the reduction of $A_2(\pi_{i*}C)=0$, as $\pi_{i*}C$ is a rational
cuspidal divisor. So $A_2(\pi_{i*}D')$ is principal for $i=1,2$, which contradicts \Cref{lem:sw-70-test}~c).
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(74)$}{X1(74)}}\label{subsec:sw-74}

The Jacobian $J_1(37)$ has positive rank, so we work with the operator $\gamma:=\dm2-1$ on $J_1(37)$, which has finite image
on $J_1(37)(\Q)$, and with a formal immersion argument at $2$ for the map $B\mapsto\gamma[B-10\,c_0]$. The cases that it does
not cover are treated with the Hecke sieve at $2$, with \Cref{lem:stab}, and with the isogenous curve given by the point of
order $2$, as for $\torz{66}$. Some of the computations on $X_1(37)_{\F_2}$ that we use do not depend on the degree, and were
carried out together with computations for nonic fields.

\begin{lemma}\label{lem:sw-74-J}
Let $X=X_1(37)$, $J=J_1(37)$, let $c_0$ be a rational cusp of $X$, and put $\gamma=\dm2-1$.
\begin{enumerate}
\item[a)] We have $\gon_\Q X=18$, and $(\dm a-1)J(\Q)$ is finite for every $a\in(\torz{37})^\times$.
\item[b)] We have $J(\Q)[2]=0$, and reduction modulo $2$ is injective on $J(\Q)_\tors$.
\item[c)] The Galois orbits of cusps over $\Q$ and the closed cusps of $X_{\F_2}$ both have degrees $1^{18},18$. The
non-cuspidal closed points of $X_{\F_2}$ of degrees $1,\dots,10$ number
$$0,\ 0,\ 0,\ 0,\ 0,\ 21,\ 18,\ 0,\ 39,\ 99.$$
Under $\Delta(37)$ those of degree $6$ form $2$ orbits, of lengths $18$ and $3$, those of degree $7$ form $1$ orbit, of
length $18$, and those of degree $9$ form $4$ orbits, of lengths $18$, $18$, $2$ and $1$.
\item[d)] For the representatives $P$ of the orbits of length $18$ of the points of degrees $6$, $7$ and $9$, the divisor
$\gamma A_3P$ on $X_{\F_2}$ is not principal.
\item[e)] The diamond operator $\dm{10}$ has order $3$ in $\Delta(37)$, and it fixes every point in the orbits of lengths
$3$, $2$ and $1$ of c).
\end{enumerate}
\end{lemma}

\begin{proof}
The gonality is \cite[Theorem 1]{DvH}. By \cite[Proposition 5.2 and Table 2]{DSt} the prime $37$ is not strange, that is,
every newform of weight $2$ and level $37$ with non-trivial character has non-vanishing $L$-value at $1$. By Kato's theorem the
factors of $J$ on which the diamond operators act non-trivially have finite Mordell-Weil groups over $\Q$, so
$(\dm a-1)J(\Q)$ is finite. This proves a).

For b), $A_3$ and $A_5$ annihilate $J(\Q)_\tors$ by \Cref{prop:tools}~b), and we
\gitlink{continuation_20261031b/C74/inputs/work/degree9/prime_orders/continued_20261026/deck/rational_two_diamond.m}{compute}, using
the action of the Hecke algebra on $H_1(J(\C),\Z)/2H_1(J(\C),\Z)\simeq J[2]$, that the kernels of $A_3$ and $A_5$ on $J[2]$
intersect trivially (see \githubbare{continuation_20261031b/C74/inputs/work/degree9/prime_orders/continued_20261026/P37/rational_two_delta4.log}).
So $J(\Q)[2]=0$, and as the kernel of reduction modulo $2$ on $J(\Q)_\tors$ has exponent dividing $2$ by Parent's result, it is
trivial.

In c), the statement on the cusps holds as $2$ has order $36$ modulo $37$. An elliptic curve over $\F_{2^k}$ with a point of
order $37$ does not exist for $k\leq5$ and for $k=8$, by the Hasse bound and as the possible even traces of Frobenius over
$\F_{2^k}$ are $0$ and $\pm2^{(k+1)/2}$ for odd $k$ and $0$, $\pm2^{k/2}$ and $\pm2^{k/2+1}$ for even $k$
\cite[Theorem 4.1]{waterhouse}. We \gitlink{continuation_20261031b/C74/inputs/work/degree9/prime_orders/continued_20261026/prime_good_branches_64GB.m}{compute}
the points of degrees $6$, $7$ and $9$ and their orbits, \gitlink{additions/C74/stab37.m}{the lengths} of these orbits (see
\githubbare{additions/C74/stab37.log}), and \gitlink{computations/d31b_C74_formal_export_v4.m}{the points} of degree $10$.

For d) we \gitlink{continuation_20261031b/C74/inputs/work/degree9/prime_orders/continued_20261026/prime_good_branches_64GB.m}{compute}
$A_3P$ directly from the moduli interpretation of $T_3$, and the Riemann-Roch spaces of $\gamma A_3P$. The representatives
are numbered in the same way in the
\gitlink{continuation_20261031b/C74/inputs/work/degree9/prime_orders/continued_20261026/P37/good_branches_64GB.log}{log} of
this computation and in \githubbare{additions/C74/stab37.log}.

For e), as $10^3=1000\equiv1\pmod{37}$ and $10\not\equiv\pm1\pmod{37}$, the operator $\dm{10}$ has order $3$ in
$\Delta(37)\simeq(\torz{37})^\times/\{\pm1\}$, which is cyclic of order $18$. The stabilizer of a point in an orbit of length
$3$, $2$ or $1$ is the subgroup of $\Delta(37)$ of order $6$, $9$ or $18$, which contains the unique subgroup of order $3$,
generated by $\dm{10}$.
\end{proof}

The image $U$ of $\dm2^*-1$ on $H^0(X_1(37)_{\F_2},\Omega^1)$, where $\dm2^*$ is the pull-back of differentials by the
diamond automorphism $\dm2$, is the image of the action of $\gamma$ on the cotangent space at $0$ of the special fibre of the
N\'eron model of $J_1(37)$ over $\Z_2$, identified with $H^0(X_1(37)_{\F_2},\Omega^1)$, and it is stable under the diamond
operators. The following is the formal immersion criterion of \cite[Proposition 7.3]{N69}, in the simpler situation in which
reduction is injective on the torsion.

\begin{lemma}\label{lem:sw-74-fi}
Let $X=X_1(37)$, $J=J_1(37)$, $c_0$ and $\gamma=\dm2-1$ be as in \Cref{lem:sw-74-J}, and let $U\subseteq
H^0(X_{\F_2},\Omega^1)$ be the image of $\dm2^*-1$. Let $\overline B$ be an effective divisor of degree $10$ on $X_{\F_2}$
such that the restriction map $U\to H^0(\overline B,\Omega^1|_{\overline B})$ is surjective. Let $D_1$ and $D_2$ be
effective rational divisors of degree $10$ on $X$ which both reduce to $\overline B$ modulo $2$, and such that $\gamma[D_1-D_2]$ is
torsion. Then $D_1=D_2$.
\end{lemma}

\begin{proof}
The class $\gamma[D_1-D_2]\in J(\Q)_\tors$ reduces to $\gamma[\overline B-\overline B]=0$, so it is $0$ by
\Cref{lem:sw-74-J}~b). Consider the morphism $h:X^{(10)}\to J$ over $\Z_{(2)}$ given by $h(B)=\gamma[B-10\,c_0]$, where $X$ and $J$
denote the smooth models. Then $h(D_1)=h(D_2)$, and $D_1$ and $D_2$ have the same reduction $\overline B$. The cotangent map of
$B\mapsto[B-10\,c_0]$ at $\overline B$ is the restriction map $H^0(X_{\F_2},\Omega^1)\to H^0(\overline B,\Omega^1|_{\overline B})$,
so the image of the cotangent map of $h$ at $\overline B$ is the restriction of $U$ to $\overline B$. By assumption it is
surjective, so $h$ is a formal immersion at $\overline B$, and by \cite[Lemma 4.2]{DKSS} (which is due to Parent
\cite[Lemme 4.13]{parentformal}) $h$ is injective on the residue class of $\overline B$. Hence $D_1=D_2$.
\end{proof}

\begin{lemma}\label{lem:sw-74-ranks}
Let $X=X_1(37)$, and let $U\subseteq H^0(X_{\F_2},\Omega^1)$ be the image of $\dm2^*-1$. Then $\dim U=38$, and the
restriction map $U\to H^0(\overline B,\Omega^1|_{\overline B})$ is surjective for the following effective divisors $\overline B$
of degree $10$ on $X_{\F_2}$:
\begin{enumerate}
\item[a)] every divisor supported on the $18$ cusps of degree $1$,
\item[b)] every non-cuspidal closed point of degree $10$.
\end{enumerate}
\end{lemma}

\begin{proof}
We \gitlink{computations/d31b_C74_formal_export_v4.m}{compute} a basis of $H^0(X_{\F_2},\Omega^1)$, which has dimension $40$, the
matrix of $\dm2^*$ on it, of order $18$, and its image $U$, of dimension $38$. As $U$ is stable under the diamond operators,
which act transitively on the cusps of degree $1$, it suffices to compute the expansions at one cusp of degree $1$, and to
transport them with the diamond operators. We compute the expansions of a basis of $U$ at a cusp of degree $1$ up to order
$10$, and at each of the $99$ points of degree $10$, and we \gitlink{computations/d31b_C74_prefix_rank_driver.py}{check} that the
restriction maps have rank $10$ for all the $\binom{27}{10}=8436285$ divisors of a) (with the program
\githubbare{computations/d31b_C74_prefix_ranks.cpp}), and for all the $99$ divisors of b).
\end{proof}

\begin{proposition}\label{prop:74}
The group $\torz{74}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(37)$, $J=J_1(37)$, $c_0$ and $\gamma$ be as in \Cref{lem:sw-74-J}. Let $E/K$ have a point $R$ of order $74$, where
$[K:\Q]=10$. Put $P=2R$, of order $37$, let $\phi:E\to E_\phi=E/\dm{37R}$, which is defined over $K$, and $P_\phi=\phi(P)$.
Let $D$ and $D_\phi$ be the trace divisors of $(E,P)$ and $(E_\phi,P_\phi)$ on $X$. By \Cref{rem:exactdegree}, $D$ is a
closed point of degree $10$. As $E(K)$ has a point of order $74$, \Cref{lem:CM} shows that $E$ has no complex
multiplication. Note that for every effective rational divisor $B$ of degree $10$ on $X$ the class $\gamma[D-B]$ lies in
$\gamma J(\Q)$, which is finite by \Cref{lem:sw-74-J}~a). We consider the reduction $\overline D$ of $D$ modulo $2$.

Suppose first that $\overline D$ is cuspidal. Then it is supported on the cusps of degree $1$, so it is the reduction of a rational
cuspidal divisor $C$, and \Cref{lem:sw-74-fi} and \Cref{lem:sw-74-ranks}~a) give $D=C$, which is impossible. So $\overline D=D'+C'$ with
$D'\neq0$, and by \Cref{lem:sw-74-J}~c), $D'$ is a single closed point of degree $6$, $7$, $9$ or $10$ with multiplicity $1$, and
$C'$ is supported on the cusps of degree $1$. Let $C$ be the rational cuspidal divisor with $\overline C=C'$.

The class $\gamma[D-10\,c_0]$ is torsion, so $A_3\gamma[D-10\,c_0]=0$ by \Cref{prop:tools}~b). As $\gamma c_0$ and
$\gamma C$ are rational cuspidal divisors, $A_3\gamma c_0=A_3\gamma C=0$ as divisors by \Cref{prop:tools}~c), so
$\gamma A_3(D-C)$ is principal, and so is its reduction $\gamma A_3D'$. As $\gamma A_3$ commutes with the diamond operators,
\Cref{lem:sw-74-J}~d) shows that $D'$ lies in one of the orbits of lengths $3$, $2$ and $1$ of \Cref{lem:sw-74-J}~c), of degree
$6$, $9$ and $9$, or has degree $10$.

If $\deg D'\in\{6,9\}$, then $C$ has degree $10-\deg D'\leq4$, and $g=\dm{10}$ fixes the reduction $D'$ of $D-C$ by
\Cref{lem:sw-74-J}~e). The automorphism $g$ has odd order $3$, it acts trivially on $J(\Q)[2]=0$, $(g-1)J(\Q)$ is finite, and
$\gon_\Q X=18>10+\deg C$. So \Cref{lem:stab}~d) gives $gD=D$. As $E$ has no complex multiplication, \Cref{lem:orbits} shows that
$3$ divides $\deg D=10$, which is a contradiction.

Finally, suppose that $D'=\overline D$ is a closed point of degree $10$. By \Cref{subsec:trace}, $\overline D$ is the reduction
of $(E,P)$ modulo a prime $\mathfrak p$ of $K$ above $2$ which is unramified with residue field $\F_{2^{10}}$, so $\mathfrak p$ is
the only prime of $K$ above $2$, and $E$ has good reduction at $\mathfrak p$. By \Cref{lem:sw-twoisog}~a) the reduction is
ordinary. As in the proof of \Cref{prop:66}, the reduction of $D_\phi$ is $\overline D$ or $\dm2\overline D$, and both are
closed points of degree $10$. Applying \Cref{lem:sw-74-fi} and \Cref{lem:sw-74-ranks}~b) to $D_\phi$ and $D$, respectively
$\dm2D$, we get $D_\phi=D$, respectively $D_\phi=\dm2D$. As in the proof of \Cref{prop:66}, it follows that
$E_\phi\simeq E^\sigma$ over $K$ for an automorphism $\sigma$ of $K$ with $\sigma(\mathfrak p)=\mathfrak p$, which
contradicts \Cref{lem:sw-twoisog}~b).
\end{proof}

\section{Formal immersion at the prime \texorpdfstring{$2$}{2}}\label{sec:formal}

In this section we show that the groups $\torz n$ for $n\in\{49,51,55,75,77,85,91,93\}$ are not subgroups of the
torsion of an elliptic curve over a number field of degree $10$. These levels were treated in degrees at most $9$ in
\cite[Sections 7 and 8]{N69}, and we follow the arguments given there. We reduce the trace divisor $D$ modulo $2$
and write its reduction as $D'+C'$ (\Cref{subsec:sieve}). The reductions with $D'\neq0$ are excluded with the Hecke
sieve, and for $n\in\{77,85,91,93\}$, where $J_1(n)$ has positive rank, with a variant of it which uses elements of the
Hecke algebra with finite image on the Mordell-Weil group. Except for $n\in\{91,93\}$ there are non-cuspidal closed
points of degree $10$ on $X_1(n)_{\F_2}$, which play no role in degree $9$. The entirely cuspidal reductions are
excluded with the formal immersion criterion of \Cref{prop:cartier}, except for $n=49$ and $n=75$, where
\Cref{prop:main}~b) applies, and $n=55$, where reduction modulo $2$ is injective on $J_1(55)(\Q)$. For $n=91$ and $n=93$
the argument of \cite[Proposition 8.5]{N69}, which uses \Cref{lem:stab}~c), would need $\gon_\C X_1(n)>2(10+10)=40$, which
we do not know. For $n=91$ we replace it by a relative version of \Cref{prop:cartier} (\Cref{lem:fi-relative}), and for $n=93$
we combine it with a descent to $X_1(31)$ and with \Cref{prop:cartier}.

\subsection{The curve \texorpdfstring{$X_1(49)$}{X1(49)}}\label{subsec:fi-49}

\begin{lemma}\label{lem:fi-49-points}
The non-cuspidal closed points of $X_1(49)_{\F_2}$ of degree at most $10$ are $42$ points of degree $9$, which form $2$
diamond orbits, and $126$ points of degree $10$, which form $6$ diamond orbits. For each of these points $P$ the
divisor $A_3P$ is not principal.
\end{lemma}

\begin{proof}
No elliptic curve over $\F_{2^e}$ with $e\leq 8$ has a point of order $49$ (see the proof of
\cite[Proposition 7.7]{N69}). We \gitlink{next_cases_20261030/cyclic_primepowers/pp49_finite_sieve.m}{compute} the
non-cuspidal closed points of degree $9$ and $10$ and their diamond orbits, and that $A_3P$ is not principal for a
representative $P$ of each of the $8$ orbits. As $A_3$ commutes with the diamond operators, this proves the lemma.
\end{proof}

\begin{proposition}\label{prop:49}
The group $\torz{49}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(49)$, let $D$ be the trace divisor of a point of order $49$ over a number field of degree $10$, and let
$D'+C'$ be its reduction modulo $2$. The group $J_1(49)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}, and
$\gon_\Q X=21>20$ \cite[Theorem D]{Varivoda26}, so $D'\neq0$ by \Cref{prop:main}~b) with $p=2$. By
\Cref{lem:fi-49-points}, either $D'$ is a closed point of degree $10$ and $C'=0$, or $D'$ is a closed point of degree $9$
and $C'$ is a cusp of degree $1$. The cusps of degree $1$ of $X_{\F_2}$ are the reductions of the $21$ rational cusps of
$X$ (see the proof of \cite[Proposition 7.7]{N69}), so $3$ is admissible for $C'$, and the Hecke sieve (\Cref{subsec:sieve}) gives
$[A_3D']=0$, which contradicts \Cref{lem:fi-49-points}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(51)$}{X1(51)}}\label{subsec:fi-51}

\begin{lemma}\label{lem:fi-51-points}
The non-cuspidal closed points of $X_1(51)_{\F_2}$ of degree at most $10$ are $80$ points of degree $9$, which form $5$
diamond orbits, and $64$ points of degree $10$, which form $4$ diamond orbits. For each of these points $P$ the
divisor $A_5P$ is not principal.
\end{lemma}

\begin{proof}
No elliptic curve over $\F_{2^e}$ with $e\leq8$ has a point of order $51$ (see the proof of
\cite[Proposition 7.9]{N69}). We \gitlink{next_cases_20261030/cyclic_further/C51/further51_finite_sieve.m}{compute} the
non-cuspidal closed points of degree $9$ and $10$ and their diamond orbits, and that $A_5P$ is not principal for a
representative $P$ of each of the $9$ orbits.
\end{proof}

\begin{lemma}\label{lem:fi-51-cusps}
Let $X=X_1(51)$ and $U=(\Cart-1)H^0(X_{\F_2},\Omega^1)$. The closed cusps of $X_{\F_2}$ have degrees $1^{16},2^8,8^4$
\cite[Proposition 7.9]{N69},
and the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective for each of the
\[
[t^{10}](1-t)^{-16}(1-t^2)^{-8}(1-t^8)^{-4}=9656144
\]
effective cuspidal divisors $\overline C$ of degree $10$ on $X_{\F_2}$.
\end{lemma}

\begin{proof}
The curve $X$ has genus $65$, and $U$ has dimension $62$. In the proof of \cite[Proposition 7.9]{N69} we
\gitlink{next_cases_20261030/cyclic_further/C51/inputs/degree9/generic_cartier_completion_export.m}{computed} the
subspaces $\Omega(m\overline c)$ for the closed cusps $\overline c$ with $m\deg\overline c\leq8$. From them we
\gitlink{next_cases_20261030/cyclic_further/C51/further51_replay_old_jets.py}{check} that the restriction of $U$ is
surjective at each of the $9655880$ divisors $\sum_{\overline c}m_{\overline c}\overline c$ of degree $10$ with
$m_{\overline c}\deg\overline c\leq8$ for every $\overline c$. The remaining $264$ divisors are $10\overline c$ and
$9\overline c+\overline c'$ with distinct cusps $\overline c,\overline c'$ of degree $1$, and $5\overline r$ with
$\overline r$ of degree $2$. The diamond operator $\dm5$ generates $\Delta(51)$, it
\gitlink{next_cases_20261030/cyclic_further/C51/further51_cusp_orbits.py}{acts} transitively on the $16$ cusps of degree
$1$ and on the $8$ cusps of degree $2$, and $U$ is stable under it. So it suffices to consider $10\overline{c_0}$, the
$15$ divisors $9\overline{c_0}+\overline c'$ and $5\overline{r_0}$, where $\overline{c_0}$ is the reduction of the standard cusp
$c_0$ and $\overline{r_0}$ is a fixed cusp of degree $2$. We \gitlink{next_cases_20261030/cyclic_further/C51/further51_new_jets.m}{compute}
the subspaces $\Omega(10\overline{c_0})$ and $\Omega(5\overline{r_0})$, in a common basis of $H^0(X_{\F_2},\Omega^1)$ with
the subspaces above, and that the restriction of $U$ is surjective at these $17$ divisors.
\end{proof}

\begin{proposition}\label{prop:51}
The group $\torz{51}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(51)$, let $D$ be the trace divisor of a point of order $51$ over a number field of degree $10$, and let
$D'+C'$ be its reduction modulo $2$. The group $J_1(51)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}.

Suppose first that $D'\neq0$. By \Cref{lem:fi-51-points}, either $D'$ is a closed point of degree $10$ and $C'=0$, or $D'$
is a closed point of degree $9$ and $C'$ is a cusp of degree $1$, which is the reduction of one of the $16$ rational
cusps of $X$. So $5$ is admissible for $C'$, and the Hecke sieve gives $[A_5D']=0$, which contradicts
\Cref{lem:fi-51-points}. So $D'=0$, and \Cref{prop:cartier} with $H=\{1\}$, $r=1$ and $\psi_1=1$, together with
\Cref{lem:fi-51-cusps}, gives a contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(55)$}{X1(55)}}\label{subsec:fi-55}

In degree $10$ the formal immersion criterion is not needed for $X_1(55)$, as the gonality is large enough once we
know that reduction modulo $2$ is injective on the rational torsion of the Jacobian. We use the quotient
$Y=X_1(55)/\dm{16}$ of \cite[Lemma 7.10]{N69}, which has genus $17$ and good reduction at $2$.

\begin{lemma}\label{lem:fi-55-inj}
Reduction modulo $2$ is injective on $J_1(55)(\Q)$.
\end{lemma}

\begin{proof}
The group $J_1(55)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}, and every torsion point in the kernel of reduction modulo
$2$ has order a power of $2$, so it suffices to consider $J_1(55)(\Q)[2^\infty]$, which is isomorphic to
$\torz2\times\torz{16}$ \cite[Theorem 4.13 and Table 2]{DEHMZ}. Let $\pi:X_1(55)\to Y$ be the quotient map. In the proof of
\cite[Proposition 7.11]{N69} we \gitlink{continuation_20261030b/C55/inputs/N55_quotient_injectivity_D9_v2.m}{computed}
that $J_Y(\F_2)\simeq(\torz5)^2\times\torz{10}\times\torz{1200}$ and that the reductions of the rational cuspidal divisors
generate a subgroup isomorphic to $\torz5\times\torz{10}\times\torz{1200}$, whose $2$-primary part has order $32$. The
group $J_Y(\Q)$ is finite, as $J_Y$ is a quotient of $J_1(55)$, and it contains the classes of the rational cuspidal
divisors, so the image of $J_Y(\Q)[2^\infty]$ under reduction has order at least $32$. As $\pi_*\pi^*=5$, the map $\pi^*$
is injective on $J_Y(\Q)[2^\infty]$, so this group has order at most $32$. Hence $J_Y(\Q)[2^\infty]$ has order $32$,
reduction modulo $2$ is injective on it, and $\pi^*$ maps it isomorphically onto $J_1(55)(\Q)[2^\infty]$. If $z=\pi^*y\in J_1(55)(\Q)[2^\infty]$ reduces to $0$, then so does $\pi_*z=5y$. So $5y=0$, and as
$y$ has order a power of $2$, we get $y=0$ and $z=0$.
\end{proof}

\begin{lemma}\label{lem:fi-55-points}
The non-cuspidal closed points of $X_1(55)_{\F_2}$ of degree at most $10$ are $20$ points of degree $7$, which form a
single diamond orbit, $40$ points of degree $9$, which form $2$ diamond orbits, and $100$ points of degree $10$, which
form $5$ diamond orbits. For each of these points $P$ the divisor $A_3P$ is not principal.
\end{lemma}

\begin{proof}
For the points of degree at most $9$ this is shown in the proof of \cite[Proposition 7.11]{N69}. We
\gitlink{computations/contb55_census.m}{compute} that exactly $50$ elliptic curves over $\F_{2^{10}}$ have a point of
order $55$, that their $j$-invariants form $5$ Frobenius orbits of length $10$, and that their subgroup of order $55$
is cyclic. This gives $100$ closed points of degree $10$, and the $20$ generators of the subgroup of order $55$ up
to sign are permuted transitively by the diamond operators, so they form $5$ diamond orbits. For a representative $P$ of
each of them we compute $T_3P$ from the $4$ isogenies of degree $3$ of an elliptic curve representing $P$. It consists
of a closed point of degree $10$ and one of degree $30$, or, for one orbit, of $4$ closed points of degree $10$, each
with multiplicity $1$, and we compute that $\ell(A_3P)=0$ (for the orbits
\gitlink{computations/contb55_source_case1.m}{1}, \gitlink{computations/contb55_source_case2.m}{2},
\gitlink{computations/contb55_source_case3.m}{3}, \gitlink{computations/contb55_source_case4.m}{4} and
\gitlink{computations/contb55_source_case5.m}{5}).
\end{proof}

\begin{proposition}\label{prop:55}
The group $\torz{55}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(55)$, let $D$ be the trace divisor of a point of order $55$ over a number field of degree $10$, and let
$D'+C'$ be its reduction modulo $2$. The group $J_1(55)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}. The Galois orbits of
cusps of $X$ and the closed cusps of $X_{\F_2}$ both have degrees $1^{20},4^5,10^2,20$, and we
\gitlink{continuation_20261030b/C55/cusp_audit.py}{check} that every closed cusp of $X_{\F_2}$ is the reduction of a
Galois orbit of cusps of the same degree.

Suppose first that $D'\neq0$. By \Cref{lem:fi-55-points}, $D'$ is a closed point of degree $7$, $9$ or $10$, and $C'$
is a cuspidal divisor of degree $3$, $1$ or $0$, so it is supported on the cusps of degree $1$, which are the
reductions of the $20$ rational cusps. So $3$ is admissible for $C'$, and the Hecke sieve gives $[A_3D']=0$, which
contradicts \Cref{lem:fi-55-points}.

So $D'=0$, and $C'$ is the reduction of an effective rational cuspidal divisor $C$ of degree $10$. The class
$[D-C]\in J_1(55)(\Q)$ reduces to $0$, so $D\sim C$ by \Cref{lem:fi-55-inj}. As Abramovich's bound gives
$\gon_\Q X\geq\gon_\C X>14.28>10$, \Cref{lem:closed} gives $D=C$, which is a contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(75)$}{X1(75)}}\label{subsec:fi-75}

We use the quotient $Y=X_1(75)/\dm{26}$ of \cite[Section 7.6]{N69}, which has genus $73$ and good reduction at $2$, and
parametrizes elliptic curves with a point of order $25$ and a cyclic subgroup of order $3$. Its model over $\F_2$ is
obtained by adjoining to the function field of $X_1(25)_{\F_2}$ the common $x$-coordinate $x_3$ of the non-zero points of
a subgroup of order $3$ of the universal ordinary elliptic curve $y^2+xy=x^3+a_2x^2+1/j$, which satisfies
$x_3^4+x_3^3+1/j=0$. We write $\pi:X_1(75)\to Y$ for the quotient map, and $A_7=T_7-1-7\dm7$ also for the operator on $Y$.

\begin{lemma}\label{lem:fi-75-points}
The non-cuspidal closed points of $X_1(75)_{\F_2}$ of degree at most $10$ are $20$ points of degree $7$, which form a
single diamond orbit, and $120$ points of degree $10$, which form $6$ diamond orbits. For each of these points $P$ the
image $\pi(P)$ is a closed point of $Y_{\F_2}$ of the same degree as $P$, and the divisor $A_7\pi(P)$ on $Y_{\F_2}$ is not
principal.
\end{lemma}

\begin{proof}
For the points of degree at most $9$ this is shown in the proof of \cite[Proposition 7.13]{N69}. We
\gitlink{continuation_20261030b/C75/cont75_census10.m}{compute} that among the $2053$ elliptic curves over
$\F_{2^{10}}$ up to isomorphism exactly $60$ have a point of order $75$, that their $j$-invariants form $6$ Frobenius
orbits of length $10$, and that each of them has $E(\F_{2^{10}})\simeq\torz{1050}$. So each of them has a unique
subgroup of order $75$, whose $20$ generators up to sign are permuted transitively by the diamond operators, which gives
$120$ closed points of degree $10$ in $6$ diamond orbits. The degree of $\pi(P)$ divides that of $P$. For $P$ of degree
$10$ the $j$-invariant of $P$ generates $\F_{2^{10}}$, and for $P$ of degree $7$ the point $\pi(P)$ is not defined over
$\F_2$, as no elliptic curve over $\F_2$ has a point of order $25$. So in both cases $\pi(P)$ has the same degree as $P$.
For a representative
$P$ of each orbit of points of degree $10$ we compute $T_7\pi(P)$ from the $8$ isogenies of degree $7$ of an elliptic curve
representing $P$, carrying along the point of order $25$ and the subgroup of order $3$. It consists of $2$ closed points of
degree $10$ and $2$ of degree $30$, each with multiplicity $1$, and we compute that $\ell(A_7\pi(P))=0$ (for the orbits
\gitlink{continuation_20261030b/C75/cont75_nc10_job1_v2.m}{1 and 2}, \gitlink{continuation_20261030b/C75/cont75_nc10_job2_v2.m}{3
and 4}, and \gitlink{continuation_20261030b/C75/cont75_nc10_job3_v2.m}{5 and 6}). As $A_7$ commutes with the diamond
operators, this proves the lemma.
\end{proof}

\begin{proposition}\label{prop:75}
The group $\torz{75}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $75$ over a number field of degree $10$, and let $D'+C'$ be its reduction
modulo $2$. We have $\rk J_1(75)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ}, and Abramovich's bound gives
$\gon_\Q X_1(75)>23.80>20$. So by \Cref{prop:main}~b) the reduction of $D$ is not entirely cuspidal, i.e.\ $D'\neq0$.

By \Cref{lem:fi-75-points}, $D'$ is a closed point $P$ of degree $7$ and $C'$ has degree $3$, or $P$ has degree $10$ and
$C'=0$. The closed cusps of $X_1(75)_{\F_2}$ of degree at most $3$ have degrees $1^{20},2^{10}$, and we
\gitlink{continuation_20261030b/C75/cont75_verify_cusps_v2.py}{check} that they are the reductions of Galois orbits of
cusps of $X_1(75)$ of the same degree. So $C'$ is the reduction of an effective rational cuspidal divisor $C$. The group
$J_Y(\Q)$ is finite, as $J_Y$ is a quotient of $J_1(75)$, so $A_7$ annihilates it by \Cref{prop:tools}~b), and
$A_7(\pi_*C)=A_7c_0=0$ by \Cref{prop:tools}~c). Hence $[A_7(\pi_*D-10c_0)]=0$, and its reduction gives
$[A_7\pi_*P]=0$. As $\pi_*P=\pi(P)$ by \Cref{lem:fi-75-points}, this contradicts \Cref{lem:fi-75-points}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(77)$}{X1(77)}}\label{subsec:fi-77}

\begin{lemma}\label{lem:fi-77-Y}
Let $H\subseteq\Delta(77)$ be the subgroup of order $5$ generated by $\dm{36}$, let $Y=X_1(77)/H$, let
$\pi:X_1(77)\to Y$ be the quotient map, and let $\delta$ be the automorphism of $Y$ induced by $\dm2$.
\begin{itemize}
\item[a)] The curve $Y$ has genus $37$ and good reduction at $2$, and $Y\to X_0(77)$ is an unramified cyclic cover of
degree $6$, also over $\F_2$, whose group of automorphisms is generated by $\delta$. The automorphism of $Y$ induced by
$\dm3$ is $\delta^{-1}$.
\item[b)] The group $T_2J_Y(\Q)$ is finite.
\item[c)] The closed cusps of $X_1(77)_{\F_2}$ have degrees $1^{30},3^{10},10^3,30$. Those of degree $1$, $3$ and $10$ map to
the $6$ rational cusps of $Y_{\F_2}$ above the cusp of width $77$ of $X_0(77)$, to the $2$ closed cusps of degree $3$ above
the cusp of width $11$, and to the $3$ closed cusps of degree $2$ above the cusp of width $7$, respectively. In particular
the push-forward to $Y_{\F_2}$ of a closed cusp of degree $10$ is $5\overline r$ for a closed cusp $\overline r$ of degree $2$.
\end{itemize}
\end{lemma}

\begin{proof}
The first two assertions of a) are \cite[Lemma 7.15]{N69}. The group $\Delta(77)/H$ has order $6$, and as $2^6\equiv36^2$
and no smaller positive power of $2$ is congruent to $\pm36^i$ modulo $77$, it is generated by $\dm2$. As
$36^3\equiv-6\pmod{77}$, we have $\dm2\dm3=\dm6\in H$, which proves a). The group $T_2J_1(77)(\Q)$ is finite by
\cite[Lemma 7.14]{N69}. As $\pi_*$ commutes with $T_2$ and $\pi_*\pi^*=5$, we get $5T_2J_Y(\Q)\subseteq\pi_*T_2J_1(77)(\Q)$,
which proves b). The Frobenius elements at $2$ of the cusps of widths $77$, $11$, $7$ and $1$ of $X_0(77)$ in the
cover $Y\to X_0(77)$ are $\delta^0$, $\delta^2$, $\delta^3$ and $\delta^5$ (see \cite[Section 7.7]{N69}), of orders $1$,
$3$, $2$ and $6$, so above them there are $6$ rational cusps, $2$ closed cusps of degree $3$, $3$ of degree $2$ and one of
degree $6$. The cover $X_1(77)\to X_0(77)$ has degree $30$ and is unramified, so the closed cusps of degree $1$, $3$, $10$
and $30$ of $X_1(77)_{\F_2}$ lie above the cusps of widths $77$, $11$, $7$ and $1$, respectively, which gives c), as we
also \gitlink{continuation_20261030b/C77/cusp_audit.py}{check} with the explicit description of the cusps.
\end{proof}

\begin{lemma}\label{lem:fi-77-cusps}
Let $Y$ be as in \Cref{lem:fi-77-Y}, and let $U=\Cart(\Cart-1)H^0(Y_{\F_2},\Omega^1)$. Then $\dim U=32$, and the
restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective for each of the
\[
\sum_{r=0}^{3}(r+1)\tbinom{15-3r}{5}=4989
\]
effective divisors $\overline C$ of degree $10$ supported on the $6$ rational cusps and the $2$ closed cusps of degree $3$
of \Cref{lem:fi-77-Y}~c), and for the $3$ divisors $5\overline r$, where $\overline r$ is a closed cusp of degree $2$ of
\Cref{lem:fi-77-Y}~c).
\end{lemma}

\begin{proof}
We use the model of $Y_{\F_2}$ constructed after \cite[Lemma 7.15]{N69}, on which we
\gitlink{computations/contb77_fi10.m}{compute} the action of the automorphisms of $Y$ over $X_0(77)$ on
$H^0(Y_{\F_2},\Omega^1)$, which commutes with $\Cart$, and $\dim U=32$. We use the subspaces $\Omega(jP)$ for $j\leq8$ at
the rational cusps $P$ from the proof of \cite[Proposition 7.16]{N69}, and we compute the subspaces $\Omega(jP)$ for
$j\in\{9,10\}$ at a rational cusp, for $j\leq3$ at a cusp of degree $3$ and for $j=5$ at a cusp of degree $2$, which we
transport to the other cusps of the same degree with these automorphisms. From these we check that the restriction of $U$
is surjective at all the $4992$ divisors of the lemma.
\end{proof}

\begin{lemma}\label{lem:fi-77-points}
Let $Y$, $\pi$ and $\delta$ be as in \Cref{lem:fi-77-Y}. The non-cuspidal closed points of $X_1(77)_{\F_2}$ of degree at
most $10$ are $90$ points of degree $10$, which form $3$ diamond orbits. For each of these points $P$ the image
$Q=\pi(P)$ is a closed point of $Y_{\F_2}$ of degree $10$, and the divisor
\[
B=T+2\delta T-7Q-2\delta Q-3\delta^{-1}Q,\qquad T=T_3Q,
\]
on $Y_{\F_2}$ is not principal.
\end{lemma}

\begin{proof}
No elliptic curve over $\F_{2^e}$ with $e\leq9$ has a point of order $77$ (see the proof of \cite[Lemma 7.14]{N69}). We
\gitlink{computations/contb77_census.m}{compute} that exactly $30$ elliptic curves over $\F_{2^{10}}$ have a point of
order $77$, that each of them has $E(\F_{2^{10}})\simeq\torz{1078}$, and that their $j$-invariants form $3$ Frobenius
orbits of length $10$. The $30$ generators up to sign of the unique subgroup of order $77$ of each of them are permuted
transitively by the diamond operators, which gives $90$ closed points of degree $10$ in $3$ diamond orbits. As the
$j$-invariant of $P$ generates $\F_{2^{10}}$, the image $Q$ has degree $10$.

Our model of $Y_{\F_2}$ is a double cover of $X_1(7)\times_{X(1)}X_0(11)$, given by an Artin-Schreier equation, and its
automorphism over this curve is $\delta^3$. We compute the images on $X_1(7)\times_{X(1)}X_0(11)$ of $P$ and of the targets
of the $4$ isogenies of degree $3$ of an elliptic curve representing $P$, from the Tate normal form of the point of order
$7$ and the $j$-invariants of the curve and of its quotient by the subgroup of order $11$. So each closed point occurring in
$T$ is determined up to $\delta^3$. Replacing $Q$ by $\delta^3Q$ replaces $B$ by $\delta^3B$, so we may fix $Q$, and we test
all the possible choices of the closed points in $T$. For the representatives of the $3$ orbits the kernels of the
isogenies of degree $3$ form Frobenius orbits of lengths $(1,3)$, $(1,1,1,1)$ and $(1,3)$, the corresponding closed points
have degrees $10$ and $30$, each with multiplicity $1$, and there are $4$, $16$ and $4$ choices. We compute that
$\ell(B)=0$ in all these $24$ cases (for the orbits \gitlink{computations/contb77_nc_case1_v3.m}{1},
\gitlink{computations/contb77_nc_case2_v3.m}{2} and \gitlink{computations/contb77_nc_case3_v3.m}{3}). As $T_3$ commutes with
the diamond operators, this proves the lemma.
\end{proof}

\begin{proposition}\label{prop:77}
The group $\torz{77}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $77$ over a number field of degree $10$, let $D'+C'$ be its reduction
modulo $2$, and let $Y$, $\pi$ and $\delta$ be as in \Cref{lem:fi-77-Y}.

Suppose first that $D'=0$. As $C'$ has degree $10$, it is supported on the closed cusps of degree $1$ and $3$, or it is a
single closed cusp of degree $10$. By \Cref{lem:fi-77-Y}~c), the reduction of $\pi_*D$ is then one of the divisors of
\Cref{lem:fi-77-cusps}. The group $T_2J_Y(\Q)$ is finite by \Cref{lem:fi-77-Y}~b), and we apply \Cref{prop:cartier} with
$r=1$ and $\psi_1=T_2$. By the Eichler-Shimura relation $T_2^*=\Cart\dm2^*$ on $H^0(Y_{\F_2},\Omega^1)$, and as $\dm2^*$
is invertible and commutes with $\Cart$, we get
\[
(\Cart-1)T_2^*H^0(Y_{\F_2},\Omega^1)=\Cart(\Cart-1)H^0(Y_{\F_2},\Omega^1).
\]
So \Cref{lem:fi-77-cusps} and \Cref{prop:cartier} give a contradiction.

So $D'\neq0$, and by \Cref{lem:fi-77-points} the divisor $D'$ is a closed point $P$ of degree $10$ and $C'=0$, and the
reduction of $\pi_*D$ is $Q=\pi(P)$. As $T_2J_Y(\Q)$ is finite, the operator $A_3T_2$ annihilates $J_Y(\Q)$ by
\Cref{prop:tools}~b). By the Eichler-Shimura relation $T_2=F+\delta V$ on $J_{Y,\F_2}$, and as the Frobenius $F$ is the
identity on $J_Y(\F_2)$ and $VF=2$, the operator $T_2$ acts on $J_Y(\F_2)$ as $1+2\delta$. By \Cref{lem:cuspHecke} we have
$A_3c_0=A_3\delta c_0=0$ as divisors. So reducing $A_3T_2[\pi_*D-10c_0]=0$ modulo $2$ we obtain $[(1+2\delta)A_3Q]=0$. As
$\dm3$ acts on $Y$ as $\delta^{-1}$, we have $(1+2\delta)A_3Q=B$, with $B$ as in \Cref{lem:fi-77-points}, which is a
contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(85)$}{X1(85)}}\label{subsec:fi-85}

For the levels $85$ and $93$ we compute, as in \cite[Section 8]{N69}, with the model of $X_1(n)$ given by $q$-expansions
(\Cref{subsec:hecke}). The reductions modulo $2$ of a basis of the lattice of cusp forms of weight $2$ on $\Gamma_1(n)$ with
integral $q$-expansions form a basis of $H^0(X_1(n)_{\F_2},\Omega^1)$, and we compute the Hecke and diamond operators on
it. On $q$-expansions with coefficients in $\F_2$ the Cartier operator acts as Atkin's operator
$\sum_ja_jq^j\mapsto\sum_ja_{2j}q^j$ (see \cite[Section 7]{N69}), which is also the reduction modulo $2$ of $T_2$, as $n$ is
odd. At each rational cusp $c$ we use the local parameter obtained from the parameter $q$ at the cusp $\infty$ with a
diamond operator, and for $j\geq1$ we write $\lambda_{c,j}(\omega)$ for the $j$-th coefficient of the expansion of a
differential $\omega$ at $c$, i.e.\ $\omega=\sum_{j\geq1}\lambda_{c,j}(\omega)q^{j-1}dq$ near $c$. If
$\overline C=\sum_cm_c\overline c$ is supported on the rational cusps, then the restriction of a subspace $U$ of
$H^0(X_1(n)_{\F_2},\Omega^1)$ to $\overline C$ is surjective if and only if the linear forms $\lambda_{c,j}$ with
$1\leq j\leq m_c$ are linearly independent on $U$.

\begin{lemma}\label{lem:fi-85-MW}
Put $k_2(X)=(X^2+2X-1)(X^2+2X+1)$ and $k_3(X)=(X^2+4X+2)(X^2+2X+2)$. Then the groups $(\dm2-1)J_1(85)(\Q)$,
$k_2(T_2)J_1(85)(\Q)$ and $k_3(T_3)J_1(85)(\Q)$ are finite.
\end{lemma}

\begin{proof}
By the proof of \cite[Proposition 8.5]{N69}, the factors of $J_1(85)$ outside the winding quotient are $2$ factors of
dimension $2$, whose characters are trivial on $\dm2$, and all the other factors have finitely many rational points. This
gives the first claim. We
\gitlink{continuation_20261030c/C85/inherited_degree9/prime_orders/continued_20261026/composite85/rational_cusp_FI_positive.m}{compute}
that the characteristic polynomials of $T_2$ on these $2$ factors are $X^2+2X-1$ and $X^2+2X+1$, and those of $T_3$ are
$X^2+4X+2$ and $X^2+2X+2$. So $k_2(T_2)$ and $k_3(T_3)$ act as $0$ on these factors, which proves the other claims.
\end{proof}

\begin{lemma}\label{lem:fi-85-cusps}
Let $X=X_1(85)$ and
\[
U=(\Cart-1)\bigl(k_2(T_2)^*H^0(X_{\F_2},\Omega^1)+k_3(T_3)^*H^0(X_{\F_2},\Omega^1)\bigr),
\]
with $k_2,k_3$ as in \Cref{lem:fi-85-MW}. The closed cusps of $X_{\F_2}$ have degrees $1^{32},4^8,8^8$
\cite[Proposition 8.5]{N69}, and the restriction
map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective for every effective cuspidal divisor $\overline C$ of
degree $10$ on $X_{\F_2}$.
\end{lemma}

\begin{proof}
As $k_2(X)\equiv X^4+1$ and $k_3(X)\equiv X^4\pmod 2$, the space $U$ is spanned by the images of $(T_2-1)(T_2^4+1)$ and
$(T_2-1)T_3^4$ on the reductions of the $q$-expansions, and we
\gitlink{continuation_20261030c/C85/contc85_cusp_blocks.py}{compute} that it has dimension $198$. It is stable under the
diamond operators, as they commute with $\Cart$ and with the Hecke operators, so it suffices to prove the claim for one
divisor in each diamond orbit.

Suppose first that $\overline C=\sum_cm_c\overline c$ is supported on the $32$ rational cusps. The diamond operators act
transitively on them, so we may assume that $m_\infty$ is the largest multiplicity, and then $m_c\leq5$ for $c\neq\infty$.
We compute the $165$ linear forms $\lambda_{\infty,j}$ with $j\leq10$
and $\lambda_{c,j}$ with $j\leq5$ for the other $31$ rational cusps $c$ on $U$. They span a space of dimension $152$. For a
linear relation between them let $j_c$ be the largest $j$ for which $\lambda_{c,j}$ occurs in it, with $j_c=0$ if there is
none, and put $w=\max_cj_c+\sum_{c\neq\infty}j_c$. We \gitlink{continuation_20261030c/C85/contc85_cusp_FI.py}{check}
that $w\geq32$ for each of the $2^{13}-1=8191$ non-trivial linear relations. A relation between the forms $\lambda_{c,j}$
with $j\leq m_c$ would have $j_c\leq m_c\leq m_\infty$ for every $c$, and hence $w\leq m_\infty+\sum_{c\neq\infty}m_c=10$. So
these forms are linearly independent on $U$.

Suppose now that $\overline C$ contains a cusp of degree $4$ or $8$. The diamond operators act transitively on the $8$
cusps of degree $4$, and the $8$ cusps of degree $8$ form $2$ diamond orbits. So we may assume that $\overline C$ is the
sum of a fixed cusp of degree $4$ and a divisor of degree $6$ on the rational cusps, or of a fixed cusp of degree $4$, one
of the $8$ cusps of degree $4$ and a divisor of degree $2$ on the rational cusps, or of one of $2$ fixed cusps of degree
$8$ and a divisor of degree $2$ on the rational cusps. We compute the expansions of the differentials at these cusps, to
$2$ coefficients at the cusps of degree $4$ and to $1$ coefficient at the cusps of degree $8$, from the Tate curves
$E(q^{17})$ with the point $\zeta_5q$ (\gitlink{continuation_20261030c/C85/contc85_arc_q4.m}{degree $4$}), $E(q^5)$ with
the point $\zeta_{17}q$ (\gitlink{continuation_20261030c/C85/contc85_arc_q8width5.m}{degree $8$}) and $E(q)$ with the
point $\zeta_{85}$ (\gitlink{continuation_20261030c/C85/contc85_arc_q8width1.m}{degree $8$}), using the modular units
of \cite[Sections 2 and 2.1]{DvH}, and we \gitlink{continuation_20261030c/C85/contc85_cusp_FI.py}{check} that the
restriction of $U$ is surjective at each of the
\[
\tbinom{37}{6}+8\tbinom{33}{2}+2\tbinom{33}{2}=2330064
\]
divisors of these forms.
\end{proof}

\begin{lemma}\label{lem:fi-85-points}
The non-cuspidal closed points of $X_1(85)_{\F_2}$ of degree at most $10$ are $160$ points of degree $9$, which form $5$
diamond orbits, and $128$ points of degree $10$, which form $4$ diamond orbits. Put $\sigma=\dm2^{-1}$, $\tau=\dm3$ and
$A_3=T_3-1-3\tau$. For each of these points $P$ the divisor
\[
B=A_3(\sigma P-P)=\sigma T-T-\sigma P+P-3\sigma\tau P+3\tau P,\qquad T=T_3P,
\]
is not principal.
\end{lemma}

\begin{proof}
For the points of degree at most $9$ this is shown in the proof of \cite[Proposition 8.5]{N69}. We
\gitlink{computations/contc_parent_source_census.py}{compute} that the non-cuspidal closed points of degree $10$ come from
elliptic curves over $\F_{2^{10}}$ with $1020$ points, whose $j$-invariants form $4$ Frobenius orbits of length $10$ and
whose groups of points are cyclic. This gives $128$ closed points of degree $10$, which form $4$ diamond orbits of length
$32$. For a representative $P$ of each orbit, $T_3P$ consists of a closed point of degree $10$ and one of degree $30$, each
with multiplicity $1$, so $B$ has positive and negative parts of degree $80$. As in \cite[Section 8]{N69} we
\gitlink{continuation_20261030c/C85/contc85_jets10.m}{compute} local parameters at $P$ and at the points of $T_3P$ from the
deformation $a_6\mapsto a_6+t$ of the corresponding ordinary elliptic curves, and their images on the model given by
$q$-expansions, of genus $225$, from the modular units of \cite[Sections 2 and 2.1]{DvH}. On this model we compute $\sigma
P$, $\tau P$ and $\sigma\tau P$ with the diamond operators, using that the diamond operator $\dm a$ of this model
corresponds to $\dm a^{-1}$ on the moduli problem, which we
\gitlink{continuation_20261030c/C85/inherited_degree9/prime_orders/continued_20261026/composite85/verify_stage1_readonly.py}{verify}
for $a\in\{2,3\}$ by comparing the modular units at the points $q$ and $q^a$ of order $85$ of the Tate curve $E(q^{85})$. We
\gitlink{continuation_20261030c/C85/contc85_R1_sieve.py}{check} with \Cref{lem:mult}, with $\mathcal L=\mathcal M=K_X$,
for which $H^0(X,2K_X)$ has dimension $672$, that $\ell(B)=0$ for these $4$ representatives. As $A_3$ commutes with the
diamond operators, this proves the lemma.
\end{proof}

\begin{proposition}\label{prop:85}
The group $\torz{85}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $85$ over a number field of degree $10$, and let $D'+C'$ be its reduction
modulo $2$.

Suppose first that $D'=0$. By \Cref{lem:fi-85-MW} we may apply \Cref{prop:cartier} with $H=\{1\}$, $r=2$,
$\psi_1=k_2(T_2)$ and $\psi_2=k_3(T_3)$, and by \Cref{lem:fi-85-cusps} it shows that $D$ does not reduce to $C'$, which is a
contradiction.

So $D'\neq0$, and by \Cref{lem:fi-85-points}, either $D'$ is a closed point $P$ of degree $10$ and $C'=0$, or $D'$ is a
closed point $P$ of degree $9$ and $C'$ is a cusp of degree $1$, which is the reduction of a rational cusp $c$. Let $\sigma$,
$\tau$ and $A_3$ be as in \Cref{lem:fi-85-points}. The class
$[\sigma D-D]=(\sigma-1)[D-10c_0]+10[\sigma c_0-c_0]$ is torsion by \Cref{lem:fi-85-MW} and by the Manin-Drinfeld theorem, so it
is annihilated by $A_3$ by \Cref{prop:tools}~b). As $A_3$ annihilates the rational cusps $c$ and $\sigma c$ as divisors, the
reduction of $A_3(\sigma D-D)$ is $A_3(\sigma P-P)$, so $A_3(\sigma P-P)$ is principal. This contradicts
\Cref{lem:fi-85-points}.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(91)$}{X1(91)}}\label{subsec:fi-91}

For $n=91$ we work on a quotient $Y$ of $X_1(91)$ of genus $23$ with an automorphism $\tau$ of order $3$, and use the
element $\tau-1$, which has finite image on $J_Y(\Q)$. As it kills the pull-backs of divisors from $Y/\dm\tau$, the
criterion of \Cref{prop:cartier} fails at the cuspidal divisors which contain such pull-backs. The following lemma shows
that near such a divisor the fibre of the corresponding map to the Jacobian consists only of divisors of this form.

\begin{lemma}\label{lem:fi-relative}
Let $Y=X_1(n)/H$ be as in \Cref{subsec:formal}, let $\tau$ be an automorphism of $Y$ of order $3$ induced by a diamond
operator, let $Z=Y/\dm\tau$, assume that $Z$ has positive genus, and let $\pi:Y\to Z$ be the quotient map. Assume that
$(\tau-1)J_Y(\Q)$ is finite, and put
\[
U=(\Cart-1)(\tau^*-1)H^0(Y_{\F_2},\Omega^1).
\]
Let $A$ be an effective rational divisor of degree $d$ on $Y$, and let $C$ be an effective divisor of degree $d$ on $Y$
defined over $\Q_2$, with the same reduction $\overline C$ modulo $2$ as $A$, such that $(\tau-1)[C-dc_0]$ is torsion.
Suppose that $C=C_0+\pi^*E$ for an effective divisor $E$ of degree $k$ on $Z$ defined over $\Q_2$, such that the morphism
$Z^{(k)}\to Y^{(d)}$, $E'\mapsto C_0+\pi^*E'$, of the smooth models over $\Z_2$ induces a surjection of the completed local
rings at $\overline E$ and $\overline C$. If the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ has rank
$d-k$, then $A\geq C_0$.
\end{lemma}

\begin{proof}
By \Cref{lem:goodred} the curve $Z$ has good reduction at $2$ and $\pi$ extends to the smooth models over $\Z_2$. Put
$\alpha=\tau-1$ and $M=T_2-\dm2$. The class $\alpha[A-C]=\alpha[A-dc_0]-\alpha[C-dc_0]\in J_Y(\Q_2)$ is torsion by
assumption, and it reduces to $0$, as $A$ and $C$ have the same reduction. It is killed by $2$, by the argument behind the
result of Parent recalled in \Cref{subsec:hecke} (see \cite[Section 2.3]{N69}), which is local at $2$. So $M\alpha[A-C]=0$
by \Cref{lem:dyadic}, applied to the N\'eron model of $J_Y$ over $\Z_2$ with $T=T_2$ and $\delta=\dm2$. Consider the
morphism
\[
\Psi:Y^{(d)}\to J_Y,\qquad B\mapsto M\alpha[B-dc_0]
\]
over $\Z_2$. Then $\Psi(A)=\Psi(C)$. As in the proof of \cite[Proposition 7.3]{N69}, the image of the cotangent map of
$\Psi$ at $\overline C$ is the restriction to $\overline C$ of $(\tau^*-1)(\Cart-1)\dm2^*H^0(Y_{\F_2},\Omega^1)$, which equals
$U$, as $\dm2^*$ is invertible and commutes with $\Cart$ and $\tau^*$. By assumption this restriction has dimension $d-k$.
Choose local coordinates $f_1,\dots,f_g$ of $J_Y$ over $\Z_2$ at $\Psi(C)$, vanishing at $\Psi(C)$, such that the
differentials of $f_1\circ\Psi,\dots,f_{d-k}\circ\Psi$ at $\overline C$ are linearly independent. As $Y^{(d)}$ is smooth
over $\Z_2$ of relative dimension $d$, the closed formal subscheme $\mathcal V$ of the formal neighbourhood of $\overline C$
defined by $f_1\circ\Psi,\dots,f_{d-k}\circ\Psi$ is formally smooth over $\Z_2$ of relative dimension $k$, i.e.\ its ring is
isomorphic to $\Z_2[[s_1,\dots,s_k]]$. As $\tau\pi^*=\pi^*$ on $J_Z$, we have
$\Psi(C_0+\pi^*E')=\Psi(C)+M\alpha\pi^*[E'-E]=\Psi(C)$ for every $E'$, so the image of the formal neighbourhood of
$\overline E$ in $Z^{(k)}$, whose ring is isomorphic to $\Z_2[[e_1,\dots,e_k]]$, lies in $\mathcal V$. By assumption the
corresponding homomorphism $\Z_2[[s_1,\dots,s_k]]\to\Z_2[[e_1,\dots,e_k]]$ is surjective, and as both rings are integral
domains of dimension $k+1$, it is an isomorphism. So $\mathcal V$ is the image of the formal neighbourhood of $\overline E$.
The point $A\in Y^{(d)}(\Z_2)$ reduces to $\overline C$ and $\Psi(A)=\Psi(C)$, so it lies in $\mathcal V$, and hence
$A=C_0+\pi^*E'$ for some $E'\in Z^{(k)}(\Z_2)$. In particular $A\geq C_0$.
\end{proof}

Note that for $k=0$ the conclusion is $A=C$, as in \Cref{prop:cartier} with $r=1$ and $\psi_1=\tau-1$.

\begin{lemma}\label{lem:fi-91-Y}
Let $H\subseteq\Delta(91)$ be the subgroup of the $\dm a$ with $a\equiv\pm1\pmod 7$, which has order $12$, let
$Y=X_1(91)/H$, let $\pi_X:X_1(91)\to Y$ be the quotient map, let $\tau$ be the automorphism of $Y$ induced by $\dm3$, and let
$\pi:Y\to Z=Y/\dm\tau$ be the quotient map.
\begin{itemize}
\item[a)] The group $H$ acts freely on the geometric points of $X_1(91)$, in characteristic $0$ and $2$. The curve $Y$ is the
normalization of $X_1(7)\times_{X(1)}X_0(13)$, with $\pi_X(E,P)=(E,13P,\dm{7P})$, it has genus $23$ and good reduction
at $2$, and it is a curve as in \Cref{subsec:formal}. The automorphism $\tau$ has order $3$, and $Z=X_0(91)$ has genus $7$.
The group $(\tau-1)J_Y(\Q)$ is finite.
\item[b)] The closed cusps of $X_1(91)_{\F_2}$ have degrees $1^{36},3^{12},12^6$. The push-forward by $\pi_X$ maps each of
those of degree $1$ to one of the reductions $\overline{c_1},\overline{c_2},\overline{c_3}$ of the $3$ rational cusps
$c_1,c_2,c_3$ of $Y$ of width $91$, and each of those of degree $3$ to the reduction $\overline q$, which has degree $3$, of a closed
cusp $q$ of $Y$ of degree $3$ and width $13$, in both cases with multiplicity $1$. The automorphism $\tau$ permutes $c_1,c_2,c_3$
cyclically and the $3$ geometric points of $q$ transitively, and $\pi$ is unramified at these cusps.
\item[c)] The fixed points of $\tau$ on $Y_{\F_2}$ are $2$ closed points $p_1,p_2$ of degree $2$, and $\tau$ acts on the
tangent spaces at them by a primitive cube root of unity. Each $p_i$ is the reduction of a unique point $P_i$ of $Y$ of
degree $2$ over $\Q_2$ with $\tau P_i=P_i$, and $\pi^*\pi(P_i)=3P_i$.
\item[d)] The non-cuspidal closed points of $X_1(91)_{\F_2}$ of degree at most $10$ are $3$ points of degree $8$ and $144$
points of degree $9$. The push-forward by $\pi_X$ of each of the points of degree $8$ is $4p_1$ or $4p_2$.
\end{itemize}
\end{lemma}

\begin{proof}
a) If $\dm a\in H$ fixes a geometric point, then by \cite[Lemma 7.2]{N69} either it is a cusp and $a$ is congruent to the
same sign $\pm1$ modulo $7$ and $13$, or it is not a cusp and $a\not\equiv\pm1\pmod 7$. As $a\equiv\pm1\pmod 7$, in both cases
$\dm a=1$. The map $\pi_X$ is invariant under $H$, and $X_1(91)\to X_1(7)\times_{X(1)}X_0(13)$ has degree
$i(91)/(i(7)\cdot14)=12$, which proves the second assertion. By the Riemann-Hurwitz formula $Y$ has genus
$1+(265-1)/12=23$, as $X_1(91)$ has genus $265$, and as $H$ acts freely also in characteristic $2$, it is a curve as in
\Cref{subsec:formal}, with good reduction at $2$. As $3$ has order $6$
in $(\torz7)^\times$, the automorphism $\tau$ generates $\Delta(91)/H$, which has order $3$, and $Z=X_1(91)/\Delta(91)=X_0(91)$.
The group $(\dm3-1)J_1(91)(\Q)$ is finite by the proof of \cite[Proposition 8.5]{N69}. As $\pi_{X*}$ intertwines $\dm3$ and
$\tau$ and $\pi_{X*}\pi_X^*=12$, we get $12(\tau-1)J_Y(\Q)\subseteq\pi_{X*}(\dm3-1)J_1(91)(\Q)$, so $(\tau-1)J_Y(\Q)$ is
finite.

We construct $Y_{\F_2}$ as follows. Over $\F_2(t)$ put $b=t^3-t^2$, $c=t^2-t$ and
$E_t:y^2+(1-c)xy-by=x^3-bx^2$, on which $(0,0)$ has order $7$, and
\[
j_{13}(s)=\frac{(s^2+5s+13)(s^4+7s^3+20s^2+19s+1)^3}{s}.
\]
We \gitlink{continuation_20261030c/C91/tate7_quotient_common.m}{check} that $j_{13}(s)=j(E_t)$ defines an irreducible
extension of degree $14$ of $\F_2(t)$ of genus $23$, so its normalization is $Y_{\F_2}$, and that $t\mapsto1/(t+1)$,
$s\mapsto s$ defines an automorphism of $Y_{\F_2}$ of order $3$ over $X_0(91)_{\F_2}$. It acts on $X_1(7)$ as a diamond operator and trivially on $X_0(13)$, so it is $\tau$ or $\tau^{-1}$, and as
all our assertions depend only on the group generated by $\tau$, we may compute with it.

b) The cusps of $Y_{\F_2}$ are the
\gitlink{computations/contc91_tate7_cusps.m}{poles} of $j(E_t)$, namely $3$ rational cusps of width $91$, $3$ of width $7$,
and one closed cusp of degree $3$ of width $13$ and one of width $1$, and the Galois orbits of cusps of $Y$ have the same
degrees. The degrees of the closed cusps of $X_1(91)_{\F_2}$ and the other assertions follow from the description of the
cusps, as we \gitlink{continuation_20261030c/C91/tate7_cusp_audit_v2.py}{check}.

c) The fixed points of $\tau$ on $Y_{\F_2}$ are the ramification points of $Y_{\F_2}\to Z_{\F_2}$, which is tamely ramified
of degree $3$. As $Y_{\F_2}$ and $Z_{\F_2}$ have genus $23$ and $7$, the Riemann-Hurwitz formula
$44=3\cdot12+2r$ shows that there are $r=4$ geometric fixed points. We
\gitlink{computations/contc91_export_native_v2.m}{compute} that above the closed point $t^2+t+1=0$ there are $2$ closed
points of degree $2$ of $Y_{\F_2}$ which are fixed by $\tau$, and that $\tau$ multiplies a uniformizer at each of them by a
primitive cube root of unity, modulo its square. These are the $4$ geometric fixed points. So the fixed point scheme of
$\tau$ over $\Z_2$ is \'etale at $p_i$, which gives the unique lift $P_i$, and $\pi$ is totally ramified at $P_i$.

d) The non-cuspidal closed points of degree at most $9$ are given in \cite[Proposition 8.5]{N69}, and we
\gitlink{computations/contc_parent_source_census.py}{compute} that there are none of degree $10$. The points of degree $8$
have $j=0$ and come from $2$ elliptic curves over $\F_{2^8}$ with $273$ points \cite[Proposition 8.5]{N69}. We
\gitlink{computations/contc_parent_source_census.py}{compute} that their groups of points are cyclic, and we
\gitlink{continuation_20261030c/C91_CM_control/CM_level7_binding.m}{check} that on each
of them an automorphism $u$ of order $3$ satisfies $u(P)=16P$ for a point $P$ of order $91$, and hence for every point of
order $91$ over $\F_{2^8}$, as these are multiples of $P$. As
$16\equiv2\pmod7$ and $16\equiv3\pmod{13}$, the automorphism $u$ gives an isomorphism between $(E,13P,\dm{7P})$ and
$(E,2\cdot13P,\dm{7P})$, which is the image of $(E,13P,\dm{7P})$ under the automorphism of $Y$ induced by $\dm2$, and this
automorphism is $\tau^{-1}$, as $2\equiv3^2\pmod 7$. So the image of a point of degree $8$ on $Y_{\F_2}$ is fixed by $\tau$,
and by c) it is $p_1$ or $p_2$. As it has degree $2$, the push-forward is $4p_1$ or $4p_2$.
\end{proof}

\begin{lemma}\label{lem:fi-91-ranks}
Let $Y$, $\tau$, $c_1,c_2,c_3$, $q$ and $p_1,p_2$ be as in \Cref{lem:fi-91-Y}, and let
$U=(\Cart-1)(\tau^*-1)H^0(Y_{\F_2},\Omega^1)$. Then $\dim U=14$, and the following hold.
\begin{itemize}
\item[a)] For each of the $120$ divisors $\overline C=a_1\overline{c_1}+a_2\overline{c_2}+a_3\overline{c_3}+b\overline q$ with
$a_1+a_2+a_3+3b=10$, the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ has rank
$10-\min(a_1,a_2,a_3)-b$.
\item[b)] For $i\in\{1,2\}$ and each of the $6$ effective divisors $\overline R$ of degree $2$ supported on
$\overline{c_1},\overline{c_2},\overline{c_3}$, the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ for
$\overline C=4p_i+\overline R$ has rank $8$.
\end{itemize}
\end{lemma}

\begin{proof}
On the model of the proof of \Cref{lem:fi-91-Y} we compute the matrices of $\Cart$ and $\tau^*$, which commute, and of
ranks $21$ and $16$ for $\Cart$ and $\tau^*-1$, and $\dim U=14$. We compute the spaces $\Omega(\overline C)$ and the ranks for
\gitlink{computations/contc91_tate7_cusps.m}{a)} and \gitlink{computations/contc91_tate7_CM.m}{b)}.
\end{proof}

\begin{lemma}\label{lem:fi-91-immersion}
Let $Y$, $Z$, $\pi$, $c_1,c_2,c_3$, $q$ and $P_1,P_2$ be as in \Cref{lem:fi-91-Y}, considered over $\Z_2$, and let $C=C_0+\pi^*E$ be
one of the following divisors.
\begin{itemize}
\item[a)] $C=a_1c_1+a_2c_2+a_3c_3+bq$ with $a_1+a_2+a_3+3b=10$, $E=m\pi(c_1)+b\pi(q)$ with $m=\min(a_1,a_2,a_3)$, and
$C_0=C-\pi^*E$.
\item[b)] $C=4P_i+R$ with $R$ an effective divisor of degree $2$ supported on $c_1,c_2,c_3$, $E=\pi(P_i)$ and $C_0=P_i+R$.
\end{itemize}
Then the morphism $Z^{(k)}\to Y^{(10)}$, $E'\mapsto C_0+\pi^*E'$, where $k=\deg E$, induces a surjection of the completed local
rings at $\overline E$ and $\overline C$.
\end{lemma}

\begin{proof}
Surjectivity can be checked after the unramified base change to the ring of integers $W$ of the unramified extension of
$\Q_2$ of degree $6$, over which all the points involved split into points defined over $W$. Near $\overline E$ a divisor
$E'$ decomposes as a sum of divisors near the geometric points of $\overline E$, each of them given by a monic polynomial in a
local parameter $w$ of $Z$ whose degree is the multiplicity of the point in $\overline E$, and with non-leading coefficients
in the maximal ideal. It suffices to show that these polynomials can be recovered from the local equations of
$C_0+\pi^*E'$.

a) As $\pi$ is unramified at $c_1,c_2,c_3$ and at the geometric points of $q$, the pull-back of $w$ is a local parameter
$u$ at each of the points above. Some $a_i$ equals $m$, so $C_0$ does not contain $c_i$, and near $c_i$ the divisor
$C_0+\pi^*E'$ is given by $f(u)$, where $f(w)$ is the polynomial of the part of $E'$ near $\pi(c_1)$. Similarly $C_0$ does
not contain $q$, and near each geometric point of $q$ the divisor $C_0+\pi^*E'$ is given by the polynomial of the part of $E'$
near $\pi(q)$.

b) Near each of the $2$ geometric points of $P_i$, as $\tau$ has order prime to $2$ and multiplies the tangent space by a
primitive cube root of unity $\zeta$, there is a local parameter $z$ with $\tau^*z=\zeta z$, and $w=z^3$ is a local parameter of
$Z$. The part of $E'$ near the image of this point is given by $w-a$, and near the point the divisor $C_0+\pi^*E'$ is given by
$z(z^3-a)=z^4-az$, whose coefficient of $z$ recovers $a$.
\end{proof}

\begin{proposition}\label{prop:91}
The group $\torz{91}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $91$ over a number field of degree $10$, let $D'+C'$ be its reduction modulo
$2$, and let $Y$, $\pi_X$, $\tau$ and $\pi$ be as in \Cref{lem:fi-91-Y}. The divisor $A=\pi_{X*}D$ is an effective rational
divisor of degree $10$ on $Y$ whose support contains no cusp, and its reduction is $\pi_{X*}(D'+C')$. By
\Cref{lem:fi-91-Y}~d), either $D'=0$, or $D'$ is a closed point of degree $8$ and $C'$ has degree $2$, or $D'$ is a closed point
of degree $9$ and $C'$ is a cusp of degree $1$.

Suppose first that $D'=0$. By \Cref{lem:fi-91-Y}~b), the reduction of $A$ is
$\overline C=a_1\overline{c_1}+a_2\overline{c_2}+a_3\overline{c_3}+b\overline q$ with $a_1+a_2+a_3+3b=10$, and it is the
reduction of the rational cuspidal divisor $C=a_1c_1+a_2c_2+a_3c_3+bq$. The class $(\tau-1)[C-10c_0]$ is cuspidal, so it is
torsion by the Manin-Drinfeld theorem. With $m$, $E$ and $C_0$ as in \Cref{lem:fi-91-immersion}~a) we have $k=\deg E=m+b$,
and $C_0$ is cuspidal of degree $10-3k$, which is positive, as $3\nmid10$. By \Cref{lem:fi-91-ranks}~a) and
\Cref{lem:fi-91-immersion}~a), \Cref{lem:fi-relative} applies and gives $A\geq C_0$, which is impossible, as the support of $A$
contains no cusp.

Suppose now that $D'$ is a closed point of degree $8$. The closed cusps of $X_1(91)_{\F_2}$ of degree at most $2$ have degree
$1$, so by \Cref{lem:fi-91-Y}~b) and~d) the reduction of $A$ is $4p_i+\overline R$ for some $i$ and an effective divisor
$\overline R$ of degree $2$ supported on $\overline{c_1},\overline{c_2},\overline{c_3}$. It is the reduction of $C=4P_i+R$, where
$R$ is the rational cuspidal divisor which reduces to $\overline R$. As $\tau P_i=P_i$, the class
$(\tau-1)[C-10c_0]=[\tau R-R]-10[\tau c_0-c_0]$ is torsion. With $E$ and $C_0$ as in \Cref{lem:fi-91-immersion}~b) we have
$k=2$, and \Cref{lem:fi-91-ranks}~b), \Cref{lem:fi-91-immersion}~b) and \Cref{lem:fi-relative} give $A\geq C_0\geq R$, which is
impossible.

Suppose finally that $D'$ is a closed point $P$ of degree $9$ and $C'$ is the reduction of a rational cusp $c$. Put
$\sigma=\dm3^{-1}$. The class $[\sigma D-D]=(\sigma-1)[D-10c_0]+10[\sigma c_0-c_0]$ is torsion, as $(\dm3-1)J_1(91)(\Q)$ is finite
(see the proof of \cite[Proposition 8.5]{N69}) and by the Manin-Drinfeld theorem, so it is annihilated by $A_3$, and as $A_3$ annihilates the rational cusps $c$ and $\sigma c$ as
divisors, the divisor $A_3(\sigma P-P)$ on $X_1(91)_{\F_2}$ is principal. In the proof of \cite[Proposition 8.5]{N69} it is
shown that this is not the case for any non-cuspidal closed point $P$ of degree $9$, which is a contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(93)$}{X1(93)}}\label{subsec:fi-93}

\begin{lemma}\label{lem:fi-93-cusps}
Let $X=X_1(93)$, let $h=\dm{32}$, which has order $2$ in $\Delta(93)$, and let
\[
U=(\Cart-1)\bigl((\dm2^*-1)H^0(X_{\F_2},\Omega^1)+(\dm5^*-1)H^0(X_{\F_2},\Omega^1)\bigr).
\]
\begin{itemize}
\item[a)] The closed cusps of $X_{\F_2}$ have degrees $1^{30},2^{15},5^6,10^3$, and $h$ maps every closed cusp of degree $2$ or
$10$ to itself. The automorphism $h$ fixes no non-cuspidal geometric point of $X$ in characteristic $0$.
\item[b)] We have $\dim U=248$, and the restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective for every
effective divisor $\overline C$ of degree $10$ on $X_{\F_2}$ supported on the closed cusps of degree $1$ and $5$.
\end{itemize}
\end{lemma}

\begin{proof}
a) The assertions on the cusps follow from their description, as we
\gitlink{continuation_20261030c/C93/contc93_cusp_descent.py}{check}. As $32^2\equiv1\pmod{93}$, we have
$32^2\not\equiv-1$ and $32^2\pm32+1\not\equiv0\pmod{93}$, so the last assertion follows from \cite[Lemma 7.2]{N69}.

b) We use the model given by $q$-expansions, as in \Cref{subsec:fi-85}, and we
\gitlink{continuation_20261030c/C93/contc93_cusp_blocks.py}{compute} that $\dim U=248$. The space $U$ is stable under the
diamond operators, so it suffices to prove the claim for one divisor in each diamond orbit. If $\overline C$ is supported
on the $30$ rational cusps, we may assume that $\infty$ has the largest multiplicity in it, and we compute the $155$ linear
forms $\lambda_{\infty,j}$ with $j\leq10$ and $\lambda_{c,j}$ with $j\leq5$ for the other $29$ rational cusps $c$ on $U$. They
span a space of dimension $150$, and with $w$ as in the proof of \Cref{lem:fi-85-cusps} we
\gitlink{continuation_20261030c/C93/contc93_cusp_FI.py}{check} that $w\geq30$ for each of the $2^5-1=31$ non-trivial
linear relations between them. As in the proof of \Cref{lem:fi-85-cusps}, this proves the claim for these divisors. The $6$ cusps of degree $5$ form one diamond orbit. If $\overline C$ contains one of them, we may assume that it
contains a fixed one, and then $\overline C$ is the sum of this cusp and of a divisor of degree $5$ on the rational cusps, or of
this cusp and one of the $6$ cusps of degree $5$. We compute the expansions of the differentials at the cusps of degree $5$ to
$2$ coefficients from the \gitlink{continuation_20261030c/C93/contc93_arc_q5.m}{Tate curve} $E(q^3)$ with the point
$\zeta_{31}q$, using the modular units of \cite[Sections 2 and 2.1]{DvH}, and we
\gitlink{continuation_20261030c/C93/contc93_cusp_FI.py}{check} that the restriction of $U$ is surjective at each of the
$\binom{34}{5}+6=278262$ divisors of these forms.
\end{proof}

\begin{proposition}\label{prop:93}
The group $\torz{93}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(93)$, let $D$ be the trace divisor of a point $x$ of order $93$ over a number field of degree $10$, and let $D'+C'$
be its reduction modulo $2$. By \Cref{rem:exactdegree}, $D$ is a closed point of degree $10$. By the proof of
\cite[Proposition 8.5]{N69}, the only factor of $J_1(93)$ outside the winding quotient has trivial character, so
$(g-1)J_1(93)(\Q)$ is finite for every diamond operator $g$.

The non-cuspidal closed points of $X_{\F_2}$ of degree at most $9$ are $10$ points of degree $9$, which form one diamond orbit
\cite[Proposition 8.5]{N69}, and we \gitlink{computations/contc_parent_source_census.py}{compute} that there are none of
degree $10$. Suppose that $D'\neq0$. Then $D'$ is a closed point $P$ of degree $9$, and $C'$ is the reduction of a rational
cusp $c$. Put $\sigma=\dm2^{-1}$, $\tau=\dm5$ and $A_5=T_5-1-5\tau$. As in the proof of \Cref{prop:85}, the class
$[\sigma D-D]$ is torsion and annihilated by $A_5$, and the reduction of $A_5(\sigma D-D)$ is $A_5(\sigma P-P)$, so
$A_5(\sigma P-P)$ is principal. In the proof of \cite[Proposition 8.5]{N69} it is shown that this is not the case, which is
a contradiction.

So $D'=0$. Let $L=\Q(\zeta_{93})$, over which all the cusps of $X$ are defined, and let $\lambda$ be a prime of $L$ above $2$.
As the cuspidal subscheme is finite \'etale at $2$, the divisor $C'$ is the reduction modulo $\lambda$ of a unique cuspidal
divisor $C$ defined over $L$. Suppose first that $C'$ contains a closed cusp of degree $2$ or $10$, and let $h$ be as in
\Cref{lem:fi-93-cusps}. We follow the proof of \Cref{lem:stab}~c). The class
$y=(h-1)[D-C]=(h-1)[D-10c_0]-(h-1)[C-10c_0]\in J_1(93)(L)$ is torsion, by the finiteness of $(h-1)J_1(93)(\Q)$ and the
Manin-Drinfeld theorem, and it reduces to $0$ modulo $\lambda$, so $2y=0$ by the result of Parent recalled in
\Cref{subsec:hecke}, as $L$ is unramified above $2$. So $2hD+2C\sim2D+2hC$ over $L$. Let $G$ be the largest effective divisor with $G\leq C$ and $G\leq hC$. By
\Cref{lem:fi-93-cusps}~a), $h$ fixes the closed cusp of degree $2$ or $10$ contained in $C$, so $\deg G\geq2$. The divisors
$2hD+2(C-G)$ and $2D+2(hC-G)$ are effective, linearly equivalent and of degree at most $36$. As Abramovich's bound gives
$\gon_L X\geq\gon_\C X>38.09>36$, they are equal by \Cref{lem:closed}, and comparing their non-cuspidal parts we get $hD=D$.
So $h$ maps the closed point $D$ to itself, and it induces an automorphism $\eta$ of its residue field $K=\Q(x)$, of degree
$10$. As $h$ fixes no geometric point of $D$ by \Cref{lem:fi-93-cusps}~a), $\eta$ has order $2$, and its fixed field $K_0$ has
degree $5$. The morphism $f:X_1(93)\to X_1(31)$, $(E,P)\mapsto(E,3P)$, satisfies $f\circ h=f$, as $32\equiv1\pmod{31}$. So the
residue field of the non-cuspidal point $f(x)$ is contained in $K_0$, and there is an elliptic curve over a number field of
degree $1$ or $5$ with a point of order $31$. This is impossible, as $31\notin S(1)\cup S(5)$ \cite{mazur,DKSS}.

Suppose finally that $C'$ is supported on the closed cusps of degree $1$ and $5$. By the finiteness of $(\dm2-1)J_1(93)(\Q)$
and $(\dm5-1)J_1(93)(\Q)$ we may apply \Cref{prop:cartier} with $H=\{1\}$, $r=2$, $\psi_1=\dm2-1$ and $\psi_2=\dm5-1$, and by
\Cref{lem:fi-93-cusps}~b) it shows that $D$ does not reduce to $C'$, which is a contradiction.
\end{proof}

\section{Further cyclic groups}\label{sec:further}

We show that the groups $\torz n$ for
$$n\in\{57,63,65,69,78,81,87,90,99,105,117\}$$
and the group $\tg{3}{39}$ are not subgroups of the torsion of an elliptic curve over a number field of degree $10$.
For all of them we reduce modulo $2$ the trace divisor on $X_1(n)$, or its push-forward to a quotient of
$X_1(n)$, to $X_0(n)$ or to $X_1(n')$ for a divisor $n'$ of $n$. We exclude the reductions with non-cuspidal
support mostly with the Eichler-Shimura relation and Riemann-Roch computations over finite fields, often by
linear algebra in the canonical ring (\Cref{lem:mult}), and the entirely cuspidal reductions by gonality bounds
or by formal immersion at $2$. For $n\in\{57,65\}$ the Jacobian $J_1(n)$ has positive rank, and for these levels and
for $n\in\{99,105\}$ we use elements of the Hecke algebra whose image on $J_1(n)(\Q)$ is finite. The groups
$\torz n$ with $n\in\{57,63,65,69,81,87\}$ were excluded in some of the degrees $6$, $7$, $8$ and $9$ in
\cite{N69}, where the curves $X_1(39)$ and $X_1(45)$ were also studied, and we reuse the computations from there which
do not depend on the degree.

\subsection{The group \texorpdfstring{$\torz{57}$}{Z/57Z}}\label{subsec:fa-57}

We largely follow the proof of \cite[Proposition 8.3]{N69}, which excludes $\torz{57}$ over nonic fields.
The Jacobians $J_1(57)$ and $J_1(65)$ have positive rank, and we use the following facts about them.

\begin{lemma}\label{lem:fa-MW}
Let $n\in\{57,65\}$, let $X$ be $X_1(n)$ or its quotient by a subgroup of $\Delta(n)$, and let $a_r$ be the
$r$-th Fourier coefficient of the newform \lmfdbnewform{57}{2}{a}{a} if $n=57$, and of
\lmfdbnewform{65}{2}{a}{a} if $n=65$. Then $(\dm a-1)J_X(\Q)$ is finite for every $a\in(\torz n)^\times$,
and $(T_r-a_r)J_X(\Q)$ is finite for $r\in\{2,5,7,11,13\}$ if $n=57$ and for $r\in\{2,3,7,11,17\}$ if
$n=65$, where
$$\begin{aligned}
(a_2,a_5,a_7,a_{11},a_{13})&=(-2,-3,-5,1,2)&&\text{for } n=57,\\
(a_2,a_3,a_7,a_{11},a_{17})&=(-1,-2,-4,2,2)&&\text{for } n=65.
\end{aligned}$$
\end{lemma}

\begin{proof}
By \cite[Lemma 9.1]{N69}, the newform $f$ above is the only newform of level dividing $n$ with $L(f,1)=0$, and
it has trivial character. By Kato's theorem all the isogeny factors of $J_1(n)$ except the one corresponding
to $f$ have finitely many rational points, and the operators $\dm a-1$ and $T_r-a_r$ act as $0$ on the factor
corresponding to $f$ (see the proofs of \cite[Lemma 9.1, Propositions 8.3 and 8.4]{N69}). The Jacobian of $X$
is a quotient of $J_1(n)$.
\end{proof}

We first restrict the possible reductions with a quotient of $X_1(57)$ of genus $9$. On it we use the model given
by $q$-expansions, which is the dual model of \Cref{subsec:hecke}. The diamond operator $\dm5$ acts on this
quotient as an involution, so it is the same on both models.

\begin{lemma}\label{lem:fa-57-Y}
Let $H\subseteq\Delta(57)$ be the subgroup of order $9$, which is generated by $\dm4$, let $Y_{57}:=X_1(57)/H$,
let $\pi\colon X_1(57)\to Y_{57}$ be the quotient map, and put $\sigma:=\dm5$ and $\alpha:=\sigma-1$. Then
$Y_{57}$ has genus $9$ and good reduction at $2$, the group $\alpha J_{Y_{57}}(\Q)$ is finite, and
$$J_{Y_{57}}(\F_2)\simeq\torz{105}\times\torz{210}.$$
The group $V:=\alpha J_{Y_{57}}(\F_2)$ is isomorphic to $(\torz7)^2$ and is generated by the images under
$\alpha$ of the classes of the cuspidal divisors of degree $0$ on $Y_{57,\F_2}$. The reduction modulo $2$ of
$\alpha J_{Y_{57}}(\Q)$ is contained in the kernel $V_0\simeq\torz7$ of the operator $T_5-\dm5-5$ of the dual
model on $V$.
\end{lemma}

\begin{proof}
The genus and the good reduction are \cite[Lemma 9.4]{N69}, and $\alpha J_{Y_{57}}(\Q)$ is finite by
\Cref{lem:fa-MW}. The group $J_{Y_{57}}(\F_2)$, the fact that $V\simeq(\torz7)^2$ is generated by the images of the
cuspidal classes, and the kernel $V_0\simeq\torz7$ of $T_5-\dm5-5$ on $V$ are computed in Step 1 of the proof of
\cite[Proposition 8.3]{N69}. By \Cref{prop:tools}~b), in the form for the dual model (\Cref{subsec:hecke}), the
operator $T_5-\dm5-5$ annihilates the finite group $\alpha J_{Y_{57}}(\Q)$, so the reduction of this group lies in
$V_0$.
\end{proof}

\begin{lemma}\label{lem:fa-57-filter}
Let $\pi$, $\alpha$ and $V_0$ be as in \Cref{lem:fa-57-Y}, and let $c_\ast$ be a rational cusp of $Y_{57}$. Let
$P$ be a non-cuspidal closed point of $X_1(57)_{\F_2}$ of degree $e\leq10$ such that
$\alpha[\pi_*P-e\,\overline{c_\ast}]\in V_0$. Then $e\in\{6,8,10\}$. The non-cuspidal closed points of
$X_1(57)_{\F_2}$ of degree $10$ form $12$ orbits under $\Delta(57)$, and if $e=10$, then $P$ lies in one of the $6$
orbits whose points $(E,R)$ have the property that $j(E/\dm R)$ is a root of one of the polynomials
$$x^{10}+x^7+1,\qquad x^{10}+x^9+x^7+x^3+1,\qquad x^{10}+x^7+x^6+x^3+1.$$
If $c$ is one of the $2$ closed cusps of $X_1(57)_{\F_2}$ of degree $9$, then
$\alpha[\pi_*c-9\,\overline{c_\ast}]\notin V_0$.
\end{lemma}

\begin{proof}
For two rational cusps $c_\ast$ and $c_\ast'$ of $Y_{57}$ the class $\alpha[c_\ast-c_\ast']$ lies in
$\alpha J_{Y_{57}}(\Q)$, so its reduction lies in $V_0$ by \Cref{lem:fa-57-Y}, and the conditions do not depend on
the choice of $c_\ast$. By the Hasse bound $e\geq6$, as $\#E(\F_{2^k})\leq44<57$ for every elliptic curve $E$
over $\F_{2^k}$ with $k\leq5$. For $e\leq9$ and for the cusps of degree $9$ the statement is shown in Step 1 of the proof of
\cite[Proposition 8.3]{N69}.

Let $e=10$. The point $P$ corresponds to a pair $(E,R)$, where $E$ is an elliptic curve over $\F_{1024}$ and
$R\in E(\F_{1024})$ has order $57$, and in the dual model $\pi_*P$ lies above $j(E/\dm R)$, which does not change
under $\Delta(57)$. We \gitlink{continuation_20261030b/C57/cont57_census10.m}{compute} that $60$ of the $2053$
elliptic curves over $\F_{1024}$, up to isomorphism, have a point of order $57$, and that their $j$-invariants are
the roots of $6$ irreducible polynomials of degree $10$ over $\F_2$, and we
\gitlink{continuation_20261030b/C57/cont57_dual_match.m}{compute} that $40$ of these curves have
$E(\F_{1024})\simeq\torz{1026}$ and $20$ have $E(\F_{1024})\simeq\tg{3}{342}$, and that their $j$-invariants form $4$
and $2$ Frobenius orbits respectively. On a curve of the first kind the points of order $57$ generate one cyclic
subgroup, and on a curve of the second kind they generate $4$. Hence the non-cuspidal closed points of
$X_1(57)_{\F_2}$ of degree $10$ form $4+2\cdot4=12$ orbits under $\Delta(57)$. As
$\#(E/\dm R)(\F_{1024})=\#E(\F_{1024})$ and $57$ is squarefree, the curve $E/\dm R$ also has a point of order $57$
over $\F_{1024}$, so $\pi_*P$ is a closed point of degree $10$ above a root of one of the $6$ polynomials. There are
$48$ such closed points on $Y_{57,\F_2}$, and we \gitlink{continuation_20261030b/C57/cont57_quotient10.m}{find} that
the condition $\alpha[\pi_*P-10\,\overline{c_\ast}]\in V_0$ holds for $6$ of them, which lie above the roots of the
$3$ polynomials in the statement. The second computation above also gives $j(E/\dm R)$ for a point $(E,R)$ in each
of the $12$ orbits, and it is a root of one of these $3$ polynomials for $6$ of the $12$ orbits. So $P$ lies in one
of these $6$ orbits.
\end{proof}

\begin{lemma}\label{lem:fa-57-B}
Let $P$ be a non-cuspidal closed point of $X_1(57)_{\F_2}$ of degree $10$ in one of the $6$ orbits of
\Cref{lem:fa-57-filter}. Put $\sigma:=\dm5$ and $T:=T_5P$. Then the divisor
$$B:=\sigma T-T+P+4\sigma P-5\sigma^2P$$
on $X_1(57)_{\F_2}$ is not principal.
\end{lemma}

\begin{proof}
As the divisor $B$ for $\dm aP$ is $\dm aB$, it suffices to show that $B$ is not principal for a representative $P$
of each of the $6$ orbits.

For each representative we compute $T$ from the $6$ isogenies of degree $5$ of the corresponding elliptic curve,
carrying the level structure through them, and find that $T$ is the sum of $2$ closed points, of degrees $10$
and $50$, with multiplicity $1$. So the positive and the negative part of $B$ have degree $110$. As in Step 3 of
the proof of \cite[Proposition 8.3]{N69}, the points $\sigma P$, $\sigma^2P$ and the points of $T$ are computed on
the moduli model, so the identification of the diamond operators of the moduli model and the canonical model
plays no role. We apply \Cref{lem:mult} with $\mathcal L=\mathcal M=2K$ on $X_1(57)_{\F_2}$, which has genus
$85$, as in \cite[Section 8]{N69}. Put $R_i:=H^0(X_1(57)_{\F_2},iK)$. We compute the canonical model from an
integral basis of $S_2(\Gamma_1(57))$ and its $q$-expansions up to $q^{1100}$, and find $\dim R_1=85$,
$\dim R_2=252$ and $\dim R_4=588$, where $R_2$ and $R_4$ are spanned by products of the elements of the bases of
$R_1$ and $R_2$, and the identities between these products are checked beyond the Sturm bounds $480$ and $960$.
We obtain local parameters at the points in the support of $B$ from the deformation $a_6\mapsto a_6+t$ of the
ordinary curves $y^2+xy=x^3+a_2x^2+a_6$, by lifting the point of order $57$ by Hensel's lemma, and the canonical
coordinates from the modular units of \cite[Sections 2 and 2.1]{DvH} (see
\githubbare{continuation_20261030b/C57/cont57_good10_1.m}). For each of the $6$ representatives we
\gitlink{continuation_20261030b/C57/cont57_RR_v2.m}{compute} that the vanishing conditions at the positive and at
the negative part of $B$ both have rank $110$, that multiplication by the chosen section $F\in R_2$ has rank $252$,
and that the map of \Cref{lem:mult} has rank $252$, so it is injective and $\ell(B)=0$.
\end{proof}

\begin{lemma}\label{lem:fa-57-FI}
For $r\in\{2,5,7,11,13\}$ and $\ell\in\{5,7,11,13\}$ let
$$\Phi_{r,\ell}:=(T_r-a_r)(T_\ell-\dm\ell-\ell)$$
on the dual model of $X_1(57)$, with $a_r$ as in \Cref{lem:fa-MW}, and let $c_\ast$ be a rational cusp of
$X_1(57)$. Then each $\Phi_{r,\ell}$ annihilates $J_1(57)(\Q)$, and the morphism
$$f\colon X_1(57)^{(10)}\to J_1(57)^{20},\qquad B\mapsto\bigl(\Phi_{r,\ell}[B-10c_\ast]\bigr)_{r,\ell},$$
is a formal immersion modulo $2$ at every effective divisor of degree $10$ on $X_1(57)_{\F_2}$ supported on the
$18$ closed cusps of degree $1$ and the $9$ closed cusps of degree $2$.
\end{lemma}

\begin{proof}
The operator $T_r-a_r$ has finite image on $J_1(57)(\Q)$ by \Cref{lem:fa-MW}, and $T_\ell-\dm\ell-\ell$
annihilates $J_1(57)(\Q)_\tors$ by \Cref{prop:tools}~b) in the form for the dual model (\Cref{subsec:hecke}), so
$\Phi_{r,\ell}$ annihilates $J_1(57)(\Q)$. The image of the cotangent map of $f$ at an effective cuspidal divisor
$\overline C$ is the image of the restriction map from the space
$$W:=\sum_{r,\ell}\Phi_{r,\ell}^*H^0(X_1(57)_{\F_2},\Omega^1)$$
to $H^0(\overline C,\Omega^1|_{\overline C})$, so $f$ is a formal immersion at $\overline C$ if this restriction
has rank $10$. As in Step 2 of the proof of \cite[Proposition 8.3]{N69}, we compute $W$ modulo $2$ from the
action of the Hecke operators on an integral basis of $q$-expansions, and find $\dim W=82$. We use the
$q$-expansions as local expansions at the rational cusps, and at the cusps of degree $2$ we use local parameters
obtained from the Tate curve $E(q^{19})$ with the point $\zeta_3q$, which we check up to order $20$. As
$\Phi_{r,\ell}$ commutes with $\dm a$, we have $f(\dm aB)=\dm af(B)+f(10\dm ac_\ast)$, so $f$ is a formal immersion
at $\overline C$ if and only if it is one at $\dm a\overline C$. As $57$ is squarefree, $\Delta(57)$, of order $18$,
acts freely on the cusps \cite[Lemma 7.2]{N69}, so it acts simply transitively on the $18$ rational cusps. So, if $\overline C$ contains a rational cusp, we may assume that a rational cusp of maximal
multiplicity $n_0$ in $\overline C$ is the reduction of $c_\ast$. The other rational cusps then have multiplicity
at most $\min(n_0,5)$, and the cusps of degree $2$ at most $5$. For $n_0=1,\dots,10$ this gives
$$598417,\ 1165590,\ 455634,\ 124979,\ 29835,\ 6267,\ 1122,\ 162,\ 17,\ 1$$
divisors, and there are $\binom{13}{8}=1287$ divisors supported on the cusps of degree $2$. We
\gitlink{continuation_20261030b/C57/cont57_cusp_FI.py}{check} that the restriction of $W$ to each of these
$2383311$ divisors has rank $10$.
\end{proof}

\begin{proposition}\label{prop:57}
The group $\torz{57}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(57)$, let $D$ be the trace divisor of a point of order $57$ over a number field of degree $10$, and let
$\overline D$ be its reduction modulo $2$. Let $\pi$, $\sigma$, $\alpha$ and $V_0$ be as in \Cref{lem:fa-57-Y}, and
let $c_\ast$ be a rational cusp of $Y_{57}$. The Galois orbits of cusps of $X$ have degrees $1^{18},2^9,18^2$, and
the closed cusps of $X_{\F_2}$ have degrees $1^{18},2^9,9^2,18$ \cite[Section 9.1]{N69}. So the closed cusps of
degree $1$ and $2$ are reductions of Galois orbits of cusps of the same degree, and every effective cuspidal
divisor on $X_{\F_2}$ supported on them is the reduction of an effective rational cuspidal divisor. For every
effective rational cuspidal divisor $C$ of degree $k$ on $X$, the classes $\alpha[\pi_*D-10c_\ast]$ and
$\alpha[\pi_*C-kc_\ast]$ lie in $\alpha J_{Y_{57}}(\Q)$, so their reductions lie in $V_0$ by \Cref{lem:fa-57-Y}.

Suppose first that $\overline D$ contains a non-cuspidal closed point $P$, of degree $e$. By the Hasse bound
$e\geq6$ (see the proof of \Cref{lem:fa-57-filter}), so, as $2\cdot6>10$, we have $\overline D=P+\overline C$, where
$\overline C$ is cuspidal of degree $10-e\leq4$. So $\overline C$ is supported on the cusps of degree $1$ and $2$, and it is the reduction of an
effective rational cuspidal divisor $C$. Hence
$$\alpha[\pi_*P-e\,\overline{c_\ast}]=\alpha[\pi_*\overline D-10\,\overline{c_\ast}]-\alpha[\pi_*\overline C-(10-e)\,\overline{c_\ast}]\in V_0,$$
and by \Cref{lem:fa-57-filter} we have $e\in\{6,8,10\}$, and if $e=10$, then $P$ lies in one of the $6$ orbits of
that lemma. Let $c$ be a rational cusp of $X$. The class
$[\sigma D-D]=(\sigma-1)[D-10c]+10[\sigma c-c]$ is torsion by \Cref{lem:fa-MW} and by Manin-Drinfeld, so it is
annihilated by $A_5=T_5-5\sigma-1$ (\Cref{prop:tools}~b)). As $A_5C=0$ by \Cref{prop:tools}~c), we also have
$A_5(\sigma C-C)=\sigma A_5C-A_5C=0$. Reducing modulo $2$, we get that
$$A_5(\sigma P-P)=\sigma T-T+P+4\sigma P-5\sigma^2P,\qquad T=T_5P,$$
is principal on $X_{\F_2}$. If $e=10$, this contradicts \Cref{lem:fa-57-B}. If $e\in\{6,8\}$, then $P$ is one of
the $2$ non-cuspidal closed points of $X_{\F_2}$ of degree $6$, or lies in the single $\Delta(57)$-orbit of
non-cuspidal closed points of degree $8$ \cite[Section 9.1 and proof of Proposition 9.6]{N69}, and it is shown in
Step 3 of the proof of \cite[Proposition 8.3]{N69} that this divisor is not principal for these points. This
computation depends only on $P$, so we again get a contradiction.

Suppose next that $\overline D$ is cuspidal and contains one of the $2$ closed cusps $c$ of degree $9$. Then
$\overline D=c+\overline r$, where $r$ is a rational cusp, and as above
$\alpha[\pi_*c-9\,\overline{c_\ast}]\in V_0$, which contradicts \Cref{lem:fa-57-filter}.

Suppose finally that $\overline D$ is supported on the cusps of degree $1$ and $2$. Then $\overline D$ is the
reduction of an effective rational cuspidal divisor $C$ of degree $10$. Let $f$ be the morphism of
\Cref{lem:fa-57-FI}. As $[D-C]\in J_1(57)(\Q)$, we have $f(D)=f(C)$, and $D$ and $C$ have the same reduction
$\overline D$, at which $f$ is a formal immersion by \Cref{lem:fa-57-FI}. By \cite[Lemma 4.2]{DKSS} (which is due
to Parent \cite[Lemme 4.13]{parentformal}) we get $D=C$, which is a contradiction, as the support of $D$ contains
no cusp.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{65}$}{Z/65Z}}\label{subsec:fa-65}

We largely follow the proof of \cite[Proposition 8.4]{N69}, which excludes $\torz{65}$ over nonic fields. The
following lemma collects the facts about a quotient of genus $9$ which we use for a reduction containing a cusp of
degree $6$. All of them are shown in the proof of \cite[Proposition 8.4]{N69}.

\begin{lemma}\label{lem:fa-65-Y}
Let $Y_{65}$ be the quotient of $X_1(65)$ by the kernel of the character $\dm u\mapsto\left(\frac{65}{u}\right)$ of
$\Delta(65)$, let $\pi\colon X_1(65)\to Y_{65}$ be the quotient map, put $\alpha:=\dm3-1$, and let $c_\ast$ be a
rational cusp of $Y_{65}$. Then $Y_{65}$ has genus $9$ and good reduction at $2$, and
$J_{Y_{65}}(\F_2)\simeq\torz4\times\torz{16}\times\torz{336}$. For each of the $4$ closed cusps $c$ of degree $6$
of $X_1(65)_{\F_2}$ we have $\pi_*c=6c_Y$ for a closed cusp $c_Y$ of $Y_{65,\F_2}$ of degree $1$, and the class
$6\alpha[c_Y-\overline{c_\ast}]$ is not annihilated by $T_3-\dm3-3$, the annihilator of the dual model.
\end{lemma}

\begin{proof}
The genus and the remaining statements are shown in the proof of \cite[Proposition 8.4]{N69}, and $Y_{65}$ has
good reduction at $2$ by \Cref{lem:goodred}. There the classes are normalized at a fixed rational cusp. For another
rational cusp $c_\ast'$ the class $\alpha[c_\ast-c_\ast']$ lies in $\alpha J_{Y_{65}}(\Q)$, which is finite by
\Cref{lem:fa-MW}, so it is annihilated by $T_3-\dm3-3$ (\Cref{prop:tools}~b) and \Cref{subsec:hecke}), and the
last statement does not depend on the choice of $c_\ast$.
\end{proof}

\begin{lemma}\label{lem:fa-65-B}
Let $P$ be a non-cuspidal closed point of $X_1(65)_{\F_2}$ of degree $10$. Put $\sigma:=\dm3^{-1}$,
$\tau:=\dm3$ and $T:=T_3P$. Then the divisor
$$B:=\sigma T-T-\sigma P-2P+3\tau P$$
on $X_1(65)_{\F_2}$ is not principal.
\end{lemma}

\begin{proof}
We \gitlink{computations/contc65_source_census_v2.m}{compute} that $45$ of the $2053$ elliptic curves over
$\F_{1024}$, up to isomorphism, have a point of order $65$, all with $E(\F_{1024})\simeq\torz{1040}$, and that they
give $108$ non-cuspidal closed points of $X_1(65)_{\F_2}$ of degree $10$, which form $5$ orbits under
$\Delta(65)$, of lengths $24$, $24$, $24$, $12$ and $24$. (Each closed point in the orbit of length $12$ is
mapped to itself by a diamond operator of order $2$, which permutes its geometric points as a power of the
Frobenius.) As the divisor
$B$ for $\dm aP$ is $\dm aB$, it suffices to treat a representative $P$ of each orbit.

For each representative we \gitlink{computations/contc65_ordinary10_9.m}{compute} $T$ from the $4$ isogenies of
degree $3$ of the corresponding elliptic curve, and find that $T$ is the sum of $2$ closed points of degree $20$
with multiplicity $1$. So the positive and the negative part of $B$ have degree $70$. As in the proof of
\cite[Proposition 8.4]{N69}, we compute $X_1(65)$, of genus $121$, through its canonical forms and the modular
units of \cite[Sections 2 and 2.1]{DvH}, and apply \Cref{lem:mult} with $\mathcal L=\mathcal M=K$. The space
$H^0(X_1(65)_{\F_2},2K)$ has dimension $360$ and is spanned by the products of the canonical forms, which we check
beyond the Sturm bound $672$. We obtain local parameters from the deformation $a_6\mapsto a_6+t$ of the ordinary
curves $y^2+xy=x^3+a_2x^2+a_6$ by lifting the point of order $65$ by Hensel's lemma. As the identification of the
diamond operators of the moduli model with those of the canonical model is a matter of convention
(\Cref{subsec:hecke}), we test, as in \cite[Section 8]{N69}, both $B$ and the divisor
$\sigma T-T+2P+\tau P-3\sigma P$ obtained from the annihilator of the dual model, for each of the $24$ simultaneous
diamond translates of the points of $T$. For each of these $5\cdot24\cdot2=240$ divisors we
\gitlink{computations/contc65_R1_sieve.py}{check} that the map of \Cref{lem:mult}, a $121\times309$ matrix, has rank
$121$, so it is injective and the divisor is not principal.
\end{proof}

\begin{lemma}\label{lem:fa-65-FI}
For $r\in\{2,3,7,11,17\}$ and $\ell\in\{3,7,11,17\}$ let
$$\Phi_{r,\ell}:=(T_r-a_r)(T_\ell-\dm\ell-\ell)$$
on the dual model of $X_1(65)$, with $a_r$ as in \Cref{lem:fa-MW}, and let $c_\ast$ be a rational cusp of
$X_1(65)$. Then each $\Phi_{r,\ell}$ annihilates $J_1(65)(\Q)$, and the morphism
$$f\colon X_1(65)^{(10)}\to J_1(65)^{20},\qquad B\mapsto\bigl(\Phi_{r,\ell}[B-10c_\ast]\bigr)_{r,\ell},$$
is a formal immersion modulo $2$ at every effective divisor of degree $10$ on $X_1(65)_{\F_2}$ supported on the
$24$ closed cusps of degree $1$ and the $6$ closed cusps of degree $4$.
\end{lemma}

\begin{proof}
This is proved in the same way as \Cref{lem:fa-57-FI}. The space
$$W:=\sum_{r,\ell}\Phi_{r,\ell}^*H^0(X_1(65)_{\F_2},\Omega^1)$$
has dimension $106$, and at the cusps of degree $4$ we use local parameters obtained from the Tate curve
$E(q^{13})$ with the point $\zeta_5q$ and its diamond translates. As $4\nmid10$, every effective divisor of degree
$10$ supported on these cusps contains a rational cusp. As $65$ is squarefree, $\Delta(65)$, of order $24$, acts
freely on the cusps \cite[Lemma 7.2]{N69}, so it acts simply transitively on the $24$ rational cusps, and we may
assume that a rational cusp of maximal multiplicity $n_0$ is the reduction of
$c_\ast$. The other rational cusps then have multiplicity at most $\min(n_0,5)$, and the cusps of degree $4$ at
most $2$. For $n_0=1,\dots,10$ this gives
$$1019567,\ 4152510,\ 1521680,\ 377867,\ 80868,\ 14956,\ 2300,\ 276,\ 23,\ 1$$
divisors, $7170048$ in total, and we \gitlink{computations/contc65_cusp_FI_n1.py}{check} that the restriction of
$W$ to each of them has rank $10$ (see also \githubbare{computations/contc65_cusp_FI_common.py}).
\end{proof}

\begin{proposition}\label{prop:65}
The group $\torz{65}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $X=X_1(65)$, let $D$ be the trace divisor of a point of order $65$ over a number field of degree $10$, and let
$\overline D$ be its reduction modulo $2$. The Galois orbits of cusps of $X$ have degrees $1^{24},4^6,12^2,24$,
and the closed cusps of $X_{\F_2}$ have degrees $1^{24},4^6,6^4,12^2$ \cite[Section 9.1]{N69}. So the closed
cusps of degree $1$ and $4$ are reductions of Galois orbits of cusps of the same degree, and every effective
cuspidal divisor on $X_{\F_2}$ supported on them is the reduction of an effective rational cuspidal divisor. By
the Hasse bound and \cite[proof of Proposition 8.4]{N69}, the non-cuspidal closed points of $X_{\F_2}$ of degree at
most $9$ have degrees $6$, $7$, $8$ and $9$.

Suppose first that $\overline D$ contains a non-cuspidal closed point $P$, of degree $e$. Then $e\geq6$, and as
$2\cdot6>10$ we have $\overline D=P+\overline C$, where $\overline C$ is cuspidal of degree $10-e\leq4$, so
$\overline C$ is the reduction of an effective rational cuspidal divisor $C$. Put $\sigma=\dm3^{-1}$, $\tau=\dm3$ and $A_3=T_3-1-3\tau$. As in the
proof of \Cref{prop:57}, the class $[\sigma D-D]$ is torsion by \Cref{lem:fa-MW} and by Manin-Drinfeld, so it is
annihilated by $A_3$, and $A_3(\sigma C-C)=0$. Reducing modulo $2$, we get that
$$A_3(\sigma P-P)=\sigma T-T-\sigma P-2P+3\tau P,\qquad T=T_3P,$$
is principal on $X_{\F_2}$. For $e=10$ this contradicts \Cref{lem:fa-65-B}. For $e\leq9$ it is shown in the proof
of \cite[Proposition 8.4]{N69}, for a representative $P$ of each $\Delta(65)$-orbit and hence for all $P$, that this
divisor is not principal (for $e=6$ it is shown for $A_3(\tau P-P)=-\tau A_3(\sigma P-P)$). This computation
depends only on $P$, so we again get a contradiction.

Suppose next that $\overline D$ is cuspidal and contains one of the $4$ closed cusps $c$ of degree $6$. Then
$\overline D=c+\overline C$, where $\overline C$ has degree $4$ and is the reduction of an effective rational
cuspidal divisor $C$. Let $\pi$, $\alpha$, $c_\ast$ and $c_Y$ be as in \Cref{lem:fa-65-Y}. The classes
$\alpha[\pi_*D-10c_\ast]$ and $\alpha[\pi_*C-4c_\ast]$ lie in $\alpha J_{Y_{65}}(\Q)$, which is finite by
\Cref{lem:fa-MW}, so they are annihilated by $T_3-\dm3-3$ (\Cref{prop:tools}~b) and \Cref{subsec:hecke}). The
reduction of their difference is $\alpha[\pi_*c-6\,\overline{c_\ast}]=6\alpha[c_Y-\overline{c_\ast}]$, which is
then also annihilated by $T_3-\dm3-3$, and this contradicts \Cref{lem:fa-65-Y}.

Suppose finally that $\overline D$ is cuspidal and does not contain a cusp of degree $6$. As it has degree $10$, it
is supported on the cusps of degree $1$ and $4$, so it is the reduction of an effective rational cuspidal divisor
$C$. As in the proof of \Cref{prop:57}, the morphism $f$ of \Cref{lem:fa-65-FI} satisfies $f(D)=f(C)$, and it is a
formal immersion at $\overline D$, so $D=C$ by \cite[Lemma 4.2]{DKSS}, which is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{63}$}{Z/63Z}}\label{subsec:fa-63}

We work on the quotient $Y_{63}$ of \cite[Lemma 7.8]{N69}, as in \cite[Proposition 7.12]{N69}. In degree $10$ the
cuspidal part of a reduction can contain a closed cusp of degree $3$ which is not the reduction of a rational
cuspidal divisor, and we treat it separately.

\begin{lemma}\label{lem:fa-63-Y}
Let $Y_{63}:=X_1(63)/\dm8$ and let $\pi\colon X_1(63)\to Y_{63}$ be the quotient map.
\begin{itemize}
\item[a)] The diamond operator $\dm8$ has order $2$ and acts freely on $X_1(63)$, also in characteristic $2$, the
curve $Y_{63}$ has genus $49$ and good reduction at $2$, and $J_{Y_{63}}(\Q)$ is finite.
\item[b)] The Galois orbits of cusps of $Y_{63}$ have degrees $1^9,2^3,3^6,6,9$, and the closed cusps of
$Y_{63,\F_2}$ have degrees $1^9,2^3,3^9,6$. The closed cusps of degree $1$ and $2$, and $6$ of the closed cusps of
degree $3$, are reductions of Galois orbits of cusps of the same degree. The other $3$ closed cusps of degree $3$,
which we denote by $C_1$, $C_2$ and $C_3$, are the closed cusps of degree $3$ at which $j$ has a simple pole, and
$\sigma_5$ acts on them as $\dm5$.
\item[c)] Let $P$ be a non-cuspidal closed point of $X_1(63)_{\F_2}$ of degree $e\leq10$. Then $e\in\{7,8,9,10\}$,
and $\pi_*P$ is a closed point of $Y_{63,\F_2}$ of degree $e$. For $e=7,8,9,10$ these closed points of
$Y_{63,\F_2}$ are $27$, $27$, $36$ and $27$ points, which form $3$, $3$, $4$ and $3$ orbits under the diamond
operators $\dm2$ and $\dm5$.
\end{itemize}
\end{lemma}

\begin{proof}
Part a) is \cite[Lemma 7.8]{N69}. We \gitlink{continuation_20261031a/C63/inputs/C63/cusp63.py}{compute} the
degrees in b) from the description of the cusps of $X_1(63)$, and we check there that the closed cusps of degree at
most $2$ are reductions of Galois orbits of cusps of the same degree (see also \cite[proof of Proposition
7.12]{N69}). Comparing the two lists of degrees, each Galois orbit of degree $3$ reduces to a closed cusp of degree
$3$, and the orbit of degree $9$ splits into the other $3$ closed cusps of degree $3$. The cusps of $X_1(63)$ at which
$j$ has a simple pole are the $18$ cusps $(\mathrm{Tate}(q),\zeta)$, with $\zeta$ a primitive $63$-rd root of unity
taken up to sign. As $\dm8$ acts freely, their images are the cusps of $Y_{63}$ at which $j$ has a simple pole, and
they form the Galois orbit of degree $9$. Both $\sigma_5$ and $\dm5$ map $(\mathrm{Tate}(q),\zeta)$ to
$(\mathrm{Tate}(q),\zeta^5)$, so they act in the same way on these cusps.

For $e\leq9$ part c) is shown in the proof of \cite[Proposition 7.12]{N69}, where it is also shown that there are
no such points of degree at most $6$. Let $e=10$. The function field of $Y_{63}$ is obtained by adjoining to the function field $\Q(t)$ of
$X_1(9)$ a root $u$ of the $7$-division polynomial of the universal elliptic curve $E_t$ with a point of order $9$ in
Tate normal form \cite[Lemma 7.8]{N69}. We \gitlink{computations/d31a_63_good10.m}{enumerate} the pairs $(t,u)$
over $\F_{1024}$ for which $E_t$ is an elliptic curve with $63\mid\#E_t(\F_{1024})$ and $u$ is the $x$-coordinate
of a point of order $7$ of $E_t(\F_{1024})$, which give the images on $Y_{63}$ of all the non-cuspidal points of
$X_1(63)$ over $\F_{1024}$. There are $270$ of them, and they form $27$ Frobenius orbits of length $10$, which form
$3$ orbits under $\dm2$ and $\dm5$.
\end{proof}

\begin{lemma}\label{lem:fa-63-A5}
Let $Y_{63}$ and $C_1,C_2,C_3$ be as in \Cref{lem:fa-63-Y}, and put $A_5:=T_5-1-5\dm5$ on $Y_{63}$.
\begin{itemize}
\item[a)] For every non-cuspidal closed point $P$ of $Y_{63,\F_2}$ of degree $10$ as in \Cref{lem:fa-63-Y}~c), the
divisor $A_5P$ is not principal.
\item[b)] For every non-cuspidal closed point $P$ of $Y_{63,\F_2}$ of degree $7$ as in \Cref{lem:fa-63-Y}~c), and
all $i\neq j$ in $\{1,2,3\}$, the divisor $A_5P+4(C_i-C_j)$ is not principal.
\end{itemize}
\end{lemma}

\begin{proof}
The diamond operators commute with $A_5$ and permute $C_1$, $C_2$ and $C_3$, so it suffices to consider a
representative $P$ of each of the $3$ orbits in each degree, together with all the ordered pairs $(i,j)$. We use
the model of $Y_{63,\F_2}$ described in the proof of \Cref{lem:fa-63-Y}, and compute $T_5P$ from the $6$ isogenies
of degree $5$ of the corresponding elliptic curve, carrying the points of order $9$ and $7$ through them. For $P$ of
degree $10$, $T_5P$ is the sum of $2$ closed points of degree $30$, and we
\gitlink{computations/d31a_63_good10.m}{compute} that $\ell(A_5P)=0$ for the $3$ representatives. For $P$ of degree
$7$, $T_5P$ is a closed point of degree $42$, and we \gitlink{computations/d31a_63_good7.m}{compute} that
$\ell(A_5P+4(C_i-C_j))=0$ in all the $3\cdot6=18$ cases.
\end{proof}

\begin{lemma}\label{lem:fa-63-cusp}
Let $Y_{63}$ be as in \Cref{lem:fa-63-Y}, and put $U:=(\Cart-1)H^0(Y_{63,\F_2},\Omega^1)$. Then $\dim U=45$, and the
restriction map $U\to H^0(\overline C,\Omega^1|_{\overline C})$ is surjective for every effective cuspidal divisor
$\overline C$ of degree $10$ on $Y_{63,\F_2}$.
\end{lemma}

\begin{proof}
The dimension of $U$ is computed in the proof of \cite[Proposition 7.12]{N69}. By \Cref{lem:fa-63-Y}~b) there are
$[x^{10}](1-x)^{-9}(1-x^2)^{-3}(1-x^3)^{-9}(1-x^6)^{-1}=239238$ effective cuspidal divisors of degree $10$ on
$Y_{63,\F_2}$. For a closed cusp $c$ and $m\deg c\leq9$ we use the subspaces $\Omega(mc)$ from the computation for
degree $9$ in the proof of \cite[Proposition 7.12]{N69}, and we \gitlink{computations/d31a_63_high_1.m}{compute}
the subspaces $\Omega(10c)$ for the $9$ cusps $c$ of degree $1$ and $\Omega(5c)$ for the $3$ cusps $c$ of degree
$2$. Using these, we \gitlink{computations/d31a_63_existing_boundary.py}{check} that
$\dim U-\dim\bigl(U\cap\Omega(\overline C)\bigr)=10$ for each of the $239238$ divisors $\overline C$.
\end{proof}

\begin{proposition}\label{prop:63}
The group $\torz{63}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $63$ over a number field of degree $10$, let $\pi$, $C_1$, $C_2$
and $C_3$ be as in \Cref{lem:fa-63-Y}, and let $c_\ast$ be a rational cusp of $Y_{63}$. As $J_{Y_{63}}(\Q)$ is
finite, the operator $A_5=T_5-1-5\dm5$ annihilates it (\Cref{prop:tools}~b)), and $A_5c_\ast=0$
(\Cref{prop:tools}~c)), so $A_5\pi_*D$ is principal, as its class is $A_5[\pi_*D-10c_\ast]=0$.

Suppose first that the reduction of $D$ modulo $2$ is not entirely cuspidal. By \Cref{lem:fa-63-Y}~c) its
non-cuspidal part is a single closed point of degree $e\in\{7,8,9,10\}$, with multiplicity $1$ as $2\cdot7>10$, and
the reduction of $\pi_*D$ is $P+\overline C$, where $P$ is one of the closed points of $Y_{63,\F_2}$ of degree $e$ of
\Cref{lem:fa-63-Y}~c) and $\overline C$ is cuspidal of degree $10-e\leq3$. If $\overline C$ is the reduction of an effective rational
cuspidal divisor $C$, then $A_5C=0$ by \Cref{prop:tools}~c), so $A_5P$ is principal. For $e=10$ this contradicts
\Cref{lem:fa-63-A5}~a), and for $e\leq9$ it is shown in the proof of \cite[Proposition 7.12]{N69} that $A_5P$ is not
principal for a representative $P$ of each orbit, and hence for all of them. Otherwise, by \Cref{lem:fa-63-Y}~b),
$e=7$ and $\overline C=C_i$ for some $i$. By \Cref{lem:cuspHecke}, as $\sigma_5$ acts on $C_i$ as $\dm5$, we have
$$A_5C_i=\sigma_5C_i-C_i+5\dm5\bigl(\dm5^{-1}C_i-C_i\bigr)=4(C_i-\sigma_5C_i),$$
and $\sigma_5C_i=C_j$ for some $j$. If $j=i$, then $A_5P$ is principal, which we have just excluded. If $j\neq i$,
then $A_5P+4(C_i-C_j)$ is principal, which contradicts \Cref{lem:fa-63-A5}~b).

So the reduction of $\pi_*D$ is entirely cuspidal. By \Cref{lem:fa-63-Y}~a) the curve $Y_{63}$ satisfies the
assumptions of \Cref{prop:cartier}, and $J_{Y_{63}}(\Q)$ is finite, so we may take $r=1$ and $\psi_1=1$. By
\Cref{lem:fa-63-cusp} the restriction of $U$ to the reduction of $\pi_*D$ is surjective, and \Cref{prop:cartier}
gives a contradiction, as $\pi_*D$ is an effective rational divisor of degree $10$ with non-cuspidal support.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{81}$}{Z/81Z}}\label{subsec:fa-81}

In degrees $6$, $7$, $8$ and $9$ the group $\torz{81}$ is excluded in \cite[Proposition 4.8]{N69} by showing that
$T_2D=D+2\dm2D$ for the trace divisor $D$, which follows from $T_2D\sim D+2\dm2D$ as both sides have degree
$3d<\gon_\C X_1(81)$. In degree $10$ both sides have degree $30$, and we replace the gonality bound by a
Riemann-Roch computation over $\F_2$ on a quotient of $X_1(81)$ of genus $46$, after excluding some of the
reductions with $X_0(81)$.

\begin{lemma}\label{lem:fa-81-MW}
Let $Y_{81}:=X_1(81)/\dm{28}$, where $\dm{28}$ has order $3$. Then $Y_{81}$ has good reduction at $2$. The groups
$J_1(81)(\Q)$, $J_0(81)(\Q)$ and $J_{Y_{81}}(\Q)$ are finite and have no non-trivial $2$-torsion, reduction modulo
$2$ is injective on each of them, and $A_2:=T_2-1-2\dm2$ annihilates $J_{Y_{81}}(\Q)$.
\end{lemma}

\begin{proof}
The curve $Y_{81}$ has good reduction at $2$ by \Cref{lem:goodred}. The group $J_1(81)(\Q)$ is finite by
\cite[Theorem 3.1(2)]{DEHMZ}, and $J_1(81)(\Q)[2]=0$ by \cite[proof of Proposition 4.8]{N69}. Let $\rho$ be one of
the natural maps $X_1(81)\to X_0(81)$ and $X_1(81)\to Y_{81}$, of degrees $27$ and $3$. As $\rho_*\rho^*$ is
multiplication by the odd integer $\deg\rho$ on the Jacobian of the target, the kernel of $\rho^*$ on its rational
points is finite of odd order, so the Jacobian of the target has finitely many rational points and no non-trivial
rational $2$-torsion. By Parent's result (\Cref{subsec:hecke}) the kernel of reduction modulo $2$ on these finite
groups has exponent at most $2$, so it is trivial. By the Eichler-Shimura relation \cite[(10.2.3)]{DiamondIm} at
$2$ we have $T_2=F+\dm2V$ on the special fibre of the N\'eron model of $J_{Y_{81}}$ at $2$, and on
$J_{Y_{81}}(\F_2)$ the Frobenius $F$ is the identity, so $V=VF=2$. Hence $A_2$ annihilates $J_{Y_{81}}(\F_2)$,
and as reduction is injective on $J_{Y_{81}}(\Q)$ and commutes with $T_2$ and $\dm2$, it annihilates
$J_{Y_{81}}(\Q)$, as in \cite[proof of Proposition 4.8]{N69}.
\end{proof}

\begin{lemma}\label{lem:fa-81-points}
The non-cuspidal closed points of $X_1(81)_{\F_2}$ of degree at most $10$ are $135$ points of degree $9$ and $135$
points of degree $10$, and the points of each degree form $5$ orbits under $\Delta(81)$. Every Galois orbit of
cusps of $X_1(81)$ reduces to a single closed cusp of $X_1(81)_{\F_2}$ of the same degree.
\end{lemma}

\begin{proof}
We \gitlink{computations/b81_source_census.m}{compute} that no elliptic curve over $\F_{2^e}$ with $e\leq8$ has a point
of order $81$, that over $\F_{512}$ there are $45$ such curves, up to isomorphism, all with
$E(\F_{512})\simeq\torz{486}$, and that over $\F_{1024}$ there are $30$, of which $20$ have
$E(\F_{1024})\simeq\torz{972}$ and $10$ have $E(\F_{1024})\simeq\tg{3}{324}$. Their points of order $81$ give the
closed points and the orbits in the statement. The cusps are defined over $\Q(\zeta_{81})$ and the cuspidal
subscheme is finite \'etale over $\Z[\tfrac1{81}]$. As $2$ generates $(\torz{81})^\times$, the Frobenius at $2$
generates $\Gal(\Q(\zeta_{81})/\Q)$, so every Galois orbit of cusps reduces to a single closed cusp.
\end{proof}

\begin{lemma}\label{lem:fa-81-X0}
Let $\pi_0\colon X_1(81)\to X_0(81)$ be the natural map, let $c_\ast$ be a rational cusp of $X_0(81)$, and let $G$
be the subgroup of odd order of $J_0(81)(\F_2)$. Then $J_0(81)(\F_2)\simeq\torz3\times\torz{18}$, and for every
non-cuspidal closed point $P$ of $X_1(81)_{\F_2}$ of degree $e\leq10$, the push-forward $\pi_{0*}P$ is a closed point
of degree $e$. For $P$ in $2$ of the $5$ orbits of \Cref{lem:fa-81-points} of degree $9$, and in $3$ of the $5$
orbits of degree $10$, we have $[\pi_{0*}P-e\,\overline{c_\ast}]\notin G$.
\end{lemma}

\begin{proof}
The diamond operators act trivially on $X_0(81)$, so $\pi_{0*}P$ depends only on the orbit of $P$. We
\gitlink{computations/b81_x0_setup.m}{compute} $J_0(81)(\F_2)$ with Magma's proven class group algorithm on a model of
$X_0(81)_{\F_2}$, which has genus $4$. For a representative $P$ of each of the $10$ orbits we
\gitlink{computations/b81_x0_filter.m}{compute} $\pi_{0*}P$ from the $j$-invariants of the corresponding elliptic
curve and of its quotient by the cyclic subgroup of order $81$, find that it is a closed point of degree $e$, and
compute its class.
\end{proof}

To exclude the remaining reductions we use the following model of $Y_{81}$. Let $(E_{27},R)$ be the universal
elliptic curve over $X_1(27)$ with a point $R$ of order $27$, in Tate normal form, put $S:=9R$, which has order $3$,
and let $\phi\colon E_{27}\to E_{27}/\dm S$ be the quotient map and $\widehat\phi$ its dual. For a point $P$ of
order $81$, let $\phi_P$ be the quotient by $\dm{27P}$. The map $(E,P)\mapsto(E,3P,\phi_P(P))$ is invariant under
$P\mapsto28P$, as $\phi_P(27P)=0$, and $\widehat{\phi_P}(\phi_P(P))=3P$. So $Y_{81}$ parametrizes the points $V$ of
$E_{27}/\dm S$ with $\widehat\phi(V)=R$, and its function field is obtained from that of $X_1(27)$ by adjoining $x(V)$,
which is a root of a cubic polynomial.

\begin{lemma}\label{lem:fa-81-model}
Let $(E_{27},R)$, $S$ and $V$ be as above, let $m$ be the slope of the tangent line to $E_{27}$ at $S$, and put
$$f:=\bigl(y(R)-y(S)\bigr)-m\bigl(x(R)-x(S)\bigr).$$
Then the function field of $Y_{81,\F_4}$ is the extension of the function field of $X_1(27)_{\F_4}$ generated by a
root $w$ of $w^3=f$, and $x(V)=a+Aw+Bw^2$ for functions $a$, $A$, $B$ on $X_1(27)_{\F_4}$. The map
$Y_{81,\F_4}\to X_1(27)_{\F_4}$ is ramified at $9$ points and at no other point. These $9$ points are the images of
the closed cusps of $X_1(81)_{\F_2}$ of degree $1$, and $Y_{81}$ has genus $46$.
\end{lemma}

\begin{proof}
We \gitlink{computations/b81_y46_kummer_model_v2.m}{compute} a model of $X_1(27)_{\F_4}$, which has genus $13$, the
cubic polynomial of $x(V)$, which is irreducible, and functions $a$, $A$, $B$ such that $a+Aw+Bw^2$ is a root of it.
The function $f$ has valuation $2$ modulo $3$ at $9$ places, which are cusps, and valuation divisible by $3$ at all
the other places, so the extension is ramified at these $9$ places, and the Riemann-Hurwitz formula gives
$g(Y_{81})=1+3\cdot12+9=46$. By \Cref{lem:fa-81-points}, the closed cusps of $X_1(81)_{\F_2}$ of degree $1$ are
the reductions of the $27$ rational cusps $(\mathrm{Tate}(q),q^{b/81})$, with $b\in(\torz{81})^\times/\{\pm1\}$. At
these cusps $j$ has a pole of order $81$, and at their images $(\mathrm{Tate}(q),q^{b/27})$ on $X_1(27)$ a pole of
order $27$, so the map $X_1(81)\to X_1(27)$ has ramification index $3$ at them. As $\dm{28}$ maps the cusp with label
$b$ to the one with label $28b\not\equiv\pm b\pmod{81}$, the map $X_1(81)\to Y_{81}$ is unramified at them, so
$Y_{81}\to X_1(27)$ is ramified at their images, which are therefore the $9$ ramified cusps.
\end{proof}

\begin{lemma}\label{lem:fa-81-RR}
Let $\pi\colon X_1(81)\to Y_{81}$ be the quotient map and $\delta:=\dm2$. Let $P$ be a non-cuspidal closed point of
$X_1(81)_{\F_2}$ of degree $e\in\{9,10\}$ in one of the $5$ orbits of \Cref{lem:fa-81-points} which are not excluded
in \Cref{lem:fa-81-X0}. If $e=9$, let $c$ be a closed cusp of $X_1(81)_{\F_2}$ of degree $1$, and if $e=10$, put
$c=0$. Then $L:=\pi_*(P+c)$ satisfies
$$\ell(L+2\delta L)=1$$
on $Y_{81,\F_2}$.
\end{lemma}

\begin{proof}
For $a\in(\torz{81})^\times$ we have $\pi_*(\dm aP+c)=\dm a\pi_*(P+\dm a^{-1}c)$, so it suffices to consider a
representative $P$ of each of the $5$ orbits, $3$ of degree $9$ and $2$ of degree $10$. By \Cref{lem:fa-81-model}
there are $9$ possibilities for $\pi_*c$ if $e=9$, so there are $3\cdot9+2=29$ cases. As $\ell$ does not change
under base change, we compute $\ell(L+2\delta L)$ on $Y_{81,\F_4}$, with the model of \Cref{lem:fa-81-model}. Let
$M$ be the push-forward of $\pi_*P+2\delta\pi_*P$ to $X_1(27)_{\F_4}$, and let $L'$ be the space of the functions on
$Y_{81,\F_4}$ whose poles are bounded by $L+2\delta L$ at the cusps and by the pull-back of $M$ at the other points.
Under the automorphisms $w\mapsto\zeta w$, with $\zeta^3=1$, of $Y_{81,\F_4}$ over $X_1(27)_{\F_4}$, the space $L'$
decomposes as $\bigoplus_{k=0}^2 V_k\,w^k$, where $V_k$ is a Riemann-Roch space on $X_1(27)_{\F_4}$ determined by $M$,
by the poles allowed at the cusps and by the valuations of $f$. Above every point $p$ in the support of $M$ only one of
the $3$ points of $Y_{81,\F_4}$ occurs in $L+2\delta L$, and $L(L+2\delta L)$ is the subspace of $L'$ of the
functions without poles at the other $2$ points. We determine the point which occurs by the formula for $x(V)$ and a
computation of the isogenies of degree $3$ of the corresponding elliptic curve. We
\gitlink{computations/b81_rr_case1.m}{compute} that $V_0$, $V_1$ and $V_2$ have dimensions $15$, $11$ and $13$ in the
$27$ cases with $e=9$, and $18$, $12$ and $15$ in the $2$ cases with $e=10$, and that the conditions at the other
points have rank $38$ and $44$ respectively. Hence $\ell(L+2\delta L)=39-38=45-44=1$.
\end{proof}

\begin{proposition}\label{prop:81}
The group $\torz{81}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $81$ over a number field of degree $10$, and let $\overline D$ be
its reduction modulo $2$. The group $J_1(81)(\Q)$ is finite by \Cref{lem:fa-81-MW}, and
$\gon_\C X_1(81)\geq\tfrac{325}{2^{15}}\cdot2916>28.92>20$, as $i(81)=2916$. So $\overline D$ is not entirely
cuspidal by \Cref{prop:main}~b). By \Cref{lem:fa-81-points}, as $2\cdot9>10$, we have $\overline D=P+\overline c$,
where $P$ is a non-cuspidal closed point of degree $e\in\{9,10\}$, and $c$ is a rational cusp if $e=9$, while $c=0$
if $e=10$.

Let $\pi_0$, $c_\ast$ and $G$ be as in \Cref{lem:fa-81-X0}. The class $[\pi_{0*}D-10c_\ast]$ lies in
$J_0(81)(\Q)$, and so does $[\pi_{0*}c-c_\ast]$ if $e=9$. As $J_0(81)(\Q)$ is finite of odd order by
\Cref{lem:fa-81-MW}, the reductions of these classes lie in $G$, and hence $[\pi_{0*}P-e\,\overline{c_\ast}]\in G$. By \Cref{lem:fa-81-X0}, $P$ lies in one of the $5$
orbits of \Cref{lem:fa-81-RR}.

Let $\pi$ and $\delta$ be as in \Cref{lem:fa-81-RR}, and let $y_\ast$ be a rational cusp of $Y_{81}$. By
\Cref{lem:cuspHecke} with $q=2$ we have $T_2y_\ast=y_\ast+2\delta y_\ast$, so $A_2y_\ast=0$, and as $A_2$ annihilates
$J_{Y_{81}}(\Q)$ by \Cref{lem:fa-81-MW}, we get $[A_2\pi_*D]=A_2[\pi_*D-10y_\ast]=0$, so
$$T_2\pi_*D\sim\pi_*D+2\delta\pi_*D.$$
Both sides are effective of degree $30$. The divisor $\pi_*D+2\delta\pi_*D$ extends to an effective relative divisor
on the smooth model of $Y_{81}$ over $\Z_{(2)}$, whose special fibre is $L+2\delta L$ with $L=\pi_*(P+\overline c)$,
so by the semicontinuity theorem \cite[Theorem III.12.8]{hartshorne} and \Cref{lem:fa-81-RR},
$\ell(\pi_*D+2\delta\pi_*D)\leq1$. Hence $\pi_*D+2\delta\pi_*D$ is the only effective divisor in its linear
equivalence class, and $T_2\pi_*D=\pi_*D+2\delta\pi_*D$.

So the finite non-empty set of $j$-invariants of the points in the support of $\pi_*D$ is closed under cyclic
isogenies of degree $2$, as $T_2$ maps a point to the sum of the points obtained from its $3$ isogenies of degree
$2$, and $\delta$ does not change the $j$-invariant. But for $E_\tau=\C/(\Z+\tau\Z)$ the map $E_\tau\to E_{2\tau}$,
$z\mapsto2z$, is a cyclic isogeny of degree $2$, and $j(2^k\tau)=q^{-2^k}+744+O(q^{2^k})$, with $q=e^{2\pi i\tau}$,
is unbounded as $k\to\infty$, which is a contradiction.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{87}$}{Z/87Z}}\label{subsec:fa-87}

Over nonic fields the group $\torz{87}$ is excluded in \cite[Proposition 8.2]{N69} with a quotient of $X_1(87)$ of
genus $33$. In degree $10$ we work on $X_0(87)$, which has genus $9$. As $87$ is squarefree, the $4$ cusps of
$X_0(87)$ are rational.

\begin{lemma}\label{lem:fa-87-points}
Let $\pi_0\colon X_1(87)\to X_0(87)$ be the natural map, and let $P$ be a non-cuspidal closed point of
$X_1(87)_{\F_2}$ of degree $e\leq10$. Then $e\in\{9,10\}$ and $\pi_{0*}P$ is a closed point of $X_0(87)_{\F_2}$ of
degree $e$. These closed points of $X_0(87)_{\F_2}$ are $4$ points of degree $9$ and $8$ points of degree $10$.
\end{lemma}

\begin{proof}
No elliptic curve over $\F_{2^e}$ with $e\leq8$ has a point of order $87$ \cite[proof of Proposition 8.2]{N69}. We
\gitlink{computations/b87_base_test_v3.m}{compute} that over $\F_{512}$ there are $36$ elliptic curves with a point
of order $87$, up to isomorphism, all with $E(\F_{512})\simeq\torz{522}$, and that over $\F_{1024}$ there are $50$,
of which $40$ have $E(\F_{1024})\simeq\torz{1044}$ and $10$ have $E(\F_{1024})\simeq\tg{3}{348}$. The subgroup of
order $29$ is unique, and on the curves of the last kind each of the $4$ subgroups of order $3$ is generated by a
rational point. So the points of order $87$ generate $36$ and $40+10\cdot4=80$ cyclic subgroups of order $87$,
respectively, and the corresponding points of $X_0(87)$ form $4$ Frobenius orbits of length $9$ and $8$ Frobenius
orbits of length $10$.
\end{proof}

\begin{lemma}\label{lem:fa-87-RR}
Let $P$ be one of the $12$ closed points of $X_0(87)_{\F_2}$ of \Cref{lem:fa-87-points}, of degree $e$. Then the
divisor $T_5P-6P$ on $X_0(87)_{\F_2}$ is not principal.
\end{lemma}

\begin{proof}
We obtain a model of $X_0(87)_{\F_2}$ as the normalization of the fibre product of $X_0(29)_{\F_2}$, which has genus
$2$, and $X_0(3)_{\F_2}$ over the $j$-line, by adjoining to the function field of $X_0(29)_{\F_2}$ a root $v$ of
$v^4+v^3+1/j=0$. Here $j=1/(v^3(v+1))$ is the $j$-invariant of the curve $y^2+xy+vy=x^3$, on which $(0,0)$ has
order $3$. The point $P$ is determined by the kernel of the isogeny of degree $29$ and by the point of order $3$ of
the corresponding elliptic curve. We \gitlink{computations/b87_base_test_v3.m}{compute} $T_5P$ from the $6$ cyclic
subgroups of order $5$, carrying the subgroup of order $87$ through the isogenies. For $e=9$ it is a closed point of
degree $54$, and for $e=10$ it is the sum of closed points of degrees $10$ and $50$, with multiplicity $1$. We then
compute that $\ell(T_5P-6P)=0$ for all the $12$ points $P$.
\end{proof}

\begin{proposition}\label{prop:87}
The group $\torz{87}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $87$ over a number field of degree $10$, and let $\overline D$ be
its reduction modulo $2$. The group $J_1(87)(\Q)$ is finite \cite[Theorem 3.1(2)]{DEHMZ}, and
$\gon_\C X_1(87)\geq\tfrac{325}{2^{15}}\cdot3360>33>20$, as $i(87)=3360$. So $\overline D$ is not entirely cuspidal
by \Cref{prop:main}~b). By \Cref{lem:fa-87-points}, as $2\cdot9>10$, we have $\overline D=P+\overline C$, where $P$
is a non-cuspidal closed point of degree $e\in\{9,10\}$ and $\overline C$ is cuspidal of degree $10-e\leq1$.

Let $\pi_0$ be as in \Cref{lem:fa-87-points}. The group $J_0(87)(\Q)$ is finite, as $J_0(87)$ is a quotient of
$J_1(87)$. As the diamond operators act trivially on $X_0(87)$, we have $A_5=T_5-6$ on $X_0(87)$, which annihilates
$J_0(87)(\Q)$ by \Cref{prop:tools}~b). As all the cusps of $X_0(87)$ are rational, \Cref{lem:cuspHecke} shows that
$A_5$ annihilates every cuspidal divisor on $X_0(87)$ and on $X_0(87)_{\F_2}$. Hence, for a cusp $c_\ast$ of
$X_0(87)$, the class of $A_5\pi_{0*}D$ is $A_5[\pi_{0*}D-10c_\ast]=0$, and reducing modulo $2$ we get that $A_5\pi_{0*}P=T_5\pi_{0*}P-6\pi_{0*}P$ is principal on $X_0(87)_{\F_2}$. As
$\pi_{0*}P$ is one of the $12$ points of \Cref{lem:fa-87-points}, this contradicts \Cref{lem:fa-87-RR}.
\end{proof}


\subsection{The group \texorpdfstring{$\torz{69}$}{Z/69Z}}\label{subsec:fb-69}

Over number fields of degree $7$, $8$ and $9$ the group $\torz{69}$ was excluded in
\cite[Proposition 9.9]{N69} with the unramified double cover $Y_{69}\to Z_{69}=X_0(69)$ of
\cite[Lemma 9.4]{N69}. Here $Y_{69}=X_1(69)/H$, where $H$ is the subgroup of order $11$ of $\Delta(69)$, and
we use the model of $Y_{69,\F_2}$ constructed in \cite[Section 9.2]{N69}. In degree $10$ the reduction of the
trace divisor modulo $2$ can also be a closed point of degree $10$, and for one of the two diamond orbits of such
points the double cover does not suffice. For this orbit we use the following quotient of $X_1(69)$ of degree $2$,
on which the images of a point and of its Hecke translates can be computed from the moduli interpretation.

\begin{lemma}\label{lem:fb-W69}
The diamond operator $\dm{22}$ has order $2$ in $\Delta(69)$ and fixes no geometric point of $X_1(69)$, in
characteristic $0$ or $2$. The curve $W_{69}:=X_1(69)/\dm{22}$ has genus $67$ and good reduction at $2$, and
$J(W_{69})(\Q)$ is finite. The curve $W_{69}$ parametrizes triples $(E,\pm P_{23},C_3)$, where $P_{23}$ is a point of
order $23$ and $C_3$ a cyclic subgroup of order $3$ of $E$, and the image of $(E,P)$ is $(E,\pm3P,\dm{23P})$. Let
$F_{23}$ be the function field of $X_1(23)_{\F_2}$, which has genus $12$, let $j\in F_{23}$ be the $j$-invariant,
and let $v$ be the coordinate on $X_0(3)_{\F_2}$ for which the pair $(E,C_3)$ is given by the curve
$y^2+xy+vy=x^3$ and the subgroup generated by $(0,0)$. Then $j=1/(v^3(v+1))$ on $X_0(3)_{\F_2}$, and the function
field of $W_{69,\F_2}$ is $F_{23}(v)$, where
\[
v^4+v^3+1/j=0 .
\]
\end{lemma}

\begin{proof}
We have $22^2\equiv1\pmod{69}$ and $22\not\equiv\pm1\pmod{69}$, so $\dm{22}$ has order $2$. As $22\equiv1\pmod 3$
and $22\equiv-1\pmod{23}$, and as $22^2\equiv1$, $22^2+22+1\equiv24$ and $22^2-22+1\equiv49$ modulo $69$,
\cite[Lemma 7.2]{N69} shows that $\dm{22}$ fixes no cusp and no non-cuspidal geometric point of $X_1(69)$, in
characteristic $0$ or $2$. Hence $\dm{22}$ acts freely on the smooth model of $X_1(69)$ over $\Z_{(2)}$, the
quotient is a smooth model of $W_{69}$ with special fibre $X_1(69)_{\F_2}/\dm{22}$, and as $X_1(69)$ has genus
$133$, the Riemann-Hurwitz formula $2\cdot133-2=2(2g(W_{69})-2)$ gives $g(W_{69})=67$. Let
$\pi:X_1(69)\to W_{69}$ be the quotient map. As $\pi_*\pi^*=2$ on $J(W_{69})$ and $J_1(69)(\Q)$ is finite
\cite[Theorem 3.1(2)]{DEHMZ}, the group $J(W_{69})(\Q)$ is finite.

The operator $\dm{22}$ maps $(E,P)$ to $(E,22P)$, so it fixes $23P$ and maps $3P$ to $-3P$. Hence $(E,P)$ and
$(E,P')$ have the same image on $W_{69}$ if and only if $P'=aP$ with $a\equiv\pm1\pmod 3$ and $a\equiv\pm1\pmod{23}$,
i.e. if and only if $\dm{23P'}=\dm{23P}$ and $3P'=\pm3P$. This proves the moduli description. Over $\F_2$ the
maps $(E,P)\mapsto(E,\pm3P)$ to $X_1(23)$ and $(E,P)\mapsto(E,\dm{23P})$ to $X_0(3)$ show that the function field of
$W_{69,\F_2}$ contains $F_{23}$ and $v$, and it has degree $4$ over $F_{23}$, as $X_1(69)\to X_1(23)$ has degree
$i(69)/i(23)=2112/264=8$. The curve $y^2+xy+vy=x^3$ over $\F_2(v)$ has the point $(0,0)$ of order $3$ and
$j$-invariant $1/(v^3(v+1))$, so $v$ is a root of $v^4+v^3+1/j$. We
\gitlink{next_cases_20261030/C69/quotient67/q67_profile_rr_v2.m}{compute} that this polynomial is irreducible over
$F_{23}$, so $F_{23}(v)$ is the function field of $W_{69,\F_2}$, and we also compute that it has genus $67$.
\end{proof}

\begin{lemma}\label{lem:fb-69red}
Let $E$ be an elliptic curve over a number field of degree $10$ with a point of order $69$, and let $D$ be the
trace divisor on $X_1(69)$ of this point. Then the reduction of $D$ modulo $2$ is $G+\overline C$, where $G$ is a
non-cuspidal closed point of $X_1(69)_{\F_2}$ of degree $e\in\{7,8,9,10\}$ and $\overline C$ is the reduction of an
effective rational cuspidal divisor $C$ of degree $10-e$. The non-cuspidal closed points of $X_1(69)_{\F_2}$ of degree
at most $10$ have degrees $7$, $8$, $9$ and $10$, and there are $66$, $44$, $44$ and $44$ of them.
\end{lemma}

\begin{proof}
By \cite[Theorem 3.1(2)]{DEHMZ} the group $J_1(69)(\Q)$ is finite. As $i(69)=2112$, Abramovich's bound gives
$\gon_\C X_1(69)>20.94$, so $\gon_\Q X_1(69)>20$, and by \Cref{prop:main}~b), applied with $p=2$ and $d=10$, the
reduction of $D$ modulo $2$ is not entirely cuspidal. The numbers of non-cuspidal closed points of degree at most
$9$ are computed in the proof of \cite[Proposition 9.9]{N69}. We
\gitlink{computations/cont69_cover_all_decic_v2.m}{compute} that there are $20$ elliptic curves over $\F_{1024}$ with a
point of order $69$, all with cyclic group of order $966$. Each of them has $\varphi(69)/2=22$ points of order $69$
up to sign, which gives $440$ geometric points of $X_1(69)$ over $\F_{1024}$, and as there are no non-cuspidal
closed points of degree $1$, $2$ or $5$, these form $44$ closed points of degree $10$. As $2\cdot7>10$, the
non-cuspidal part of the reduction of $D$ is a single closed point $G$, with multiplicity $1$. The Galois orbits
of cusps of $X_1(69)$ over $\Q$ have degrees $1^{22},2^{11},22^2$, and the closed cusps of $X_1(69)_{\F_2}$ have
degrees $1^{22},2^{11},11^2,22$ (see the proof of \cite[Proposition 9.9]{N69}), so the closed cusps of degree $1$
and $2$ are reductions of Galois orbits of cusps of the same degree. As the cuspidal part of the reduction has
degree $10-e\leq3$, it is the reduction of an effective rational cuspidal divisor.
\end{proof}

\begin{proposition}\label{prop:69}
The group $\torz{69}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $69$ over a number field of degree $10$, and let $G$, $e$ and $C$
be as in \Cref{lem:fb-69red}. Let $P$ and $P_Y$ be the images of $G$ on $Z_{69,\F_2}$ and on $Y_{69,\F_2}$. As in
the proof of \cite[Proposition 9.9]{N69}, the groups $J(Y_{69})(\Q)$ and $J(Z_{69})(\Q)$ are finite, and as
$\dm5\in H$, the operator $A_5=T_5-6$ annihilates them (\Cref{prop:tools}) and annihilates the images of the
rational cuspidal divisors, such as $C$, as divisors (\Cref{lem:cuspHecke}). So $T_5P-6P$ is principal on
$Z_{69,\F_2}$ and $T_5P_Y-6P_Y$ is principal on $Y_{69,\F_2}$. The divisor $T_5P_Y$ is one of the effective divisors
on $Y_{69,\F_2}$ whose push-forward to $Z_{69,\F_2}$ is $T_5P$, which we call the lifts of $T_5P$. The non-trivial
automorphism of $Y_{69}$ over $Z_{69}$ commutes with $T_5$ and exchanges the two points of $Y_{69,\F_2}$ above $P$,
so we may take $P_Y$ to be a fixed one of them.

Suppose first that $e\leq9$. It is shown in the proof of \cite[Proposition 9.9]{N69} that the images of the points
$G$ on $Z_{69,\F_2}$ are $3$ closed points of degree $7$, $2$ of degree $8$ and $2$ of degree $9$, that the divisor
$T_5P-6P$ is not principal for two of those of degree $7$, both of degree $8$ and one of degree $9$, and that for the
remaining point of degree $7$ and the remaining one of degree $9$ the divisor $T-6P_Y$ is not principal for any of the
lifts $T$ of $T_5P$. These tests depend only on $G$ and not on $\overline C$, so they exclude these reductions.

Suppose now that $e=10$. Then the reduction of $D$ is $G$. The map $X_1(69)\to Z_{69}$ is the quotient by
$\Delta(69)$, and we \gitlink{computations/cont69_cover_all_decic_v2.m}{compute} that the $44$ closed points of degree
$10$ lie above $2$ closed points $P_1$ and $P_2$ of $Z_{69,\F_2}$, both of degree $10$, so they form $2$ diamond
orbits of $22$ points each. For both $i=1,2$, the divisor $T_5P_i-6P_i$ is principal, and $T_5P_i=Q_i+Q_i'$, where
$Q_i$ and $Q_i'$ are closed points of degree $10$ and $50$ which both split in $Y_{69}$. So there are $4$ lifts of
$T_5P_i$. For $P=P_1$ the divisor $T-6P_Y$ is not principal for any of them, so $G$ lies above $P_2$.

We \gitlink{next_cases_20261030/C69/direct_full/direct69_select_input_v2.m}{compute} that the $j$-invariants of the
points above $P_1$ and above $P_2$ have different minimal polynomials over $\F_2$, that those above $P_2$ are the
roots of
\[
j^{10}+j^8+j^7+j^6+j^5+j^4+j^3+j+1 ,
\]
and that for such a root $j_0$ there is exactly one elliptic curve $E_0$ over $\F_{1024}$ with $j(E_0)=j_0$ and a
point of order $69$, and that $E_0(\F_{1024})\simeq\torz{966}$. Let $P_0\in E_0(\F_{1024})$ be a point of order $69$ and
$G_0$ the closed point of $(E_0,P_0)$, which has degree $10$ and hence lies above $P_1$ or $P_2$, so it lies above
$P_2$. As the closed points above $P_2$ form one diamond orbit, $G=\dm aG_0$ for some $a\in(\torz{69})^\times$.

Let $\pi:X_1(69)\to W_{69}$ be the quotient map of \Cref{lem:fb-W69}, let $P_W$ be the image of $G_0$, and put
$A_5=T_5-1-5\dm5$ on $W_{69}$. As $J(W_{69})(\Q)$ is finite (\Cref{lem:fb-W69}), $A_5\pi_*D$ is principal
(\Cref{prop:tools}), and so is its reduction $A_5\pi_*G=\dm aA_5\pi_*G_0$. We compute below that $P_W$ has degree
$10$, so $\pi_*G_0=P_W$ and $A_5P_W$ is principal. We
\gitlink{next_cases_20261030/C69/quotient67/q67_profile_rr_v2.m}{compute} $A_5P_W$ on the model of
\Cref{lem:fb-W69} as follows. The image of $(E_0,\pm3P_0)$ on $X_1(23)_{\F_2}$ is a closed point of degree $10$, at
which the reduction of $v^4+v^3+1/j$ is the product of a linear and an irreducible cubic polynomial over $\F_{1024}$.
The subgroup $\dm{23P_0}$ is defined over $\F_{1024}$, so $P_W$ is the unique point of degree $10$ of $W_{69,\F_2}$
above this point, and in the same way we obtain $\dm5P_W$ from $(E_0,5P_0)$. The six subgroups of order $5$ of
$E_0$ form two orbits under the Frobenius, of lengths $1$ and $5$. For a subgroup $S$ in each of them, the image of
$(E_0/S,\pm3P_0\bmod S)$ on $X_1(23)_{\F_2}$ is a closed point of degree $10$, respectively $50$, and at both of
them the quartic again factors as a linear times an irreducible cubic polynomial over the residue field. So
$T_5P_W=Q+Q'$, where $Q$ and $Q'$ are the unique points of $W_{69,\F_2}$ of degree $10$ and $50$ above these two
points. We compute that
\[
\ell\bigl(T_5P_W-P_W-5\dm5P_W\bigr)=0 ,
\]
so $A_5P_W$ is not principal, which is a contradiction.
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(39)$}{X1(39)}}\label{subsec:fb-39}

Over number fields of degree $10$ there is an elliptic curve with a point of order $39$, and we show that it is the
only one up to isomorphism. This excludes $\torz{78}$, $\tg{3}{39}$ and $\torz{117}$, as in
\cite[Proposition 13.14]{N69} over octic fields.

Let $X=X_1(39)$. By \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ},
$J_X(\Q)\simeq\torz7\times\torz{31122}\times\torz{3236688}$, reduction modulo $2$ is injective on $J_X(\Q)$
\cite[Lemma 13.12]{N69}, and $\gon_\Q X=14$ \cite[Theorem 4 and Table 1]{DvH}. The Galois orbits of cusps over $\Q$ and
the closed cusps of $X_{\F_2}$ both have degrees $1^{12},2^6,12^2$, so every effective cuspidal divisor on $X_{\F_2}$
is the reduction of an effective rational cuspidal divisor of the same degree (see \cite[Section 13.8]{N69}). We
denote by $D_8$ the closed point of degree $8$ of $X$ given by the octic point of level $39$ of
\cite[Proposition 13.3]{N69}, and by $D_9$ the closed point of degree $9$ given by the point $x_{39}$ of
\cite[Proposition 13.5]{N69}. The point of degree $10$ is the following one.

\begin{lemma}\label{lem:fb-x39}
Let $(K_{39},E_{39})$ be the pair of \Cref{prop:explicit_cyclic} with $N=39$. The trace divisor $D_{10}$ of
$(E_{39},(0,0))$ on $X_1(39)$ is a closed point of degree $10$ (the point \xpoint{1.39.10.a} of \cite{x1mn}), and its
reduction modulo $2$ is a closed point of degree $10$.
\end{lemma}

\begin{proof}
We \gitlink{computations/d31a_78_independent_genuine.py}{check}, with the model of $(K_{39},E_{39})$ used in the proof
of \Cref{prop:explicit_cyclic}, that the reduction of $D_{10}$ modulo $2$ is a closed point of degree $10$. (Another
model of the pair replaces $D_{10}$ by a diamond translate, as $E_{39}(K_{39})_\tors\simeq\torz{39}$.) As every closed
point in the support of $D_{10}$ reduces to an effective divisor of the same degree, $D_{10}$ is a closed point of
degree $10$.
\end{proof}

\begin{lemma}\label{lem:fb-39}
Let $X=X_1(39)$.
\begin{itemize}
\item[a)] The non-cuspidal closed points of $X_{\F_2}$ of degrees $1,\dots,10$ number $0$, $0$, $0$, $0$, $0$, $12$, $0$, $49$, $52$ and $60$.
      Those of degree $6$ form one diamond orbit, and those of degree $8$, $9$ and $10$ form $5$ diamond orbits each.
\item[b)] Let $P$ be a non-cuspidal closed point of $X_{\F_2}$ of degree at most $10$ such that $A_5P$ is principal.
      Then $P$ is the reduction of $D_8$, or the reduction of a diamond translate of $D_9$ or of $D_{10}$.
\end{itemize}
\end{lemma}

\begin{proof}
The statements about the points of degree at most $8$ are \cite[Section 13.8]{N69} and the computation in the proof
of \cite[Proposition 13.14]{N69}: $A_5P$ is not principal for the points of degree $6$ and for those in $4$ of the
$5$ orbits of degree $8$, and the fifth orbit of degree $8$ consists of the reduction of $D_8$ alone. We
\gitlink{computations/d31a_78_source.m}{compute} that $39$ elliptic curves over $\F_{512}$ have a point of order $39$,
$36$ of them with cyclic group of order $546$ and $3$ with cyclic group of order $468$, and that $50$ elliptic curves
over $\F_{1024}$ have a point of order $39$, all with cyclic group of order $1014$. Their points of order $39$ give
$52$ closed points of degree $9$ and $60$ of degree $10$, each forming $5$ diamond orbits. As $A_5$ commutes with
the diamond operators, it suffices to test one point in each orbit, and we
\gitlink{computations/d31a_78_A5.m}{compute} that $\ell(A_5P)=0$ for the representatives of $4$ of the $5$ orbits in
each of the degrees $9$ and $10$. We \gitlink{computations/d31a_78_independent_genuine.py}{check} that the fifth
orbit of degree $9$ contains the reduction of $D_9$, and the fifth orbit of degree $10$ that of $D_{10}$.
\end{proof}

\begin{proposition}\label{prop:78-3x39}
Every effective rational divisor of degree $10$ on $X_1(39)$ with non-cuspidal support is a diamond translate of
$D_{10}$. Hence, if $E$ is an elliptic curve over a number field $K$ of degree $10$ with a point of order $39$,
then $(K,E)$ is isomorphic to the pair $(K_{39},E_{39})$ of \Cref{prop:explicit_cyclic}, and $E(K)_\tors\simeq\torz{39}$. In
particular, $\torz{78}$ and $\tg{3}{39}$ are not subgroups of the torsion of an elliptic curve over a number field
of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be an effective rational divisor of degree $10$ on $X=X_1(39)$ with non-cuspidal support. We first note
that $D$ is equal to every effective rational divisor $B$ of degree $10$ with the same reduction modulo $2$: the
class $[D-B]\in J_X(\Q)$ reduces to $0$, so $D\sim B$ by injectivity, and $D=B$ by \Cref{lem:closed}, as
$\gon_\Q X=14>10$.

Suppose that the reduction of $D$ is entirely cuspidal. It is the reduction of an effective rational cuspidal
divisor $C$ of degree $10$, so $D=C$, which is impossible as the support of $D$ contains no cusp. So by
\Cref{lem:fb-39}~a) the reduction of $D$ is $P+\overline C$, where $P$ is a non-cuspidal closed point of degree $6$,
$8$, $9$ or $10$ (as $2\cdot6>10$) and $\overline C$ is the reduction of an effective rational cuspidal divisor $C$ of
degree $10-\deg P$. As $J_X(\Q)$ is finite, $A_5D$ is principal (\Cref{prop:tools}), and $A_5C=0$ as a divisor, so
$A_5P$ is principal. By \Cref{lem:fb-39}~b), the reduction of $D$ is the reduction of $D_8+C$, of $hD_9+C$ or of
$hD_{10}$ for a diamond operator $h$. These are effective rational divisors of degree $10$, so $D$ is equal to one of
them, and as the support of $D$ contains no cusp, $D=hD_{10}$.

Now let $E$ be an elliptic curve over a number field $K$ of degree $10$ with a point $P$ of order $39$, and let $D$
be the trace divisor of $(E,P)$ (\Cref{subsec:trace}). By the first part $D=hD_{10}$ for a diamond operator $h$, so
$(K,E)\simeq(K_{39},E_{39})$ by \Cref{lem:spor-determined}, applied with $m=1$ and the point $(E_{39},(0,0))$, whose
trace divisor $D_{10}$ is a closed point of degree $10$ by \Cref{lem:fb-x39}. Hence $E(K)_\tors\simeq\torz{39}$ by
\Cref{prop:explicit_cyclic}. If $E(K)$ contained $\torz{78}$ or $\tg{3}{39}$, it would contain
a point of order $39$, and $E(K)_\tors\simeq\torz{39}$ would contain a point of order $78$, respectively two
independent points of order $3$, which is impossible.
\end{proof}

\begin{proposition}\label{prop:117}
The group $\torz{117}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $E$ be an elliptic curve over a number field $K$ of degree $10$ with a point $Q$ of order $117$. Then $3Q$ has
order $39$, so $E(K)_\tors\simeq\torz{39}$ by \Cref{prop:78-3x39}, which contains no point of order $117$.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{90}$}{Z/90Z}}\label{subsec:fb-90}

The group $\torz{45}$ occurs over number fields of degree $10$, so we cannot exclude $\torz{90}$ on $X_1(45)$ alone.
As in the proof of \cite[Proposition 13.17]{N69}, where $\torz{78}$ is excluded over nonic fields, we use the
isogeny of degree $2$ given by the point of order $2$, and show that it would give an isogeny of degree $2$ from the
curve to one of its Galois conjugates, which is impossible by \Cref{lem:sw-twoisog}, as in the proofs of
\Cref{prop:66,prop:74}.

\begin{lemma}\label{lem:fb-45}
Let $X=X_1(45)$, which has genus $41$.
\begin{itemize}
\item[a)] The group $J_X(\Q)$ is finite, reduction modulo $2$ is injective on it, and $\gon_\Q X=18$.
\item[b)] The Galois orbits of cusps of $X$ over $\Q$ have degrees $1^{12},2^4,4^3,6^2,8,12$, and the closed cusps of
      $X_{\F_2}$ have degrees $1^{12},2^4,4^5,6^2,12$. In particular, every effective cuspidal divisor of degree
      at most $10$ on $X_{\F_2}$ which contains no closed cusp of degree $4$ is the reduction of an effective rational
      cuspidal divisor of the same degree.
\item[c)] The non-cuspidal closed points of $X_{\F_2}$ of degree at most $10$ are $60$ points of degree $8$, $60$
      points of degree $9$ and $108$ points of degree $10$. For every point $P$ of degree $8$ or $9$ there is a prime
      $q\nmid90$ such that $A_qP$ is not principal, and $\ell(P)=1$ for every point $P$ of degree $10$.
\item[d)] The space $U:=(\Cart-1)H^0(X_{\F_2},\Omega^1)$ has dimension $39$, and its restriction to every
      effective cuspidal divisor of degree $10$ on $X_{\F_2}$ which contains a closed cusp of degree $4$ is
      surjective.
\end{itemize}
\end{lemma}

\begin{proof}
a) We have $\rk J_X(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ}, the injectivity of reduction modulo $2$ is shown at the end
of the proof of \cite[Proposition 7.6]{N69}, and $\gon_\Q X=18$ by \cite[Theorem D]{Varivoda26}.

b) The degrees of the Galois orbits of cusps are given in \cite[Lemma 2.8]{DEHMZ}, and those of the closed cusps
of $X_{\F_2}$ in the proof of \cite[Proposition 7.6]{N69}. The cuspidal subscheme is finite \'etale over
$\Z[\tfrac1{45}]$, so distinct geometric cusps have distinct reductions. Hence the $12$ rational and the $4$
quadratic closed cusps of $X_{\F_2}$ are the reductions of the Galois orbits of degree $1$ and $2$, and as $X_{\F_2}$
has no closed cusps of degree $3$, each of the two Galois orbits of degree $6$ reduces to a closed cusp of degree
$6$. This proves the last statement, as a cuspidal divisor of degree at most $10$ on $X_{\F_2}$ which contains no
closed cusp of degree $4$ is supported on the closed cusps of degree $1$, $2$ and $6$.

c) The points of degree at most $9$ and the Hecke tests for them are in the proof of \cite[Proposition 7.6]{N69}:
the points of degree $8$ and $9$ form $5$ diamond orbits each, for a representative $P$ of each orbit of degree $8$
one of the classes $[A_qP]$ with $q\in\{7,11,13,17,19\}$ is non-zero, and for a representative of each orbit of
degree $9$ the divisor $A_7P$ is not principal. As $A_q$ commutes with the diamond operators, this holds for all the
points. We \gitlink{computations/d31a_90_source.m}{compute} that the points of order $45$ of the elliptic curves
over $\F_{1024}$ give $108$ closed points of degree $10$ of $X_{\F_2}$, which form $10$ orbits under the diamond
operators, and we \gitlink{additions/C90/ell45.m}{compute} that $\ell(P)=1$ for a representative $P$ of each orbit. As
the diamond operators are automorphisms of $X_{\F_2}$, it follows that $\ell(P)=1$ for all the $108$ points.

d) The dimension of $U$ is computed in the proof of \cite[Proposition 7.6]{N69}, together with the restrictions of
$U$ to the divisors $mc$ for every closed cusp $c$ of $X_{\F_2}$ and every $m$ with $m\deg c\leq8$. In an effective
cuspidal divisor of degree $10$ which contains a closed cusp of degree $4$, this cusp has multiplicity at most $2$,
and every other closed cusp $c$ occurs with a multiplicity $m$ with $m\deg c\leq6$. So the restriction of $U$ to
such a divisor is determined by these data. There are $94420$ such divisors, and we
\gitlink{computations/d31a_90_quartic_boundary_v2.py}{compute} that the restriction of $U$ to each of them has
rank $10$.
\end{proof}

\begin{lemma}\label{lem:fb-45red}
Let $E$ be an elliptic curve over a number field $K$ of degree $10$ with a point $P$ of order $45$, and let $D$ be
the trace divisor of $(E,P)$ on $X_1(45)$. Then $D$ is a closed point of degree $10$ with residue field $K$, the field
$K$ has a unique prime $\mathfrak p$ above $2$, which is unramified with residue field $\F_{1024}$, $E$ has good
reduction at $\mathfrak p$, and the reduction of $D$ modulo $2$ is a non-cuspidal closed point of degree $10$.
\end{lemma}

\begin{proof}
Let $X=X_1(45)$. Suppose first that the reduction $\overline D$ of $D$ is entirely cuspidal. If $\overline D$
contains no closed cusp of degree $4$, then by \Cref{lem:fb-45}~b) it is the reduction of an effective rational
cuspidal divisor $C$ of degree $10$, so $D\sim C$ by \Cref{lem:fb-45}~a), and $D=C$ by \Cref{lem:closed}, as
$\gon_\Q X=18>10$. This is impossible, as the support of $D$ contains no cusp. If $\overline D$ contains a closed cusp
of degree $4$, then \Cref{prop:cartier}, applied with $Y=X$, $r=1$ and $\psi_1=1$ (as $J_X(\Q)$ is finite), and
\Cref{lem:fb-45}~d) give a contradiction.

So $\overline D$ is not entirely cuspidal, and by \Cref{lem:fb-45}~c), as $2\cdot8>10$, it is $G+\overline C$ with
$G$ a non-cuspidal closed point of degree $8$, $9$ or $10$ and $\overline C$ cuspidal of degree at most $2$. If
$\deg G\leq9$, then by \Cref{lem:fb-45}~b) $\overline C$ is the reduction of an effective rational cuspidal divisor
$C$. As $J_X(\Q)$ is finite, $A_qD$ is principal for every prime $q\nmid90$ (\Cref{prop:tools}), and $A_qC=0$ as a
divisor, so $A_qG$ is principal, which contradicts \Cref{lem:fb-45}~c). Hence $\overline D=G$ is a closed point of
degree $10$ with multiplicity $1$. If $x\in X(K)$ is the point given by $(E,P)$, then $D$ is the sum of the
conjugates of $x$, each counted $[K:\Q(x)]$ times, so $[K:\Q(x)]=1$ and $D$ is a closed point with residue field
$K$. By \Cref{subsec:trace}, $G$ is the reduction of $x$ modulo a prime $\mathfrak p$ of $K$ above $2$ which is
unramified and has residue field $\kappa(G)=\F_{1024}$, so $\mathfrak p$ is the only prime of $K$ above $2$. As $G$
is not a cusp and $X$ is a fine moduli space, $E$ has good reduction at $\mathfrak p$.
\end{proof}

\begin{proposition}\label{prop:90}
The group $\torz{90}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $E$ be an elliptic curve over a number field $K$ of degree $10$ with a point $Q$ of order $90$. Put $P=2Q$ and
$R=45Q$, let $\phi:E\to E'=E/\dm R$, which is defined over $K$, and put $P'=\phi(P)$, which has order $45$. Let $D$
and $D'$ be the trace divisors of $(E,P)$ and $(E',P')$ on $X=X_1(45)$. By \Cref{lem:fb-45red}, applied to both
of them, the prime $\mathfrak p$ of $K$ above $2$ is unique and unramified with residue field $\F_{1024}$, $E$ and $E'$
have good reduction at $\mathfrak p$, and $D$ and $D'$ are closed points of degree $10$ with residue field $K$ which
reduce to non-cuspidal closed points of degree $10$. As $\mathfrak p$ is unramified over $2$, the reduction of $E$ at
$\mathfrak p$ is ordinary by \Cref{lem:sw-twoisog}~a).

The reduction of $\phi$ at $\mathfrak p$ is an isogeny of degree $2$ of an ordinary elliptic curve, so its kernel is
either the connected subgroup of order $2$, in which case it is the Frobenius isogeny, or the unique \'etale
subgroup of order $2$, in which case it is the Verschiebung up to isomorphism. Hence, as in the proof of
\cite[Proposition 13.17]{N69}, the reduction of $(E',P')$ is the image of the reduction of $(E,P)$ under the
Frobenius, or under $\dm2$ composed with the inverse of the Frobenius. As closed points are stable under the
Frobenius, the reduction of $D'$ is that of $D$ or of $\dm2D$. These are effective rational divisors of degree $10$,
so the class of $D'-D$, respectively of $D'-\dm2D$, lies in $J_X(\Q)$ and reduces to $0$, and by \Cref{lem:fb-45}~a)
we get $D'\sim D$, respectively $D'\sim\dm2D$. The reductions of $D$ and $\dm2D$ are
non-cuspidal closed points of degree $10$, so $\ell(D)=\ell(\dm2D)=1$ by \Cref{lem:fb-45}~c) and semicontinuity
\cite[Theorem III.12.8]{hartshorne}, and hence $D'=D$, respectively $D'=\dm2D$.

Note that $\dm2D$ is the trace divisor of $(E,2P)$. So the $K$-point of $X$ given by $(E',P')$ and the one given
by $(E,P)$, respectively $(E,2P)$, lie on the same closed point with residue field $K$, and they differ by an
automorphism $\sigma$ of $K$. As $X$ is a fine moduli space, $E'\simeq E^\sigma$ over $K$, and $\sigma(\mathfrak p)=
\mathfrak p$, as $\mathfrak p$ is the only prime of $K$ above $2$. As $\torz{90}$ is not a subgroup of any of the
groups of \Cref{lem:CM}, the curve $E$ has no complex multiplication, so $\End_{\overline K}(E)=\Z$, and this
contradicts \Cref{lem:sw-twoisog}~b).
\end{proof}

\subsection{The groups \texorpdfstring{$\torz{99}$ and $\torz{105}$}{Z/99Z and Z/105Z}}\label{subsec:fb-99-105}

For $n=99$ and $n=105$ we do not show that $J_1(n)(\Q)$ is finite, and we only use that $(\dm a-1)J_1(n)(\Q)$ is
finite for a suitable $a$. The entirely cuspidal reductions modulo $2$ are then excluded by the following lemma, and
the non-cuspidal ones with Hecke operators on $X_1(33)$ and on a quotient of $X_1(99)$ of genus $29$, respectively on
$X_1(35)$.

\begin{lemma}\label{lem:fb-cusp}
Let $n$ be odd, let $X=X_1(n)$, and let $a\in(\torz n)^\times$ be such that $(\dm a-1)J_X(\Q)$ is finite,
$\gon_\C X>40$, and the order of $\dm a$ in $\Delta(n)$ does not divide $10$. Then no effective rational divisor of
degree $10$ on $X$ whose support contains no cusp reduces modulo $2$ to a cuspidal divisor.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, and suppose that its reduction modulo $2$ is cuspidal. The cusps of $X$ are defined over
$\Q(\zeta_n)$, which is unramified above $2$, and the cuspidal subscheme is finite \'etale over $\Z[\tfrac1n]$, so
the reduction of $D$ lifts to an effective cuspidal divisor $C$ of degree $10$ defined over $\Q(\zeta_n)$. The
operator $g=\dm a$ fixes the reduction of $D-C$, which is $0$. By \Cref{lem:stab}~c), applied with $p=2$ and
$d=e=10$, as $\gon_\C X>40$, we get $gD+C=D+gC$, and as the support of $D$ contains no cusp, $gD=D$. Every point
in the support of $D$ reduces to a cusp modulo a prime above $2$, so its $j$-invariant is not integral, and the
corresponding elliptic curve has no complex multiplication. By \Cref{lem:orbits}, applied to the group generated
by $g$, the order of $g$ in $\Delta(n)$ divides $\deg D=10$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:fb-99}
Let $X=X_1(99)$, which has genus $281$.
\begin{itemize}
\item[a)] The group $(\dm a-1)J_X(\Q)$ is finite for every $a\in(\torz{99})^\times$.
\item[b)] The curve $X_{\F_2}$ has no non-cuspidal closed points of degree at most $9$, and $120$ of degree $10$,
      which form $4$ diamond orbits.
\item[c)] We have $\gon_\C X>42.84$.
\end{itemize}
\end{lemma}

\begin{proof}
a) We \gitlink{computations/cont_winding99.m}{compute}, for each Galois orbit of even Dirichlet characters modulo
$99$, the winding submodule of the space of cuspidal modular symbols of weight $2$ with that character. The dimensions
of these spaces, counted with the sizes of the orbits, add up to $281$. The winding submodule is the whole space for
every non-trivial character, and it has codimension $1$ for the trivial character. By Kato's theorem
\cite[Corollary 14.3]{kato}, every factor of $J_X$ with non-trivial character has finitely many rational points, and
$\dm a$ acts trivially on the factor with trivial character, so $(\dm a-1)J_X(\Q)$ is finite.

b) We \gitlink{computations/contc99_source_census.m}{compute} that no elliptic curve over $\F_{2^k}$ with $k\leq9$ has
a point of order $99$, and that $40$ elliptic curves over $\F_{1024}$ have one, all with cyclic group of order $990$.
Their points of order $99$ give $120$ closed points of degree $10$, which form $4$ orbits under $\Delta(99)$, a group
of order $30$.

c) As $i(99)=4320$, Abramovich's bound gives $\gon_\C X\geq\tfrac{325}{2^{15}}\cdot4320>42.84$.
\end{proof}

For the remaining orbit of $\torz{99}$ we use the following quotient of $X_1(99)$.

\begin{lemma}\label{lem:fb-V99}
Let $H_{99}\subseteq\Delta(99)$ be the subgroup of the $\dm a$ with $a\equiv\pm1\pmod 9$, which has order $10$, let
$V_{99}=X_1(99)/H_{99}$, and let $\pi:X_1(99)\to V_{99}$ be the quotient map.
\begin{itemize}
\item[a)] The curve $V_{99}$ parametrizes triples $(E,\pm P_9,C_{11})$, where $P_9$ is a point of order $9$ and
      $C_{11}$ a cyclic subgroup of order $11$ of $E$, and $\pi(E,P)=(E,\pm11P,\dm{9P})$. It is the normalization of
      $X_1(9)\times_{X(1)}X_0(11)$, it has good reduction at $2$, and every $\dm a$ induces an automorphism
      $\delta_a$ of $V_{99}$, which depends only on $a$ modulo $9$ up to sign. In particular $\delta_{10}=1$.
\item[b)] The group $(\delta_2-1)J(V_{99})(\Q)$ is finite.
\item[c)] Let $t$ be the coordinate on $X_1(9)$ for which the pair $(E,P_9)$ is given by the curve
      \[
      E_t:y^2+(1-c)xy-by=x^3-bx^2,\qquad c=t^2(t-1),\quad b=c(t^2-t+1),
      \]
      and the point $(0,0)$. Then the function field of $V_{99,\F_2}$ is generated over $\F_2(t)$ by the function
      field of $X_0(11)_{\F_2}$, it has degree $12$ over $\F_2(t)$, and the curve $V_{99}$ has genus $29$.
\end{itemize}
\end{lemma}

\begin{proof}
a) Two points $(E,P)$ and $(E,P')$ of $X_1(99)$ satisfy $11P'=\pm11P$ and $\dm{9P'}=\dm{9P}$ if and only if $P'=aP$
with $a\equiv\pm1\pmod9$, i.e. if and only if $(E,P')=\dm a(E,P)$ with $\dm a\in H_{99}$. This proves the moduli
description, and hence $V_{99}$ is the normalization of $X_1(9)\times_{X(1)}X_0(11)$. It has good reduction at $2$
by \Cref{lem:goodred}, as its genus is positive by c). As $\Delta(99)$ is abelian, every $\dm a$ induces an
automorphism $\delta_a$ of $V_{99}$, which acts by $(E,\pm P_9,C_{11})\mapsto(E,\pm aP_9,C_{11})$. As
$10\equiv1\pmod9$, we have $\delta_{10}=1$.

b) We have $\pi_*\pi^*=10$ on $J(V_{99})$ and $\pi_*\dm2=\delta_2\pi_*$. So for $y\in J(V_{99})(\Q)$ we get
$10(\delta_2-1)y=\pi_*\bigl((\dm2-1)\pi^*y\bigr)$, which lies in the finite group $\pi_*\bigl((\dm2-1)J_1(99)(\Q)\bigr)$
by \Cref{lem:fb-99}~a). As $J(V_{99})(\Q)$ is finitely generated, $(\delta_2-1)J(V_{99})(\Q)$ is finite.

c) The map $V_{99}\to X_1(9)$ has degree $i(99)/(10\,i(9))=4320/360=12$, which is also the degree of
$X_0(11)\to X(1)$. Over $\F_2$ the maps $(E,\pm P_9,C_{11})\mapsto(E,\pm P_9)$ and $(E,\pm P_9,C_{11})\mapsto(E,C_{11})$
to $X_1(9)$ and $X_0(11)$ show that the function field of $V_{99,\F_2}$ contains $\F_2(t)$ and the function field of
$X_0(11)_{\F_2}$. We \gitlink{computations/contc99_independent_Y29_model_v5.m}{compute} that $(0,0)$ has order $9$ on
$E_t$ over $\F_2(t)$, and, eliminating the $j$-invariant between $E_t$ and the $j$-map of a model of
$X_0(11)_{\F_2}$, that the compositum of these two fields is given by an irreducible polynomial of degree $12$ over
$\F_2(t)$. So it is the function field of $V_{99,\F_2}$, and we compute that it has genus $29$. On this model we also
express $j(E/C_{11})$, using the Atkin-Lehner involution of $X_0(11)$. The image on $V_{99,\F_2}$ of a point $(E,P)$
of $X_1(99)_{\F_2}$ is then determined by the value of $t$ at $(E,\pm11P)$ and by the point $(E,\dm{9P})$ of
$X_0(11)_{\F_2}$, which we compute from $j(E)$ and $j(E/\dm{9P})$.
\end{proof}

\begin{proposition}\label{prop:99}
The group $\torz{99}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $99$ over a number field of degree $10$. As
$2^{15}\equiv-1\pmod{99}$ and $2,2^3,2^5\not\equiv\pm1\pmod{99}$, the operator $\dm2$ has order $15$ in
$\Delta(99)$. By \Cref{lem:fb-99} and \Cref{lem:fb-cusp}, applied with $a=2$, the reduction $\overline D$ of $D$
modulo $2$ is not entirely cuspidal, so by \Cref{lem:fb-99}~b) it is a non-cuspidal closed point $G$ of degree $10$.
Then $G=\dm aG_i$ for some $a$ and $i$, where $G_1,\dots,G_4$ are representatives of the $4$ diamond orbits of such
points.

We first use the map $\pi_{33}:X_1(99)\to X_1(33)$, $(E,P)\mapsto(E,3P)$, which commutes with the diamond operators.
We have $\rk J_1(33)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ}, so for $A_5=T_5-1-5\dm5$ on
$X_1(33)$ the divisor $A_5\pi_{33*}D$ is principal (\Cref{prop:tools}~d)), and so is its reduction
$\dm aA_5\pi_{33*}G_i$. We \gitlink{computations/contc99_quotient33_RR.m}{compute} that for every $i$ the image
$P_i=\pi_{33*}G_i$ is a closed point of degree $10$, that the six subgroups of order $5$ form Frobenius orbits of
lengths $1$, $1$, $2$ and $2$, which give $T_5P_i$ as a sum of closed points of degrees $10$, $10$, $20$ and $20$, each
with multiplicity $1$, and that $\ell(A_5P_i)=0$ for $i=1,2,4$. So $G=\dm aG_3$.

Let $\pi:X_1(99)\to V_{99}$ be as in \Cref{lem:fb-V99}, let $c_0$ be the image of the standard cusp, which is
rational, and put $A_5=T_5-1-5\delta_5$ on $V_{99}$. We have
\[
(\delta_2-1)\pi_*D=(\delta_2-1)(\pi_*D-10c_0)+10(\delta_2c_0-c_0).
\]
The class of the first term lies in the finite group $(\delta_2-1)J(V_{99})(\Q)$ (\Cref{lem:fb-V99}~b)), and the
second term is a rational cuspidal divisor of degree $0$, whose class is torsion by the Manin-Drinfeld theorem. So
the class of $(\delta_2-1)\pi_*D$ is a rational torsion point of $J(V_{99})$, and it is annihilated by $A_5$
(\Cref{prop:tools}). Hence the reduction $(\delta_2-1)A_5\pi_*G$ of $A_5(\delta_2-1)\pi_*D$ is principal. As the
operators $\delta_b$ are automorphisms of $V_{99}$ which commute with $A_5$, it follows that
$B=(\delta_2-1)A_5P_V$ is principal, where $P_V=\pi_*G_3$. Writing $T=T_5P_V$, and using $\delta_{10}=1$, we have
\[
B=\delta_2T-T-\delta_2P_V+5\delta_5P_V-4P_V .
\]
We \gitlink{computations/contc99_independent_Y29_RR.m}{compute} $B$ on the model of \Cref{lem:fb-V99}~c), carrying the
level structure of a point of $G_3$ through the six isogenies of degree $5$: the point $P_V$ has degree $10$, $T$ and
$\delta_2T$ are sums of closed points of degrees $10$, $10$, $20$ and $20$, each with multiplicity $1$, and the
positive and negative parts of $B$ have degree $110$. We compute that $\ell(B)=0$, so $B$ is not principal, which is
a contradiction.
\end{proof}

\begin{lemma}\label{lem:fb-105}
Let $X=X_1(105)$, which has genus $289$.
\begin{itemize}
\item[a)] The group $(\dm{22}-1)J_X(\Q)$ is finite.
\item[b)] The curve $X_{\F_2}$ has no non-cuspidal closed points of degree at most $9$, and $144$ of degree $10$,
      which form $6$ diamond orbits.
\item[c)] We have $\gon_\C X>45.70$.
\end{itemize}
\end{lemma}

\begin{proof}
a) We \gitlink{computations/cont_winding105.m}{compute} the winding submodules as in the proof of
\Cref{lem:fb-99}. The dimensions add up to $289$, and the winding submodule is the whole space for every Galois orbit
of even characters except one, which consists of characters of order $6$ and conductor $21$, and for which it has
codimension $1$. As $22\equiv1\pmod{21}$, these characters are trivial at $22$, so $\dm{22}$ acts trivially on the
corresponding factor of $J_X$, and by Kato's theorem \cite[Corollary 14.3]{kato} the group $(\dm{22}-1)J_X(\Q)$ is
finite.

b) We \gitlink{computations/contc105_source_census.m}{compute} that no elliptic curve over $\F_{2^k}$ with $k\leq9$ has
a point of order $105$, and that $60$ elliptic curves over $\F_{1024}$ have one, all with cyclic group of order
$1050$. Their points of order $105$ give $144$ closed points of degree $10$, which form $6$ orbits under
$\Delta(105)$, a group of order $24$.

c) As $i(105)=4608$, Abramovich's bound gives $\gon_\C X\geq\tfrac{325}{2^{15}}\cdot4608>45.70$.
\end{proof}

\begin{proposition}\label{prop:105}
The group $\torz{105}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Let $D$ be the trace divisor of a point of order $105$ over a number field of degree $10$. We have
$22^2\equiv64$ and $22^4\equiv1$ modulo $105$, and $64\not\equiv-1\pmod{105}$, so $\dm{22}$ has order $4$ in
$\Delta(105)$. By \Cref{lem:fb-105} and \Cref{lem:fb-cusp}, applied with $a=22$, the reduction of $D$ modulo $2$ is
not entirely cuspidal, so by \Cref{lem:fb-105}~b) it is a non-cuspidal closed point $G$ of degree $10$, and
$G=\dm aG_i$ for a representative $G_i$ of one of the $6$ diamond orbits.

Let $\pi_{35}:X_1(105)\to X_1(35)$ be the map $(E,P)\mapsto(E,3P)$, which commutes with the diamond operators.
We have $\rk J_1(35)(\Q)=0$ \cite[Theorem 3.1(2)]{DEHMZ}, so for $A_3=T_3-1-3\dm3$ on $X_1(35)$
the divisor $A_3\pi_{35*}D$ is principal (\Cref{prop:tools}~d)), and so is its reduction $\dm aA_3\pi_{35*}G_i$. We
\gitlink{computations/contc105_quotient35_RR.m}{compute} that for each of the $6$ representatives the image
$P_i=\pi_{35*}G_i$ is a closed point of degree $10$, that the four subgroups of order $3$ form Frobenius orbits of
lengths $1$ and $3$, which give $T_3P_i$ as a sum of closed points of degrees $10$ and $30$, each with multiplicity
$1$, and that
\[
\ell\bigl(T_3P_i-P_i-3\dm3P_i\bigr)=0 .
\]
So $A_3P_i$ is not principal for any $i$, which is a contradiction.
\end{proof}

\section{Sporadic points and complete classifications}\label{sec:sporadic}

We treat the groups $\tg{6}{12}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{2}{26}$. Each of them is the
torsion group of an elliptic curve over a number field of degree $10$, but only of finitely many. For each of them
we give explicit elliptic curves over explicit decic fields with exactly this torsion group, and we determine all
the effective $\Q(\zeta_m)$-rational divisors of degree $d_m$ on $X_1(m,n)$ whose support contains no cusp. This shows
that the curves we give are, up to isomorphism, the only elliptic curves over decic fields with a subgroup isomorphic
to these groups, and it excludes the groups $\tg{3}{30}$, $\tg{3}{45}$, $\tg{3}{36}$, $\tg{6}{18}$ and $\torz{52}$.
\Cref{table:spor} lists the curves.

In all four cases the Jacobian of the modular curve $X$ is finite over $F=\Q(\zeta_m)$ by \cite[Theorem 4.1]{DS}
(for $X_1(2,26)$ see also \cite[Theorem 3.1(3)]{DEHMZ}), and $\gon_FX>d_m$. Hence, by \Cref{lem:closed}, distinct effective $F$-rational
divisors of degree $d_m$ on $X$ have distinct classes, and $X$ has only finitely many such divisors. We work at primes
$\mathfrak p$ of $F$ not dividing $n$, at which $X$ has good reduction, which are odd except in one step for
$X_1(3,15)$, so that reduction is injective on $J_X(F)$ by Katz's result. We identify the Galois orbits of cusps over $F$
with their reductions using the valuations of integral modular units, as in \cite[Sections 11, 12 and 13]{N69}. The arguments below then show that the class of the trace divisor $D$ is, after applying a level
automorphism, the class of a known effective divisor, which is then equal to $D$. By \Cref{lem:CM}, an elliptic curve
over a number field of degree $10$ whose torsion contains one of the four groups has no complex multiplication.
Finally, the following lemma shows that the pair $(K,E)$ is determined up to isomorphism.

\begin{lemma}\label{lem:spor-determined}
Let $m\mid n$ with $n\geq4$, let $F=\Q(\zeta_m)$ and $X=X_1(m,n)$ over $F$, and put $d_m=10/\varphi(m)$. Let $E_0$ be
an elliptic curve over a number field $K_0$ of degree $10$, and let $x_0=(E_0,P_0,Q_0)\in Y_1(m,n)(K_0)$ be a point
whose trace divisor $D_0$ is a closed point of degree $d_m$. Let $E$ be an elliptic curve over a number field $K$ of
degree $10$, and let $x=(E,P,Q)\in Y_1(m,n)(K)$ be a point whose trace divisor is $gD_0$ for a level automorphism $g$
of $X$ defined over $F$. Then $(K,E)$ is isomorphic to $(K_0,E_0)$.
\end{lemma}

\begin{proof}
As $D_0$ is a closed point of degree $d_m=[K_0:F]$, the residue field $F(x_0)\subseteq K_0$ of $x_0$ is $K_0$. The
automorphism $g$ is defined over $F$, so $g(x_0)\in Y_1(m,n)(K_0)$ also has residue field $K_0$, and its closed point
is $gD_0$. The trace divisor of $x$ is the sum of the $F$-conjugates of $x$, each counted $[K:F(x)]$ times
(\Cref{subsec:trace}), and as it is a closed point with multiplicity $1$, we have $F(x)=K$. So $x$ and $g(x_0)$ lie
above the same closed point of $X$, and there is an isomorphism $\sigma\colon K_0\to K$ over $F$ such that $x$ is the
image of $g(x_0)$ under $\sigma$. As $Y_1(m,n)$ is a fine moduli space and $g$ does not change the elliptic curve, $E\simeq E_0^\sigma$ over
$K$.
\end{proof}

For $b,c$ in a field we write
\begin{equation}\label{eq:spor-tate}
E(b,c):\quad y^2+(1-c)xy-by=x^3-bx^2
\end{equation}
for the curve in Tate normal form, on which $(0,0)$ has order $n$ when $(b,c)$ comes from a point of $Y_1(n)$, and
\begin{equation}\label{eq:spor-tate2}
E'(b,c):\quad y^2=x^3+cx^2+b(1-b-c)x,
\end{equation}
on which $(0,0)$ has order $2$ and $(b,b)$ has order $n$ when $(b,c)$ comes from a point of $Y_1(2,n)$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|l|c|l|l|l}
$G$ & $K$ & pairs & $E$ & \cite{x1mn} & \\\hline
$\tg{6}{12}$ & \lmfdbnf{10.0.4678854192.1} & $1$ & $E_{6,12}$ & \xpoint{6.12.10.a} & \Cref{prop:6x12}\\
$\tg{3}{15}$ & \lmfdbnf{10.0.306454347.1} & $1$ & $E_{3,15}$ & \xpoint{3.15.10.a} & \Cref{prop:3x15}\\
$\tg{3}{18}$ & \lmfdbnf{10.0.2571428187.1} & $2$ & $E_{3,18}$ & \xpoint{3.18.10.a} & \Cref{prop:3x18}\\
             &                             &     & $E'_{3,18}$ & \xpoint{3.18.10.b} & \\
$\tg{2}{26}$ & \lmfdbnf{10.6.396320664709.1} & $1$ & $E_{2,26}$ & \xpoint{2.26.10.a} & \Cref{prop:2x26}\\
             & \lmfdbnf{10.2.799905449.1} & $1$ & $E'_{2,26}$ & \xpoint{2.26.10.b} &
\end{tabular}
\caption{The elliptic curves $E$ over number fields $K$ of degree $10$ with $E(K)_\tors\simeq G$, for the four groups
$G$ of this section, the number of pairs $(K,E)$ up to isomorphism over each field, and the labels of the corresponding
points in \cite{x1mn}. These are all the pairs with $G\subseteq E(K)_\tors$. The curves $E_{3,18}$ and $E'_{3,18}$ are
$2$-isogenous. In all cases $j(E)$ has degree $5$ over $\Q$ and is not an algebraic integer, so $E$ has no complex
multiplication.}
\label{table:spor}
\end{table}

\subsection{The curve \texorpdfstring{$X_1(6,12)$}{X1(6,12)}}\label{subsec:spor-6x12}

Let $F=\Q(z)$ with $z^2-z+1=0$, so that $z$ is a primitive sixth root of unity, and let $X=X_1(6,12)$ over $F$. It is
a curve of genus $9$, $J_X(F)$ is finite \cite[Theorem 4.1]{DS}, and $\gon_FX\geq6$ \cite[Table 1]{NV}. We use the
plane model of $X$ from \cite{mdmagma} (see \githubbare{shared/mdmagma/models_X1_m_n/X1_6_12.txt}), with affine
coordinates $u,v$. On it the point $Q$ of order $12$ is the point $(0,0)$ of the curve $E(b,c)$ of
\eqref{eq:spor-tate}, where
\begin{equation}\label{eq:spor-rs}
r=\frac{u^2+1}{u^2-u},\qquad s=\frac{u^2+u+1}{u^2},\qquad b=rs(r-1),\qquad c=s(r-1).
\end{equation}
So $u$ is a coordinate on $X_1(12)\simeq\PP^1$, and $u:X\to\PP^1$ is the map forgetting $P$, which has degree $6$.

The level automorphisms of $X$ defined over $F$ are the maps
\begin{equation}\label{eq:spor-G612}
(P,Q)\longmapsto(\alpha P+2\beta Q,\ \gamma P+\delta Q),\qquad \alpha,\beta,\gamma\in\torz6,\ \
\delta\in\torz{12},\ \ \alpha\delta-2\beta\gamma\equiv1\ (\mathrm{mod}\ 6),
\end{equation}
which preserve the Weil pairing of $P$ and $2Q$. Taken modulo $\pm1$ they form a group $G_{6,12}$ of order $96$, as we
\gitlink{continuation_20261029/deps/full_aut_6_12.m}{compute}.

\begin{lemma}\label{lem:spor-612-jac}
Let $F=\Q(\zeta_6)$, let $X=X_1(6,12)$ over $F$, and let $\mathfrak p_7$ be a prime of $F$ above $7$, with residue
field $\F_7$.
\begin{enumerate}
\item[a)] The closed cusps of $X_{\F_7}$ have degrees $1^{16},2^8$, and each of them is the reduction of a Galois orbit of
cusps over $F$ of the same degree.
\item[b)] We have
\[
J_X(\F_7)\simeq\torz6\times\torz{12}\times(\torz{24})^2\times(\torz{48})^2,\qquad
\ClCusp_FX\simeq\torz6\times(\torz{12})^3\times(\torz{24})^2,
\]
so $\#\ClCusp_FX=5971968$, and reduction modulo $\mathfrak p_7$ is injective on $J_X(F)$.
\item[c)] The kernel of $A_{13}=T_{13}-14$ on $J_X(\F_7)$ contains the reduction of $\ClCusp_FX$, with quotient
isomorphic to $\torz2\times\torz2$. In particular $2J_X(F)\subseteq\ClCusp_FX$.
\item[d)] The non-cuspidal closed points of $X_{\F_7}$ of degrees $1,\dots,5$ number $0$, $0$, $96$, $468$ and
$3264$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts a) and b) and the first four numbers in d) are in the proof of \cite[Proposition 12.7]{N69}, and reduction
modulo $\mathfrak p_7$ is injective on $J_X(F)=J_X(F)_\tors$ by Katz's result, as $7$ is odd, unramified in $F$ and
prime to $12$. We \gitlink{computations/cont_local_6_12_q7.m}{compute} the number $3264$ of closed points of degree
$5$. As $13\equiv1\pmod{12}$, the diamond operator $\dm{13}$ is trivial and $A_{13}=T_{13}-14$. We
\gitlink{computations/cont_diagonal_6_12_D5_v5.m}{compute} the kernel of $A_{13}$ on $J_X(\F_7)$, and that its
quotient by the reduction of $\ClCusp_FX$ is isomorphic to $\torz2\times\torz2$. As $13$ splits completely in $F$, $A_{13}$ annihilates
$J_X(F)$ by \Cref{prop:tools}~b), so the reduction of $J_X(F)$ lies in this kernel. As reduction is injective on
$J_X(F)$, it follows that $J_X(F)/\ClCusp_FX$ embeds into $\torz2\times\torz2$, which proves c).
\end{proof}

\begin{lemma}\label{lem:spor-612-sieve7}
Let $F=\Q(\zeta_6)$ and $X=X_1(6,12)$ over $F$. There are $3360$ explicit $F$-rational cuspidal divisors
$L_1,\dots,L_{3360}$ of degree $10$ on $X$ (not necessarily effective), given in
\githubbare{continuation_20261029/M6N12_D5_all_source_lifts.m}, such that for every effective $F$-rational divisor $D$ of
degree $5$ on $X$ whose support contains no cusp we have $2D\sim L_k$ for some $k$.
\end{lemma}

\begin{proof}
Let $D$ be such a divisor, let $\mathfrak p_7$ be as in \Cref{lem:spor-612-jac}, and fix an $F$-rational cusp $c_\ast$.
As $\gon_FX\geq6>5$, by \Cref{prop:main}~a) the reduction of $D$ modulo $\mathfrak p_7$ is not cuspidal, so by
\Cref{lem:spor-612-jac}~d) it is $x+C'$, where $x$ is a closed point of degree $3$, $4$ or $5$ and $C'$ is an effective
cuspidal divisor of degree $5-\deg x$. By \Cref{lem:spor-612-jac}~a) there are $\binom{17}{2}+8=144$ effective cuspidal
divisors of degree $2$ and $16$ of degree $1$, so there are
\[
96\cdot144+468\cdot16+3264=24576
\]
possibilities for $x+C'$. The class $[D-5c_\ast]$ lies in $J_X(F)$, so it is killed by $A_{13}$, and hence so is its
reduction $[x+C'-5\overline{c_\ast}]$. We \gitlink{computations/cont_diagonal_6_12_D5_v5.m}{compute} that this
holds for $3552$ of the $24576$ possibilities, and that they give $3360$ distinct classes
$2[x+C'-5\overline{c_\ast}]$. By \Cref{lem:spor-612-jac}~c) these classes lie in the reduction of $\ClCusp_FX$, and by
the injectivity of reduction we \gitlink{computations/cont_M6N12_D5_all_source_lifts.m}{obtain} $3360$ explicit
$F$-rational cuspidal divisors $L_1,\dots,L_{3360}$ of degree $10$ such that $2D\sim L_k$ for some $k$.
\end{proof}

\begin{lemma}\label{lem:spor-612-13}
Let $F=\Q(z)$ with $z^2-z+1=0$, let $X=X_1(6,12)$ over $F$, let $L_1,\dots,L_{3360}$ be as in
\Cref{lem:spor-612-sieve7}, and let $\mathfrak p_{13}=(13,z-4)$, a prime of $F$ above $13$, with residue field
$\F_{13}$. For exactly $192$ of the $3360$ indices $k$ the linear system $|\overline{L_k}|$ on $X_{\F_{13}}$ contains a
divisor of the form $2A$, where $A$ is effective and its support is not contained in the cusps, and for these
$\ell(L_k)=2$.
\end{lemma}

\begin{proof}
We \gitlink{computations/cont_RR612_norm13_shard0.m}{compute} all the effective $\F_{13}$-rational divisors in the
linear systems $|\overline{L_k}|$ (we have $\ell(\overline{L_k})=2$ for $2880$ of them and $\ell(\overline{L_k})=3$ for the
other $480$), and find that such a divisor $2A$ exists for exactly $192$ of the $3360$ classes, and that
$\ell(\overline{L_k})=2$ for all of these. For these $192$ divisors $L_k$ we have $\ell(L_k)\geq 10+1-9=2$ by the
Riemann-Roch theorem, and $\ell(L_k)\leq\ell(\overline{L_k})=2$ by semicontinuity \cite[Theorem III.12.8]{hartshorne},
so $\ell(L_k)=2$.
\end{proof}

\begin{lemma}\label{lem:spor-612-L8}
Let $F=\Q(\zeta_6)$, let $X=X_1(6,12)$ over $F$, and let $L_{8,1},\dots,L_{8,6}$ be the six effective cuspidal divisors
of degree $8$ with $\ell(L_{8,i})=2$ of the proof of \cite[Proposition 12.7]{N69}. Then $96$ of the $192$ divisors $L_k$
of \Cref{lem:spor-612-13} are linearly equivalent to divisors $L_{8,i}+2c$, where $c$ is an $F$-rational cusp, and no
effective $F$-rational divisor $D$ of degree $5$ on $X$ whose support contains no cusp satisfies
$2D\sim L_{8,i}+2c$.
\end{lemma}

\begin{proof}
We \gitlink{computations/cont_replay612_complete_v2.py}{find} that $96$ of the $192$ classes are the classes of the
divisors $L_{8,i}+2c$, where $c$ runs over the $16$ $F$-rational cusps. We verify these identities of classes with the
divisors of $141$ modular units. They span a sublattice of rank $23$ and index $5971968=\#\ClCusp_FX$ of the lattice
of $F$-rational cuspidal divisors of degree $0$, which is also the index of the sublattice of principal divisors, so
the two sublattices are equal. By \Cref{lem:spor-612-13} we have $\ell(L_{8,i}+2c)=2=\ell(L_{8,i})$, so every effective
divisor linearly equivalent to $L_{8,i}+2c$ is of the form $B+2c$ with $B\in|L_{8,i}|$. So $2D\sim L_{8,i}+2c$ would
imply that $c$ lies in the support of $D$, which is impossible.
\end{proof}

\begin{lemma}\label{lem:spor-612-double}
Let $F=\Q(\zeta_6)$ and $X=X_1(6,12)$ over $F$, and let $D$ be an effective $F$-rational divisor of degree $5$ on $X$
whose support contains no cusp. Then there is $g\in G_{6,12}$ such that $2gD\sim L$, where $L$ is the effective
cuspidal divisor of degree $10$ given in \githubbare{jobs/cont_reduce612_quintic_lattice_v2.log}.
\end{lemma}

\begin{proof}
By \Cref{lem:spor-612-sieve7} we have $2D\sim L_k$ for some $k$. Let $\mathfrak p_{13}$ be as in \Cref{lem:spor-612-13}.
As $\gon_FX\geq6>5$, by \Cref{prop:main}~a) the reduction of $D$ modulo $\mathfrak p_{13}$ is not cuspidal, so the
reduction of $2D$ is a divisor in $|\overline{L_k}|$ of the form $2A$, where $A$ is effective and its support is not
contained in the cusps. So $L_k$ is one of the $192$ divisors of \Cref{lem:spor-612-13}, and by \Cref{lem:spor-612-L8} it is not
linearly equivalent to any of the divisors $L_{8,i}+2c$. We
\gitlink{computations/cont_quintic612_class_orbits_v2.m}{compute} that the remaining $96$ classes are the classes of the
divisors $gL$, $g\in G_{6,12}$. As the elements of $G_{6,12}$ are automorphisms of $X$ over $F$ which map cusps to cusps,
$2D\sim gL$ is equivalent to $2g^{-1}D\sim L$.
\end{proof}

\begin{proposition}\label{prop:6x12}
Let $F=\Q(z)$ with $z^2-z+1=0$, let $w$ be a root of
\[
3w^5+(4-5z)w^4+(7-8z)w^3-7(z+1)w^2+6(z-1)w+2z-1,
\]
and put $K_{6,12}=F(w)$, which is the field \lmfdbnf{10.0.4678854192.1}. Let $E_{6,12}=E(b,c)$ be the curve
\eqref{eq:spor-tate} with $r$, $s$, $b$ and $c$ given by \eqref{eq:spor-rs} with $u=w$, i.e.
\[
E_{6,12}:\ y^2+(1+s-rs)xy+rs(1-r)y=x^3+rs(1-r)x^2,\qquad r=\frac{w^2+1}{w^2-w},\ \ s=\frac{w^2+w+1}{w^2}.
\]
\begin{enumerate}
\item[a)] We have $E_{6,12}(K_{6,12})_\tors\simeq\tg{6}{12}$. The point $Q=(0,0)$ has order $12$, the point $P$ with
\begin{align*}
2x(P)&=(25z+10)w^4+(45-20z)w^3+(79-17z)w^2+(22-109z)w+39z-46,\\
2y(P)&=(222z+237)w^4+(651-537z)w^3+(1012-601z)w^2\\
&\qquad-(1518z+223)w+808z-861
\end{align*}
has order $6$, and $e_6(P,2Q)=z$. The $j$-invariant of $E_{6,12}$ has degree $5$ over $\Q$ and is not an algebraic
integer.
\item[b)] Every effective $F$-rational divisor of degree $5$ on $X_1(6,12)$ whose support contains no cusp is one of the
$96$ closed points of degree $5$ in the orbit under $G_{6,12}$ of the trace divisor $D_{6,12}$ of $(E_{6,12},P,Q)$.
\item[c)] If $E$ is an elliptic curve over a number field $K$ of degree $10$ with $\tg{6}{12}\subseteq E(K)$, then
$(K,E)$ is isomorphic to $(K_{6,12},E_{6,12})$, and $E(K)_\tors\simeq\tg{6}{12}$. In particular, no group properly
containing $\tg{6}{12}$ is a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{enumerate}
\end{proposition}

\begin{proof}
We \gitlink{computations/cont_witness612.m}{compute} that the quintic polynomial is irreducible over $F$, that $Q$ and
$P$ have orders $12$ and $6$, and that $e_6(P,2Q)=z$, so $\tg{6}{12}\subseteq E_{6,12}(K_{6,12})$. The prime of
$K_{6,12}$ given by $z\mapsto14$, $w\mapsto8$ has residue field $\F_{61}$, and it is unramified, as both defining
polynomials have simple roots modulo $61$. The curve has good reduction $y^2-4xy+4y=x^3+4x^2$ there, with $72$ points
over $\F_{61}$. As $61$ is odd, reduction is injective on $E_{6,12}(K_{6,12})_\tors$, so its order divides $72$, which
proves the first claim of a). The same computation shows that the minimal polynomial of $j(E_{6,12})$ over $F$ has
rational, non-integral coefficients and degree $5$.

We prove b). By \eqref{eq:spor-rs} the point $(E_{6,12},P,Q)$ of $X$ has $u$-coordinate $w$, so its residue field
is $F(w)=K_{6,12}$, and $D_{6,12}$ is a closed point of degree $5$. Let $D$ be as in b). By
\Cref{lem:spor-612-double}, applied to $D$ and to $D_{6,12}$, there are $g,g_0\in G_{6,12}$ with $2gD\sim L$ and
$2g_0D_{6,12}\sim L$. Let $\mathfrak p_{13}=(13,z-4)$ be the prime of $F$ above $13$ of \Cref{lem:spor-612-13}. We
\gitlink{additions/C6x12/square13.m}{compute} that $\ell(\overline L)=2$ on $X_{\F_{13}}$, and that exactly one of the
$14$ effective divisors in $|\overline L|$ is of the form $2A$ with $A$ effective and its support not contained in the
cusps (and $A$ is the sum of a closed point of degree $2$ and a closed point of degree $3$). By \Cref{prop:main}~a), as
$\gon_FX\geq6>5$, the reductions of $gD$ and of $g_0D_{6,12}$ modulo $\mathfrak p_{13}$ are not entirely cuspidal, and
twice each of them lies in $|\overline L|$, so both are equal to $A$. Hence $[gD-g_0D_{6,12}]\in J_X(F)$
reduces to $0$, so $gD\sim g_0D_{6,12}$ by Katz's result, as $13$ is odd, unramified in $F$ and prime to $12$, and
$gD=g_0D_{6,12}$ by \Cref{lem:closed}, as $\gon_FX\geq6>5$. So every $D$ as in b) is in the orbit of $D_{6,12}$ under
$G_{6,12}$. If $S\subseteq G_{6,12}$ is the stabilizer of $D_{6,12}$, then $\#S$ divides $\deg D_{6,12}=5$ by
\Cref{lem:orbits}, as $E_{6,12}$ has no complex multiplication by \Cref{lem:CM}, and $\#S$ divides $96$, so $S$ is
trivial and the orbit has $96$ elements. This proves b).

For c), let $E/K$ be as in c). By the Weil pairing $F\subseteq K$, and choosing $P',Q'\in E(K)$ of orders $6$ and $12$
with $e_6(P',2Q')=z$ we obtain a point of $Y_1(6,12)(K)$, whose trace divisor has degree $5$. By b) it is
$gD_{6,12}$ for some $g\in G_{6,12}$, so $(K,E)\simeq(K_{6,12},E_{6,12})$ by \Cref{lem:spor-determined}. The last
claim of c) follows from a).
\end{proof}

\subsection{The curve \texorpdfstring{$X_1(3,15)$}{X1(3,15)}}\label{subsec:spor-3x15}

Let $F=\Q(z)$ with $z^2+z+1=0$, and let $X=X_1(3,15)$ over $F$. It is a curve of genus $9$, $J_X(F)$ is finite
\cite[Theorem 4.1]{DS}, and $\gon_FX\geq6$ \cite[Table 1]{NV}. As in \cite[Lemma 5.4]{N69} we use the normal form
$y^2+a_1xy+a_3y=x^3$, in which $P=(0,0)$ has order $3$, and we write $Q$ for the point of order $15$. The cusps are
defined over $\Q(\zeta_{15})=F(\zeta_5)$, and the $20$ Galois orbits of cusps over $F$ have degrees $1^{16},4^4$. We
identify them with their reductions at the primes of $F$ above $2$ and $7$ using the valuations of integral modular
units, as in the proof of \cite[Lemma 5.4]{N69}. Modulo the prime above $7$ these orbits stay irreducible, and modulo
the prime above $2$, whose residue field is $\F_4$, each orbit of degree $4$ splits into two closed cusps of degree $2$.

Put $Q_3=5Q$ and $Q_5=3Q$, of orders $3$ and $5$. The level automorphisms of $X$ defined over $F$ are the maps
\begin{equation}\label{eq:spor-G315}
(P,Q)\longmapsto\bigl(\alpha P+\beta Q_3,\ 2(\gamma P+\delta Q_3)+2\varepsilon Q_5\bigr),\qquad
\begin{pmatrix}\alpha&\beta\\\gamma&\delta\end{pmatrix}\in\SL_2(\F_3),\quad \varepsilon\in\F_5^\times,
\end{equation}
taken modulo $\pm1$, and they form a group $G_{3,15}\simeq(\SL_2(\F_3)\times\F_5^\times)/\dm{(-I,-1)}$ of order $48$
(see \cite[proof of Proposition 13.23]{N69}, where the representatives with $\varepsilon\in\{1,2\}$ are used).

\begin{lemma}\label{lem:spor-315-jac}
Let $F=\Q(\zeta_3)$ and $X=X_1(3,15)$ over $F$. Then
\[
J_X(F)=\ClCusp_FX\simeq\torz3\times\torz3\times\torz{24}\times\torz{96}\times\torz{96},
\]
and reduction modulo the prime of $F$ above $2$ is injective on $J_X(F)$.
\end{lemma}

\begin{proof}
By \cite[Lemma 5.4]{N69}, $\ClCusp_FX$ has these invariant factors, $J_X(F)/\ClCusp_FX$ has order dividing $3$, and
reduction modulo the prime $\mathfrak p$ of $F$ above $2$ is injective on $J_X(F)$. It remains to show that
$J_X(F)[3^\infty]\subseteq\ClCusp_FX$.

We \gitlink{computations/probe315_galois3.m}{compute} that $J_X(\F_4)\simeq(\torz3)^3\times\torz{24}\times(\torz{96})^2$,
so its $3$-primary part is $(\torz3)^6$, and that the classes $[\overline C-\deg(\overline C)\overline{c_\ast}]$ of the
closed cusps $\overline C$ of $X_{\F_4}$ generate a subgroup whose $3$-primary part is all of $(\torz3)^6$. Let
$L_0\subseteq F(\zeta_5)$ be the quadratic extension of $F$. As $4$ has order $2$ modulo $5$, the decomposition group
of a prime of $F(\zeta_5)$ above $\mathfrak p$ is $\Gal(F(\zeta_5)/L_0)$, so $\mathfrak p$ splits in $L_0$ into two
primes with residue field $\F_4$. Let $\lambda$ be one of them. As in the proof of \Cref{lem:doubled}, every closed cusp of
$X_{\F_4}$ is the reduction modulo $\lambda$ of an $L_0$-rational cuspidal divisor of the same degree. Let $C_1,\dots,C_r$
be such lifts of all the closed cusps, let $c_\ast$ be an $F$-rational cusp, and let $N$ be the prime-to-$3$ part of the
order of the subgroup of $J_X(L_0)$ generated by the classes $y_i=[C_i-\deg(C_i)c_\ast]$, which are torsion by the
Manin-Drinfeld theorem. The reductions of the classes $Ny_i$ generate the $3$-primary part of $J_X(\F_4)$.

Let $y\in J_X(F)[3^\infty]$. As reduction modulo $\lambda$ is injective on the torsion of odd order of $J_X(L_0)$ (the kernel of reduction is the
group of points of a formal group over a $2$-adic ring, which has no torsion of odd order), and the
$3$-primary part of $J_X(\F_4)$ is killed by $3$, we have $3y=0$, and $y=\sum_in_iNy_i$ for some integers $n_i$. Let
$\sigma$ be the non-trivial element of $\Gal(L_0/F)$. As $y$ is $F$-rational,
\[
2y=y+\sigma(y)=\sum_in_iN\,[C_i+\sigma(C_i)-2\deg(C_i)c_\ast],
\]
and the divisors $C_i+\sigma(C_i)$ are $F$-rational and cuspidal. So $2y\in\ClCusp_FX$, and as $3y=0$, also
$y=-2y\in\ClCusp_FX$.
\end{proof}

\begin{lemma}\label{lem:spor-315-classes}
Let $F=\Q(\zeta_3)$, let $X=X_1(3,15)$ over $F$, and fix an $F$-rational cusp $c_\ast$. Let $D$ be an effective $F$-rational
divisor of degree $5$ on $X$ whose support contains no cusp. Then $[D-5c_\ast]$ is one of $48$ explicit elements of
$\ClCusp_FX$.
\end{lemma}

\begin{proof}
We consider the reductions $D_2$ and $D_7$ of $D$ modulo the primes $\mathfrak p_2$ and $\mathfrak p_7$ of $F$ above $2$ and
$7$, with residue fields $\F_4$ and $\F_7$. We \gitlink{computations/diagonal315_D5.m}{compute} that the numbers of
non-cuspidal closed points of degrees $1,\dots,5$ are $0,0,0,102,192$ on $X_{\F_4}$ and $0,24,144,396,3312$ on $X_{\F_7}$.
Modulo $\mathfrak p_2$ we allow all the effective divisors of degree $5$: there are $22608$ cuspidal ones, $102\cdot16$
which are a point of degree $4$ plus one of the $16$ cusps of degree $1$, and the $192$ points of degree $5$, $24432$ in
all. Modulo $\mathfrak p_7$ the reduction is not cuspidal by \Cref{prop:main}~a), as $\gon_FX>5$. So $D_7$ is a point of
degree $2$, $3$, $4$ or $5$ plus an effective cuspidal divisor of the complementary degree, which gives $19584$, $19584$,
$6336$ and $3312$ possibilities, or a sum of two points of degree $2$ (possibly equal) and a cusp of degree $1$, which
gives $4800$ possibilities, or the sum of a point of degree $2$ and a point of degree $3$, which gives $3456$
possibilities. This makes $57072$ possibilities for $D_7$.

By \Cref{lem:spor-315-jac}, the class $y=[D-5c_\ast]$ lies in $\ClCusp_FX$, and its reductions modulo $\mathfrak p_2$ and
$\mathfrak p_7$ are $[D_2-5\overline{c_\ast}]$ and $[D_7-5\overline{c_\ast}]$. We
\gitlink{computations/diagonal315_D5_exact.m}{compute}, for all the pairs $(D_2,D_7)$ above, whether there is an
element of $\ClCusp_FX$ whose reductions are these two classes, and find that this leaves $240$ elements of
$\ClCusp_FX$ for $y$.

By \cite[Proposition 13.23 and its proof]{N69} there is a closed point $A_0$ of degree $4$ on $X$, coming from an
elliptic curve over an octic field, whose orbit under $G_{3,15}$ consists of $12$ closed points $A_1,\dots,A_{12}$ of
degree $4$ (see \githubbare{exclusions/315d5/M3N15_D4_exact_cusp_lifts.txt} for their classes). We
\gitlink{computations/diagonal315_D5_exact.m}{compute} that $192$ of
the $240$ elements above are the classes $[A_i+c-5c_\ast]$, where $c$ runs over the $16$ $F$-rational cusps. If $y$ is one of
them, then $D\sim A_i+c$, so $D=A_i+c$ by \Cref{lem:closed}, as $\gon_FX>5$. This is impossible, as the support of $D$
contains no cusp. So $y$ is one of the remaining $48$ elements.
\end{proof}

\begin{proposition}\label{prop:3x15}
Let $F=\Q(z)$ with $z^2+z+1=0$, let $w$ be a root of
\[
w^5+13(z+1)w^4-(24z+22)w^3+4(z+1)w^2+(z+4)w+z+1,
\]
and put $K_{3,15}=F(w)$, which is the field \lmfdbnf{10.0.306454347.1}. Let
\[
q=\frac{(293z+23)w^2+(105-238z)w+357-28z}{217w^2+(603z+271)w+283+86z}
\]
and
\[
E_{3,15}:\quad y^2+\bigl((1+q)w+2-q\bigr)xy+\bigl(qw^2+(1-q)w\bigr)y=x^3.
\]
\begin{enumerate}
\item[a)] We have $E_{3,15}(K_{3,15})_\tors\simeq\tg{3}{15}$. The points $P=(0,0)$ and $Q=(-w,w^2)$ have orders $3$ and
$15$, and $e_3(P,5Q)=z^2$. The $j$-invariant of $E_{3,15}$ has degree $5$ over $\Q$ and is not an algebraic integer.
\item[b)] Every effective $F$-rational divisor of degree $5$ on $X_1(3,15)$ whose support contains no cusp is one of the
$48$ closed points of degree $5$ in the orbit under $G_{3,15}$ of the trace divisor $D_{3,15}$ of $(E_{3,15},P,Q)$.
\item[c)] If $E$ is an elliptic curve over a number field $K$ of degree $10$ with $\tg{3}{15}\subseteq E(K)$, then
$(K,E)$ is isomorphic to $(K_{3,15},E_{3,15})$, and $E(K)_\tors\simeq\tg{3}{15}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We \gitlink{computations/new315_witness.m}{compute} that the quintic polynomial is irreducible over $F$, that $P$ and $Q$
have orders $3$ and $15$, and that $e_3(P,5Q)=z^2$, so $\tg{3}{15}\subseteq E_{3,15}(K_{3,15})$. The prime of $K_{3,15}$
given by $z\mapsto6$, $w\mapsto28$ has residue field $\F_{43}$ and is unramified, and the curve has good reduction
$y^2+36xy+24y=x^3$ there, with group $\tg{3}{15}$. As reduction at an odd unramified prime is injective on the
torsion, this proves the first claim of a). The same computation gives the minimal polynomial of $j(E_{3,15})$ over $F$,
which has rational, non-integral coefficients and degree $5$. The computation uses an expression of $q$ as a
polynomial in $w$, and we \gitlink{computations/simplify315.py}{check} that it is equal to the formula above.

We prove b). As $j(E_{3,15})$ is a function on $X$ and has degree $5$ over $F$, the residue field of the point
$(E_{3,15},P,Q)$ is $F(j(E_{3,15}))=K_{3,15}$, so $D_{3,15}$ is a closed point of degree $5$. If $S\subseteq G_{3,15}$ is its
stabilizer, then $\#S$ divides $5$ by \Cref{lem:orbits}, as $E_{3,15}$ has no complex multiplication by \Cref{lem:CM},
and $\#S$ divides $48$. So $S$ is trivial, and the orbit of $D_{3,15}$ consists of $48$ distinct closed points of degree $5$. By
\Cref{lem:closed} their classes $[gD_{3,15}-5c_\ast]$ are distinct, and by \Cref{lem:spor-315-classes} they are among
the $48$ elements of $\ClCusp_FX$ of that lemma, so they are all of them. Now let $D$ be as in b). By
\Cref{lem:spor-315-classes}, $D\sim gD_{3,15}$ for some $g\in G_{3,15}$, and $D=gD_{3,15}$ by \Cref{lem:closed}.

Part c) follows from a), b) and \Cref{lem:spor-determined} as in the proof of \Cref{prop:6x12}~c), using the Weil
pairing $e_3(P',5Q')=z^2$.
\end{proof}

\begin{corollary}\label{cor:3x30-3x45}
The groups $\tg{3}{30}$ and $\tg{3}{45}$ are not subgroups of the torsion of an elliptic curve over a number field of
degree $10$.
\end{corollary}

\begin{proof}
Both groups contain $\tg{3}{15}$, so by \Cref{prop:3x15}~c) such a curve would have torsion group $\tg{3}{15}$.
\end{proof}

\begin{remark}\label{rem:spor-315}
The $5$ conjugates of $j(E_{3,15})$ give $5$ elliptic curves over $\Qbar$ which are pairwise not isomorphic, but by
\Cref{prop:3x15} they all come from the single pair $(K_{3,15},E_{3,15})$.
\end{remark}

\subsection{The curve \texorpdfstring{$X_1(3,18)$}{X1(3,18)}}\label{subsec:spor-3x18}

Let $F=\Q(\zeta_3)$ and $X=X_1(3,18)$ over $F$, a curve of genus $10$ with $J_X(F)$ finite \cite[Theorem 4.1]{DS} and
$\gon_FX\geq6$ \cite[Table 1]{NV}. We use the model of \cite[Section 12.4]{N69}, on which the universal curve is
$y^2+a_1xy+a_3y=x^3$ with $P=(0,0)$ of order $3$, normalized by $y(Q)=x(Q)^2$ for the point $Q$ of order $18$. We work
at primes $\mathfrak p_7$ and $\mathfrak p_{13}$ of $F$ above $7$ and $13$, with residue fields $\F_7$ and $\F_{13}$. As
in \cite[Section 12.4]{N69}, at both primes the closed cusps have degrees $1^{18},3^6$, every closed cusp is the
reduction of a Galois orbit of cusps over $F$ of the same degree, and we identify these orbits at the two primes using
the valuations of integral modular units. Reduction modulo $\mathfrak p_7$ and modulo $\mathfrak p_{13}$ is injective on
$J_X(F)$ by Katz's result.

The level automorphisms of $X$ defined over $F$ are the maps
\begin{equation}\label{eq:spor-G318}
(P,Q)\longmapsto(\alpha P+6\beta Q,\ \gamma P+\delta Q),\qquad \beta,\gamma\in\torz3,\quad \delta\in(\torz{18})^\times,
\quad \alpha\equiv\delta^{-1}\pmod3,
\end{equation}
taken modulo $\pm1$, so that we may take $\delta\in\{1,5,7\}$. They form a group $G_{3,18}$ of order $27$ (these are the
automorphisms of \cite[proof of Proposition 12.5]{N69}). Every element of $G_{3,18}$ fixes the point $9Q$ of order $2$.
If $g\neq1$ fixed a geometric non-cuspidal point $(E,P,Q)$ in characteristic $0$ or $p\geq5$, it would be induced by an
automorphism $u$ of $E$ whose image in $\Aut(E)/\{\pm1\}$ is non-trivial of order dividing $27$, hence of order $3$, and
such a $u$ fixes no non-zero point $T$ of order $2$: replacing $u$ by $-u$, which acts in the same way on $E[2]$, we
may assume that $u^2+u+1=0$, and then $uT=T$ gives $3T=0$. So $G_{3,18}$ acts freely on the non-cuspidal geometric points of $X$, also those with complex multiplication, and of
$X_{\F_7}$ and $X_{\F_{13}}$.

We also need an involution of $X$ which is not a level automorphism. For a point $(E,P,Q)$ of $Y_1(3,18)$ let
$\phi:E\to E'=E/\dm{9Q}$ and let $T'$ be the point of order $2$ in the kernel of the dual isogeny. Then
\begin{equation}\label{eq:spor-tau}
\tau(E,P,Q)=(E',\ \phi(P),\ 2\phi(Q)+T')
\end{equation}
defines an involution $\tau$ of $X$ over $F$: the point $2\phi(Q)+T'$ has order $18$, the Weil pairing is raised to
the power $2\deg\phi=4\equiv1\pmod3$, and $\tau^2(E,P,Q)=(E,-P,-Q)$.

\begin{lemma}\label{lem:spor-318-jac}
Let $F=\Q(\zeta_3)$, $X=X_1(3,18)$ over $F$, and let $\mathfrak p_7$ be a prime of $F$ above $7$.
\begin{enumerate}
\item[a)] We have $J_X(\F_7)\simeq(\torz3)^3\times(\torz9)^2\times(\torz{63})^2\times\torz{189}$ and
$\ClCusp_FX\simeq(\torz3)^4\times(\torz{63})^3$, of order $20253807$.
\item[b)] The common kernel of $A_{13}$ and $A_{19}$ on $J_X(\F_7)$ contains the reduction of $\ClCusp_FX$, with quotient
isomorphic to $(\torz3)^3$. In particular $3J_X(F)\subseteq\ClCusp_FX$.
\item[c)] The numbers of non-cuspidal closed points of degrees $1,\dots,5$ are $0,27,144,513,3672$ on $X_{\F_7}$ and
$0,54,846,7506,75384$ on $X_{\F_{13}}$. The numbers of orbits of $G_{3,18}$ on them in degrees $2,\dots,5$ are $1,8,19,136$
on $X_{\F_7}$ and $2,38,278,2792$ on $X_{\F_{13}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The invariants of $\ClCusp_FX$ are also given in \cite[Section 12.4]{N69}. We
\gitlink{computations/d31b_m318_paired_p7.m}{compute} $J_X(\F_7)$ and the reduction of $\ClCusp_FX$. As $13$ and $19$
are $\equiv1\pmod3$, the operators $A_{13}$ and $A_{19}$ annihilate $J_X(F)$ and the $F$-rational cuspidal divisors by
\Cref{prop:tools}. We \gitlink{computations/d31b_m318_kernel_structure_v2.m}{compute} their common kernel on
$J_X(\F_7)$, and as in the proof of \Cref{lem:spor-612-jac}~c) the injectivity of reduction gives $3J_X(F)\subseteq
\ClCusp_FX$. We \gitlink{computations/d31b_m3n18_frob_preflight.m}{compute} the numbers of closed points from the zeta
functions of $X_{\F_7}$ and $X_{\F_{13}}$, and the numbers of orbits by
\gitlink{computations/d31b_m318_paired_p7.m}{enumerating} the closed points at $7$ and
\gitlink{computations/d31b_m318_paired_p13.m}{at $13$} (in degree $5$ at $13$ see
\githubbare{computations/d31b_m318_p13_lean_s0.m}).
\end{proof}

We use the following formal argument, which replaces \Cref{lem:stab} when the gonality is too small for it. Let
$p\in\{7,13\}$, let $R=\Z_p$ be the completion of the ring of integers of $F$ at $\mathfrak p_p$, and let $h$ be an automorphism of $X$ over $F$ which maps cusps to cusps. We denote by $\alpha=h_*-1$ the induced endomorphism of
$J_X$. Recall that the cotangent space of $X^{(5)}_{\F_p}$ at an effective divisor $\overline D$ is
$H^0(\overline D,\Omega^1|_{\overline D})$, and that, after identifying the cotangent space of $J_X$ at $0$ with
$H^0(X_{\F_p},\Omega^1)$, the cotangent map at $\overline D$ of the map $X^{(5)}\to J_X$, $Z\mapsto[\alpha(Z)]=[hZ-Z]$, is
$\omega\mapsto((h^*-1)\omega)|_{\overline D}$.

\begin{lemma}\label{lem:spor-318-fibre}
Let $F=\Q(\zeta_3)$, $X=X_1(3,18)$ over $F$, $p\in\{7,13\}$, and let $h$ be an automorphism of $X$ over $F$ of order
$r\in\{2,3\}$ which maps cusps to cusps and extends to the smooth model of $X$ over $R=\Z_p$. Let $\overline N$ be a
non-cuspidal effective divisor on $X_{\F_p}$ with $h\overline N=\overline N$ such that $h$ acts freely on the geometric
points of $\overline N$, and let $\overline C$ be an effective cuspidal divisor on $X_{\F_p}$ which is the reduction of an
$F$-rational cuspidal divisor $C$, with $\deg\overline N+\deg\overline C=5$. Let $Y=X/\dm h$ and $\pi:X\to Y$ the quotient
map, and assume that
\begin{enumerate}
\item[a)] $\overline N=\pi^*(\overline M)$ for an effective divisor $\overline M$ on $Y_{\F_p}$ of degree $k=\deg\overline
N/r$, which is a sum of $k$ distinct points or a single closed point of degree $k$, and
\item[b)] the restriction map $(h^*-1)H^0(X_{\F_p},\Omega^1)\to H^0(\overline N+\overline C,\Omega^1|_{\overline
N+\overline C})$ has rank $5-k$.
\end{enumerate}
Then no effective $F$-rational divisor $D$ of degree $5$ on $X$ whose support contains no cusp reduces to $\overline
N+\overline C$ modulo $\mathfrak p_p$.
\end{lemma}

\begin{proof}
Suppose that $D$ reduces to $\overline N+\overline C$. As $h$ acts freely on the points of $\overline N$, it acts freely
on a neighbourhood of them in the smooth model of $X$ over $R$, so $\pi$ is \'etale there and $Y$ is smooth over $R$ at
the support of $\overline M$. Hence $\overline M$ lifts to an effective divisor $M$ on $Y$ over $R$ of the same shape. The
class
\[
y=[hD-D-hC+C]\in J_X(F)
\]
is torsion, as $J_X(F)$ is finite, and its reduction is $[h\overline N-\overline N]=0$. As $p$ is odd and unramified in
$F$, $y=0$ by Katz's result. So $D$ lies in the fibre $V=\{Z: [hZ-Z-hC+C]=0\}$ of the map $X^{(5)}_R\to J_{X,R}$ over
$0$. For every effective divisor $M'$ on $Y$ in a formal neighbourhood of $M$, the divisor $C+\pi^*M'$ lies in $V$, as
$\pi^*M'$ is $h$-invariant. These divisors form a closed formal subscheme $W$ of $V$ through $\overline N+\overline C$
which is smooth of relative dimension $k$ over $R$, as $M'$ is determined by $\pi^*M'$, and $\pi$ is \'etale at the
points of $\overline N$, whose support is disjoint from that of $\overline C$. On the other hand, by b) and the
description of the cotangent map above, the formal neighbourhood of $\overline N+\overline C$ in $V$ is contained in the
zero locus of $5-k$ functions on the formal neighbourhood of $\overline N+\overline C$ in $X^{(5)}_R$ (which is smooth of
relative dimension $5$ over $R$) with linearly independent differentials. This zero locus is formally smooth of relative
dimension $k$ over $R$ and integral, and it contains $W$, which has the same dimension, so it equals $W$. So $D=C+\pi^*M'$
for some $M'$, and the support of $D$ contains the cusps in the support of $C$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:spor-318-cubic}
Let $F=\Q(\zeta_3)$, $X=X_1(3,18)$ over $F$, $p\in\{7,13\}$, and let $\mathfrak p_p$ be a prime of $F$ above $p$. Let
$\overline N$ be a non-cuspidal closed point of degree $3$ of $X_{\F_p}$ whose orbit under $G_{3,18}$ has length $9$, and
let $\overline C$ be an effective cuspidal divisor of degree $2$ on $X_{\F_p}$. Then no effective $F$-rational divisor
of degree $5$ on $X$ whose support contains no cusp reduces to $\overline N+\overline C$ modulo $\mathfrak p_p$.
\end{lemma}

\begin{proof}
As the closed cusps of $X_{\F_p}$ have degrees $1$ and $3$, the divisor $\overline C$ is a sum of cusps of degree $1$, and
it is the reduction of an $F$-rational cuspidal divisor, as every closed cusp is the reduction of a Galois orbit of
cusps over $F$ of the same degree. There are $\binom{19}{2}=171$ such divisors. If $D$ reduces to $\overline N+\overline
C$, then $gD$ reduces to $g\overline N+g\overline C$ for every $g\in G_{3,18}$, so we may assume that $\overline N$ is one
of the orbit representatives of \Cref{lem:spor-318-jac}~c). As $G_{3,18}$ acts freely on the non-cuspidal geometric
points of $X_{\F_p}$, the stabilizer of a closed point of degree $3$ acts freely on its $3$ geometric points, so the
orbits of these points have length $9$ or $27$, and by the numbers in \Cref{lem:spor-318-jac}~c), $4$ of the $8$ orbits
at $7$ and $10$ of the $38$ orbits at $13$ have length $9$. The stabilizer of $\overline N$ in $G_{3,18}$ has order $3$.
Let $h$ be a generator of it. Then $h$ permutes the $3$ geometric points of $\overline N$ freely, so $\overline N$ is the
fibre of $X\to X/\dm h$ over a point of degree $1$. As a level automorphism, $h$ maps cusps to cusps and extends to the smooth model of $X$ over $\Z_p$. We
\gitlink{computations/d31b_m318_relative_cubic_rank.m}{compute} that the assumption b) of \Cref{lem:spor-318-fibre},
with $r=3$ and $k=1$, holds in all the $4\cdot171=684$ cases at $7$, and
\gitlink{computations/d31b_m318_relative_cubic_rank_p13.m}{in all} the $10\cdot171=1710$ cases at $13$, so
\Cref{lem:spor-318-fibre} gives the claim.
\end{proof}

\begin{lemma}\label{lem:spor-318-quartic}
Let $F=\Q(\zeta_3)$, $X=X_1(3,18)$ over $F$, and let $\mathfrak p_7$ be a prime of $F$ above $7$. Let $\overline N_{12}$
and $\overline N_{17}$ be the representatives number $12$ and $17$ of the $19$ orbits of $G_{3,18}$ on the non-cuspidal
closed points of degree $4$ of $X_{\F_7}$ listed in \githubbare{continuation_20261031b/M3N18/paired_p7_degree4_data.m}.
Let $i\in\{12,17\}$, $g\in G_{3,18}$, and let $\overline c$ be a cusp of $X_{\F_7}$ of degree $1$. Then no effective
$F$-rational divisor of degree $5$ on $X$ whose support contains no cusp reduces to $g(\overline N_i+\overline c)$
modulo $\mathfrak p_7$.
\end{lemma}

\begin{proof}
Suppose that $D$ is such a divisor. Replacing $D$ by $g^{-1}D$, we may assume that $g=1$. The points $\overline N_{12}$ and $\overline N_{17}$ are fixed by the
involutions $h_{12}=g_{12}^{-1}\tau g_{12}$ and $h_{17}=g_{17}^{-1}\tau g_{17}$ respectively, where $g_{12}(P,Q)=(P+12Q,Q)$
and $g_{17}(P,Q)=(P+12Q,P+Q)$, which act on their residue field $\F_{7^4}$ as the square of the Frobenius, as we
\gitlink{computations/d31b_m318_quartic_phase_binding.m}{compute} (see also
\githubbare{computations/d31b_m318_tau_frame_p7.m} for $\tau$). As $\tau$ is defined by an isogeny of degree $2$, the
involutions $h_i$ map cusps to cusps and extend to the smooth model of $X$ over $\Z_7$. So $h_i$ acts freely on the
geometric points of $\overline N_i$, and $\overline N_i=\pi^*(\overline M_i)$ for a closed point $\overline M_i$ of
degree $2$ of $X/\dm{h_i}$, where $\pi$ is the quotient map. The cusp $\overline c$ is the reduction of an $F$-rational
cusp. The space $(h_i^*-1)H^0(X_{\F_7},\Omega^1)$ has dimension $6$, and we
\gitlink{computations/d31b_m318_relative_quartic_12.m}{compute} (and \gitlink{computations/d31b_m318_relative_quartic_17.m}{for
$\overline N_{17}$}) that its restriction to $\overline N_i+\overline c$ has rank $3$ for each of the $18$ cusps
$\overline c$ of degree $1$. So \Cref{lem:spor-318-fibre}, with $r=2$ and $k=2$, gives a contradiction.
\end{proof}

\begin{lemma}\label{lem:spor-318-classes}
Let $F=\Q(\zeta_3)$, $X=X_1(3,18)$ over $F$, and let $D$ be an effective $F$-rational divisor of degree $5$ on $X$ whose
support contains no cusp. Then there are $g\in G_{3,18}$ and $i\in\{1,2\}$ with $gD\sim A_i$, where $A_1$ and $A_2$ are
the $F$-rational cuspidal divisors of degree $5$ given in \githubbare{jobs/d31b_m318_short_cusp_divisors.log} (see also
\githubbare{continuation_20261031b/M3N18/endomorphism_gluing/short_cusp_divisors.m}).
\end{lemma}

\begin{proof}
Fix an $F$-rational cusp $c_\ast$. As $\gon_FX\geq6>5$, by \Cref{prop:main}~a) the reductions of $D$ modulo $\mathfrak
p_7$ and $\mathfrak p_{13}$ are not cuspidal. By \Cref{lem:spor-318-jac}~c), the non-cuspidal part of each of them is a
closed point of degree $2,\dots,5$ or a sum of two points of degree $2$ (possibly equal) or of a point of degree $2$ and a
point of degree $3$, and its cuspidal part is an effective cuspidal divisor of the complementary degree, which may contain
cusps of degree $3$. Applying an element of $G_{3,18}$, we may assume that at $\mathfrak p_7$ the first point of the
non-cuspidal part is one of the orbit representatives of \Cref{lem:spor-318-jac}~c), and we do the same separately at
$\mathfrak p_{13}$. This gives the following numbers of cases, according to the type of the non-cuspidal part.
\[
\begin{array}{c|rrrrrr|r}
 p&[2]&[3]&[4]&[5]&[2,2]&[2,3]&\text{total}\\\hline
 7&1146&1368&342&136&486&144&3622\\
 13&2292&6498&5004&2792&1944&1692&20222
\end{array}
\]

By the Hecke sieve (\Cref{subsec:sieve}), with $q=13$ and $q=19$, which are admissible for every cuspidal part as every
closed cusp is the reduction of an $F$-rational cuspidal divisor of the same degree, the class of the reduction modulo
$\mathfrak p_7$ of $D-5c_\ast$ lies in the common kernel of $A_{13}$ and $A_{19}$. By \Cref{lem:spor-318-cubic}, the
cases of a point of degree $3$ in an orbit of length $9$ with a cuspidal part, $4\cdot171=684$ at $\mathfrak p_7$ and
$10\cdot171=1710$ at $\mathfrak p_{13}$, do not occur. We
\gitlink{computations/d31b_m318_paired_three_relative_v2.py}{compute} that the Hecke sieve and these exclusions leave
$242$ of the $3622$ cases at $\mathfrak p_7$. Here, for the types $[2,2]$ and $[2,3]$, we use the classes of all the
closed points of degree $2$ and $3$ of $X_{\F_7}$ and $X_{\F_{13}}$, not only those of the orbit representatives, which
we \gitlink{independent_checks/recompute_318_classes.m}{compute} from the model of $X$.

By \Cref{lem:spor-318-jac}~b), the class $v=3[D-5c_\ast]$ lies in $\ClCusp_FX$, so its reductions modulo $\mathfrak p_7$ and
$\mathfrak p_{13}$ are the reductions of the same element of $\ClCusp_FX$. As we normalized the reductions by
$G_{3,18}$ at the two primes separately, we compare each case at $\mathfrak p_{13}$ with the $27$ translates of each of the
$242$ cases at $\mathfrak p_7$, computing the action of $G_{3,18}$ on the classes from its action on the cusps. We
\gitlink{computations/d31b_m318_paired_three_relative_v2.py}{find} that only $78$ of the cases at $\mathfrak p_{13}$ admit
such a match, with $53$ distinct non-cuspidal parts $\overline N$. For these we use the Hecke sieve at $\mathfrak p_{13}$
with $q=7$: as $7$ is admissible for every cuspidal part, $A_7\overline N$ has to be principal, and we
\gitlink{computations/d31b_m318_final_Hecke7_v2_s0.m}{compute} that it is not for $43$ of the $53$ divisors $\overline N$.
The remaining $10$ give $12$ cases at $\mathfrak p_{13}$. The cases at $\mathfrak p_7$ which match them are of type
$[4]$, with a point in the orbit of $\overline N_{12}$ or of $\overline N_{17}$ plus a cusp of degree $1$, which
\Cref{lem:spor-318-quartic} excludes, or one of two cases of type $[2,3]$.

There remain $4$ pairs of cases at $\mathfrak p_7$ and $\mathfrak p_{13}$, with $2$ cases of type $[2,3]$ at $\mathfrak
p_7$. For both of these, we \gitlink{computations/d31b_m318_direct_cusp_membership.py}{compute} that the class of the
reduction of $D-5c_\ast$ itself (not only its multiple by $3$) lies in the reduction of $\ClCusp_FX$, so by the
injectivity of reduction $[D-5c_\ast]\in\ClCusp_FX$. Comparing the classes $[D-5c_\ast]$ at the two primes, with the
action of $G_{3,18}$ on the cusps taken into account, two of the $4$ pairs are excluded, as their classes at $\mathfrak
p_{13}$ do not lie in the reduction of $\ClCusp_FX$, and the other two give the classes $[A_1-5c_\ast]$ and
$[A_2-5c_\ast]$. By injectivity, $gD\sim A_1$ or $gD\sim A_2$ for some $g\in G_{3,18}$.
\end{proof}

\begin{proposition}\label{prop:3x18}
Let $F=\Q(\zeta_3)$, let $u$ be a root of
\[
3u^5+(1+5\zeta_3)u^4+(6\zeta_3-3)u^3-(6\zeta_3+9)u^2-(5\zeta_3+4)u+3,
\]
and put $K_{3,18}=F(u)$, which is the field \lmfdbnf{10.0.2571428187.1}. Let
\[
19t=(4\zeta_3-25)u^4+(12-65\zeta_3)u^3+(20+31\zeta_3)u^2+(69+30\zeta_3)u+3\zeta_3-33,
\]
\[
E_{3,18}:\quad y^2+\bigl((u+2)t+1-u\bigr)xy+\bigl((u+1)t^2-ut\bigr)y=x^3,
\]
$P=(0,0)$, $Q=(-t,t^2)$, and let $E_{3,18}'=E_{3,18}/\dm{9Q}$.
\begin{enumerate}
\item[a)] The points $P$ and $Q$ have orders $3$ and $18$ and generate a subgroup isomorphic to $\tg{3}{18}$, and
$E_{3,18}(K_{3,18})_\tors\simeq E'_{3,18}(K_{3,18})_\tors\simeq\tg{3}{18}$. The $j$-invariants of $E_{3,18}$ and
$E'_{3,18}$ have degree $5$ over $\Q$, they are not algebraic integers, and their minimal polynomials over $\Q$ are
different.
\item[b)] Every effective $F$-rational divisor of degree $5$ on $X_1(3,18)$ whose support contains no cusp is one of the
$54$ closed points of degree $5$ in the two orbits under $G_{3,18}$ of the trace divisor $D_{3,18}$ of $(E_{3,18},P,Q)$ and of
$\tau(D_{3,18})$, each of which has $27$ elements.
\item[c)] If $E$ is an elliptic curve over a number field $K$ of degree $10$ with $\tg{3}{18}\subseteq E(K)$, then the
pair $(K,E)$ is isomorphic to $(K_{3,18},E_{3,18})$ or to $(K_{3,18},E'_{3,18})$, and $E(K)_\tors\simeq\tg{3}{18}$. These two pairs
are not isomorphic.
\end{enumerate}
\end{proposition}

\begin{proof}
We \gitlink{computations/d31b_m318_global_point13900_v2.m}{compute} that the quintic polynomial is irreducible over $F$,
that $P$ and $Q$ have orders $3$ and $18$, and that their Weil pairing is primitive, so $\tg{3}{18}\subseteq
E_{3,18}(K_{3,18})$. The image of $(P,Q)$ under the isogeny gives $\tg{3}{18}\subseteq E'_{3,18}(K_{3,18})$, as
in \eqref{eq:spor-tau}. We \gitlink{computations/d31b_m318_parent_nf_reductions.m}{compute} that an absolute defining
polynomial of $K_{3,18}$ is squarefree modulo $7$, with irreducible factors of degrees $2,2,3,3$, and that at the two primes of
$K_{3,18}$ of residue degree $2$ above $7$ both curves have good reduction with $54$ points over $\F_{49}$. As $7$ is odd and
unramified in $K_{3,18}$, the torsion of both curves has order dividing $54$. We
\gitlink{independent_checks/sporadic_check.m}{compute} the minimal polynomials of $j(E_{3,18})$ and $j(E'_{3,18})$,
which proves the rest of a).

We prove b). As $j(E_{3,18})$ has degree $5$ over $\Q$ and $[F:\Q]=2$, it has degree $5$ over $F$. The residue field of
the point $(E_{3,18},P,Q)$ contains $F(j(E_{3,18}))$ and is contained in $K_{3,18}$, so it is $K_{3,18}$, and $D_{3,18}$
is a closed point of degree $5$. As $\tau$ is an automorphism of $X$ over $F$ which maps cusps to cusps,
$\tau(D_{3,18})$ is a closed point of degree $5$ whose support contains no cusp, and its elliptic curve is
$E'_{3,18}$. By \Cref{lem:spor-318-classes} there are $g_1,g_2\in G_{3,18}$ and $i_1,i_2\in\{1,2\}$ with
$g_1D_{3,18}\sim A_{i_1}$ and $g_2\tau(D_{3,18})\sim A_{i_2}$. If $i_1=i_2$, then $g_1D_{3,18}=g_2\tau(D_{3,18})$ by
\Cref{lem:closed}, as $\gon_FX\geq6>5$, and as the level automorphisms do not change the elliptic curve,
$j(E_{3,18})$ and $j(E'_{3,18})$ would be conjugate, which contradicts a). So $\{i_1,i_2\}=\{1,2\}$. Now let $D$ be as
in b). By \Cref{lem:spor-318-classes} there are $g\in G_{3,18}$ and $i\in\{1,2\}$ with $gD\sim A_i$, so $gD$ is
linearly equivalent, and by \Cref{lem:closed} equal, to $g_1D_{3,18}$ or to $g_2\tau(D_{3,18})$. By \Cref{lem:orbits},
as $E_{3,18}$ and $E'_{3,18}$ have no complex multiplication by \Cref{lem:CM}, the stabilizers of $D_{3,18}$ and of
$\tau(D_{3,18})$ in $G_{3,18}$ have order dividing $\gcd(27,5)=1$, so both orbits have $27$ elements. As the level
automorphisms do not change the elliptic curve, and the $j$-invariants of $E_{3,18}$ and $E'_{3,18}$ are not conjugate
by a), the two orbits are distinct.

Part c) follows from a), b) and \Cref{lem:spor-determined}, applied to the point $(E_{3,18},P,Q)$ and to its image
under $\tau$, as in the proof of \Cref{prop:6x12}~c). As the minimal polynomials of $j(E_{3,18})$ and
$j(E'_{3,18})$ are different, no field automorphism maps one to the other, so the two pairs are not isomorphic.
\end{proof}

\begin{corollary}\label{cor:3x36-6x18}
The groups $\tg{3}{36}$ and $\tg{6}{18}$ are not subgroups of the torsion of an elliptic curve over a number field of
degree $10$.
\end{corollary}

\begin{proof}
Both groups contain $\tg{3}{18}$, so by \Cref{prop:3x18}~c) the torsion group of such a curve would be $\tg{3}{18}$, of
order $54$.
\end{proof}

\begin{remark}\label{rem:spor-318}
For the curve $X_1(3,18)$ over sextic and octic fields, where the trace divisor has degree $3$ or $4$, the stabilizer
argument of \Cref{lem:stab}~a) was enough to deal with the points of degree $3$ fixed by an element of order $3$ of
$G_{3,18}$ (see the proof of \cite[Proposition 12.5]{N69}). Here it would require $\gon_FX>7$, which is why we use
\Cref{lem:spor-318-fibre} instead. Note also that the field $K_{3,18}$ has an automorphism which acts non-trivially on $F$
(we \gitlink{independent_checks/aut_318_check.m}{compute} that $\Aut(K_{3,18})$ has order $2$ and that its
non-trivial element does not fix $\zeta_3$), so the last claim of \Cref{prop:3x18}~c) does not follow from b) alone.
\end{remark}

\subsection{The curve \texorpdfstring{$X_1(2,26)$}{X1(2,26)}}\label{subsec:spor-2x26}

Let $X=X_1(2,26)$ over $\Q$, a curve of genus $25$. We use the normal form \eqref{eq:spor-tate2}, with $P=(0,0)$ and
$Q=(b,b)$. By \cite[Theorem 3.1(3), Proposition 4.16 and Table 3]{DEHMZ},
$J_X(\Q)\simeq\torz2\times\torz{14}\times\torz{266}\times\torz{3990}\times\torz{11970}$ is generated by rational cuspidal
divisor classes, and $\gon_\Q X\geq12$ \cite[Table 1]{NV}. As in the proof of \cite[Proposition 13.22]{N69}, the closed cusps
of $X_{\F_3}$ have degrees $1^{18},3^6$, the $18$ cusps of degree $1$ are the reductions of the $18$ rational cusps, and
their differences generate the reduction of $J_X(\Q)$, which is a subgroup of index $350$ of
\[
J_X(\F_3)\simeq\torz2\times\torz{14}\times\torz{70}\times\torz{1330}\times\torz{3990}\times\torz{11970}
\]
Reduction modulo $3$ is injective on $J_X(\Q)$ by Katz's
result. The level automorphisms of $X$ permute the three points of order $2$ and act by $\Delta(13)$ on the point of order
$13$, and they form a group $G_{2,26}\simeq S_3\times\Delta(13)$ of order $36$ (see \cite[Section 11]{N69}). They are
defined over $\Q$.

\begin{lemma}\label{lem:spor-226-j0}
Let $K$ be a number field of degree at most $10$ and $E/K$ an elliptic curve with $j(E)=0$. Then $\tg{2}{26}\not\subseteq E(K)$.
\end{lemma}

\begin{proof}
Suppose the opposite. Then $E$ has a model $y^2=x^3-\lambda^3$ with $\lambda\in K^\times$, and as the other two roots
$\lambda\zeta_3^{\pm1}$ of $x^3-\lambda^3$ lie in $K$, we have $F=\Q(\zeta_3)\subseteq K$, so $[K:F]\leq5$. The curve $E$ is the
quadratic twist by $\lambda$ of $E_0:y^2=x^3-1$, so the $x$-coordinate of a point of order $13$ in $E(K)$, divided by $\lambda$,
is the $x$-coordinate of a point of order $13$ of $E_0$, and lies in $K$. So the $13$-division polynomial of $E_0$ has a root of
degree at most $5$ over $F$. We \gitlink{computations/late226_j0_twists_v2.m}{compute} that its irreducible factors over $F$
have degrees $6,6,72$, which is a contradiction.
\end{proof}

\begin{lemma}\label{lem:spor-226-red}
Let $X=X_1(2,26)$ and let $D$ be an effective rational divisor of degree $10$ on $X$ whose support contains no cusp. Then
there is $g\in G_{2,26}$ such that the reduction of $gD$ modulo $3$ is one of the following divisors, where
$\overline{N_9}$, $\overline{N_5}$, $\overline{N_5'}$ and $\overline{N_{10}}$ are closed points of $X_{\F_3}$ of degrees
$9$, $5$, $5$ and $10$ determined in the proof:
\begin{enumerate}
\item[a)] $\overline{N_9}+\overline c$, where $\overline c$ is a cusp of degree $1$,
\item[b)] $\overline{N_5}+\overline{N_5'}$,
\item[c)] $\overline{N_{10}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $\gon_\Q X\geq12>10$, by \Cref{prop:main}~a) the reduction of $D$ modulo $3$ is not cuspidal. We
\gitlink{computations/late226_source.m}{compute} that the numbers of non-cuspidal closed points of $X_{\F_3}$ of degrees
$1,\dots,10$ are $0,0,0,0,36,122,288,936,2328,5382$ (the first nine are also in \cite[Table 4]{N69}). So the reduction of $D$ is
$x+C'$, where $x$ is a closed point of degree $e\in\{5,\dots,10\}$ or a sum of two closed points of degree $5$, and $C'$ is an
effective cuspidal divisor of degree $10-\deg x$, which may contain cusps of degree $3$. The $36$ points of degree $5$ form a single
orbit under $G_{2,26}$, and the points of degrees $6,\dots,10$ form $7$, $8$, $29$, $66$ and $154$ orbits. Applying an
element of $G_{2,26}$, we may assume that $x$, or its first summand of degree $5$, is one of these $265$ orbit
representatives, which gives $265+36=301$ possibilities for $x$.

By \Cref{lem:classtest}, applied with the reduction of $J_X(\Q)$, the class $[x+C'-10\overline{c_\ast}]$ lies in the
reduction of $J_X(\Q)$, so a possibility for $x$ can only occur if this holds for some effective cuspidal divisor $C'$
of degree $10-\deg x$ on $X_{\F_3}$. To speed up the
computation, we first \gitlink{computations/late226_filter26.m}{apply} the analogous condition \eqref{eq:pushclass} to the
push-forwards of $x$ by the four maps $X\to X_1(26)$ of \cite[Section 11]{N69}, which keep $Q$ or $P+Q$, or divide $E$ by
$\dm P$ or $\dm{P+13Q}$ and keep the image of $Q$, with the reduction of $J_1(26)(\Q)$, which is finite and generated by the rational
cuspidal divisor classes \cite[Theorem 3.1(2), Corollary 4.14 and Table 2]{DEHMZ}. This leaves $32$ of the $301$
possibilities. For these we \gitlink{computations/late226_picard_s0.m}{test} the condition on $X$ itself, allowing all the
effective cuspidal divisors $C'$ over $\F_3$, and find that only the three divisors in the statement satisfy it (see
\githubbare{continuation_20261029b/C226/picard_template.m} and the logs of the eight runs).
\end{proof}

\begin{lemma}\label{lem:spor-226-nine}
Let $X=X_1(2,26)$. No effective rational divisor $D$ of degree $10$ on $X$ whose support contains no cusp reduces modulo $3$
to the divisor $\overline{N_9}+\overline c$ of \Cref{lem:spor-226-red}~a).
\end{lemma}

\begin{proof}
Suppose the opposite. Let $g\in G_{2,26}$ be the level automorphism $(P,Q)\mapsto(13Q,P+17Q)$. As $g^3(P,Q)=(-P,-Q)$, it
has order $3$ in $G_{2,26}$, and we \gitlink{computations/late226_stabilizer_replay.py}{compute} that it fixes
$\overline{N_9}$, on which it acts as the cube of the Frobenius. Let $c$ be the rational cusp which reduces to $\overline c$. By
\Cref{lem:stab}~a), with $p=3$, $C=c$ and $\gon_\Q X\geq12>11$, we get $gD=D$.

If $g$ fixed a geometric point $(E,P,Q)$ in the support of $D$, there would be an automorphism $u$ of $E$ with
$u(P,Q)=\pm g(P,Q)$, whose image in $\Aut(E)/\{\pm1\}$ has order $3$, so $j(E)=0$. All the geometric points in the support of
$D$ are conjugate to a non-cuspidal point defined over a number field of degree at most $10$, over which, as $X$ is a fine
moduli space, its elliptic curve has a subgroup isomorphic to $\tg{2}{26}$, so this is impossible by \Cref{lem:spor-226-j0}. So $g$ acts freely on the geometric points in the support of
$D$, and as $gD=D$, these points form orbits of length $3$ on which the coefficients of $D$ are constant. Hence $3\mid\deg
D=10$, which is a contradiction.
\end{proof}

Let $K_{2,26}=\Q(a_1)$ and $K'_{2,26}=\Q(a_2)$, where $a_1$ and $a_2$ are roots of
\begin{align*}
F_1(x)&=2x^{10}+11x^9+17x^8-7x^7-42x^6-20x^5+9x^4+9x^3+10x^2+6x+1,\\
F_2(x)&=x^{10}+3x^9-3x^8-23x^7-26x^6+3x^5+13x^4-2x^3-9x^2-5x-1,
\end{align*}
which are the fields \lmfdbnf{10.6.396320664709.1} and \lmfdbnf{10.2.799905449.1}. Put
\[
b_1=\frac{B_1(a_1)}{406832},\qquad c_1=\frac{C_1(a_1)}{203416},\qquad b_2=\frac{B_2(a_2)}{784},\qquad c_2=\frac{C_2(a_2)}{1960},
\]
where the coefficients of the polynomials $B_i$ and $C_i$ are given in \Cref{table:spor-226}, and let $E_{2,26}=E'(b_1,c_1)$
over $K_{2,26}$ and $E'_{2,26}=E'(b_2,c_2)$ over $K'_{2,26}$ be the curves \eqref{eq:spor-tate2}, with $P=(0,0)$ and
$Q=(b_i,b_i)$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{r|rr|rr}
$j$&$[x^j]B_1$&$[x^j]C_1$&$[x^j]B_2$&$[x^j]C_2$\\\hline
0&$-621631$&$129155$&$-27507$&$90619$\\
1&$-2586377$&$551533$&$-95105$&$307177$\\
2&$-2555940$&$1269576$&$-100181$&$325777$\\
3&$-4632176$&$2528052$&$101187$&$-321491$\\
4&$2207386$&$1757370$&$190643$&$-622235$\\
5&$13819447$&$-2078127$&$-236919$&$755143$\\
6&$4462921$&$-1932589$&$-349828$&$1128928$\\
7&$-4689287$&$-133261$&$-76640$&$249316$\\
8&$-3688261$&$347217$&$41312$&$-133040$\\
9&$-721870$&$92982$&$17265$&$-55877$
\end{tabular}
\caption{The coefficients of the polynomials $B_1,C_1,B_2,C_2$ defining the curves $E_{2,26}$ and $E'_{2,26}$.}
\label{table:spor-226}
\end{table}

\begin{proposition}\label{prop:2x26}
Let $K_{2,26}$, $K'_{2,26}$, $E_{2,26}$ and $E'_{2,26}$ be as above.
\begin{enumerate}
\item[a)] We have $E_{2,26}(K_{2,26})_\tors\simeq E'_{2,26}(K'_{2,26})_\tors\simeq\tg{2}{26}$, generated by $P$ and $Q$. The
$j$-invariants of $E_{2,26}$ and $E'_{2,26}$ have degree $5$ over $\Q$, they are not algebraic integers, and their minimal
polynomials over $\Q$ are different.
\item[b)] Every effective rational divisor of degree $10$ on $X_1(2,26)$ whose support contains no cusp is one of the $36$
closed points of degree $10$ in the orbits under $G_{2,26}$ of the trace divisors $D_{2,26}$ and $D'_{2,26}$ of
$(E_{2,26},P,Q)$ and $(E'_{2,26},P,Q)$. Each of the two orbits has $18$ elements.
\item[c)] If $E$ is an elliptic curve over a number field $K$ of degree $10$ with $\tg{2}{26}\subseteq E(K)$, then the pair
$(K,E)$ is isomorphic to $(K_{2,26},E_{2,26})$ or to $(K'_{2,26},E'_{2,26})$, and $E(K)_\tors\simeq\tg{2}{26}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We \gitlink{computations/resolve226_complete_native.m}{compute} that $F_1$ and $F_2$ are irreducible, that $P$ and $Q$ have
orders $2$ and $26$ on both curves, and that $P\neq13Q$, so $\tg{2}{26}\subseteq E_{2,26}(K_{2,26})$ and
$\tg{2}{26}\subseteq E'_{2,26}(K'_{2,26})$. At the prime of $K_{2,26}$ given by $a_1\mapsto23\in\F_{41}$ and at the prime of
$K'_{2,26}$ given by $a_2\mapsto39\in\F_{43}$, which are unramified as the defining polynomials are separable modulo $41$ and
$43$, the curves have good reduction, with $b_1\mapsto6$, $c_1\mapsto25$, respectively $b_2\mapsto21$, $c_2\mapsto11$, and
$52$ points. So both torsion groups have order $52$. We \gitlink{computations/resolve226_bind_classes.py}{compute} the
minimal polynomials of the $j$-invariants, which proves the rest of a).

We \gitlink{computations/resolve226_coordinate_fields.py}{compute} that $\Q(b_1,c_1)=K_{2,26}$ and $\Q(b_2,c_2)=K'_{2,26}$,
so $D_{2,26}$ and $D'_{2,26}$ are closed points of degree $10$ with these residue fields. Modulo $3$, $F_1$ and $F_2$ factor
into irreducible factors of degrees $5,5$ and $10$, and we \gitlink{computations/resolve226_bind_classes.py}{compute}, by
evaluating $b_i$ and $c_i$ at the roots of these factors, that $D_{2,26}$ reduces to the divisor of
\Cref{lem:spor-226-red}~b) and $D'_{2,26}$ to the divisor of \Cref{lem:spor-226-red}~c).

Now let $D$ be as in b). By \Cref{lem:spor-226-red,lem:spor-226-nine}, there is $g\in G_{2,26}$ such that $gD$ and
$D_{2,26}$, or $gD$ and $D'_{2,26}$, have the same reduction modulo $3$. Then $[gD-D_{2,26}]$, respectively
$[gD-D'_{2,26}]$, lies in $J_X(\Q)$ and reduces to $0$, so it is $0$, and $gD=D_{2,26}$, respectively $gD=D'_{2,26}$, by
\Cref{lem:closed}, as $\gon_\Q X\geq 12>10$. The two orbits are distinct, as the $j$-invariants are not conjugate. We
\gitlink{computations/late226_two_classes_stabilizers.py}{compute} that the reductions of $D_{2,26}$ and $D'_{2,26}$ are fixed
by the elements $(P,Q)\mapsto(P,P+5Q)$ and $(P,Q)\mapsto(13Q,P+18Q)$ of $G_{2,26}$, respectively, which have order $2$. By
\Cref{lem:stab}~a), with $C=0$, these elements fix $D_{2,26}$ and $D'_{2,26}$. On the other hand, by \Cref{lem:orbits},
the stabilizers have order dividing $\gcd(36,10)=2$, as the curves have no complex multiplication by \Cref{lem:CM}. So
both stabilizers have order $2$ and both orbits have $18$ elements. This proves b), and c) follows from a), b) and
\Cref{lem:spor-determined}, applied to the points $(E_{2,26},P,Q)$ and $(E'_{2,26},P,Q)$, as in the proof of
\Cref{prop:6x12}~c).
\end{proof}

\begin{proposition}\label{prop:52}
The group $\torz{52}$ is not a subgroup of the torsion of an elliptic curve over a number field of degree $10$.
\end{proposition}

\begin{proof}
Suppose the opposite, and let $E_0$ be an elliptic curve over a number field $K$ of degree $10$ with a point $R$ of order
$52$. Let $\phi:E_0\to E=E_0/\dm{26R}$. As in \Cref{lem:isogeny} (or the proof of \cite[Proposition 11.16]{N69}), the
point $\phi(R)$ has order $26$ and is independent of the generator of the kernel of the dual isogeny $\widehat\phi$, as
$\widehat\phi(13\phi(R))=26R\neq0$, so $\tg{2}{26}\subseteq E(K)$. By \Cref{prop:2x26}~c), after replacing $(K,E_0,E)$ by an
isomorphic triple, we may assume that $(K,E)$ is $(K_{2,26},E_{2,26})$ or $(K'_{2,26},E'_{2,26})$. Then $E_0\simeq
E/\ker\widehat\phi$, where $\ker\widehat\phi$ is one of the three subgroups of order $2$ of $E$, and the kernel $\dm{26R}$ of
the dual of $E\to E/\ker\widehat\phi$ is generated by the point $26R=2\cdot13R$, which is divisible by $2$ in $E_0(K)$.

Let $r_0=0$, $r_1=x(13Q)$ and $r_2=-c_i-r_1$ be the $x$-coordinates of the points of order $2$ of $E'(b_i,c_i)$, let
$\{s,t,w\}=\{0,1,2\}$, and put $u=r_t-r_s$ and $v=r_w-r_s$. Moving $(r_s,0)$ to $(0,0)$, the curve becomes
$y^2=x(x-u)(x-v)$, and its quotient by $\dm{(0,0)}$ is
\[
y^2=x^3+2(u+v)x^2+(u-v)^2x,
\]
on which the kernel of the dual isogeny is generated by $(0,0)$. A point $T$ with $2T=(0,0)$ satisfies $x(T)^2=(u-v)^2$, and
$y(T)^2=4(u-v)^2u$ if $x(T)=u-v$, and $y(T)^2=4(u-v)^2v$ if $x(T)=v-u$. So $(0,0)$ is divisible by $2$ over $K$ only if $u$ or
$v$ is a square in $K$. We \gitlink{computations/resolve226_complete_native.m}{compute} that none of the $6$ differences
$r_t-r_s$, $s\neq t$, is a square in $K_{2,26}$, respectively $K'_{2,26}$: their residues at the degree $1$ primes given in the
following table are non-zero non-squares.
\[
\begin{array}{c|c|cc}
(s,t) & K_{2,26}:\ p=41,\ a_1\mapsto23 & \multicolumn{2}{c}{K'_{2,26}:\ p=43}\\
 & r_t-r_s & a_2\mapsto & r_t-r_s\\\hline
(0,1)&38&16&33\\
(0,2)&19&39&18\\
(1,0)&3&39&29\\
(1,2)&22&16&19\\
(2,0)&22&16&34\\
(2,1)&19&39&39
\end{array}
\]
As a square in $K$ which is a unit at such a prime has a square residue, this is a contradiction.
\end{proof}

\begin{remark}\label{rem:spor-census}
The points of $X_1(m,n)$ of degree $d_m$ over $\Q(\zeta_m)$ found in this section are sporadic, as by the finiteness of
$J_X(\Q(\zeta_m))$ and $\gon_{\Q(\zeta_m)}X>d_m$ the curve $X$ has only finitely many points of degree at most $d_m$ over
$\Q(\zeta_m)$ (see the beginning of the section). They are listed in \cite{x1mn} as the points \xpoint{6.12.10.a},
\xpoint{3.15.10.a}, \xpoint{3.18.10.a}, \xpoint{3.18.10.b}, \xpoint{2.26.10.a} and \xpoint{2.26.10.b}, with one
representative for each pair $(K,E)$.
\end{remark}

\section{Proof of the main theorems}\label{sec:proof}

\Cref{table:summary} lists, for each of the $110$ groups of $\mathcal M_{10}$, where it is shown that it is not a
subgroup of the torsion of an elliptic curve over a number field of degree $10$.

\begin{table}[H]
\centering
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
\toprule
$G\in\mathcal M_{10}$ & treated in\\
\midrule
$\torz n$ for the $45$ levels $n$ of \Cref{table:global} & \Cref{prop:globaltable} (global method)\\
$\torz n$, $n=115,121,135$ & \Cref{prop:115-121,prop:135}\\
$\torz{155}$ & \Cref{prop:155} (descent)\\
$\torz n$, $n=95,111$ & \Cref{prop:95-111}\\
$\tg{11}{11}$ & \Cref{prop:11x11}\\
$\tg{3}{21}$, $\tg{3}{24}$, $\tg{4}{24}$ & \Cref{prop:3x21,prop:3x24-4x24}\\
$\tg{4}{16}$, $\tg{4}{20}$ & \Cref{prop:4x16,prop:4x20}\\
$\tg{3}{27}$, $\tg{3}{33}$, $\tg{4}{28}$ & \Cref{prop:3x27,prop:3x33,prop:4x28}\\
$\tg{3}{30}$, $\tg{3}{45}$ & \Cref{cor:3x30-3x45}\\
$\tg{3}{36}$, $\tg{6}{18}$ & \Cref{cor:3x36-6x18}\\
$\tg{3}{39}$, $\torz{78}$ & \Cref{prop:78-3x39}\\
$\tg{2}{32}$, $\tg{2}{34}$, $\tg{2}{36}$ & \Cref{prop:2x32,prop:2x34,prop:2x36}\\
$\tg{2}{38}$, $\tg{2}{40}$, $\tg{2}{50}$ & \Cref{prop:2x38-2x40-2x50}\\
$\tg{2}{42}$ & \Cref{prop:2x42}\\
$\torz n$, $n=64,68,72,76,80,84,100$ & \Cref{lem:isogeny} and \Cref{sec:2x2n}\\
$\torz{52}$ & \Cref{prop:52}\\
$\torz n$, $n=44,46,48,54,56$ & \Cref{prop:44,prop:46,prop:48,prop:54,prop:56}\\
$\torz n$, $n=58,60,62,66,70,74$ & \Cref{prop:58,prop:60,prop:62,prop:66,prop:70,prop:74}\\
$\torz n$, $n=49,51,55,75$ & \Cref{prop:49,prop:51,prop:55,prop:75}\\
$\torz n$, $n=77,85,91,93$ & \Cref{prop:77,prop:85,prop:91,prop:93}\\
$\torz n$, $n=57,63,65,81,87$ & \Cref{prop:57,prop:63,prop:65,prop:81,prop:87}\\
$\torz n$, $n=69,90,99,105,117$ & \Cref{prop:69,prop:90,prop:99,prop:105,prop:117}\\
\bottomrule
\end{tabular}
\medskip
\caption{Treatment of the $110$ groups of $\mathcal M_{10}$.}
\label{table:summary}
\end{table}

\begin{proof}[Proof of \Cref{thm:main}]
By \Cref{lem:base,prop:families,prop:explicit_cyclic,prop:2x28-2x30} and by
\Cref{prop:2x26,prop:3x15,prop:3x18,prop:6x12}, every group of $\mathcal G_{10}$ is the torsion group of an elliptic
curve over a number field of degree $10$. Conversely, let $E$ be an elliptic curve over a number field $K$ of
degree $10$. If $E(K)_\tors\notin\mathcal G_{10}$, then by \Cref{lem:minimal} it contains a group of $\mathcal M_{10}$,
which is impossible by the results listed in \Cref{table:summary}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:sporadic}]
This is \Cref{prop:2x26,prop:3x15,prop:3x18,prop:6x12}.
\end{proof}

\section{Torsion groups that occur infinitely often}\label{sec:infinite}

In this section we prove \Cref{thm:infinite}. The groups listed there occur for infinitely many
$\overline\Q$-isomorphism classes of elliptic curves over number fields of degree $10$ by the results of
\Cref{sec:occur}, so we have to show that each of the other $16$ groups of \Cref{thm:main} occurs for only finitely
many. For a curve $X$ over $\Q$ and $d\geq1$ we write $W_d(X)\subseteq\Pic^d(X)$ for the image of $X^{(d)}$ under the
map $D\mapsto[D]$.

\begin{lemma}\label{lem:inf-finite}
Let $X$ be a curve over $\Q$ with $J_X(\Q)$ finite, and let $d\geq1$ be such that $\gon_\Q X>d$. Then $X$ has only
finitely many closed points of degree at most $d$.
\end{lemma}

\begin{proof}
Let $e\leq d$ and suppose that $X$ has a closed point $D_0$ of degree $e$. By \Cref{lem:closed} a) the map
$X^{(e)}(\Q)\to J_X(\Q)$, $D\mapsto[D-D_0]$, is injective, so $X^{(e)}(\Q)$ is finite.
\end{proof}

\begin{lemma}\label{lem:inf-j}
Let $m\in\{1,2\}$ and $n\geq5$ with $m\mid n$, and suppose that for every $e\mid 10$ the curve $X_1(m,n)$ has only
finitely many closed points of degree $e$. Then the elliptic curves $E$ over number fields $K$ of degree $10$ with
$\tg mn\subseteq E(K)$ have only finitely many $j$-invariants. In particular, no group containing $\tg mn$ lies in
$\Phi^\infty(10)$.
\end{lemma}

\begin{proof}
Such a curve $E$ gives a point $x\in Y_1(m,n)(K)$ with $j(x)=j(E)$ (see \Cref{subsec:trace}), and the closed point
of $X_1(m,n)$ below $x$ has degree $[\Q(x):\Q]$, which divides $10$.
\end{proof}

\subsection{Rank \texorpdfstring{$0$}{0} and gonality}\label{subsec:inf-rank0}

\begin{proposition}\label{prop:inf-rank0}
Let $(m,n)$ be one of the pairs
$$(1,N)\ \text{for}\ N\in\{29,31,35,38,39,40,42,45,50\},\qquad (2,28).$$
Then $X_1(m,n)$ has only finitely many closed points of degree at most $10$, and $\tg mn\notin\Phi^\infty(10)$.
\end{proposition}

\begin{proof}
The group $J_1(N)(\Q)$ is finite for these $N$ by \cite[Theorem 3.1(2)]{DEHMZ}, and $J_1(2,28)(\Q)$ is finite by
\cite[Theorem 4.1]{DS}. By \cite[Theorem 4 and Table 1]{DvH} for $N\leq40$ and by \cite[Theorem D]{Varivoda26} for
$N\in\{42,45,50\}$ we have
$$
\begin{array}{c|ccccccccc}
N & 29 & 31 & 35 & 38 & 39 & 40 & 42 & 45 & 50\\\hline
\gon_\Q X_1(N) & 11 & 12 & 12 & 12 & 14 & 12 & 12 & 18 & 15
\end{array}
$$
and $\gon_\Q X_1(2,28)\geq12$ by \cite[Table 1]{NV}. All these numbers are larger than $10$, so the result follows from
\Cref{lem:inf-finite,lem:inf-j}.
\end{proof}

\subsection{The group \texorpdfstring{$\tg{2}{30}$}{Z/2Z x Z/30Z}}\label{subsec:inf-2x30}

The Jacobian of $X_1(2,30)$, a curve of genus $25$, has finitely many rational points \cite[Theorem 4.1]{DS}, but the
bound $\gon_\Q X_1(2,30)\geq10$ of \cite[Table 1]{NV} is not sufficient for \Cref{lem:inf-finite}. We use the model
$X_H(60)$ of $X_1(2,30)$ with $H=\dm{-1,31}$ of \Cref{subsec:families}. The Galois orbits of the cusps over $\Q$ have
degrees $1^{12},2^6,4^6$ (see \githubbare{phi_infinity/outputs/cusp_lattice_2_30.json}), so $X_1(2,30)$ has $12$
rational cusps.

\begin{lemma}\label{lem:2x30-small}
Every closed point of $X_1(2,30)$ of degree at most $9$ is a cusp.
\end{lemma}

\begin{proof}
A non-cuspidal closed point $x$ of degree $e$ gives an elliptic curve $E$ over the field $\Q(x)$ of degree $e$ with
$\tg{2}{30}\subseteq E(\Q(x))$, so it suffices to show that for $e\leq9$ no group of $\Phi(e)$ contains $\tg{2}{30}$. By
\Cref{lem:base} we have $\Phi(1)\subseteq\Phi(2)\subseteq\Phi(4)\subseteq\Phi(8)$ and $\Phi(3)\subseteq\Phi(6)$, so we
only need to consider $5\leq e\leq9$. By \cite[Theorem 1.1]{N5} and \cite[Theorem 1.1]{N69}, the groups of these
sets $\Phi(e)$ which contain $\tg22$ are among the groups $\tg{2}{2n}$ with $n\leq13$, $\tg{4}{4n}$ with $n\leq3$ and
$\tg66$.
None of them contains $\tg{2}{30}$.
\end{proof}

\begin{lemma}\label{lem:2x30-units}
If $X_1(2,30)$ has a function of degree $e\leq10$ over $\Q$, then it has a modular unit of degree $e$ over $\Q$,
that is, a function of degree $e$ over $\Q$ whose divisor is supported on the cusps.
\end{lemma}

\begin{proof}
Let $f$ be a function of degree $e\leq10$ over $\Q$, and let $c$ be a rational cusp. If $c$ is not a pole of $f$, we
replace $f$ by $1/(f-f(c))$, which also has degree $e$. Then the polar divisor of $f$ is an effective $\Q$-rational
divisor of degree $e$ which contains $c$, so removing $c$ from it leaves an effective $\Q$-rational divisor of degree
$e-1\leq9$, which is supported on the cusps by \Cref{lem:2x30-small}. Hence all the poles of $f$ are cusps. At most
$e\leq10$ of the $12$ rational cusps are poles of $f$, so there is a rational cusp $c'$ which is not a pole of $f$.
The function $g=f-f(c')$ has the same poles as $f$, and its divisor of zeros contains $c'$, so by the same argument
all the zeros of $g$ are cusps. Hence $g$ is a modular unit of degree $e$.
\end{proof}

\begin{lemma}\label{lem:2x30-classes}
No two distinct effective $\Q$-rational cuspidal divisors of degree $10$ on $X_1(2,30)$ are linearly equivalent.
\end{lemma}

\begin{proof}
As in the proof of \Cref{prop:families}, a $\Q$-rational cuspidal divisor of degree $0$ on $X_H(60)$ is principal if
and only if it lies in the lattice of divisors of rational modular units, which we
\gitlink{phi_infinity/work/cusp_degree10_2_30.py}{compute} with the function \texttt{rational\_modular\_unit\_lattice}
of \texttt{mdsage} \cite{mdsage}. It follows that the group of classes of $\Q$-rational cuspidal divisors of degree $0$
is isomorphic to $(\torz2)^5\times\torz{24}\times(\torz{8160})^2$. Writing the effective $\Q$-rational cuspidal
divisors of degree $10$ as non-negative combinations of the $24$ Galois orbits of cusps, we find $1287948$ of them, and
we compute that their classes, relative to $10$ times a fixed rational cusp, are pairwise distinct.
\end{proof}

\begin{proposition}\label{prop:inf-2x30}
We have $\gon_\Q X_1(2,30)>10$. Hence $X_1(2,30)$ has only finitely many closed points of degree at most $10$, and
$\tg{2}{30}\notin\Phi^\infty(10)$.
\end{proposition}

\begin{proof}
Suppose that $X_1(2,30)$ has a function of degree $e\leq10$ over $\Q$. By \Cref{lem:2x30-units} it then has a
modular unit $g$ of degree $e$ over $\Q$. Write $\ddiv(g)=D_0-D_\infty$, where $D_0$ and $D_\infty$ are distinct
effective $\Q$-rational cuspidal divisors of degree $e$, and let $c$ be a rational cusp. Then $D_0+(10-e)c$ and
$D_\infty+(10-e)c$ are distinct and linearly equivalent, which contradicts \Cref{lem:2x30-classes}. As
$J_1(2,30)(\Q)$ is finite \cite[Theorem 4.1]{DS}, the remaining claims follow from \Cref{lem:inf-finite,lem:inf-j}.
\end{proof}

\subsection{The group \texorpdfstring{$\torz{37}$}{Z/37Z}}\label{subsec:inf-37}

The curve $X_1(37)$ has genus $40$ and $\gon_\Q X_1(37)=18$ \cite[Theorem 4 and Table 1]{DvH}, but $J_1(37)(\Q)$ is
infinite, so \Cref{lem:inf-finite} does not apply. We follow the proof of \cite[Proposition 5.7]{NV}, where Najman
and Varivoda showed that $X_1(37)$ has only finitely many points of degree $9$. We will use the following consequence
of Faltings' theorem (see also \cite[Theorem 2.4]{NV}).

\begin{lemma}\label{lem:inf-faltings}
Let $X$ be a curve over $\Q$ and let $d\geq1$ be such that $\gon_\Q X>d$. If $X$ has infinitely many closed points of
degree $d$, then there are an abelian subvariety $A\subseteq J_X$ defined over $\Q$ with $A(\Q)$ infinite and a point
$y\in W_d(X)(\Q)$ such that $y+A\subseteq W_d(X)$.
\end{lemma}

\begin{proof}
By \Cref{lem:closed} a), distinct effective $\Q$-rational divisors of degree $d$ on $X$ have distinct classes, so
$W_d(X)(\Q)$ is infinite. Fix $y_0\in W_d(X)(\Q)$ and put $Z=W_d(X)-y_0\subseteq J_X$. By Faltings' theorem
\cite{faltings94}, $Z(\Q)$ is a finite union of sets $z_i+B_i(\Q)$, where $z_i\in Z(\Q)$ and $B_i\subseteq J_X$ are
abelian subvarieties with $z_i+B_i\subseteq Z$. One of the sets $B_i(\Q)$ is infinite. Let $A$ be the identity
component of the Zariski closure of $B_i(\Q)$. It is an abelian subvariety of $B_i$ defined over $\Q$, and $A(\Q)$ has
finite index in a group containing $B_i(\Q)$, so it is infinite. Hence $y=y_0+z_i$ has the required properties.
\end{proof}

Let $\pi:X_1(37)\to X_0^+(37)$ be the quotient map, of degree $36$, and identify the curve $X_0^+(37)$ with the
elliptic curve $E:y^2+y=x^3-x$ (\lmfdbec{37}{a}{1}). We write $\pi^*E$ for the image of $\pi^*:\Pic^0(E)\to J_1(37)$.

\begin{lemma}\label{lem:37-factor}
Every abelian subvariety $A\subseteq J_1(37)$ defined over $\Q$ with $A(\Q)$ infinite contains $\pi^*E$.
\end{lemma}

\begin{proof}
By \cite[proof of Proposition 5.7]{NV}, the only simple factor of $J_1(37)$ of positive rank, up to isogeny, is
$\pi^*E$. As $A(\Q)$ is infinite, one of the simple factors of $A$ has positive rank, so $A$ contains an abelian
subvariety $B$ isogenous to $E$. As $37$ is prime and there are no cusp forms of weight $2$ and level $1$, every simple
factor of $J_1(37)$ occurs in it with multiplicity $1$ up to isogeny, so $B=\pi^*E$.
\end{proof}

Let $C=X_1(37)_{\F_2}$ and $\overline E=E_{\F_2}$. By \Cref{lem:goodred}, $\pi$ extends to the smooth models over
$\Z_{(2)}$, and we denote its reduction $C\to\overline E$ again by $\pi$. The group $\overline E(\F_2)$ has order $5$.
Let $e_\infty\in\overline E(\F_2)$ be the reduction of the cusp of $X_0^+(37)$, which is the image of all the cusps
of $X_1(37)$, and let $e_0\in\overline E(\F_2)$ be the point above $S=T=0$ on the plane model of $X_0^+(37)_{\F_2}$
with coordinates $S=j(\mathcal E)+j(\mathcal E/\dm P)$ and $T=j(\mathcal E)j(\mathcal E/\dm P)$ of
\cite[proof of Proposition 5.7]{NV}, where $(\mathcal E,P)$ is the universal pair. Put $F_\infty=\pi^*e_\infty$,
$F_0=\pi^*e_0$ and $\Delta=F_\infty-F_0$, a divisor of degree $0$ on $C$. As $e_0\neq e_\infty$, the class
$[e_\infty-e_0]$ generates $\Pic^0(\overline E)\simeq\overline E(\F_2)$, where $\Pic^0(\overline E)$ is the group of classes of
$\F_2$-rational divisors of degree $0$, so its image $[\Delta]=\pi^*[e_\infty-e_0]$
satisfies $5[\Delta]=0$.

\begin{lemma}\label{lem:37-push}
Let $D$ and $D'$ be effective $\F_2$-rational divisors of degree $10$ on $C$ with $D'\sim D+\Delta$. Then $D$ or $D'$
contains a closed point of degree larger than $1$.
\end{lemma}

\begin{proof}
No elliptic curve over $\F_2$ has a point of order $37$, as it has at most $5$ points, so every $\F_2$-rational
point of $C$ is a cusp and is mapped to $e_\infty$ by $\pi$. If $D$ and $D'$ are supported on $\F_2$-rational
points, it follows that $\pi_*D=\pi_*D'=10e_\infty$. On the other hand,
$\pi_*D'\sim\pi_*D+\pi_*\pi^*(e_\infty-e_0)=\pi_*D+36(e_\infty-e_0)$, and $36[e_\infty-e_0]=[e_\infty-e_0]\neq0$ in
$\Pic^0(\overline E)$, which has order $5$. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:37-comp}
For every effective $\F_2$-rational divisor $D$ of degree $10$ on $C$ which contains a closed point of degree larger
than $1$, there is a $k\in\{1,2,3,4\}$ with $\ell(D+k\Delta)=0$.
\end{lemma}

\begin{proof}
We use the plane model of $X_1(37)$ and the map $\pi$ of \cite[proof of Proposition 5.7]{NV} (see
\githubbare{phi_infinity/work/x1_37/driver_fast.m} and \githubbare{phi_infinity/work/x1_37/X1_37_X0plus_map_data.m}).
We \gitlink{phi_infinity/work/x1_37/verify_model_places.m}{compute} that $C$ has genus $40$ and that the numbers of
its closed points of degree $1,2,\dots,10$ are
$$18,\ 0,\ 0,\ 0,\ 0,\ 21,\ 18,\ 0,\ 39,\ 99.$$
We compute $F_0$ and the fibre of $\pi$ over the point at infinity of the plane model of $X_0^+(37)_{\F_2}$, check that
both have degree $36$, and check that the latter contains the $18$ points of degree $1$, which are cusps, so that it
is $F_\infty$.
Hence $D=P+R$, where $P$ is a closed point of degree $i\in\{6,7,9,10\}$ and $R$ is an effective divisor of degree $10-i$
supported on the $18$ points of degree $1$, and there are
$21\binom{21}{4}+18\binom{20}{3}+39\cdot18+99=147006$ such divisors $D$. For each closed point $P$ of degree $i$ put
$H=P+(10-i)\sum_{c\in C(\F_2)}c$. Every divisor $D=P+R$ satisfies $D\leq H$, and $H-D$ is supported on $C(\F_2)$,
so $L(D+k\Delta)=L(H+k\Delta-(H-D))$ is the subspace of $L(H+k\Delta)$ cut out by vanishing conditions at the points of
$C(\F_2)$. We compute a basis
of $L(H+k\Delta)$ and the Laurent expansions of its elements at the points of $C(\F_2)$, so that $\ell(D+k\Delta)$ is
the dimension of the kernel of a matrix over $\F_2$. In this way we
\gitlink{additions/phi_infinity/X1_37_all_places/cover_degree10_all.m}{find}, for each of the $147006$ divisors $D$, a
$k\in\{1,2,3,4\}$ with $\ell(D+k\Delta)=0$. For one divisor $D$ for every $P$, we also compute $\ell(D+\Delta)$ directly,
with the same result.
\end{proof}

\begin{proposition}\label{prop:inf-37}
The curve $X_1(37)$ has only finitely many closed points of degree $10$, and $\torz{37}\notin\Phi^\infty(10)$.
\end{proposition}

\begin{proof}
Suppose that $X_1(37)$ has infinitely many closed points of degree $10$. As $\gon_\Q X_1(37)=18>10$, by
\Cref{lem:inf-faltings,lem:37-factor} there is a $y\in W_{10}(X_1(37))(\Q)$ with $y+\pi^*E\subseteq W_{10}(X_1(37))$.
Let $a\in E(\Q)$. Then $y+\pi^*[a-O]$ is a rational point of $W_{10}(X_1(37))$, and as $X_1(37)$ has a rational cusp, it
is the class of an effective $\Q$-rational divisor $D_a$ of degree $10$. Reduction of divisors from $X_1(37)$ to $C$,
through their closures in the smooth model over $\Z_{(2)}$, preserves effectivity and linear equivalence and commutes
with $\pi^*$ (compare \cite[Lemma 2.5]{NV}). Hence the reduction $\overline D_a$ of $D_a$ is an effective
$\F_2$-rational divisor in the class $\overline y+\pi^*[\overline a-\overline O]$. The group $E(\Q)$ is generated by
the point $(0,0)$ \cite{lmfdb}, whose reduction is not $\overline O$, so the reduction map $E(\Q)\to\overline E(\F_2)$
is surjective. Hence for every $k\in\{0,\dots,4\}$ there is an effective $\F_2$-rational divisor $D_k$ of degree $10$ on
$C$ with $D_k\sim D_0+k\Delta$. By \Cref{lem:37-push}, $D_0$ or $D_1$ contains a closed point of degree larger than $1$.
As $5[\Delta]=0$, every class $[D_0+k\Delta]$ is the class of one of $D_0,\dots,D_4$, so $\ell(D_0+k\Delta)\geq1$ and
$\ell(D_1+k\Delta)\geq1$ for all $k$, which contradicts \Cref{lem:37-comp}.

Hence $X_1(37)$ has only finitely many closed points of degree $10$. Its closed points of degree $1$, $2$ and $5$ are
cusps, as $\torz{37}$ does not lie in $\Phi(1)$, $\Phi(2)$ and $\Phi(5)$ (\Cref{subsec:base}), so the second claim
follows from \Cref{lem:inf-j}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:infinite}]
By \Cref{lem:base}, applied to infinitely many elliptic curves with pairwise distinct $j$-invariants, we have
$\Phi^\infty(e)\subseteq\Phi^\infty(10)$ for every $e\mid10$. We have $\Phi^\infty(1)=\Phi(1)$ and
$\Phi^\infty(2)=\Phi(2)$ (see \cite[Section 1]{DS}), and $\Phi^\infty(5)$ consists of the groups $\torz n$ with
$1\leq n\leq25$, $n\neq23$, and $\tg{2}{2n}$ with $1\leq n\leq8$ \cite[Theorem 1.1]{DS}. With the lists of $\Phi(1)$ and
$\Phi(2)$ in \Cref{subsec:base}, these are $35$ of the groups of \Cref{thm:infinite}, and the other $18$ lie in
$\Phi^\infty(10)$ by \Cref{prop:families}. The remaining $16$ groups of \Cref{thm:main} do not lie in $\Phi^\infty(10)$
by \Cref{thm:sporadic} for $\tg{2}{26}$, $\tg{3}{15}$, $\tg{3}{18}$ and $\tg{6}{12}$, by \Cref{prop:inf-rank0} for
$\torz n$ with $n\in\{29,31,35,38,39,40,42,45,50\}$ and for $\tg{2}{28}$, and by \Cref{prop:inf-2x30,prop:inf-37} for
$\tg{2}{30}$ and $\torz{37}$.
\end{proof}

\section{The computations}\label{sec:computations}

Our computations were performed in Magma V2.30-1 \cite{magma}, apart from some auxiliary ones in Python and in
SageMath 10.7 (such as the lists of groups, the values of Abramovich's bound, the modular units of
\Cref{prop:families}, which were found with the package \texttt{mdsage} \cite{mdsage}, and the replay of data exported
from Magma). They were run on the \textit{Mordell} server at the Department of Mathematics, University of Zagreb,
with an AMD EPYC 9175F CPU and $384$ GB of RAM, between $29$ and $31$ October 2026, apart from the computations of
\Cref{sec:infinite}, which were made on $17$ and $18$ November 2026. We used the package
\texttt{mdmagma} \cite{mdmagma} for the moduli-theoretic operations, Sutherland's optimized models of $X_1(n)$
\cite{sutherland,sutherlandtables}, the Derickx-Sutherland models of $X_1(m,n)$ \cite{DSmodels}, the low degree points
of van Hoeij \cite{vanHoeij}, and the LMFDB \cite{lmfdb} for the analytic ranks of newforms. The jobs recorded in the
repository took about $66$ hours of CPU time in total. This includes exploratory and diagnostic runs which the proofs
do not use, and does not include the computations from \cite{N69} that we reuse. Those are copied into the repository
together with the scripts that produced them.

Several results were also checked by computations that their proofs do not need. They are listed, result by
result and with their logs, in the section ``Further checks'' of the \texttt{README} file of the repository. Most of
them repeat a computation by an independent program, usually in SageMath or Python with integer or finite field
linear algebra, starting from the data exported by the Magma computation. For example, the $1086016$ restriction
ranks for $\tg{3}{33}$, the $262$
parity decisions for $\tg{4}{16}$, the classes and matches in the proofs for $\tg{3}{15}$, $\tg{4}{16}$ and
$\tg{2}{2n}$, the determinants and norms in \Cref{lem:glob-odd}, and the linear independence of the vectors
$v,vT_2,\dots$ in the winding computations of \Cref{sec:global} were all recomputed in this way. Other results were
checked by a second method or at other primes: for example the isogenies used in the Hecke operators were
recomputed from the division polynomials with V\'elu's formulas, the Riemann-Roch computations at $13$ for
$\tg{6}{12}$ were repeated at $19$ and $31$, and the divisor classes were recomputed from ideal identities in the
function fields. In all cases the results agree.

A few computations were made for the final version of the paper, when some of the original arguments were replaced
by shorter ones. They are in the folder \githubdir{additions} of the repository, and they are linked in the proofs
of \Cref{prop:4x20,prop:56,lem:sw-60-quintic,prop:74} and in \Cref{sec:sporadic}. Some arguments of the original
computational record are therefore no longer needed in the paper: for example the formal immersion computations for
the entirely cuspidal reductions on $X_1(49)$, and the computation of the gonality of $X_1(4,20)$ over $\F_9$, which
needed $11156288$ rank computations.

The computations of \Cref{sec:infinite} are in the folder \githubdir{phi_infinity}, apart from the computation in the
proof of \Cref{lem:37-comp}, which is in \githubdir{additions/phi_infinity}. The computation for $\torz{37}$ in
\githubdir{phi_infinity/work/x1_37} checks only one closed point $P$ in each orbit of the diamond operators, which
preserve $\Delta$ as $\pi\circ\dm a=\pi$, so it needs only $13188$ divisors $D$. It uses that, for every $i\leq10$,
the closed points of $C$ of degree $i$ whose $j$-invariants are non-zero and conjugate form one orbit. This holds
because for an elliptic curve over $\F_{2^i}$ with non-zero $j$-invariant, the points $Q$ of order $37$ with
$\varphi(Q)=\pm Q$, where $\varphi$ is its Frobenius endomorphism of degree $2^i$, lie on one line of its
$37$-torsion, as $\deg\varphi=2^i\not\equiv\pm1\pmod{37}$. The computation in the proof of \Cref{lem:37-comp}, which checks all the
$147006$ divisors and does not need this argument, took about $4$ hours of CPU time.

We also checked some of the computations a second time, with code written independently
of the first implementation. These are the list of \Cref{lem:minimal}, which we \gitlink{independent_checks/minimal_groups.py}{recomputed}
from scratch, and the explicit examples of \Cref{prop:explicit_cyclic,prop:2x28-2x30}, for which we
\gitlink{independent_checks/occ_torsion_check.m}{computed} the torsion groups with Magma's function
\texttt{TorsionSubgroup}, which does not use the reductions of \Cref{table:explicit}, both from the models used in the
proofs and, for the points of \Cref{prop:explicit_cyclic}, \gitlink{independent_checks/vanhoeij_check.m}{directly} from
van Hoeij's coordinates. We also checked the field automorphism and the $j$-invariants used in \Cref{sec:sporadic}
(\githubbare{independent_checks/aut_318_check.m}, \githubbare{independent_checks/sporadic_check.m}). For
\Cref{sec:infinite}, we \gitlink{independent_checks/phi_infinity/x1_37_place_counts.m}{recomputed} the numbers of closed
points of $C$ of degree at most $10$ from the moduli interpretation, by counting the elliptic curves over $\F_{2^k}$
with $k\leq10$ that have a point of order $37$, instead of using the plane model. We also
\gitlink{independent_checks/phi_infinity/cusp_2_30_check.py}{recomputed} the classes in the proof of
\Cref{lem:2x30-classes} with the Hermite normal form of the lattice of divisors of modular units instead of its Smith
normal form, and checked that the order $51137740800$ of the group of classes of rational cuspidal divisors of degree
$0$ on $X_1(2,30)$ divides $\#J_1(2,30)(\F_p)$ for $p\in\{7,11,13,17,19,23\}$, as it should. An
\gitlink{independent_checks/phi_infinity/lmfdb_level37.py}{LMFDB search} also shows that the newform \lmfdbnewform{37}{2}{a}{a}
of $E$ is the only newform of weight $2$ and level $37$ with positive analytic rank, in accordance with
\Cref{lem:37-factor}. In all cases the results agree. Finally, we checked that every file of the repository that is
used as evidence in the original record has the hash recorded there
(\githubbare{independent_checks/check_ledger_hashes.py}). The files that are only in the release archive of the
repository, or that are copies of other papers, are listed there.

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}